\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Compact convex anti-de Sitter spacetimes are determined by the hyperbolic cone metrics on their boundary},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\eps}{\varepsilon}
\newcommand{\PSL}{\mathrm{PSL}_2(\R)}
\DeclareMathOperator{\id}{id}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\Teich}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}

\newcommand{\Hc}{\mathcal{H}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\ang}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\ind}{ind}
\newcommand{\AdS}{\mathrm{AdS}^3}
\newcommand{\so}{\mathfrak{so}(2,2)}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Om}{\Omega}
\newcommand{\Omt}{\widetilde{\Omega}}
\newcommand{\Ct}{\widetilde{C}}
\newcommand{\Cb}{\overline{C}}
\newcommand{\St}{\widetilde{S}}
\newcommand{\Sh}{\widehat{S}}
\newcommand{\Sit}{\widetilde{\Sigma}}
\newcommand{\Vt}{\widetilde{V}}
\newcommand{\Kb}{\mathbf{K}}
\newcommand{\GG}{\mathcal{N}}
\newcommand{\Zh}{Z}
\newcommand{\sg}{{\boldsymbol{\sigma}}}
\newcommand{\la}{\lambda}
\newcommand{\bil}[2]{\langle #1,#2\rangle}
\newcommand{\sys}{\operatorname{sys}}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Ad}{Ad}

\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\spn}{span}

\title[Convex boundaries of anti-de Sitter spacetimes]{Compact convex anti-de Sitter spacetimes are determined by the hyperbolic cone metrics on their boundary}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 53C50; Secondary 53C24, 30F60, 57K20, 57K35, 58E05, 52A15}
\keywords{anti-de Sitter spacetimes, convex core, convex surfaces, cone metrics, rigidity, earthquakes, measured laminations, shear coordinates, pleated surfaces}

\numberwithin{equation}{section}

\begin{document}

\begin{abstract}
Let $S$ be a closed oriented surface of genus at least two, and let $d_+$ and $d_-$ be hyperbolic metrics on $S$ with finitely many cone singularities, possibly none, all of angle greater than $2\pi$. We prove that exactly one marked globally hyperbolic maximal compact anti-de Sitter spacetime of dimension $2+1$ contains a past-convex Cauchy surface with metric $d_+$ and a future-convex Cauchy surface with metric $d_-$, and that these surfaces are unique. A surface without cone singularities is a boundary component of the convex core, or the core itself in the Fuchsian case. Without cone singularities this is the metric part of Mess's conjecture; in general it answers the uniqueness part of a question of Barbot et al. Existence was known. For convex cores we show moreover that the map from spacetimes to boundary metrics is a homeomorphism, and a $C^1$ diffeomorphism away from the Fuchsian locus. The two cases use two different theorems of Prosanov, Schlenker and Smith. With cone singularities we extend their index argument by a first-order expansion of pleated maps along converging measured laminations.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{The theorem}\label{sec:theorem}
Let $S$ be a closed oriented surface of genus $g\geq2$ with Teichm\"uller space $\Teich$. We study Lorentzian manifolds of dimension $2+1$ and constant curvature $-1$, which are called anti-de Sitter spacetimes. A spacetime is globally hyperbolic if it contains a Cauchy surface, that is, a spacelike surface that every inextendible causal curve meets exactly once. It is maximal if it does not embed isometrically into a larger spacetime with the same Cauchy surface, and compact if the Cauchy surface is compact. We consider globally hyperbolic maximal compact (GHMC) anti-de Sitter spacetimes whose Cauchy surfaces are homeomorphic to $S$.

All spacetimes are oriented and time oriented, and their spacelike surfaces carry the induced orientation. A \emph{marking} of a spacetime is a homotopy equivalence from $S$ to it that is homotopic to an orientation preserving homeomorphism onto a Cauchy surface; markings are considered up to homotopy. A map from $S$ to a spacetime is \emph{compatible} with the marking if it belongs to this homotopy class. An isometry between two marked spacetimes \emph{respects} or \emph{preserves the marking} if its composition with the marking of the first spacetime is the marking of the second one; if it also preserves the orientation and the time orientation, it is called a \emph{marked isometry}.

The identity component of the isometry group of anti-de Sitter space is $\PSL\times\PSL$, and the holonomy of a spacetime is therefore a pair of representations of $\pi_1(S)$ in $\PSL$, its left and its right part. Mess~\cite{Mes07} showed that both are holonomies of hyperbolic metrics on $S$, and that the pairs in $\Teich\times\Teich$ parametrize the spacetimes. If the two parts coincide, then the spacetime is called Fuchsian. Every spacetime contains a smallest non-empty closed convex subset that is homotopy equivalent to it, the \emph{convex core} $C$. For a Fuchsian spacetime it is a totally geodesic surface. In all other cases it has interior points and is bounded by two surfaces, one in the future and one in the past. Each of them is made of totally geodesic pieces and is bent along a measured geodesic lamination, and it carries a hyperbolic metric.

A spacelike Cauchy surface is \emph{future-convex} if its future is convex, and \emph{past-convex} if its past is convex. A future-convex surface lies in the past of the convex core and may touch it, and a past-convex surface lies in the future of the core. A future-convex surface $S_-$ and a past-convex surface $S_+$ together bound a convex domain that contains $C$. If the spacetime is Fuchsian, $S_-=S_+=C$ is allowed, and the domain is then replaced by the surface $C$. We ask to what extent this domain, and with it the spacetime, is determined by the metrics on $S_-$ and $S_+$.

By a \emph{cone metric} on $S$ we mean a hyperbolic metric with finitely many cone points, all of angle greater than $2\pi$; the set of cone points may be empty. So metrics without cone points are included, here and in the title. A \emph{convex realization} of a pair $(d_+,d_-)$ of such metrics consists of a GHMC anti-de Sitter spacetime $\Om$, a past-convex Cauchy surface $S_+\subset\Om$, a future-convex Cauchy surface $S_-\subset\Om$ and isometries $(S,d_\pm)\to S_\pm$ for the path metrics of these surfaces, which are compatible with the marking of $\Om$. Two realizations are considered equal if there is an isometry between the spacetimes that preserves the orientation, the time orientation and the marking and maps the surfaces to each other, compatibly with the isometries from $(S,d_\pm)$.

\begin{theorem}\label{thm:mainall}
Let $S$ be a closed oriented surface of genus at least two, and let $d_+$ and $d_-$ be hyperbolic metrics on $S$ with finitely many cone points, possibly none, all of angle greater than $2\pi$. Then the pair $(d_+,d_-)$ has exactly one convex realization $(\Om,S_+,S_-)$. If $d_+$ has no cone point, then $S_+$ is the future boundary component of the convex core of $\Om$, or the whole core if $\Om$ is Fuchsian. If $d_-$ has no cone point, then $S_-$ is the past boundary component of the core, or the whole core if $\Om$ is Fuchsian.
\end{theorem}

For two metrics without cone points a convex realization is therefore given by the convex core. If $d_+$ and $d_-$ are not isotopic, it is a spacetime whose convex core has the future boundary component $(S,d_+)$ and the past boundary component $(S,d_-)$, with the marking. If they are isotopic, it is a Fuchsian spacetime whose convex core, a totally geodesic surface, is isometric to $(S,d_+)$ with the marking. For metrics without cone points, Theorem~\ref{thm:mainall} thus says that every pair of points of $\Teich$ is the pair of the metrics on the boundary of the convex core of exactly one marked spacetime.

Mess asked whether every pair $(m_+,m_-)$ of hyperbolic metrics is obtained from exactly one spacetime as the pair of the metrics on the future and on the past boundary component of its convex core; see also~\cite[Question~3.3]{BBD12}. That the answer is positive is the metric part of Mess's conjecture~\cite[Conjecture~1.17]{BMS15}, and it is the case of Theorem~\ref{thm:mainall} without cone points. Barbot, Bonsante, Danciger, Goldman, Gu\'eritaud, Kassel, Krasnov, Schlenker and Zeghib~\cite[Question~3.6]{BBD12} ask more generally: ``Let $h_-$, $h_+$ be two hyperbolic metrics on $S$ with cone singularities of angle larger than $2\pi$. Is there a unique AdS manifold with convex, polyhedral boundary for which the induced metric on the boundary is given by $h_-$ and $h_+$?'' The word polyhedral is meant there in a wide sense: the boundary may have regions that are pleated along a measured lamination. The authors note that metrics without cone singularities are included, which is the question of Mess on the convex core. Theorem~\ref{thm:mainall} answers the uniqueness part of Question~3.6 completely. We compare with all convex realizations; that the surfaces of a convex realization are polyhedral in the wide sense is not assumed but proved in Section~\ref{sec:struct}.

The existence part was answered by Diallo~\cite{Dia13} if neither metric has a cone point, by Prosanov~\cite[Theorem~AdS2]{Pro25AdS} if both metrics have cone points, and in~\cite[Theorem~2]{TomA} in all cases. For pairs of cone metrics it is proved again in Proposition~\ref{prop:conn}, by approximation with smooth metrics and with the compactness results of~\cite{TomA}. The new statement is the uniqueness. For metrics without cone points it was proved in the first version of this paper and, in another way and also for spacetimes with particles, in~\cite{TomR}. Prosanov also proved the uniqueness for a non-empty open set of pairs with cone points on both sides that are small in a sense made precise there.

For two metrics without cone points Theorem~\ref{thm:mainall} follows from Theorem~\ref{thm:intro1} below, which is proved in Part~I, and from Lemma~\ref{lem:nocontact}, by which a convex surface without cone points is a boundary component of the convex core or the whole core. The case in which at least one metric has a cone point is proved in Part~II, where it is Theorem~\ref{thm:main}. The two parts are combined in Section~\ref{sec:mainproof}.

\subsection{Convex cores}
For a spacetime $M$ that is not Fuchsian we denote the metrics on the future and on the past boundary component of the convex core by $m_+,m_-\in\Teich$. The amount of bending is recorded by two measured geodesic laminations, $l$ in the future and $\mu$ in the past. Marked spacetimes, up to isometries that respect the marking and the time orientation, are the points of $\Teich\times\Teich$, and the Fuchsian ones form the diagonal $\Delta$. Let
\[
I\colon\Teich\times\Teich\to\Teich\times\Teich,\qquad I(M)=(m_+,m_-),
\]
where $m_+=m_-$ is the metric of the convex core if $M$ is Fuchsian. Diallo~\cite{Dia13} proved that $I$ is surjective. In Part~I we prove the following theorems.

\begin{theorem}\label{thm:intro1}
The map $I$ is a homeomorphism. It is of class $C^1$, and it is a $C^1$ diffeomorphism from the complement of $\Delta$ onto itself. In particular, a marked globally hyperbolic maximal compact anti-de Sitter spacetime is determined by the two points of $\Teich$ given by the metrics on the boundary of its convex core.
\end{theorem}

The main step is an infinitesimal statement, whose second part concerns the bending laminations. Since the space of measured laminations has no natural smooth structure, we explain in Section~\ref{sec:kernel} what it means that a deformation preserves them to first order.

\begin{theorem}\label{thm:intro2}
Let $M$ be a non-Fuchsian spacetime. Then the differential of $I$ at $M$ is injective. Moreover, no non-zero tangent vector at $M$ preserves both bending laminations to first order.
\end{theorem}

To compare the two statements we use earthquakes. The left earthquake along a weighted simple closed geodesic cuts the surface along the geodesic and glues it again after a translation to the left by the weight. For general measured laminations it is defined by continuity, and the right earthquake is its inverse. Let $E_L^l$ and $E_R^l$ be the corresponding maps of $\Teich$ to itself. If $M=(x,y)$ has the bending laminations $l$ and $\mu$, then $y=E_R^{2l}(x)=E_L^{2\mu}(x)$ by a theorem of Mess. Let $A,B\colon T_x\Teich\to T_y\Teich$ be the differentials of $E_R^{2l}$ and $E_L^{2\mu}$ at $x$ for fixed $l$ and $\mu$. In Section~\ref{sec:firstorder} we show that the kernel of $dI$ consists of the vectors $(n,-An)$ with $An=Bn$, and that $\det dI=2^{-(12g-12)}\det(\id-A^{-1}B)$ with respect to the Weil--Petersson volume. The bending laminations are preserved to first order by the vectors $(n,An)$ with $An=Bn$. Both parts of Theorem~\ref{thm:intro2} thus say that $\id-A^{-1}B$ is invertible. For convex co-compact hyperbolic manifolds the corresponding equivalence is due to Bonahon~\cite{Bon96}; see~\cite[Sec.~1.2]{DS26}.

We also estimate the holonomy in terms of the two metrics. We write $L_c(m)$ for the length of the closed geodesic homotopic to $c$ with respect to $m\in\Teich$.

\begin{theorem}\label{thm:intro3}
Let $M=(x,y)$ be a spacetime with $I(M)=(m_+,m_-)$. Then $L_c(x)+L_c(y)\le80\,(L_c(m_+)+L_c(m_-))$ for every closed curve $c$ on $S$ that is not contractible.
\end{theorem}

The constant $80$ is not optimal.

Theorems~\ref{thm:intro1} and~\ref{thm:intro2} can also be stated in terms of earthquakes on $S$, without reference to spacetimes. By Thurston's earthquake theorem, two points $x,y\in\Teich$ are joined by a unique left and by a unique right earthquake path.

\begin{corollary}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map that sends $(x,y)\in\Teich\times\Teich$ to the midpoints of the left and of the right earthquake path from $y$ to $x$ is a homeomorphism of $\Teich\times\Teich$.
\item If $l$ and $\mu$ are the bending laminations of a non-Fuchsian spacetime $(x,y)$, then $x$ is a non-degenerate fixed point of $E_L^{2l}\circ E_L^{2\mu}$, that is, $1$ is not an eigenvalue of the differential at $x$.
\end{enumerate}
\end{corollary}
\begin{proof}
The two midpoints are $m_+$ and $m_-$ by~\eqref{eq:mess}, so that~(a) is Theorem~\ref{thm:intro1}. The differential in~(b) is $A^{-1}B$, and~(b) is Theorem~\ref{thm:intro2}.
\end{proof}

Part~(a) answers~\cite[Question~3.4]{BBD12}. Finally, Theorem~\ref{thm:local} in Appendix~\ref{sec:appendix} states that every non-Fuchsian spacetime has a neighbourhood in which no two different spacetimes have the same pair of bending laminations, and we prove it directly from an infinitesimal rigidity theorem of Prosanov, Schlenker and Smith.

\subsection{Cone points}
In Part~II no assumption is made on the position of the surfaces: they may meet the convex core in closed geodesics, along whole subsurfaces, or not at all. Where a surface meets the core, it is a pleated surface, bent along a measured lamination of the boundary of the core that may have leaves which are not closed. By Theorem~\ref{thm:mainall}, a surface without cone points is a boundary component of the core, or the whole core if the spacetime is Fuchsian, also if the other surface has cone points. The convex realization depends continuously on the metrics. Metrics on $S$ converge uniformly if their distance functions converge uniformly on $S\times S$; the convergence of realizations is defined in Section~\ref{sec:conn}.

\begin{corollary}\label{cor:cont}
Let $d_n^\pm$ and $d_\pm$ be cone metrics on $S$ such that $d_n^\pm\to d_\pm$ uniformly; the number of cone points may vary. Then the convex realization $N_n$ of $(d_n^+,d_n^-)$ converges to the convex realization $N$ of $(d_+,d_-)$. If the two surfaces of $N$ do not meet the convex core, then the same is true for $N_n$ for all large $n$.
\end{corollary}

\subsection{What was known}
For smooth metrics the corresponding problem is solved: the existence of a spacetime with two given smooth metrics of curvature less than $-1$ on the boundary is due to Tamburelli~\cite{Tam18}, and the uniqueness to Prosanov, Schlenker and Smith~\cite{PSS26}. Before, Labourie and Schlenker~\cite{LS00} had treated the Fuchsian case, and Bonsante, Mondello and Schlenker~\cite{BMS15} certain pairs of constant curvatures. Prosanov and Schlenker~\cite[Theorems~1.1 and~1.3]{PS26} proved the uniqueness near the Fuchsian spacetimes, for smooth boundaries and for polyhedral boundaries that do not meet the convex core and have vertices on both sides. For a single convex surface in a Fuchsian spacetime, existence and uniqueness for cone metrics are due to Fillastre~\cite{Fil11}; Labeni~\cite{Lab22} proved that every metric of curvature at most $-1$ in the sense of Alexandrov is realized by a convex surface in a Fuchsian spacetime, and it is proved in~\cite[Theorem~3]{TomL} that this surface is unique among the surfaces in Fuchsian spacetimes. If one metric and one half of the holonomy are given instead of two metrics, existence is due to Tamburelli~\cite[Proposition~6.1]{Tam18} and uniqueness to Chen and Schlenker~\cite[Theorem~1.1]{CS25} for smooth metrics; for cone metrics existence, and uniqueness for a non-empty open set of metrics, are due to Prosanov~\cite[Theorem~AdS1]{Pro25AdS}, and uniqueness in general is~\cite[Theorem~1]{TomA}, where also metrics of curvature at most $-1$ in the sense of Alexandrov are treated. The analogous problem for flat spacetimes, with one polyhedral surface in each of the two spacetimes of a given holonomy, was solved by Fillastre and Prosanov~\cite{FP25}. The analogous questions for convex hulls of quasicircles are studied in~\cite{BDMS21}. For convex subsets of anti-de Sitter space whose ideal boundary is a quasi-circle, without a group action, Mesbah~\cite[Theorem~1.4]{Mes26} proved the existence for two smooth metrics and a given gluing map, and asks for the uniqueness~\cite[Question~1.5]{Mes26}; our theorem does not answer this question.

Mess also asked whether a spacetime is determined by its two bending laminations. In the form given in~\cite{BS12}, the question is whether every pair of measured laminations that fill the surface is realized by exactly one spacetime. Bonsante and Schlenker~\cite{BS12} proved the existence part, and uniqueness if the laminations are small. Prosanov, Schlenker and Smith~\cite{PSS26} proved uniqueness in general; another proof, also for spacetimes with particles of angles smaller than $\pi$, is in~\cite[Theorem~1.2]{TomR}. They deduced it from the rigidity of spacetimes with smooth strongly convex boundary with respect to the metrics induced on the boundary.

These questions are analogues of conjectures of Thurston on quasi-Fuchsian hyperbolic manifolds. Dular and Schlenker proved that a convex co-compact hyperbolic manifold is determined by the induced metric on the boundary of its convex core~\cite{DS26} and, if it is not Fuchsian, by the bending lamination~\cite{DS24}. For quasi-Fuchsian manifolds the existence of a manifold with given bending laminations is due to Bonahon and Otal~\cite{BO04}, under the necessary conditions on the laminations, and existence for given induced metrics follows from work of Labourie~\cite{Lab92}; see~\cite{DS24,DS26} for the history. Dular and Schlenker~\cite{DS26} also prove infinitesimal rigidity with respect to the induced metric and with respect to the bending lamination away from the Fuchsian locus. Their proof is based on an integration by parts and on estimates for the dual volume. The $C^1$ regularity of the induced metric is due to Bonahon~\cite{Bon98} in the hyperbolic case.

\subsection{What remains open}
In a remark after Question~3.6 the authors of~\cite{BBD12} suggest the same statement for all pairs of metrics of curvature at most $-1$ in the sense of Alexandrov. The existence of a spacetime for two such metrics is proved in~\cite[Theorem~2]{TomA}. Their uniqueness remains open; this includes the case of a smooth metric on one side and a cone metric on the other. Our proof uses at several places that the surfaces are polyhedral away from the convex core, with vertices at the cone points.

\subsection{What the proofs use}
Both parts depend on the preprint~\cite{PSS26} of Prosanov, Schlenker and Smith, through two different uniqueness theorems.

Part~I uses, apart from Mess's description of the convex core and an elementary lemma from~\cite{BS12} on closed curves, one external theorem on convex cores, the uniqueness theorem of Prosanov, Schlenker and Smith~\cite[Thm.~1.1.7]{PSS26}: a non-Fuchsian spacetime is determined by its bending laminations. It enters only into the proof of Theorem~\ref{thm:main2}, and only in the local form of Theorem~\ref{thm:local}, for which Appendix~\ref{sec:appendix} gives a direct proof, which uses their infinitesimal rigidity theorem~\cite[Thm.~1.1.5]{PSS26}. Theorem~\ref{thm:intro1} also requires that the map $I$ is proper. This is a theorem of Diallo~\cite{Dia13}, who deduced existence from it. In Section~\ref{sec:proper} we prove it in another way, as a consequence of Theorem~\ref{thm:intro3}. Diallo's compactness result also enters into the proof of the uniqueness theorem in~\cite{PSS26}. The other ingredients of Part~I concern the Teichm\"uller space of $S$. They are the earthquake theorem of Thurston~\cite{Thu86,Ker83}, the analyticity of earthquakes, due to Kerckhoff~\cite{Ker85}, Wolpert's description of earthquakes as Hamiltonian flows~\cite{Wol83}, and the shear coordinates of Thurston and Bonahon~\cite{Bon96}. The statements are given in Section~\ref{sec:prelim}.

Part~II depends on the theorem of Prosanov, Schlenker and Smith on smooth metrics~\cite[Theorem~1.1.4]{PSS26}: we use that two smooth metrics of curvature less than $-1$ are realized by exactly one convex domain with smooth strongly convex boundary. We also use their description of cocycles by vector fields on the limit curve~\cite[Lemma~2.3.8]{PSS26}, and their method. The index argument is theirs: they transform an infinitesimal deformation into a tangential vector field on a convex sphere in Euclidean space, show that its zeros have positive index, and compare the number of zeros with the Euler characteristic. They attribute the argument for the index to Vekua~\cite{Vek62} and follow a strategy of Schlenker~\cite{Sch06}; the transformation goes back to Pogorelov~\cite{Pog73}. The idea to study the fibres by means of an approximation by a smooth problem that is already solved is taken from Dular and Schlenker~\cite{DS24}, who show in this way that the fibres of the bending map of convex co-compact hyperbolic manifolds are contractible.

Further results that Part~II quotes are collected in Section~\ref{sec:quoted}: compactness, realization and uniqueness results of~\cite{TomA}, the existence of smooth surfaces with prescribed metric and holonomy of Tamburelli~\cite{Tam18}, a properness theorem of Diallo~\cite{Dia13}, a length comparison of Prosanov~\cite{Pro25AdS}, the description of the boundary of the convex core by Mess~\cite{Mes07,BSe20}, the continuity of the bending laminations in~\cite[Theorem~1.2]{TomR}, where the bijectivity is due to~\cite{BS12} and~\cite[Theorem~1.1.7]{PSS26}, standard facts on train tracks~\cite{Bon96,Bon97}, the bi-H\"older property of quasisymmetric maps~\cite{TV80}, a theorem of Clarke on subdifferentials~\cite{Cla83}, and facts from ergodic theory~\cite{DFPV12,Bow72,Wal82,Sul84,OP04,Bea83,DOP00}. The two parts are independent of each other. The papers~\cite{TomA,TomL,TomR,TomZ} are preprints of the author; of these, Part~II uses~\cite{TomA} and~\cite[Theorem~1.2]{TomR}, and Part~I uses none.

\subsection{Idea of the proof of Part~I}
Theorem~\ref{thm:intro1} follows from Theorem~\ref{thm:intro2} and from the properness of $I$ by a covering argument, together with the observation that $m_+\ne m_-$ if $M$ is not Fuchsian. We explain the proof of Theorem~\ref{thm:intro2}.

A spacetime $(x,y)$ with bending laminations $l$ and $\mu$ is an intersection point of two Lagrangian submanifolds of $\Teich\times\Teich$, the graphs of the right earthquake along $2l$ and of the left earthquake along $2\mu$. Locally it is a critical point of a function $f$, the difference of two generating functions. The kernel of the Hessian of $f$ corresponds to the space $N$ of vectors $n$ with $An=Bn$. Uniqueness for prescribed bending laminations says that this critical point is isolated, but it does not exclude that it is degenerate, as in the example $f(z)=z^4$.

For this reason we consider a family. Keeping $x$ fixed, we replace $\mu$ by $(1+\eps)\mu$. The spacetime then has a new right holonomy $y_\eps$ and a new future bending lamination $l_\eps$, and we obtain functions $f_\eps$ with critical points $z_\eps$. By the uniqueness theorem for the pairs $(l_\eps,(1+\eps)\mu)$, the function $f_\eps$ has only one critical point in a fixed ball, for $\eps$ of either sign. In this situation the topology of the sublevel sets of $f_\eps$ near the critical point does not change for small $|\eps|$. In particular, the Morse index is the same for all small $\eps$ for which the critical point is non-degenerate.

It remains to compute the first-order change of the Hessian on the kernel $N$. All that we know about $l_\eps$ is that it depends continuously on $\eps$. Along a suitable sequence, however, the first-order change of the earthquakes along $l_\eps$ is given by a transverse cocycle $\alpha$ for a maximal lamination $\lambda$ that contains the support of $l$, and the length of $\alpha$ is a linear function in the shear coordinates of $\lambda$. The contribution of $l_\eps$ to the change of the Hessian therefore vanishes in these coordinates. The contribution of $(1+\eps)\mu$ is the Hessian of the length function $L_\mu$ in the same coordinates, up to a constant factor, and we show in Section~\ref{sec:convex} that this Hessian is positive definite, because $l$ and $\mu$ fill $S$. The Hessian of $f_\eps$ on $N$ is therefore definite, with opposite signs for $\eps>0$ and $\eps<0$. If $N\neq\{0\}$, the Morse index would jump by $\dim N$ at $\eps=0$, but we have seen that it is constant.

Part~I is organized as follows. Section~\ref{sec:prelim} contains the facts that we use on spacetimes, earthquakes and shear coordinates. In Section~\ref{sec:firstorder} we describe the first variation of earthquakes when the lamination varies, and we compute $dI$ and its kernel. Section~\ref{sec:convex} contains the convexity theorem for length functions. The family of spacetimes is studied in Section~\ref{sec:crossing}. Section~\ref{sec:proper} is independent of Sections~\ref{sec:firstorder} to~\ref{sec:crossing}. It contains the proof of Theorem~\ref{thm:intro3}, which is restated as Theorem~\ref{thm:lengthbound}, and of the properness of $I$. The proofs of Theorems~\ref{thm:intro1} and~\ref{thm:intro2} are completed in Section~\ref{sec:Kproof}, where these theorems are restated as Theorems~\ref{thm:main1} and~\ref{thm:main2}.

\subsection{Plan of the proof of Part~II}
The set $\F$ of all convex realizations of $(d_+,d_-)$ is compact and connected. To see this, we approximate two realizations by domains with smooth boundary, connect the metrics on their boundaries by paths of smooth metrics of curvature less than $-1$ that stay close to $d_+$ and $d_-$, and apply the theorem on smooth metrics to these paths (Section~\ref{sec:conn}). It therefore suffices to show that $\F$ has no point that is a limit of other points.

Suppose that $N_k\to N$ are different realizations. We divide the difference of their positions by its size $\eps_k$. A projective transformation turns the quotient into a vector field along a convex surface in $\R^3$ that preserves the metric to first order. In the limit we obtain a tangential vector field $w$ on the normal bundle $\GG(\Kb)$ of the boundary of a convex body $\Kb\subset\R^3$, a sphere of class $C^{1,1}$. The body $\Kb$ is the convex hull of the images of the universal covers of $S_+$ and $S_-$ and of the limit curve $\Lambda$ of the spacetime. Over the polyhedral parts of the surfaces all zeros of $w$ have index one (Section~\ref{sec:index}), and after adding a Killing field we obtain three zeros at vertices of $S_+$, unless the deformation is trivial (Section~\ref{sec:count}). If the remaining zeros, in particular those over $\Lambda$, contribute a non-negative index, the theorem of Poincar\'e and Hopf gives $3\le2$, a contradiction.

The difficulty lies over $\Lambda$, where each point carries a whole cell of normals. If the surfaces meet the core only in finitely many closed geodesics, the cells are triangles at the ends of these geodesics, and they can be handled directly (Section~\ref{sec:corners}). If a surface touches the core along a subsurface, it is bent along a lamination whose leaves accumulate, and at the ends of these leaves the surface can turn by a definite angle in a way that is not controlled by any single leaf. Cells can then occur over an uncountable set, the field on them depends on the bending far out, and the bending itself changes from $N$ to $N_k$. We proceed in the following steps.

\emph{Baire step} (Section~\ref{sec:baire}). The contact of a surface with the core consists of whole blocks of the core, cut out by the closed leaves of the bending lamination, and of finitely many closed leaves. Since $\F$ is a compact connected metric space, the Baire category theorem gives a realization $N$ and a sequence $N_k\to N$ with the same contact subsurfaces and the same closed leaves inside them.

\emph{First-order variation of the bending} (Section~\ref{sec:bending}). On a contact subsurface the metric is the same for $N$ and $N_k$, so the two surfaces are pleated maps of one hyperbolic surface along two measured laminations. We show that the laminations differ by $O(\eps_k)$ in the weights of a train track, and that the normalized difference of the pleated maps converges, points on leaves included, to an infinitesimal bending $A\cdot x$ along a transverse H\"older cocycle. A uniform bound for integrals against this cocycle, with end terms that grow with the depth of the end gaps, replaces the bounds that are not available at finite $k$. The first-order variation of measured laminations and of pleated surfaces in hyperbolic space was described by Bonahon by means of transverse H\"older distributions~\cite{Bon96,Bon97,Bon98}; we follow this approach. In our situation the ambient space is anti-de Sitter, only the rate of convergence of the holonomies is known, and we need the convergence of the pleated maps themselves and a uniform bound for the integrals. Dular and Schlenker~\cite{DS26} use the results of Bonahon for the infinitesimal rigidity of hyperbolic convex cores.

\emph{Normal bound} (Section~\ref{sec:normals}). Along a geodesic ray in a contact subsurface the support planes approach the plane dual to a point $\la\in\Lambda$, with an error controlled by the bending crossed by the ray, weighted by the distances of the leaves. The component of the field along the normal $n_\la$, which may be large, is multiplied by the angle between the normals, which is small; this gives a limit vector $u(\la)$ for the field on the cell over $\la$ whenever the weighted bending is finite.

\emph{Whiskers and their index} (Sections~\ref{sec:generic} and~\ref{sec:count}). Away from countably many corners, the ends of the lifts of closed contact geodesics, the part of a cell that belongs to one side is a point or a segment of great circle issuing from $n_\la$, which we call a whisker. The points with long whiskers form a set of Hausdorff dimension less than one, by a bound on critical exponents and on the entropy of geodesics that cross little bending. For a generic Killing field the zeros on whiskers avoid thin points and tips, and the slopes of the whiskers vary monotonically along $\Lambda$; this allows us to surround each cluster of zeros by a chain of rectangles of total degree one. Together with the positivity over the polyhedral parts (Section~\ref{sec:limitfield}) we arrive at $3\le2$.

\subsection{Organization}
Section~\ref{sec:conventions} fixes the model of anti-de Sitter space and the conventions for both parts. Part~\ref{part:one} consists of Sections~\ref{sec:prelim} to~\ref{sec:Kproof} and Appendix~\ref{sec:appendix}, Part~\ref{part:two} of Sections~\ref{sec:IIback} to~\ref{sec:count} and Appendix~\ref{sec:notationindex}, and Section~\ref{sec:mainproof} combines them and contains the proof of Corollary~\ref{cor:cont}. Compared with the first version of this paper, which contained Part~I, the present version adds Part~II on metrics with cone points and Theorem~\ref{thm:mainall}, and the results of the first version are unchanged except for their numbering.
\section{Anti-de Sitter space and conventions}\label{sec:conventions}

This section fixes the model of anti-de Sitter space, its time orientation and the normalization of earthquakes and of bending for both parts of the paper, and it compares the notation of the two parts.

\subsection{Notation}\label{sec:notation}
Let $\R^{2,2}$ be the space of real $2\times2$ matrices with the bilinear form for which $\bil XX=-\det X$. The anti-de Sitter space $\AdS$ is the quotient of $\{\bil XX=-1\}$ by $\pm1$, with the induced Lorentzian metric of curvature $-1$. We regard it as a subset of $\RP^3$; as a set it is $\PSL$. The group $\PSL\times\PSL$ acts by $(G_1,G_2)X=G_1XG_2^{-1}$ and is the identity component of the isometry group. Its Lie algebra is $\so=\mathfrak{sl}_2(\R)\oplus\mathfrak{sl}_2(\R)$, and $A=(A_l,A_r)\in\so$ acts on $\R^{2,2}$ by $AX=A_lX-XA_r$. Totally geodesic subspaces are intersections with linear subspaces. A plane is given by $\{\bil\nu\cdot=0\}$, where $\nu\neq0$ is unique up to a factor; it is spacelike if and only if $\bil\nu\nu<0$. We call $\nu$ a \emph{dual} of the plane, and we normalize it by $\bil\nu\nu=-1$ if nothing else is said. The projective boundary of $\AdS$ consists of the matrices of rank one up to factors. It is identified with $\RP^1\times\RP^1$ by $a\otimes b\mapsto([a],[b^\perp])$, where $a\otimes b=ab^{\top}$ and $b^\perp$ is the image of $b$ under the rotation by $\pi/2$; so the two components are the image and the kernel of the matrix. Then $(G_1,G_2)$ acts on $\RP^1\times\RP^1$ by $([a],[a'])\mapsto([G_1a],[G_2a'])$.

We identify the hyperbolic plane with the upper half plane, with its standard orientation, and we time orient $\AdS$ such that the future unit timelike vector at the identity is $J_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$. Equivalently, the left multiplication $\mathcal K X=J_0X$ is a unit timelike Killing field that is future directed at every point of $\AdS$; it is skew-symmetric for $\bil\cdot\cdot$, and $\mathcal K^2=-1$. With the opposite convention the roles of the left and right factors below are exchanged; no step of the proof in Part~II depends on which factor is which.

Let $\Gamma=\pi_1(S)$; its elements are denoted by $\gamma$. We denote by $\theta=(\rho_l,\rho_r)$ a pair of Fuchsian representations of $\Gamma$ in $\PSL$, both compatible with the orientation of $S$, and write
\[
\theta(\gamma)X=\rho_l(\gamma)X\rho_r(\gamma)^{-1},\qquad \gamma_l=\rho_l(\gamma),\quad\gamma_r=\rho_r(\gamma).
\]
There is a unique homeomorphism $\varphi$ of $\RP^1$ that conjugates the action of $\rho_l$ to that of $\rho_r$, and it preserves the orientation. Its graph is the \emph{limit curve} $\Lambda\subset\RP^1\times\RP^1$; its points are denoted by $\la$. It is contained in an affine chart of $\RP^3$; see~\cite[Lemmas~4.5.2 and~5.5.1]{BSe20}. Let $\Cb$ be the closed convex hull of $\Lambda$ in $\RP^3$, and $\Ct=\Cb\setminus\Lambda\subset\AdS$. The \emph{domain of dependence} $\Omt\subset\AdS$ is the set of the points $x$ for which the plane with the dual $x$ does not meet $\Lambda$, or equivalently does not meet $\Cb$~\cite[Propositions~4.5.3 and~4.6.4]{BSe20}. It is convex and contains $\Ct$. The group $\Gamma$ acts on $\Omt$ freely and properly discontinuously, and $\Om(\theta)=\Omt/\theta(\Gamma)$ is a GHMC spacetime with the convex core $C=\Ct/\theta(\Gamma)$. By Mess~\cite{Mes07}, see~\cite[Section~5.5]{BSe20}, every GHMC spacetime diffeomorphic to $S\times\R$ is obtained in this way, and $\theta$ is unique up to conjugation in each factor. The spacetime is Fuchsian if $\rho_l$ and $\rho_r$ are conjugate; then $\Cb$ is a disc in a plane.

We lift $\Omt$, $\Ct$ and $\Lambda$ to $\R^{2,2}$, where $\Lambda$ is represented by vectors on the boundary rays of the cone over $\Omt$, such that
\begin{equation}\label{eq:signs}
\bil XY<0\qquad\text{for }X\in\Omt,\ Y\in\Cb .
\end{equation}
In particular $\bil X\la<0$ for $X\in\Omt$ and $\la\in\Lambda$. For two different points $\la,\la'\in\Lambda$ we have $\bil\la{\la'}<0$ as well, since $\Lambda$ is the graph of a homeomorphism and $\bil\la{\la'}\le0$ by continuity; we say that $\Lambda$ is \emph{acausal}. A plane that does not meet $\Lambda$ is spacelike, since planes that are not spacelike meet the graph of every orientation preserving homeomorphism; one of its duals lies in $\Omt$.

A \emph{cocycle} is a map $\alpha=(\alpha_l,\alpha_r)$ from $\Gamma$ to $\so$ with $\alpha(\gamma\gamma')=\alpha(\gamma)+\Ad(\theta(\gamma))\alpha(\gamma')$. The tangent vectors of families of representations $\theta_t$ are cocycles $\alpha(\gamma)=\dot\theta(\gamma)\theta(\gamma)^{-1}$. The cocycle $\gamma\mapsto A-\Ad(\theta(\gamma))A$ for $A\in\so$ is the \emph{coboundary} of $A$. An element of $\mathfrak{sl}_2(\R)$ defines a vector field on $\RP^1$, and an element of $\so$ defines one on $\RP^1\times\RP^1$. We write $\alpha(\gamma)Y=\alpha_l(\gamma)Y-Y\alpha_r(\gamma)$ for $Y\in\R^{2,2}$.

\subsection{Earthquakes, bending and the convex core}\label{sec:convcore}
A point of the Teichm\"uller space $\Teich$ of $S$ is the class of a Fuchsian representation of $\Gamma$ in $\PSL$ that is compatible with the orientation of $S$, up to conjugation, or equivalently the isotopy class of a hyperbolic metric on $S$. A marked spacetime $\Om(\theta)$ with $\theta=(\rho_l,\rho_r)$ is identified with the pair $(x,y)\in\Teich\times\Teich$, where $x$ is the class of the left part $\rho_l$ and $y$ the class of the right part $\rho_r$ of the holonomy, for the action $(G_1,G_2)X=G_1XG_2^{-1}$. In Part~I a spacetime is denoted by $M=(x,y)$, in Part~II by $\Om(\theta)$. Spacetimes are considered up to isometries that respect the marking and the time orientation in Part~I, and up to isometries that in addition preserve the orientation in Part~II. The two equivalence relations agree: an isometry that respects the marking induces a map from a Cauchy surface to its image that is homotopic to the identity of $S$ under the markings and therefore preserves the orientation of $S$, so that it preserves the orientation of the spacetime if it preserves the time orientation.

In both parts the weight of a leaf of a measured lamination is the length of the translation in an earthquake and the angle in a bending, without a factor. The left earthquake along a weighted geodesic translates the side that does not contain the base point by the weight to the left, as seen from the base point, and the right earthquake translates it to the right. In Part~I these earthquakes are the maps $E_L^l$ and $E_R^l$ of $\Teich$; in Part~II they are described by the cocycles $E^l_\beta$ and $E^r_\beta$ of Section~\ref{sec:laminations}. For a single leaf $L=\{\mathrm it\}$ of weight $w$ and a base point with negative real part, the cocycle $E^l_\beta(p_0,q)$ is $\mathrm{diag}(e^{w/2},e^{-w/2})$ for the points $q$ beyond $L$, and it acts on the half plane beyond $L$ by $z\mapsto e^wz$. This moves the points near $L$ along $L$ towards $\infty$, which is to the left as seen from the base point for the standard orientation of the upper half plane. So $E^l_\beta$ is the cocycle of the left earthquake in the sense of Part~I.

If $\Om(\theta)$ is not Fuchsian, the boundary of its convex core consists of a future component, which is past-convex, and a past component, which is future-convex. Their hyperbolic metrics are denoted by $m_+$ and $m_-$ in both parts. The bending lamination of the future component is denoted by $l$ in Part~I and by $\beta_+$ in Part~II, and that of the past component by $\mu$ in Part~I and by $\beta_-$ in Part~II. With the time orientation of Section~\ref{sec:notation}, Mess's description of the convex core is Theorem~\ref{thm:mess}: $\rho_l$ and $\rho_r$ are the holonomies of the left and of the right earthquake of $m_+$ along $\beta_+$, and of the right and of the left earthquake of $m_-$ along $\beta_-$. In the notation of Part~I this is the system~\eqref{eq:mess},
\[
x=E_L^{l}(m_+)=E_R^{\mu}(m_-),\qquad y=E_R^{l}(m_+)=E_L^{\mu}(m_-).
\]
The computation after Theorem~\ref{thm:mess} checks for one bending line that the face beyond the line lies in the past of the plane of the face of the base point, so that the surface bent by $E^l_\beta$ and $E^r_\beta$ is past-convex and is a future boundary component, in accordance with this time orientation.

In Section~\ref{sec:model} the time orientation of the double cover $\SL_2(\R)$ of anti-de Sitter space is fixed as the one for which~\eqref{eq:mess} holds when the first factor is the left part $x$. By Theorem~\ref{thm:mess} it is the lift of the time orientation of Section~\ref{sec:notation}. Both sections use the bilinear form on $\R^{2,2}$ for which $\bil XX=-\det X$ and the action $(g_1,g_2)X=g_1Xg_2^{-1}$, the matrix $\mathsf J$ is $J_0$, and the isotropic matrix $\zeta(\xi,\eta)=\xi\eta^T\mathsf J$ has the image $[\xi]$ and the kernel $[\eta]$, so that it represents the point $([\xi],[\eta])$ of $\RP^1\times\RP^1$ in the identification of Section~\ref{sec:notation}. The curve $\Lambda$ of Section~\ref{sec:model} therefore lies over the limit curve of Section~\ref{sec:notation}.

\subsection{Notation in the two parts}
The two parts share the notation of Section~\ref{sec:notation} and of this section. Otherwise each part has its own notation, and a few letters have different meanings. In Part~I, $N$ is a space of tangent vectors, $A$ and $B$ are the differentials of earthquakes, $\mathcal C$ is a cone in $\R^{2,2}$, $\mu$ is the past bending lamination, and $c$ is a closed curve on $S$. The letters $\Omega$, $\theta$, $\varphi$, $\alpha$ and $\nu$ of Section~\ref{sec:notation} are also used there with other meanings, which are given where they occur: $\Omega$ is a symplectic form, $\theta$ an angle or a flow, $\varphi$ a flow or a parameter, $\alpha$ a transverse cocycle and $\nu$ a measured lamination. In Part~II, $N$ and $N_k$ are convex realizations, $x$ is the realization map, $A$ is an infinitesimal bending map, $M$ is an affine chart, $C$ is the convex core, $\mu(\gamma)$ is the repelling point of $\gamma$ on $\Lambda$, and $c$ and $C$ also denote constants, as explained at the beginning of Section~\ref{sec:IIback}. An index of the notation of Part~II is in Appendix~\ref{sec:notationindex}.

\part{Metrics without cone points: the convex core}\label{part:one}
\section{Spacetimes, earthquakes and shear coordinates}\label{sec:prelim}

Let $S$ be a closed oriented surface of genus $g\ge2$ and $\Gamma=\pi_1(S)$. We write $\Teich$ for the Teichm\"uller space of $S$, a real analytic manifold diffeomorphic to $\R^{6g-6}$, and $\ML$ for the space of measured geodesic laminations, which is a topological manifold of the same dimension. The zero lamination belongs to $\ML$. The length function of $l\in\ML$ is denoted by $L_l\colon\Teich\to\R$, and $i$ is the intersection number on $\ML\times\ML$. We say that a geodesic lamination \emph{crosses} another one if they have leaves that intersect transversely.

\subsection{Earthquakes}\label{sec:earthquakes}
For $l\in\ML$ let $E_L^l\colon\Teich\to\Teich$ be the left earthquake along $l$ and $E_R^l=(E_L^l)^{-1}$ the right one. The maps $E_L^{tl}$, $t\in\R$, form a flow, where $E_L^{-tl}=E_R^{tl}$ for $t\ge0$. Let $e_l$ be the vector field that generates it. We fix the Weil--Petersson symplectic form $\omega$ on $\Teich$, multiplied by a constant such that the following statement holds.
\begin{enumerate}[label=(E\arabic*)]
\item\label{E1} The function $L_l$ is real analytic, $e_l$ is its Hamiltonian vector field, that is, $\omega(e_l,\cdot)=dL_l$, and $l\mapsto L_l$ and $l\mapsto e_l$ are continuous for the $C^\infty$ topology on compact subsets of $\Teich$ (Wolpert~\cite{Wol83}, Kerckhoff~\cite{Ker85}; see~\cite[Prop.~3.1]{BS12} and its proof).
\item\label{E2} For every $x\in\Teich$ the map $l\mapsto E_L^l(x)$ is a homeomorphism from $\ML$ onto $\Teich$, and so is $l\mapsto E_R^l(x)$ (Thurston~\cite{Thu86}, Kerckhoff~\cite{Ker83}).
\end{enumerate}
By~\ref{E1}, $dL_l(e_l)=\omega(e_l,e_l)=0$, so that $L_l$ is invariant under earthquakes along $l$. Moreover, $E_L^l$ and $E_R^l$ are symplectic real analytic diffeomorphisms, which depend continuously on $l$ in the $C^\infty$ topology on compact sets. If $l\ne0$, then $e_l$ has no zero, because by~\ref{E2} the flow has no fixed point. We consider the map
\[
E\colon\Teich\times\ML\to\Teich\times\Teich,\qquad E(m,l)=(E_L^l(m),E_R^l(m)).
\]

\begin{lemma}\label{lem:E}
The map $E$ is a homeomorphism.
\end{lemma}
\begin{proof}
It is continuous. Given $(x,y)$, there is exactly one $l'\in\ML$ with $x=E_L^{l'}(y)$ by~\ref{E2}, and the only solution of $E(m,l)=(x,y)$ is $l=l'/2$, $m=E_L^{l'/2}(y)$. A continuous bijection between manifolds of the same dimension is a homeomorphism by invariance of domain.
\end{proof}

\subsection{The boundary of the convex core}\label{sec:core}
We consider globally hyperbolic maximal compact spacetimes of constant curvature $-1$ whose Cauchy surfaces are homeomorphic to $S$, marked and up to isometries that respect the marking and the time orientation. Mess~\cite{Mes07} identified the space of these spacetimes with $\Teich\times\Teich$ by means of the left and the right part of the holonomy, and we denote a spacetime by the corresponding pair $M=(x,y)$. It is \emph{Fuchsian} if $x=y$. The Fuchsian spacetimes form the diagonal $\Delta\subset\Teich\times\Teich$.

If $M$ is not Fuchsian, the boundary of its convex core consists of a future and a past component. Their induced metrics are $m_+,m_-\in\Teich$. We write $l$ for the bending lamination of the future component and $\mu$ for that of the past component. If $M$ is Fuchsian, we put $m_+=m_-=x$ and $l=\mu=0$. Mess~\cite{Mes07} proved that
\begin{equation}\label{eq:mess}
x=E_L^{l}(m_+)=E_R^{\mu}(m_-),\qquad y=E_R^{l}(m_+)=E_L^{\mu}(m_-).
\end{equation}
Consequently
\begin{equation}\label{eq:Ksystem}
y=E_R^{2l}(x)=E_L^{2\mu}(x).
\end{equation}
Conversely, if $x,y\in\Teich$ and $l,\mu\in\ML$ satisfy~\eqref{eq:Ksystem}, then $l$ and $\mu$ are the bending laminations of $M=(x,y)$. Both statements can be found in this form in~\cite[Thm.~1.5]{BS12}. By~\eqref{eq:mess},
\begin{equation}\label{eq:Einverse}
(m_+,l)=E^{-1}(x,y),\qquad(m_-,\mu)=E^{-1}(y,x).
\end{equation}
In particular, the map
\[
I\colon\Teich\times\Teich\to\Teich\times\Teich,\qquad I(M)=(m_+,m_-),
\]
is continuous, and $m_\pm$, $l$ and $\mu$ depend continuously on $M$. We use one theorem on these data.

\begin{theorem}[Prosanov--Schlenker--Smith~{\cite[Thm.~1.1.7]{PSS26}}]\label{thm:PSSbend}
A non-Fuchsian spacetime is determined by its bending laminations. That is, if $M=(x,y)$ is not Fuchsian and has the bending laminations $l$ and $\mu$, then $(x,y)$ is the only solution of~\eqref{eq:Ksystem} for the given pair $(l,\mu)$.
\end{theorem}

In~\cite{PSS26} the theorem is stated for pairs of laminations that fill $S$. Lemma~\ref{lem:fill} below shows that the bending laminations of every non-Fuchsian spacetime form such a pair.

\subsection{Shear coordinates}
Let $\lambda$ be a maximal geodesic lamination of $S$, that is, one whose complement consists of ideal triangles. Realize it by geodesics for a metric $m\in\Teich$ and let $\tilde\lambda$ be its lift to $\Hy^2$. The closures of the components of $\Hy^2\setminus\tilde\lambda$ are called \emph{plaques}. A \emph{transverse cocycle} for $\lambda$ is a finitely additive real function $\alpha$ on the arcs transverse to $\lambda$ that is invariant under homotopies respecting $\lambda$. It is given by the numbers $\alpha(P,Q)$, where $P$ and $Q$ are plaques. They are $\Gamma$-invariant and symmetric, and
\begin{equation}\label{eq:additive}
\alpha(P,Q)=\alpha(P,R)+\alpha(R,Q)
\end{equation}
if $R$ separates $P$ from $Q$. The transverse cocycles form a vector space $\Hc(\lambda)$ of dimension $6g-6$~\cite[Prop.~1]{Bon96}, which contains the measured laminations with support in $\lambda$. We use the following results of Bonahon~\cite{Bon96}, which develop ideas of Thurston~\cite{Thu98}.
\begin{enumerate}[label=(S\arabic*)]
\item\label{S1} Every $m\in\Teich$ has a shearing cocycle $\sigma_m\in\Hc(\lambda)$, and $m\mapsto\sigma_m$ is a real analytic homeomorphism from $\Teich$ onto an open convex cone in $\Hc(\lambda)$~\cite[Thm.~A]{Bon96}. It is a diffeomorphism, because it is the restriction to real points of the biholomorphic map of~\cite[Thm.~D]{Bon96}. We call $\sigma_m$ the \emph{shear coordinate} of $m$ with respect to $\lambda$.
\item\label{S2} If $\alpha\in\ML$ has its support in $\lambda$, then $\sigma_{E_L^\alpha(m)}=\sigma_m+\alpha$ and $\sigma_{E_R^\alpha(m)}=\sigma_m-\alpha$. In shear coordinates these earthquakes are translations. To see this, let first $\alpha$ be small. By~\cite[Sec.~5, Lemma~16]{Bon96}, the deformation from $\sigma_m$ to $\sigma_m+\alpha$ displaces a plaque $Q$ relative to a plaque $P$ by the limit of products of translations by $\alpha(P_i,P_{i+1})\ge0$ along geodesics, oriented to the left as seen from $P$, that separate consecutive plaques $P=P_0,P_1,\dots,P_{n+1}=Q$, where $\{P_1,\dots,P_n\}$ runs through a suitable increasing sequence of finite sets of plaques that separate $P$ from $Q$. For a measured lamination this limit is the definition of the left earthquake along $\alpha$. In general, let $T$ be the supremum of all $t\in[0,1]$ such that $\sigma_{E_L^{t'\alpha}(m)}=\sigma_m+t'\alpha$ for all $t'\in[0,t]$. By continuity the formula holds for $t'=T$. If $T<1$, then the case of small cocycles at the point $E_L^{T\alpha}(m)$ shows that it holds slightly beyond $T$, a contradiction. The formula for $E_R^\alpha=(E_L^\alpha)^{-1}$ follows.
\item\label{S3} A cocycle $\alpha\in\Hc(\lambda)$ defines a H\"older distribution on every arc transverse to $\lambda$~\cite[Thm.~2]{Bon96}. By integrating the length of the leaves of $\lambda$ with respect to it, one obtains the length $L_\alpha(m)$ of $\alpha$. We have $L_\alpha(m)=\tau(\alpha,\sigma_m)$~\cite[Thm.~9]{Bon96}, where $\tau$ is the Thurston symplectic form on $\Hc(\lambda)$, which is non-degenerate since $\lambda$ is maximal~\cite[Sec.~3]{Bon96}. Thus $L_\alpha$ is a linear function of the shear coordinates, and its differential has no zero if $\alpha\ne0$.
\end{enumerate}

\begin{lemma}\label{lem:fill}
Let $M=(x,y)$ be a non-Fuchsian spacetime, with bending laminations $l$ and $\mu$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $l\neq0$ and $\mu\ne0$, and $i(\nu,l)+i(\nu,\mu)>0$ for every $\nu\in\ML\setminus\{0\}$. In particular, $i(l,\mu)>0$.
\item The laminations $l$ and $\mu$ fill $S$, that is, every component of the complement of the union of their supports is the interior of a compact polygon.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $x\ne y$, we have $l\ne0$ and $\mu\neq0$ by~\eqref{eq:Ksystem}. Suppose that $\nu\neq0$ and $i(\nu,l)=i(\nu,\mu)=0$. We may assume that the support of $\nu$ is a minimal lamination. By~\cite[Lemma~2.2]{BS12}, every simple closed geodesic $c$ satisfies $i(c,l)+i(c,\mu)>0$. Hence the support of $\nu$ is not a closed geodesic. We use the following fact: if a leaf of the support of a measured lamination $\beta$ is asymptotic to a leaf of $\nu$, then its closure contains the support of $\nu$, and since every leaf of $\beta$ is dense in a minimal component of $\beta$, the leaf itself is a leaf of $\nu$.

Realize all laminations by geodesics for a metric on $S$. Consider a component $G$ of the complement of the support of $\nu$. Its metric completion is a hyperbolic surface of finite area with geodesic boundary, whose non-compact ends are spikes between leaves of $\nu$. If $G$ is not an ideal polygon, there is a simple closed geodesic $c$ in $G$ that cuts off an annulus $G'$ bounded by $c$ and by a chain of leaves of $\nu$. Let $f$ be a leaf of $l$ or of $\mu$ that crosses $c$. It does not cross $\nu$. Thus, after entering $G'$, it either leaves $G'$ through $c$ or stays in $G'$ and is asymptotic to a leaf of $\nu$; it cannot spiral towards $c$, because a geodesic of $\Hy^2$ that crosses a lift of $c$ has no endpoint in common with it. The first case is impossible, because an arc in an annulus with both endpoints on $c$ is homotopic into $c$, and $f$ and $c$ are geodesics. In the second case $f$ is a leaf of $\nu$ by the fact above, which is impossible since $f$ crosses $c$. Therefore $i(c,l)=i(c,\mu)=0$, in contradiction to~\cite[Lemma~2.2]{BS12}.

Hence all components of the complement of the support of $\nu$ are ideal polygons. A leaf of $l$ or of $\mu$ that is not a leaf of $\nu$ is contained in one of them, and it is asymptotic to leaves of $\nu$. By the fact above there is no such leaf, and the supports of $l$ and $\mu$ are contained in that of $\nu$. Let $\lambda$ be a maximal geodesic lamination that contains the support of $\nu$. By~\ref{S2} and~\eqref{eq:Ksystem}, $\sigma_x-2l=\sigma_y=\sigma_x+2\mu$ in $\Hc(\lambda)$, and $l+\mu=0$. This is impossible, because $l$ and $\mu$ are non-negative and not zero. The last statement in~(a) follows with $\nu=l$.

(b) Let $G$ be a component of the complement of the union of the two supports. A simple closed curve in $G$ that is essential in $S$ would have intersection number zero with $l$ and with $\mu$, and by~(a) there is none. A simple closed curve in $G$ that bounds a disk in $S$ bounds a disk in $G$, because a disk in $S$ contains no leaf of a geodesic lamination. Hence $G$ is simply connected. The boundary of $G$ consists of segments of leaves of $l$ and $\mu$. If one of them is infinite, then it contains a half-leaf of one of the two laminations that does not cross the other one. The closure of the set of accumulation points of this half-leaf contains a minimal lamination, which is the support of some $\nu\in\ML\setminus\{0\}$ with $i(\nu,l)=i(\nu,\mu)=0$, since crossing is an open condition. This contradicts~(a). Thus all sides of $G$ are finite segments, which end at crossings of $l$ and $\mu$. The angles at these crossings are bounded away from $0$ and $\pi$. Otherwise a limit of crossings would be a common leaf of $l$ and $\mu$, and its closure would again contain the support of some $\nu$ as above. A lift $\tilde G$ of $G$ to $\Hy^2$ is convex and has the same area as $G$, which is finite. For consecutive vertices $z_0,\dots,z_k$ of $\tilde G$, the Gauss--Bonnet theorem for their convex hull shows that the sum of the exterior angles of $\tilde G$ at $z_1,\dots,z_{k-1}$ is at most $2\pi$ plus the area of $G$. Since the exterior angles are bounded from below, $k$ is bounded, and $G$ has finitely many sides.
\end{proof}

Part~(b) is the condition under which Theorem~\ref{thm:PSSbend} is stated in~\cite{PSS26}. The proof of the lemma does not use this theorem.
\section{The first variation of earthquakes and of the induced metrics}\label{sec:firstorder}

\subsection{Lengths of nearby laminations}
The space $\ML$ has no natural smooth structure. The next lemma describes the first-order change of the length functions along a convergent sequence of laminations. We shall use that the limit is a linear function in the shear coordinates of a lamination $\lambda$ that contains the support of the limit lamination. The lamination $\lambda$ and the cocycle $\alpha$ depend on the sequence.

\begin{lemma}\label{lem:Klengths}
Let $l_n\to l$ in $\ML$ with $l_n\ne l$. After passing to a subsequence there are a maximal geodesic lamination $\lambda$ that contains the support of $l$, a cocycle $\alpha\in\Hc(\lambda)\setminus\{0\}$, and numbers $t_n>0$ with $t_n\to0$, such that
\[
\frac1{t_n}\bigl(L_{l_n}-L_{l}\bigr)\longrightarrow L_\alpha
\]
in the $C^\infty$ topology on compact subsets of $\Teich$.
\end{lemma}

The pointwise statement expresses that the length of a transverse cocycle is the differential of the length function on $\ML$, which is due to Bonahon~\cite[Thm.~24 and Cor.~25]{Bon97} for a fixed metric. We need the convergence of all derivatives with respect to $m$, and we give a proof that contains the pointwise statement.

\begin{proof}
\emph{Weights.} Realize all laminations by geodesics of a fixed metric $m_*$. After passing to a subsequence, the supports of the $l_n$ converge in the Hausdorff topology to a geodesic lamination $\lambda_\infty$, which contains the support of $l$. Let $\lambda$ be a maximal geodesic lamination that contains $\lambda_\infty$. Choose a train track neighbourhood $\mathcal N$ of $\lambda$, see~\cite{PH92}, with short ties that are transverse to the leaves. For large $n$ the supports of $l_n$ and $l$ are contained in the interior of $\mathcal N$ and transverse to the ties. For a branch $b$ of $\mathcal N$ let $l_n(b)$ be the mass of a tie of $b$. These weights determine $l_n$, and $l_n(b)\to l(b)$. We put
\[
t_n=\max_b|l_n(b)-l(b)|>0 .
\]

For $r\ge0$ let $\Pi_r(b)$ be the set of paths in the universal cover of $\mathcal N$ that consist of $2r+1$ consecutive branches with a given lift of $b$ in the middle. For $\pi\in\Pi_r(b)$ let $\nu(\pi)$ be the mass of the leaves of a measured lamination $\nu$ that follow $\pi$. We need two facts, in which $C$ depends only on $\mathcal N$ and on an upper bound for the weights.
\begin{enumerate}[label=(\arabic*)]
\item $|l_n(\pi)-l(\pi)|\le C(r+1)t_n$ for $\pi\in\Pi_r(b)$.
\item The leaves of a geodesic lamination in the interior of $\mathcal N$ that is transverse to the ties follow at most $C(r+1)$ different paths in $\Pi_r(b)$.
\end{enumerate}
To prove~(1), represent a measured lamination $\nu$ in $\mathcal N$ by the measured foliation that consists of rectangles $[0,\nu(b)]\times[0,1]$, one for every branch, glued along the switches in the order in which the branches arrive there. Let $s\in[0,\nu(b)]$ be the position of a leaf on the tie of the middle branch. The position after $j$ steps along the path $\pi$, in either direction, is $\pm s+T_j$, where $T_j$ is a sum of at most $Cj$ weights with signs that depend only on $\pi$. The leaf follows $\pi$ if and only if this position lies, for all $j\le r$, in an interval whose endpoints are $0$ and the weight of a branch. Therefore $\nu(\pi)$ is the length of the intersection of $2r+1$ intervals whose endpoints are linear functions of the weights with Lipschitz constant at most $C(r+1)$. Thus $\nu(\pi)$ is a piecewise linear function of the weights with this order of Lipschitz constant, and~(1) follows; see also~\cite[Lemma~2]{Bon97}. To prove~(2), consider the paths that leave $b$ in one direction. If the leaves that follow a given path of $j$ steps follow more than one path of $j+1$ steps, then a cusp of $\mathcal N$ separates them at the end of the $j$-th step. The two leaves closest to this cusp, one on each side, lie between two leaves that follow the given path, and hence they follow it as well. By following them backwards from the cusp one recovers the path. Hence the number of paths increases by at most the number of cusps of $\mathcal N$ in each step. The leaves that follow a given one-sided path form an interval in the ordered set of leaves through $b$, because a leaf between two of them is trapped between them. Therefore the paths in both directions together partition the leaves through $b$ into at most $C(r+1)$ intervals.

By~(1) we can pass to a subsequence such that the limits
\[
\alpha(\pi)=\lim_{n\to\infty}\frac{l_n(\pi)-l(\pi)}{t_n}
\]
exist for all paths $\pi$ in $\Pi_r(b)$ for all $r$ and $b$. If $\alpha(\pi)\neq0$, then $\pi$ is followed by a leaf of $l$ or, for infinitely many $n$, by a leaf of $l_n$, and hence by a leaf of $\lambda$. The numbers $\alpha(\pi)$ are additive under the extension of paths. They define a transverse cocycle $\alpha\in\Hc(\lambda)$ in the following way. For given $r$ we call the set of all leaves of $\lambda$ that follow a path $\pi\in\Pi_r(b)$ the class of $\pi$. Let $k$ be an arc transverse to $\lambda$ with endpoints outside $\lambda$. If $r$ is large, then the set of leaves that $k$ crosses is a union of finitely many classes, and $\alpha(k)$ is the sum of the numbers $\alpha(\pi)$ for these classes. By additivity it does not depend on $r$. By the definition of $t_n$ we have $|\alpha(b)|=1$ for some branch $b$, and $\alpha\neq0$.

\emph{Complex lengths.} Let $K\subset\Teich$ be a compact set, which we may assume to be a closed ball in a chart. Choose a real analytic family of Fuchsian representations $\rho_m$ in the class $m$, for $m$ near $K$. It extends to a holomorphic family of representations $\rho_m\colon\Gamma\to\mathrm{PSL}_2(\C)$, where the parameter $m$ ranges over a connected neighbourhood $U$ of $K$ in $\C^{6g-6}$. If $U$ is small, these representations are quasi-Fuchsian, and there are equivariant embeddings $\phi_m\colon\partial\Gamma\to\CP^1$. They depend holomorphically on $m$, and they are H\"older continuous with uniform constants.

For each lift $v$ of a switch of $\mathcal N$ to the universal cover choose a point $\zeta_v\in\partial\Gamma$ in an equivariant way, such that $\zeta_v$ is not an endpoint of a geodesic that crosses the tie $v$ and is $C^1$-close to a leaf in $\mathcal N$. This is possible because the ties are short. Let $b$ be a branch and let $v,v'$ be the two ends of a lift of $b$. For a geodesic $g$ that passes through this lift, oriented from $v$ to $v'$, with endpoints $g^-$ and $g^+$, we put
\begin{equation}
\kappa_b(m,g)=\log\frac{(\phi_m(\zeta_{v'})-\phi_m(g^-))(\phi_m(\zeta_v)-\phi_m(g^+))}{(\phi_m(\zeta_{v'})-\phi_m(g^+))(\phi_m(\zeta_v)-\phi_m(g^-))} .
\end{equation}
For $m\in K$ the quotient is real, and we take the logarithm of its absolute value. For $m\in U$ we use the continuous extension, which is defined if $U$ is small enough, since the geodesics $g$ in question form a compact set up to the action of $\Gamma$. The value does not change if the orientation of $g$ and the roles of $v$ and $v'$ are both reversed. For $m\in K$ the number $\kappa_b(m,g)$ is the signed distance along the $m$-geodesic $g$ between the projections of $\zeta_v$ and $\zeta_{v'}$. After an isotopy that makes $\mathcal N$ a neighbourhood of the $m$-realizations of $\lambda$, $l$ and $l_n$, $\kappa_b(m,g)$ is the length of the segment of the $m$-geodesic $g$ in the branch $b$ plus $f_{v'}(g)-f_v(g)$, where $f_v(g)$ is the signed distance along $g$ from the tie $v$ to the projection of $\zeta_v$. If $\nu$ is a measured lamination in $\mathcal N$, then the integrals of the functions $f_v$ cancel at every switch, because the leaves that arrive at $v$ from one side are those that leave it on the other side. The length $L_\nu(m)$ is the integral over all branches of the lengths of the segments, and we obtain
\[
L_\nu(m)=\sum_b\int\kappa_b(m,g)\,d\nu(g)\qquad(m\in K)
\]
for all measured laminations $\nu$ in $\mathcal N$, where the integral is taken over the leaves through a lift of $b$. For $m\in U$ we define $L_\nu(m)$ by the same formula. It is a holomorphic function on $U$.

\emph{Differences.} Two geodesics that follow the same path of $\Pi_r(b)$ have endpoints at distance $O(e^{-r/C})$, and therefore the values of $\kappa_b(m,\cdot)$ on them differ by $O(e^{-cr})$ for some $c>0$, uniformly in $m\in U$. For every path $\pi\in\Pi_r(b)$ that is followed by a leaf of $\lambda$, of $l$ or of some $l_n$ choose, once and for all, one such leaf $g_\pi$, of $\lambda$ if possible. For $\pi'\in\Pi_{r+1}(b)$ let $\pi\in\Pi_r(b)$ be the path obtained by omitting the two outer branches. For $\nu=l_n$ and $\nu=l$ summation by parts gives
\begin{equation}
\int\kappa_b\,d\nu=\nu(b)\kappa_b(g_b)+\sum_{r\ge0}\ \sum_{\pi'\in\Pi_{r+1}(b)}\nu(\pi')\bigl(\kappa_b(g_{\pi'})-\kappa_b(g_\pi)\bigr).
\end{equation}
In the difference of these formulas for $l_n$ and $l$, the inner sum has at most $C(r+2)$ non-zero terms by~(2), each of which is at most $C(r+2)t_ne^{-cr}$ by~(1). It follows that
\[
|L_{l_n}(m)-L_{l}(m)|\le Ct_n\qquad(m\in U).
\]
By dominated convergence, the quotients $h_n=(L_{l_n}-L_{l})/t_n$ converge at every point $m\in K$ to
\[
h(m)=\sum_b\Bigl(\alpha(b)\kappa_b(m,g_b)+\sum_{r\ge0}\ \sum_{\pi'\in\Pi_{r+1}(b)}\alpha(\pi')\bigl(\kappa_b(m,g_{\pi'})-\kappa_b(m,g_\pi)\bigr)\Bigr).
\]
The functions $h_n$ are holomorphic and uniformly bounded on $U$, and they converge on $K$. Since a holomorphic function near $K$ that vanishes on the real points is zero, they converge locally uniformly on $U$ with all derivatives.

\emph{The limit.} The $b$-term of $h(m)$ is the limit as $r\to\infty$ of $\sum_{\pi\in\Pi_r(b)}\alpha(\pi)\kappa_b(m,g_\pi)$. If the paths of $\Pi_r(b)$ that are followed by leaves of $\lambda$ are listed in their order along a tie, summation by parts transforms this sum into the formula of~\cite[Thm.~2]{Bon96} for the integral of $\kappa_b(m,\cdot)$ with respect to the H\"older distribution defined by $\alpha$, up to an error that tends to zero. For $m\in K$ the function $\kappa_b(m,\cdot)$ differs from the length of the segments by $f_{v'}-f_v$, as above. The functions $f_v$ are H\"older continuous on the set of leaves that cross $v$, and their integrals with respect to $\alpha$ cancel at every switch, because $\alpha$ is additive there. Hence $h(m)=L_\alpha(m)$.
\end{proof}

For a cocycle $\alpha\in\Hc(\lambda)$ let $e_\alpha$ be the Hamiltonian vector field of $L_\alpha$, so that $\omega(e_\alpha,\cdot)=dL_\alpha$. If $\alpha\ne0$, it has no zero by~\ref{S3}. In the next statement we use local charts of $\Teich$ to write points near a given one as sums.

\begin{proposition}\label{prop:expansion}
Let $l_n\to l$, $\lambda$, $\alpha$ and $t_n$ be as in Lemma~\ref{lem:Klengths}, after passing to the subsequence. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $e_{l_n}=e_l+t_n(e_\alpha+o(1))$ in the $C^\infty$ topology on compact sets.
\item The flow of $e_l$ preserves $e_\alpha$.
\item For every fixed $s\in\R$ we have $E_L^{sl_n}=(\id+st_ne_\alpha+o(t_n))\circ E_L^{sl}$ and $E_R^{sl_n}=(\id-st_ne_\alpha+o(t_n))\circ E_R^{sl}$. The remainders are $o(t_n)$ in the $C^1$ topology on compact sets.
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(a) follows from Lemma~\ref{lem:Klengths} and~\ref{E1}. By~\ref{S2} and~\ref{S3}, $L_\alpha(E_L^{sl}(m))=\tau(\alpha,\sigma_m+sl)$ for $s\ge0$. Hence $dL_\alpha(e_l)=\tau(\alpha,l)$ is constant on $\Teich$. The Lie bracket $[e_l,e_\alpha]$ is, up to sign, the Hamiltonian vector field of the function $\omega(e_l,e_\alpha)=-dL_\alpha(e_l)$, and therefore it vanishes. This proves~(b).

Let $\varphi_t$ and $\psi_t$ be the flows of $e_l$ and $e_{l_n}$, and write $\psi_t=\theta_t\circ\varphi_t$. Put $Y_n=e_{l_n}-e_l$. Then $\varphi_{-t}\circ\theta_t\circ\varphi_t=\varphi_{-t}\circ\psi_t=:\theta'_t$ satisfies
\[
\tfrac{d}{dt}\theta'_t=(\varphi_t^*Y_n)\circ\theta'_t,\qquad\varphi_t^*Y_n=t_n(\varphi_t^*e_\alpha+o(1))=t_n(e_\alpha+o(1))
\]
in $C^1$ on compact sets, uniformly for $|t|\le|s|$, by~(a) and~(b). Therefore $\theta'_s=\id+st_ne_\alpha+o(t_n)$ in $C^1$. Conjugation with $\varphi_s$ preserves $e_\alpha$, and we obtain the same expansion for $\theta_s$. This is~(c) for the left earthquakes. The statement for the right earthquakes follows by replacing $s$ by $-s$.
\end{proof}

\subsection{The differential of the induced metrics}

\begin{proposition}\label{prop:C1}
The map $I$ is of class $C^1$. If $M=(x,y)$ has the metrics $m_\pm$ and the bending laminations $l$ and $\mu$, then for $(x',y')\in T_x\Teich\times T_y\Teich$
\begin{align*}
dm_+(x',y')&=\tfrac12\Bigl(\bigl(d_{m_+}E_L^{l}\bigr)^{-1}x'+\bigl(d_{m_+}E_R^{l}\bigr)^{-1}y'\Bigr),\\
dm_-(x',y')&=\tfrac12\Bigl(\bigl(d_{m_-}E_R^{\mu}\bigr)^{-1}x'+\bigl(d_{m_-}E_L^{\mu}\bigr)^{-1}y'\Bigr).
\end{align*}
\end{proposition}
\begin{proof}
By~\eqref{eq:Einverse} it is enough to consider $m_+$. Let $(x_n,y_n)$ be a sequence of points different from $(x,y)$ that converges to $(x,y)$, and put $(m_n,l_n)=E^{-1}(x_n,y_n)$. By Lemma~\ref{lem:E}, $(m_n,l_n)\to(m_+,l)$. We work in a chart around $m_+$ and define
\[
a_n=(E_L^l)^{-1}(x_n)-m_+,\qquad b_n=(E_R^l)^{-1}(y_n)-m_+ .
\]
We claim that, after passing to a subsequence,
\begin{equation}\label{eq:mean}
m_n-m_+=\tfrac12(a_n+b_n)+o(|a_n|+|b_n|).
\end{equation}
Since the sequence is arbitrary, this proves that $m_+$ is differentiable at $M$ with the stated differential. The differential depends continuously on $M$, because $m_+$ and $l$ do and because of~\ref{E1}. Hence $I$ is of class $C^1$.

If $l_n=l$ for infinitely many $n$, then $a_n=b_n=m_n-m_+$ for these $n$. Otherwise we choose a subsequence as in Proposition~\ref{prop:expansion}. Since $E_L^l$ and $E_R^l$ preserve $e_\alpha$, part~(c) with $s=1$ gives
\[
a_n=(m_n-m_+)+t_ne_\alpha(m_+)+o(t_n),\qquad b_n=(m_n-m_+)-t_ne_\alpha(m_+)+o(t_n).
\]
We subtract these equations. As $e_\alpha(m_+)\ne0$, we find $t_n=O(|a_n|+|b_n|)$. Then~\eqref{eq:mean} follows from the sum of the two equations.
\end{proof}

For quasi-Fuchsian and more general hyperbolic manifolds, Bonahon~\cite{Bon98} proved that the induced metric on the boundary of the convex core is a $C^1$ function of the holonomy. In the present setting the $C^1$ regularity of $I$ also follows from a theorem of Scarinci and Schlenker~\cite[Cor.~1.20]{SS14}, which describes $E$ as a $C^1$ diffeomorphism from the cotangent bundle of $\Teich$ onto $\Teich\times\Teich$. For the derivative see~\cite[Sec.~4.2]{SS14}.

\subsection{The kernel of the differential}\label{sec:kernel}
For $M=(x,y)$ with bending laminations $l$ and $\mu$ we define two linear maps $T_x\Teich\to T_y\Teich$ by
\begin{equation}
A=d_xE_R^{2l},\qquad B=d_xE_L^{2\mu}.
\end{equation}
The laminations are kept fixed in these derivatives. Both maps are symplectic. We put
\[
N=\ker(A-B)\subset T_x\Teich .
\]

\begin{proposition}\label{prop:kernel}
The kernel of $dI$ at $M$ is $\{(n,-An):n\in N\}$. The determinant of $dI$ with respect to the volume forms defined by the symplectic forms $\omega\oplus\omega$ is
\begin{equation}
\det dI=2^{-(12g-12)}\det(\id-A^{-1}B).
\end{equation}
\end{proposition}
\begin{proof}
Since $E_R^{2l}=E_R^l\circ(E_L^l)^{-1}$ and $E_L^{2\mu}=E_L^\mu\circ(E_R^\mu)^{-1}$, we have $d_{m_+}E_R^l=A\,d_{m_+}E_L^l$ and $d_{m_-}E_L^\mu=B\,d_{m_-}E_R^\mu$. With $F=(d_{m_+}E_L^l)^{-1}$ and $G=(d_{m_-}E_R^\mu)^{-1}$, Proposition~\ref{prop:C1} becomes
\[
dm_+(x',y')=\tfrac12F(x'+A^{-1}y'),\qquad dm_-(x',y')=\tfrac12G(x'+B^{-1}y').
\]
Thus $dI(x',y')=0$ if and only if $y'=-Ax'=-Bx'$. The maps $F$, $G$, $A$ and $B$ are symplectic and preserve the volume. Hence
\[
\det dI=2^{-(12g-12)}\det\begin{pmatrix}\id&A^{-1}\\ \id&B^{-1}\end{pmatrix}=2^{-(12g-12)}\det(B^{-1}-A^{-1})=2^{-(12g-12)}\det(\id-A^{-1}B).\qedhere
\]
\end{proof}

The space $N$ also describes the infinitesimal deformations that preserve the bending laminations. A tangent vector $(x',y')$ at $M$ is said to \emph{preserve the bending laminations to first order} if $y'=Ax'=Bx'$, that is, if it satisfies the linearization of~\eqref{eq:Ksystem} for fixed $l$ and $\mu$. These vectors form the space $\{(n,An):n\in N\}$. The next lemma shows that this definition has the expected meaning.

\begin{lemma}\label{lem:bendingfirst}
Let $(x_s,y_s)$, $s\in[0,1)$, be a curve in $\Teich\times\Teich$ that starts at $M$ and has the tangent vector $(x',y')$ at $s=0$, and let $l_s$ and $\mu_s$ be the bending laminations. The vector $(x',y')$ preserves the bending laminations to first order if and only if
\[
L_{l_s}(m)-L_l(m)=o(s)\quad\text{and}\quad L_{\mu_s}(m)-L_\mu(m)=o(s)\qquad(s\to0)
\]
for all $m\in\Teich$.
\end{lemma}
\begin{proof}
By~\eqref{eq:Ksystem}, $y_s=E_R^{2l_s}(x_s)$. Consider a sequence $s_n\to0$ with $l_{s_n}\ne l$ and choose $\lambda$, $\alpha$ and $t_n$ for $l_{s_n}$ after passing to a subsequence. By Proposition~\ref{prop:expansion}(c) with $s=2$,
\begin{equation}
y_{s_n}=E_R^{2l}(x_{s_n})-2t_ne_\alpha(y)+o(t_n)=y+s_nAx'-2t_ne_\alpha(y)+o(s_n+t_n)
\end{equation}
in a chart around $y$. Since $e_\alpha(y)\ne0$, we have $y'=Ax'$ if and only if $t_n=o(s_n)$ for all such sequences. By Lemma~\ref{lem:Klengths} the quotient of $L_{l_{s_n}}(m)-L_l(m)$ and $t_n$ tends to $L_\alpha(m)$, which is not zero for some $m$. This proves the equivalence for $l$. The argument for $\mu$ is the same.
\end{proof}
\section{Convexity of lengths in shear coordinates}\label{sec:convex}

Length functions of closed curves are convex in shear coordinates by Bestvina, Bromberg, Fujiwara and Souto~\cite[Thm.~1.3]{BBFS13}, if $\lambda$ has finitely many leaves. For closed surfaces Th\'eret~\cite[Thm.~1.1]{The14} proves that $L_\mu$ is convex in the shear coordinates of every maximal lamination $\lambda$, and strictly convex if $\mu$ crosses all leaves of $\lambda$. We need the stronger statement that the Hessian is positive definite, and we prove it here by means of a lower bound.

\begin{theorem}\label{thm:convex}
Let $l,\mu\in\ML$ be such that $i(\nu,l)+i(\nu,\mu)>0$ for all $\nu\in\ML\setminus\{0\}$, and let $\lambda$ be a maximal geodesic lamination that contains the support of $l$. Then the Hessian of $L_\mu$ in the shear coordinates of $\lambda$ is positive definite at every point of $\Teich$.
\end{theorem}

Let $m\in\Teich$, let $\lambda$ be realized by $m$-geodesics, and let $k\in\Hc(\lambda)$. By~\ref{S1} the point $m^s\in\Teich$ with $\sigma_{m^s}=\sigma_m+sk$ exists for small $|s|$. The number $\Hess L_\mu(k,k)$ is the second derivative of $L_\mu(m^s)$ at $s=0$.

\subsection{Shears along finitely many geodesics}\label{sec:finite}
Let $\gamma$ be a hyperbolic isometry of $\Hy^2$ with axis $a$ and translation length $\ell_0$. Let $g_1,\dots,g_n$ be pairwise disjoint geodesics that cross $a$ at the points $p_1,\dots,p_n$, which are contained in this order in one fundamental segment of $a$ from $p_0$ to $\gamma p_0$, and let $\theta_j\in(0,\pi)$ be the angle at $p_j$. We orient $g_j$ to the left as seen from $p_0$ and denote by $T_j^u$ the translation by $u\in\R$ along $g_j$. For real numbers $w_1,\dots,w_n$ let $\ell(s)$ be the translation length of
\[
\gamma_s=T_1^{sw_1}T_2^{sw_2}\cdots T_n^{sw_n}\gamma .
\]
Let $c=a/\langle\gamma\rangle$ be the closed curve of length $\ell_0$ that contains the images of the points $p_j$.

\begin{lemma}\label{lem:finite}
For every Lipschitz function $\Phi$ on $c$
\[
\ell''(0)\ge2\sum_{j=1}^nw_j\sin(\theta_j)\,\Phi(p_j)-\int_c(\Phi^2+\Phi'^2)\,dt .
\]
\end{lemma}
\begin{proof}
Parametrize $g_j$ by arc length such that $g_j(0)=p_j$, and put $g_{n+1}=\gamma g_1$. For $v=(v_1,\dots,v_n)\in\R^n$ and $v_{n+1}=v_1$ we define
\[
F(v,s)=\sum_{j=1}^nd\bigl(g_j(v_j-sw_j),\,g_{j+1}(v_{j+1})\bigr).
\]
Let $W_j=T_1^{sw_1}\cdots T_j^{sw_j}$ and $W_0=\id$. Since $W_jg_j(v_j-sw_j)=W_{j-1}g_j(v_j)$, the images under $W_j$ of the segments from $g_j(v_j-sw_j)$ to $g_{j+1}(v_{j+1})$, $j=1,\dots,n$, form a path. It starts at $g_1(v_1)$ and ends at $W_n\gamma g_1(v_1)=\gamma_sg_1(v_1)$. Hence $\ell(s)\le F(v,s)$. For small $s$ the axis of $\gamma_s$ is close to $a$ and crosses the geodesics $W_{j-1}g_j$, and there is a point $v(s)$ close to $0$ with $\ell(s)=F(v(s),s)$. Thus $\ell(s)=\min_vF(v,s)$, where the minimum is taken over a neighbourhood of $0$.

We compute the Hessian of $F$ at $(0,0)$. The points move along geodesics with constant speed. By the second variation formula in curvature $-1$, the Hessian in the direction $(\dot v,1)$ is
\begin{equation}\label{eq:energy}
D^2F(\dot v,1)=\sum_{j=1}^n\int_{p_j}^{p_{j+1}}(u^2+u'^2)\,dt,\qquad p_{n+1}=\gamma p_1,
\end{equation}
where $u$ is the normal component of the Jacobi field along $[p_j,p_{j+1}]$, with $u''=u$. Its value is $(\dot v_j-w_j)\sin\theta_j$ at the initial point of $[p_j,p_{j+1}]$ and $\dot v_{j+1}\sin\theta_{j+1}$ at the endpoint, with the same orientation of the normal for all $j$. We regard $u$ as a function on $c$, which has the jump $-w_j\sin\theta_j$ at $p_j$. In particular, $F$ has a positive definite Hessian with respect to $v$, because for $w=0$ the integral vanishes only if $\dot v=0$. Therefore $v(s)$ depends smoothly on $s$, and $\ell''(0)=D^2F(v'(0),1)$ is the value of~\eqref{eq:energy} for one such function $u$.

For this $u$ we have $(u-\Phi')^2+(u'-\Phi)^2\ge0$ almost everywhere, that is, $u^2+u'^2\ge2(u\Phi)'-\Phi^2-\Phi'^2$. We integrate over $c\setminus\{p_1,\dots,p_n\}$. The integral of $(u\Phi)'$ is minus the sum of the jumps of $u\Phi$, which is $\sum_jw_j\sin(\theta_j)\Phi(p_j)$. This proves the lemma.
\end{proof}

\subsection{Shears along a lamination}
Let $c$ be a simple closed $m$-geodesic of $S$ that is not a leaf of $\lambda$. We choose a lift $a$ of $c$, the element $\gamma\in\Gamma$ that generates its stabilizer, and a point $p_0\in a\setminus\tilde\lambda$ in the interior of a plaque $P_0$. If a plaque $R$ separates $P_0$ from $\gamma P_0$, let $g_R^-$ and $g_R^+$ be the boundary geodesics of $R$ that are closest to $P_0$ and to $\gamma P_0$, and let $g^-$ be the one of $\gamma P_0$ that is closest to $P_0$. For a finite set $\mathcal P=\{R_1,\dots,R_q\}$ of such plaques, in the order from $P_0$ to $\gamma P_0$, we consider
\begin{equation}\label{eq:product}
\Bigl(\prod_{i=1}^qT_{g_{R_i}^-}^{\,k(P_0,R_i)}\,T_{g_{R_i}^+}^{\,-k(P_0,R_i)}\Bigr)\,T_{g^-}^{\,k(P_0,\gamma P_0)}\,\gamma ,
\end{equation}
where all geodesics are oriented to the left as seen from $P_0$. This is an isometry of the form considered in Section~\ref{sec:finite}; a geodesic that occurs twice is listed once, with the sum of the two exponents. By~\cite[Sec.~5]{Bon96}, if $k$ is replaced by $sk$ with $|s|$ small and $\mathcal P$ increases to the set of all plaques between $P_0$ and $\gamma P_0$, then these isometries converge to the holonomy of $\gamma$ for the metric $m^s$, up to conjugation.

\begin{lemma}\label{lem:hessclosed}
Let $c$ be as above. For finite sets $\mathcal P$ let $\ell_{\mathcal P}(s)$ be the translation length of~\eqref{eq:product} with $sk$ instead of $k$. As $\mathcal P$ increases to the set of all plaques between $P_0$ and $\gamma P_0$, the second derivatives $\ell''_{\mathcal P}(0)$ converge to $\Hess L_c(k,k)$.
\end{lemma}
\begin{proof}
We show that the products converge uniformly for complex $s$ with $|s|\le s_0$, for some $s_0>0$, as elements of $\mathrm{PSL}_2(\C)$. The constants $C$ in this proof depend on $c$ and $k$. We use the estimates of~\cite[Lemmas~4--6]{Bon96} for simple geodesic arcs transverse to $\lambda$. We apply them to two simple arcs into which $c$ is divided by two points in the interiors of plaques, and we combine them by means of the additivity~\eqref{eq:additive}. They show that every plaque $R$ between $P_0$ and $\gamma P_0$ has a number $r(R)\in\{0,1,2,\dots\}$, called its divergence radius, such that each value is attained at most $C$ times, the arc $a\cap R$ has length at most $Ce^{-r(R)/C}$, and $|k(P_0,R)|\le C(r(R)+1)$. The two geodesics $g_R^\pm$ are asymptotic, and their distance near $a$ is comparable to the length of $a\cap R$. It follows that
\[
\bigl\|T_{g_R^-}^{\,sk(P_0,R)}\,T_{g_R^+}^{\,-sk(P_0,R)}-\id\bigr\|\le Ce^{C|s|(r(R)+1)}e^{-r(R)/C}.
\]
The sum of these numbers over all $R$ converges if $|s|\le s_0$. Hence the products are uniformly bounded, and they converge uniformly on $\{|s|\le s_0\}$. The translation length is a holomorphic function of the trace near $s=0$. Uniform convergence of holomorphic functions implies the convergence of the derivatives at $s=0$.
\end{proof}

\begin{proposition}\label{prop:lower}
Let $\mu\in\ML\setminus\{0\}$ and let $\tilde\mu$ be the lift of its support to $\Hy^2$. Let $g$ be a leaf of $\tilde\mu$ and let $P\ne Q$ be plaques of $\tilde\lambda$ whose interiors are crossed by $g$. There is a constant $\kappa>0$, which depends on $m$, $\lambda$, $\mu$, $g$, $P$ and $Q$, such that
\[
\Hess L_\mu(k,k)\ge\kappa\,k(P,Q)^2\qquad\text{for all }k\in\Hc(\lambda).
\]
\end{proposition}
\begin{proof}
\emph{Test functions.} Let $\mathcal G$ be a compact neighbourhood of $g$ in the space of geodesics of $\Hy^2$, such that all $h\in\mathcal G$ cross the interiors of $P$ and $Q$. Every $h\in\mathcal G$ crosses all leaves of $\tilde\lambda$ that separate $P$ from $Q$, including the boundary leaves of $P$ and $Q$ that face each other, and the angles $\theta_h(p)\in(0,\pi)$ at the crossing points $p$ satisfy $\sin\theta_h(p)\ge c_0>0$. The directions of the leaves of a geodesic lamination are Lipschitz functions on compact sets. It follows that $p\mapsto1/\sin\theta_h(p)$ is a Lipschitz function on the closed set of all crossing points of $h$ with these leaves, with a constant that does not depend on $h\in\mathcal G$. We extend it to a function $\Psi_h$ on $h$ that is affine on the bounded components of the complement of this set, decreases linearly to zero on segments of a fixed length in the interiors of $P$ and $Q$, and vanishes elsewhere. The functions $\Psi_h$, $h\in\mathcal G$, are uniformly Lipschitz, and their supports have uniformly bounded length. Let $\eta$ be a continuous function on the space of geodesics with support in $\mathcal G$, $0\le\eta\le1$ and $\eta(g)>0$.

\emph{Closed geodesics.} Let $c$ be a simple closed $m$-geodesic, and keep the notation above for its lift $a$ and for $\gamma$. We define
\[
\Phi(t)=\sum_{\beta\in\Gamma}\eta(\beta a)\,\Psi_{\beta a}(\beta t)\qquad(t\in a).
\]
Only finitely many terms are not zero near a given point, and their number is bounded by a constant that does not depend on $c$, because $\Gamma$ acts properly on $\Hy^2$ and the supports of the functions $\Psi_h$ lie in a compact set. The function $\Phi$ is invariant under $\gamma$, and we regard it as a Lipschitz function on $c$. Let $n_\eta(c)$ be the sum of $\eta(h)$ over all lifts $h$ of $c$, and let $n_{\mathcal G}(c)$ be the number of lifts of $c$ in $\mathcal G$. The Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:norm}
\int_c(\Phi^2+\Phi'^2)\,dt\le C\,n_{\mathcal G}(c),
\end{equation}
where $C$ does not depend on $c$.

We claim that, for all $k\in\Hc(\lambda)$ and $s\in\R$,
\begin{equation}\label{eq:hessc}
\Hess L_c(k,k)\ge2s\,k(P,Q)\,n_\eta(c)-s^2C\,n_{\mathcal G}(c).
\end{equation}
If $c$ is a leaf of $\lambda$, then $L_c$ is a linear function of the shear coordinates by~\ref{S3}. No lift of $c$ belongs to $\mathcal G$, and both sides of~\eqref{eq:hessc} are zero. Otherwise we apply Lemma~\ref{lem:finite} to the product~\eqref{eq:product} and the function $s\Phi$. We assume that the collection $\bigcup_i\gamma^i(\mathcal P\cup\{P_0\})$ contains all plaques $\beta^{-1}P$ and $\beta^{-1}Q$ for which $\eta(\beta a)>0$. This is possible, because these plaques cross $a$ and are finitely many up to the action of $\gamma$. The geodesics in~\eqref{eq:product} and their weights, extended $\gamma$-periodically along $a$, have the following property. If $R$ and $R'$ are two plaques in this collection, in this order along $a$, then the sum of the weights of the geodesics between them, including $g_R^+$ and $g_{R'}^-$, is equal to $k(R,R')$. This follows from the additivity~\eqref{eq:additive}. At a crossing point $p$ of $a$ with a leaf between $\beta^{-1}P$ and $\beta^{-1}Q$ we have $\sin\theta\cdot\Psi_{\beta a}(\beta p)=1$, and at crossing points with other leaves $\Psi_{\beta a}(\beta p)=0$. Therefore
\[
\sum_jw_j\sin(\theta_j)\Phi(p_j)=\sum_{\beta\in\Gamma/\langle\gamma\rangle}\eta(\beta a)\,k(P,Q)=k(P,Q)\,n_\eta(c).
\]
Lemma~\ref{lem:finite} and~\eqref{eq:norm} give~\eqref{eq:hessc} for $\ell''_{\mathcal P}(0)$ instead of $\Hess L_c(k,k)$, and Lemma~\ref{lem:hessclosed} gives~\eqref{eq:hessc}.

\emph{Measured laminations.} Let $w_ic_i$ be weighted simple closed geodesics that converge to $\mu$ in $\ML$. Then $w_iL_{c_i}\to L_\mu$ in $C^\infty$ on compact sets by~\ref{E1}. We regard $\mu$ and $w_ic_i$ as measures on the space of geodesics of $\Hy^2$, which converge vaguely. We have $w_in_\eta(c_i)\to\int\eta\,d\mu$, and $w_in_{\mathcal G}(c_i)$ is bounded by a constant $C'$, since $\mathcal G$ is compact. From~\eqref{eq:hessc} we obtain
\[
\Hess L_\mu(k,k)\ge2s\,k(P,Q)\int\eta\,d\mu-s^2CC'
\]
for all $s\in\R$. The integral is positive, because $g$ belongs to the support of $\mu$. The maximum of the right side over $s$ is $k(P,Q)^2(\int\eta\,d\mu)^2/(CC')$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:convex}}
We first show that every leaf $f$ of $\lambda$ crosses the support of $\mu$. Suppose that it does not. The closure of $f$ in $S$ contains a minimal geodesic lamination, and this lamination is the support of some $\nu\in\ML\setminus\{0\}$. It is contained in $\lambda$, which contains the support of $l$, and hence $i(\nu,l)=0$. No leaf of $\nu$ crosses the support of $\mu$, because transverse crossing is an open condition and $f$ comes arbitrarily close to every leaf of $\nu$. Hence $i(\nu,\mu)=0$, a contradiction to the assumption on $l$ and $\mu$.

In particular, there is a leaf of $\tilde\mu$ that crosses the interiors of two different plaques, and $\Hess L_\mu(k,k)\ge0$ for all $k$ by Proposition~\ref{prop:lower}. Suppose that $\Hess L_\mu(k,k)=0$. By Proposition~\ref{prop:lower},
\begin{equation}\label{eq:localzero}
k(R,R')=0\quad\text{if a leaf of }\tilde\mu\text{ crosses the interiors of }R\text{ and }R'.
\end{equation}
Let $P$ and $Q$ be two arbitrary plaques and let $\sigma$ be a geodesic segment from an interior point of $P$ to an interior point of $Q$. Every point $z\in\sigma$ has a neighbourhood in $\sigma$ such that $k(R,R')=0$ for all plaques $R,R'$ whose interiors meet this neighbourhood. This is clear if $z\notin\tilde\lambda$. If $z$ lies on a leaf $f$ of $\tilde\lambda$, then $f$ crosses a leaf $g$ of $\tilde\mu$. The leaves of $\tilde\lambda$ that meet $\sigma$ sufficiently close to $z$ remain close to $f$ up to the point $f\cap g$, and so do suitable points of the plaques whose interiors meet $\sigma$ close to $z$. These plaques are crossed by $g$, and the claim follows from~\eqref{eq:localzero}. Since $\sigma$ is compact, it is covered by finitely many such neighbourhoods, and the additivity~\eqref{eq:additive} gives $k(P,Q)=0$. Since $P$ and $Q$ are arbitrary, $k=0$.\qed
\section{Scaling one of the bending laminations}\label{sec:crossing}

Let $M=(x,y)$ be a non-Fuchsian spacetime, with bending laminations $l$ and $\mu$, and let $A$, $B$ and $N=\ker(A-B)$ be as in Section~\ref{sec:kernel}. For real numbers $\eps$ close to $0$ we define
\[
y_\eps=E_L^{2(1+\eps)\mu}(x),\qquad M_\eps=(x,y_\eps),
\]
and we let $l_\eps\in\ML$ be the lamination with $y_\eps=E_R^{2l_\eps}(x)$, which exists and is unique by~\ref{E2}. By~\eqref{eq:Ksystem} and its converse, the bending laminations of $M_\eps$ are $l_\eps$ and $(1+\eps)\mu$. Thus $x$ is fixed, the past bending lamination is multiplied by $1+\eps$, and the future bending lamination is $l_\eps$. We have $l_0=l$, and $l_\eps$ depends continuously on $\eps$. Since $\mu\neq0$, the curve $\eps\mapsto y_\eps$ is injective with derivative $2e_\mu(y)\neq0$ at $\eps=0$, and $l_\eps\ne l$ for $\eps\neq0$. Put
\[
A_\eps=d_xE_R^{2l_\eps},\qquad B_\eps=d_xE_L^{2(1+\eps)\mu},\qquad q_\eps(n)=\omega(A_\eps n,B_\eps n)\quad(n\in N).
\]
These are linear maps from $T_x\Teich$ to $T_{y_\eps}\Teich$ and a quadratic form on $N$. For $\eps=0$ we have $A_0n=B_0n$ on $N$ and $q_0=0$.

\begin{lemma}\label{lem:lipschitz}
In a fixed chart around $y$ there are constants $C$ and $\eps_0>0$ with
\[
|A_\eps-A|+|B_\eps-B|\le C|\eps|\qquad\text{for }|\eps|\le\eps_0 .
\]
\end{lemma}
\begin{proof}
The statement for $B_\eps$ is clear, since $B_\eps$ is smooth in $\eps$. If the statement for $A_\eps$ is false, there is a sequence $\eps_j\to0$, $\eps_j\ne0$, with $|A_{\eps_j}-A|/|\eps_j|\to\infty$. We apply Proposition~\ref{prop:expansion} to $l_{\eps_j}\to l$ and $s=2$ and obtain, after passing to a subsequence,
\begin{equation}\label{eq:twoexp}
y+2\eps_je_\mu(y)+o(\eps_j)=y_{\eps_j}=y-2t_je_\alpha(y)+o(t_j).
\end{equation}
Since $e_\mu(y)\neq0$ and $e_\alpha(y)\ne0$, the quotient $t_j/|\eps_j|$ is bounded. By the $C^1$ statement in Proposition~\ref{prop:expansion}(c), $|A_{\eps_j}-A|=O(t_j)=O(\eps_j)$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:crossing}
There are constants $\kappa>0$ and $\eps_0>0$, which depend on $M$, such that
\[
-\frac{q_\eps(n)}{\eps}\ge\kappa|n|^2\qquad\text{for all }n\in N\text{ and }0<|\eps|\le\eps_0 .
\]
\end{proposition}
\begin{proof}
Suppose that this is false. Then there are $\eps_j\to0$, $\eps_j\neq0$, and unit vectors $v_j\in N$ with $-q_{\eps_j}(v_j)/\eps_j<1/j$. We pass to a subsequence such that $v_j\to v$ and such that Lemma~\ref{lem:Klengths} and Proposition~\ref{prop:expansion} apply to $l_{\eps_j}\to l$. We obtain a maximal lamination $\lambda$ that contains the support of $l$, a cocycle $\alpha\in\Hc(\lambda)\setminus\{0\}$ and numbers $t_j$. By~\eqref{eq:twoexp} we may also assume that $t_j/\eps_j\to r\in\R\setminus\{0\}$, and then the vector field
\[
V=e_\mu+r e_\alpha
\]
vanishes at $y$. It is the Hamiltonian vector field of the function $H=L_\mu+rL_\alpha$, that is, $\omega(V,\cdot)=dH$. Hence $y$ is a critical point of $H$. The derivative $DV(y)\colon T_y\Teich\to T_y\Teich$ at the zero $y$ and the Hessian of $H$ at the critical point $y$ do not depend on a chart, and differentiation of $\omega(V,\cdot)=dH$ at $y$ gives
\begin{equation}\label{eq:DV}
\omega(DV(y)w,w')=\Hess_yH(w,w')\qquad(w,w'\in T_y\Teich).
\end{equation}

Fix a chart around $y$, and for $n\in N$ with $|n|=1$ let $w=An=Bn\in T_y\Teich$. By Proposition~\ref{prop:expansion}(c) for $s=2$ and since $E_L^{2(1+\eps)\mu}=E_L^{2\eps\mu}\circ E_L^{2\mu}$,
\begin{equation}
A_{\eps_j}n=w-2t_jDe_\alpha(y)w+o(\eps_j),\qquad B_{\eps_j}n=w+2\eps_jDe_\mu(y)w+o(\eps_j),
\end{equation}
where $De_\alpha$ and $De_\mu$ are derivatives in the chart, and the remainders are uniform in $n$ because the maps are linear. Both vectors are tangent to $\Teich$ at $y_{\eps_j}$. The form $\omega$ is alternating at $y_{\eps_j}$, so that the terms $\omega(w,w)$ vanish at this point. We find
\begin{align*}
q_{\eps_j}(n)&=2\eps_j\,\omega_y(w,De_\mu(y)w)-2t_j\,\omega_y(De_\alpha(y)w,w)+o(\eps_j)\\
&=2\eps_j\,\omega_y\bigl(w,De_\mu(y)w+r\,De_\alpha(y)w\bigr)+o(\eps_j)\\
&=2\eps_j\,\omega_y(w,DV(y)w)+o(\eps_j).
\end{align*}
By~\eqref{eq:DV}
\begin{equation}\label{eq:qhess}
q_{\eps_j}(n)=-2\eps_j\Hess_y(L_\mu+rL_\alpha)(w,w)+o(\eps_j).
\end{equation}

The Hessian at a critical point can be computed in every chart. We use the shear coordinates of $\lambda$. In these coordinates $L_\alpha$ is linear by~\ref{S3}, and the Hessian in~\eqref{eq:qhess} is that of $L_\mu$. It is positive definite by Theorem~\ref{thm:convex}, whose assumption on $l$ and $\mu$ is satisfied by Lemma~\ref{lem:fill}. For $n=v_j$ we have $w=Av_j\to Av\ne0$, and we obtain
\[
\liminf_{j\to\infty}\Bigl(-\frac{q_{\eps_j}(v_j)}{\eps_j}\Bigr)\ge2\Hess_yL_\mu(Av,Av)>0,
\]
which contradicts the choice of $v_j$.
\end{proof}

The number $r$ and the cocycle $\alpha$ depend on the sequence, but they do not enter into the final expression.
\section{A length estimate and properness}\label{sec:proper}

Diallo~\cite{Dia13} proved that the map $I$ is proper. In this section we give a proof with an explicit estimate. It uses only the facts of Sections~\ref{sec:earthquakes} and~\ref{sec:core} and the geometry of the convex core in the model of $2\times2$ matrices.

\begin{theorem}\label{thm:lengthbound}
Let $M=(x,y)\in\Teich\times\Teich$ and $I(M)=(m_+,m_-)$. For every closed curve $c$ on $S$ that is not contractible,
\begin{equation}\label{eq:lengthbound}
L_c(x)+L_c(y)\le80\,\bigl(L_c(m_+)+L_c(m_-)\bigr).
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:proper}
The map $I$ is proper.
\end{corollary}
\begin{proof}
There are finitely many closed curves $c_1,\dots,c_r$ such that $(L_{c_1},\dots,L_{c_r})\colon\Teich\to\R^r$ is a proper map. If $(m_+,m_-)$ stays in a compact set, then the numbers $L_{c_i}(m_\pm)$ are bounded. By~\eqref{eq:lengthbound} the numbers $L_{c_i}(x)$ and $L_{c_i}(y)$ are bounded as well, and $x$ and $y$ stay in a compact set. Since $I$ is continuous, the preimage of a compact set is closed, and hence it is compact.
\end{proof}

The idea of the proof of Theorem~\ref{thm:lengthbound} is as follows. The spacetime $M$ contains a unique spacelike geodesic in the free homotopy class of $c$, and its length is $\frac12(L_c(x)+L_c(y))$. We project the geodesic representatives of $c$ on the two boundary components of the convex core to this spacelike geodesic. Both projections are surjective. They contract lengths by a factor that is small only at points whose timelike distance from the spacelike geodesic is close to $\pi/2$. Where this factor is at least $\frac12$, the length of the projection is bounded by the length of the curve on the boundary of the core. The factors for the two components cannot both be smaller than $\frac12$ over the same point, because then the two points would lie on opposite sides at distance more than $\pi/3$ from the geodesic, while the timelike distance between two points of the convex core is at most $\pi/2$.

\subsection{The convex core in the matrix model}\label{sec:model}
Let $\R^{2,2}$ be the space of real $2\times2$ matrices with the quadratic form $\ang XX=-\det X$. The group $\SL_2(\R)\times\SL_2(\R)$ acts on it by the isometries $(g_1,g_2)X=g_1Xg_2^{-1}$. The quadric $\{\ang XX=-1\}=\SL_2(\R)$ is a double cover of anti-de Sitter space. The action preserves the time orientations of this quadric. We fix the one for which~\eqref{eq:mess} holds when the first factor is the left part $x$ and the second factor is the right part $y$ of the holonomy. This choice does not depend on $M$, because the space of non-Fuchsian spacetimes is connected. Let $\mathsf J=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$. For $\xi,\eta\in\R^2$ the matrix $\zeta(\xi,\eta)=\xi\eta^{T}\mathsf J$ is isotropic. Since $g^{-1}=\mathsf J^{-1}g^{T}\mathsf J$ for $g\in\SL_2(\R)$, we have
\begin{equation}\label{eq:null}
(g_1,g_2)\,\zeta(\xi,\eta)=\zeta(g_1\xi,g_2\eta),\qquad\ang{\zeta(\xi,\eta)}{\zeta(\xi',\eta')}=-\tfrac12\det(\xi,\xi')\det(\eta,\eta').
\end{equation}

Let $M=(x,y)$. We represent $x$ and $y$ by homomorphisms from $\Gamma$ to $\SL_2(\R)$, and we let $h$ be the orientation preserving homeomorphism of $\RP^1$ that is equivariant with respect to $x$ and $y$. Let $\xi(\varphi)=(\cos\varphi,\sin\varphi)$, and let $\eta(\varphi)$ be a continuous family of unit vectors that represent $h([\xi(\varphi)])$. Then $\eta(\varphi+\pi)=-\eta(\varphi)$. The points $\zeta(\xi(\varphi),\eta(\varphi))$ form a closed curve $\Lambda$ with period $\pi$. For $0\le\varphi<\varphi'<\pi$ the determinants $\det(\xi(\varphi),\xi(\varphi'))$ and $\det(\eta(\varphi),\eta(\varphi'))$ have the same sign, because $h$ preserves the orientation. By~\eqref{eq:null},
\begin{equation}\label{eq:neg}
\ang{\zeta}{\zeta'}<0\qquad(\zeta,\zeta'\in\Lambda,\ \zeta\ne\zeta').
\end{equation}
Let $\mathcal C$ be the convex cone generated by $\Lambda$. By~\eqref{eq:neg}, $\ang X{X'}\le0$ for all $X,X'\in\mathcal C$. The convex hull of the compact set $\Lambda$ does not contain $0$, and $\mathcal C$ is closed. Moreover,
\begin{equation}\label{eq:isotropic}
\text{every isotropic vector in $\mathcal C\setminus\{0\}$ is a positive multiple of an element of $\Lambda$.}
\end{equation}
Since $\Lambda$ is connected, every element of the holonomy group maps $\mathcal C$ onto $\mathcal C$ or onto $-\mathcal C$. The cone depends continuously on $M$ in the following sense. If $M_j\to M$, then the representations can be chosen such that they converge. The equivariant homeomorphisms then converge uniformly, and $\Lambda_j\to\Lambda$ in the Hausdorff topology. If $X_j\in\mathcal C_j$ and $X_j\to X$, it follows that $X\in\mathcal C$.

Suppose that $M$ is not Fuchsian. Then $\mathcal C\cap\SL_2(\R)$ is the universal cover of the convex core of $M$. Its boundary consists of the universal covers $\Sigma_+$ and $\Sigma_-$ of the future and of the past component. They are achronal surfaces, and with the induced path metric they are isometric to the universal covers of $(S,m_+)$ and $(S,m_-)$. The surface $\Sigma_+$ is bent along the lift of $l$, and $\Sigma_-$ is bent along the lift of $\mu$; see~\cite{Mes07,BB09}. If $l$ is a weighted multicurve, then $\Sigma_+$ is a locally finite union of pieces of spacelike totally geodesic planes that meet along the lifted leaves.

\subsection{Projection to the spacelike geodesic}
Fix $c$ and an element $\gamma\in\Gamma$ that represents it. We choose the signs of the matrices $g_1,g_2\in\SL_2(\R)$ that represent the holonomy of $\gamma$ such that both have positive trace. Their eigenvalues are $e^{\pm L_c(x)/2}$ and $e^{\pm L_c(y)/2}$. Let $\zeta_+$ and $\zeta_-$ be the elements of $\Lambda$ given by the attracting and by the repelling fixed points of $g_1$ and $g_2$, multiplied by positive numbers such that $\ang{\zeta_+}{\zeta_-}=-\frac12$. By~\eqref{eq:null}, $(g_1,g_2)\zeta_\pm=e^{\pm\Theta}\zeta_\pm$, where
\[
\Theta=\tfrac12\bigl(L_c(x)+L_c(y)\bigr).
\]
In particular, $(g_1,g_2)$ maps $\mathcal C$ onto itself. Let $\mathbb V$ be the span of $\zeta_+$ and $\zeta_-$, and let $\mathbb W$ be its orthogonal complement. Both spaces have signature $(1,1)$. The vectors
\[
\upsilon(s)=e^s\zeta_++e^{-s}\zeta_-,\qquad\upsilon'(s)=e^s\zeta_+-e^{-s}\zeta_-
\]
form an orthogonal basis of $\mathbb V$ with $\ang{\upsilon(s)}{\upsilon(s)}=-1$ and $\ang{\upsilon'(s)}{\upsilon'(s)}=1$. The curve $\upsilon$ is a spacelike geodesic in $\mathcal C$, parametrized by arc length, and $(g_1,g_2)\upsilon(s)=\upsilon(s+\Theta)$.

Consider the linear forms
\[
\mathfrak p(X)=-2\ang X{\zeta_-},\qquad\mathfrak r(X)=-2\ang X{\zeta_+}
\]
on $\R^{2,2}$. The component of $X$ in $\mathbb V$ is $\mathfrak p(X)\zeta_++\mathfrak r(X)\zeta_-$. Let $X\in\mathcal C\cap\SL_2(\R)$. If $\mathfrak p(X)=0$, then $X$ is a multiple of $\zeta_-$ by~\eqref{eq:neg}, which is impossible. Hence $\mathfrak p(X)>0$, and in the same way $\mathfrak r(X)>0$. We put
\[
\varrho(X)=\sqrt{\mathfrak p(X)\mathfrak r(X)},\qquad s(X)=\tfrac12\log\frac{\mathfrak p(X)}{\mathfrak r(X)} .
\]
Then
\begin{equation}\label{eq:decomp}
X=\varrho(X)\,\upsilon(s(X))+X_{\mathbb W},\qquad X_{\mathbb W}\in\mathbb W,\qquad\ang{X_{\mathbb W}}{X_{\mathbb W}}=\varrho(X)^2-1 .
\end{equation}
The point $\upsilon(s(X))$ is the projection mentioned above, and $\varrho(X)$ is the contraction factor. It is at most $1$ on the curves considered here, as we show in Section~\ref{sec:proofsweep}.

\begin{proposition}\label{prop:sweep}
Suppose that $M$ is not Fuchsian and that $l$ is a weighted multicurve. Let $X\colon\R\to\Sigma_+$ be the lift of the closed $m_+$-geodesic homotopic to $c$ that is invariant under $(g_1,g_2)$, parametrized by arc length such that $X(t+L)=(g_1,g_2)X(t)$ with $L=L_c(m_+)$. Then $t\mapsto s(X(t))$ is an increasing homeomorphism of $\R$ with $s(X(t+L))=s(X(t))+\Theta$. The closed set
\[
\mathcal Q=\{s(X(t)):t\in\R,\ \varrho(X(t))\ge\tfrac12\}
\]
is invariant under the translation by $\Theta$, and the measure of its intersection with an interval of length $\Theta$ is at most $40L+10$. The same holds for $\Sigma_-$, $\mu$ and $m_-$.
\end{proposition}

The proof occupies the next subsection. We write $\varrho(t)$ and $s(t)$ for $\varrho(X(t))$ and $s(X(t))$.

\subsection{Proof of Proposition~\ref{prop:sweep}}\label{sec:proofsweep}

\subsubsection*{Position, direction and normal along the geodesic}
At a point $X$ in the interior of one of the totally geodesic pieces of $\Sigma_+$ let $Z$ be the unit normal vector of the piece that points to the past. We claim that
\begin{equation}\label{eq:support}
\ang ZZ=-1,\qquad\ang ZX=0,\qquad\ang Z{X'}\le0\quad\text{for all }X'\in\mathcal C .
\end{equation}
Indeed, the plane of the piece is a support plane of the convex core. Therefore $\ang Z\cdot$ does not change its sign on $\mathcal C$, and it is negative at the points $X+\eps Z+o(\eps)$ in the interior of $\mathcal C$ for small $\eps>0$.

Let $Y=X'(t)$ be the direction of the geodesic. At times $t$ at which the geodesic does not cross a leaf, we have $\ang YY=1$, $\ang YX=\ang YZ=0$ and $X''=X$. If the geodesic is contained in a leaf, we let $Z$ be the normal of one of the two adjacent pieces.

Suppose that at $t=t_0$ the geodesic crosses a leaf $f$, from a piece with normal $Z_1$ into a piece with normal $Z_2$. Let $v$ be a unit tangent vector of $f$ at $X=X(t_0)$, and let $v_1$ and $v_2$ be the unit vectors tangent to the two pieces that are orthogonal to $v$ and point in the direction of the crossing. The vectors $v_1,v_2,Z_1,Z_2$ lie in the plane $\{X,v\}^\perp$, which has signature $(1,1)$. The vectors $v_1$ and $v_2$ belong to the same component of the set of unit spacelike vectors of this plane. Otherwise $v_1+v_2$ would be timelike or zero. In the first case $\Sigma_+$ would contain points $X-\eps v_1+O(\eps^2)$ and $X+\eps v_2+O(\eps^2)$ that are joined by a timelike segment, although $\Sigma_+$ is achronal. In the second case the two pieces would coincide near $f$. Hence there is a number $\theta\in\R$ with
\[
v_2=\cosh\theta\,v_1+\sinh\theta\,Z_1,\qquad Z_2=\cosh\theta\,Z_1+\sinh\theta\,v_1 .
\]
By~\eqref{eq:support}, $\ang{Z_1}{X+\eps v_2+O(\eps^2)}\le0$ for small $\eps>0$, and therefore $\theta\ge0$. We may assume that $\theta>0$. For $\vartheta\in[0,\theta]$ let $v_\vartheta=\cosh\vartheta\,v_1+\sinh\vartheta\,Z_1$ and $Z_\vartheta=\cosh\vartheta\,Z_1+\sinh\vartheta\,v_1$ be the vectors that interpolate between those of the two pieces. Then
\[
Z_\vartheta=\frac{\sinh(\theta-\vartheta)\,Z_1+\sinh(\vartheta)\,Z_2}{\sinh\theta},\qquad\frac{d}{d\vartheta}v_\vartheta=Z_\vartheta ,
\]
and $Z_\vartheta$ satisfies~\eqref{eq:support}. The directions of the geodesic before and after the crossing are $\cos\psi\,v+\sin\psi\,v_1$ and $\cos\psi\,v+\sin\psi\,v_2$ with the same angle $\psi\in(0,\pi)$, because it is a geodesic of the path metric. We put $Y_\vartheta=\cos\psi\,v+\sin\psi\,v_\vartheta$.

A triple $(X,Y,Z)$ obtained in this way is called a \emph{state}. There is one state for every time that is not a crossing time, and at a crossing time there is the family $(X,Y_\vartheta,Z_\vartheta)$, $\vartheta\in[0,\theta]$. The states form a continuous path. In every state $X$, $Y$, $Z$ are pairwise orthogonal, $\ang YY=1$, and~\eqref{eq:support} holds.

\subsubsection*{Monotonicity of the projection}
Between crossings the derivative of $\mathfrak p(X)$ is $\mathfrak p(Y)$, and the derivative of $\mathfrak p(Y)$ is $\mathfrak p(X)>0$. During a crossing the derivative of $\mathfrak p(Y_\vartheta)$ with respect to $\vartheta$ is $-2\sin\psi\,\ang{Z_\vartheta}{\zeta_-}\ge0$. The same holds for $\mathfrak r$. Thus $\mathfrak p(Y)$ and $\mathfrak r(Y)$ are non-decreasing along the path of states, and $\mathfrak p(X(t))$ and $\mathfrak r(X(t))$ are convex functions of $t$. They are positive and satisfy $\mathfrak p(X(t+L))=e^\Theta\mathfrak p(X(t))$ and $\mathfrak r(X(t+L))=e^{-\Theta}\mathfrak r(X(t))$. Hence the first one tends to zero at $-\infty$ and the second one at $+\infty$. By convexity $\mathfrak p(X(t))$ is strictly increasing and $\mathfrak r(X(t))$ is strictly decreasing, and
\begin{equation}
\mathfrak p(Y)>0,\qquad\mathfrak r(Y)<0
\end{equation}
in every state. This proves the assertions on the function $s(t)$.

\subsubsection*{States at which the contraction factor is critical}
Between crossings the derivative of $\log\varrho$ is
\[
\Delta=\tfrac12\Bigl(\frac{\mathfrak p(Y)}{\mathfrak p(X)}+\frac{\mathfrak r(Y)}{\mathfrak r(X)}\Bigr).
\]
We use this formula to define $\Delta$ for every state. During a crossing $\Delta$ is non-decreasing. A state is called \emph{critical} if $\Delta=0$, and then we put $\varkappa=\mathfrak p(Y)/\mathfrak p(X)=-\mathfrak r(Y)/\mathfrak r(X)>0$. We claim that at a critical state, with $\varrho=\varrho(X)$,
\begin{equation}\label{eq:critical}
\varkappa\varrho\le1\ \text{ if }\varrho<1,\qquad\varkappa\le1\ \text{ if }\varrho=1,\qquad\varkappa<1\ \text{ if }\varrho>1 .
\end{equation}
The component of $Y$ in $\mathbb V$ is $\mathfrak p(Y)\zeta_++\mathfrak r(Y)\zeta_-=\varkappa\varrho\,\upsilon'(s)$, with $s=s(X)$. Let $X_{\mathbb W}$ and $Y_{\mathbb W}$ be the components in $\mathbb W$. Then
\[
\ang{X_{\mathbb W}}{X_{\mathbb W}}=\varrho^2-1,\qquad\ang{Y_{\mathbb W}}{Y_{\mathbb W}}=1-\varkappa^2\varrho^2,\qquad\ang{X_{\mathbb W}}{Y_{\mathbb W}}=\ang XY=0,
\]
because $\upsilon(s)$ and $\upsilon'(s)$ are orthogonal. We write
\[
Z=z_1\upsilon(s)+z_2\upsilon'(s)+Z_{\mathbb W},\qquad Z_{\mathbb W}\in\mathbb W .
\]
By~\eqref{eq:support} we have $\ang Z{\zeta_\pm}\le0$, which means that
\begin{equation}\label{eq:z1z2}
|z_2|\le z_1 .
\end{equation}

If $\varrho<1$, then $X_{\mathbb W}$ is timelike. Since $\mathbb W$ has signature $(1,1)$, the vector $Y_{\mathbb W}$ is spacelike or zero, and $\varkappa\varrho\le1$.

Let $\varrho=1$. Then $X_{\mathbb W}$ is isotropic or zero. If it is not zero, $Y_{\mathbb W}$ is orthogonal to it and hence a multiple of it, and $1-\varkappa^2=0$. If $X_{\mathbb W}=0$, then $X=\upsilon(s)$, and $\ang ZX=0$ gives $z_1=0$. By~\eqref{eq:z1z2}, $z_2=0$ and $Z=Z_{\mathbb W}$ is timelike. As $Y_{\mathbb W}$ is orthogonal to $Z$, we obtain $1-\varkappa^2\ge0$.

Let $\varrho>1$ and suppose that $\varkappa\ge1$. Then $X_{\mathbb W}$ is spacelike and $Y_{\mathbb W}$ is timelike. After normalization they form an orthonormal basis of $\mathbb W$, and
\[
Z_{\mathbb W}=z_3\frac{X_{\mathbb W}}{\sqrt{\varrho^2-1}}+z_4\frac{Y_{\mathbb W}}{\sqrt{\varkappa^2\varrho^2-1}} .
\]
The equations $\ang ZX=0$ and $\ang ZY=0$ are
\[
z_3\sqrt{\varrho^2-1}=z_1\varrho,\qquad z_4\sqrt{\varkappa^2\varrho^2-1}=z_2\varkappa\varrho .
\]
We insert them into $-1=\ang ZZ=-z_1^2+z_2^2+z_3^2-z_4^2$ and obtain
\[
-1=\frac{z_1^2}{\varrho^2-1}-\frac{z_2^2}{\varkappa^2\varrho^2-1} .
\]
Consequently
\[
z_2^2=(\varkappa^2\varrho^2-1)\Bigl(1+\frac{z_1^2}{\varrho^2-1}\Bigr)>z_1^2\,\frac{\varkappa^2\varrho^2-1}{\varrho^2-1}\ge z_1^2 ,
\]
which contradicts~\eqref{eq:z1z2}. This proves~\eqref{eq:critical}.

\subsubsection*{The contraction factor is at most one}
The function $\varrho(t)$ is periodic. Suppose that its maximum is greater than $1$ and is attained at $t_0$. The one-sided derivatives of $\log\varrho$ at $t_0$ are the values of $\Delta$ at the first and at the last state at time $t_0$. The left derivative is non-negative and the right one is non-positive. Since $\Delta$ is non-decreasing during a crossing, both vanish. The last state at time $t_0$ is critical, and $\varkappa<1$ by~\eqref{eq:critical}. To the right of $t_0$ the second derivatives of $\mathfrak p(X(t))$ and $\mathfrak r(X(t))$ are equal to these functions, and the second derivative of $\log\varrho$ at $t_0$ from the right is
\[
\tfrac12\Bigl(1-\frac{\mathfrak p(Y)^2}{\mathfrak p(X)^2}+1-\frac{\mathfrak r(Y)^2}{\mathfrak r(X)^2}\Bigr)=1-\varkappa^2>0 .
\]
This contradicts the maximality of $\varrho(t_0)$. Hence $\varrho(t)\le1$ for all $t$.

\subsubsection*{The speed of the projection}
Let $\phi(t)=\arccos\varrho(t)\in[0,\frac\pi2)$, the timelike distance of $X(t)$ from its projection. We claim that
\begin{equation}\label{eq:speed}
\varrho\,s'\le1+|\phi'|
\end{equation}
for all $t$ outside a discrete set. Between two crossings $\varrho^2=\mathfrak p(X)\mathfrak r(X)$ is an analytic function of $t$. If it is constant and equal to $1$, then all states are critical, and the second derivative $1-\varkappa^2$ of $\log\varrho$ is zero. Hence $s'=\varkappa=1$. Otherwise $\varrho<1$ outside a discrete set. There~\eqref{eq:decomp} gives $X=\cos\phi\,\upsilon(s)+\sin\phi\,\Xi$ with a unit timelike vector $\Xi=\Xi(t)\in\mathbb W$, and
\[
Y=X'=\cos\phi\,s'\,\upsilon'(s)-\sin\phi\,\phi'\,\upsilon(s)+\cos\phi\,\phi'\,\Xi+\sin\phi\,\Xi' .
\]
The vector $\Xi'\in\mathbb W$ is orthogonal to $\Xi$, and it is spacelike or zero. Therefore $1=\ang YY\ge\varrho^2s'^2-\phi'^2$, and~\eqref{eq:speed} follows.

\subsubsection*{The measure of the projection}
Let $\mathcal J\subset\R$ be a compact interval of length at most $\frac14$, and let $\mathcal S=\{t\in\mathcal J:\varrho(t)\ge\frac12\}$. Since $\varrho^2$ is piecewise analytic, $\mathcal S$ has finitely many components. We show that $s(\mathcal S)$ has measure at most $10$. A period of length $L$ is covered by at most $4L+1$ such intervals, and the proposition follows.

Let $\mathcal S_0$ be the set of all $t\in\mathcal S$ at which there is a critical state. It is compact. If it is not empty, let $t_1$ and $t_2$ be its minimum and its maximum. At critical states with $\varrho\ge\frac12$ we have $\varkappa\le2$ by~\eqref{eq:critical}. Since $\mathfrak p(Y)$ is non-decreasing, $\mathfrak p(Y)\le2\mathfrak p(X(t_2))$ at all states between a critical state at $t_1$ and a critical state at $t_2$. Integration over $[t_1,t_2]$ gives $\mathfrak p(X(t_2))-\mathfrak p(X(t_1))\le\frac12\mathfrak p(X(t_2))$, that is, $\mathfrak p(X(t_1))\ge\frac12\mathfrak p(X(t_2))$. In the same way, $-\mathfrak r(Y)\le2\mathfrak r(X(t_1))$ at these states and $\mathfrak r(X(t_2))\ge\frac12\mathfrak r(X(t_1))$. Hence
\[
s(t_2)-s(t_1)=\tfrac12\log\frac{\mathfrak p(X(t_2))}{\mathfrak p(X(t_1))}+\tfrac12\log\frac{\mathfrak r(X(t_1))}{\mathfrak r(X(t_2))}\le\log2 .
\]

The set $\mathcal J\setminus[t_1,t_2]$ is a union of at most two intervals. If $\mathcal S_0$ is empty, we consider $\mathcal J$ instead. Let $\mathcal J'$ be one of these intervals and let $\mathcal S'$ be a component of $\mathcal S\cap\mathcal J'$. There is no critical state at times in $\mathcal S'$. Since $\Delta$ is continuous on the path of states, it has a constant sign over $\mathcal S'$, and $\varrho$ is strictly monotone on $\mathcal S'$. The ends of $\mathcal J'$ are among $t_1$, $t_2$ and the ends of $\mathcal J$. Suppose that both endpoints of $\mathcal S'$ are interior points of $\mathcal J'$. Then $\varrho=\frac12$ at both of them, so that $\mathcal S'$ is a single point, at which $\varrho$ has a local maximum. As above, $\Delta$ is non-negative at the first state, non-positive at the last state and non-decreasing in between, and this point has a critical state, a contradiction. Therefore every component of $\mathcal S\cap\mathcal J'$ reaches one of the two ends of $\mathcal J'$, and there are at most two components. On each of them $\phi$ is monotone with values in $[0,\frac\pi3]$, and by~\eqref{eq:speed}
\[
\int_{\mathcal S'}s'\,dt\le2\int_{\mathcal S'}(1+|\phi'|)\,dt\le2|\mathcal S'|+\frac{2\pi}3 .
\]
Altogether the measure of $s(\mathcal S)$ is at most $\log2+2\cdot\frac14+4\cdot\frac{2\pi}3<10$.

For $\Sigma_-$ we take $Z$ to be the normal vector that points to the future. Then~\eqref{eq:support} holds, and the rest of the proof is the same. This completes the proof of Proposition~\ref{prop:sweep}.\qed

\subsection{Proof of Theorem~\ref{thm:lengthbound}}
If $M$ is Fuchsian, then $x=y=m_+=m_-$, and~\eqref{eq:lengthbound} is clear. Suppose that $M$ is not Fuchsian. Then $l$ and $\mu$ are not zero.

\subsubsection*{Approximation by multicurves}
Let $l_j\to l$ and $\mu_j\to\mu$ be sequences of weighted multicurves, which are not zero for large $j$. We define spacetimes $M_j^+$ and $M_j^-=(x_j^-,y_j^-)$ by
\[
M_j^+=E(m_+,l_j),\qquad(y_j^-,x_j^-)=E(m_-,\mu_j),
\]
where the two components of $M_j^-$ are exchanged in accordance with~\eqref{eq:Einverse}. The spacetimes $M_j^\pm$ are not Fuchsian. By~\eqref{eq:Einverse}, the future component of $M_j^+$ has the metric $m_+$ and the bending lamination $l_j$, and the past component of $M_j^-$ has the metric $m_-$ and the bending lamination $\mu_j$. Both sequences converge to $M$ by Lemma~\ref{lem:E}. We keep the notation $\mathcal C$, $\zeta_\pm$, $\upsilon$, $\mathbb V$, $\mathbb W$ and $\Theta$ for $M$. The corresponding objects for $M_j^+$ and $M_j^-$ are denoted by $\mathcal C_j^\pm$, $\upsilon_j^\pm$, $\mathbb W_j^\pm$ and $\Theta_j^\pm$. We choose the representations such that these objects converge to those of $M$. Let $\mathcal Q_j^+$ be the set $\mathcal Q$ of Proposition~\ref{prop:sweep} for the future component of $M_j^+$, and $\mathcal Q_j^-$ that for the past component of $M_j^-$. We show that
\begin{equation}\label{eq:cover}
\text{for every $s_0\in\R$ there is a $j_0$ with $s_0\in\mathcal Q_j^+\cup\mathcal Q_j^-$ for all $j\ge j_0$.}
\end{equation}

\subsubsection*{The two components are not far from the same point}
Suppose that~\eqref{eq:cover} is false for $s_0$. After passing to a subsequence we have $s_0\notin\mathcal Q_j^\pm$ for all $j$. By Proposition~\ref{prop:sweep} the projections are surjective. Hence there are points $X_j^+$ on the future component for $M_j^+$ and $X_j^-$ on the past component for $M_j^-$ with
\[
X_j^\pm=\varrho_j^\pm\,\upsilon_j^\pm(s_0)+\sqrt{1-(\varrho_j^\pm)^2}\;\Xi_j^\pm,\qquad0<\varrho_j^\pm<\tfrac12,
\]
where $\Xi_j^\pm\in\mathbb W_j^\pm$ are unit timelike vectors.

We regard $\Xi_j^\pm$ as a tangent vector at $\upsilon_j^\pm(s_0)$ and claim that $\Xi_j^+$ points to the future and $\Xi_j^-$ to the past. To see this, consider $X=X_j^+$ and omit the index $j$. The geodesic $\cos(\varphi)\upsilon(s_0)+\sin(\varphi)\Xi$ starts at $\upsilon(s_0)$ with the velocity $\Xi$, and it reaches $X$ for $\cos\varphi=\varrho$ with the velocity $\Xi_1=-\sqrt{1-\varrho^2}\,\upsilon(s_0)+\varrho\,\Xi$. Let $Z$ be a normal vector at $X$ as in~\eqref{eq:support}, which points to the past, and let $z_1\upsilon(s_0)+z_2\upsilon'(s_0)$ be its component in $\mathbb V$. We have $z_1\ge0$ by~\eqref{eq:z1z2}. From $\ang ZX=0$ we obtain $\sqrt{1-\varrho^2}\,\ang Z\Xi=z_1\varrho$, and
\[
\ang Z{\Xi_1}=z_1\sqrt{1-\varrho^2}+\frac{z_1\varrho^2}{\sqrt{1-\varrho^2}}=\frac{z_1}{\sqrt{1-\varrho^2}}\ge0 .
\]
The scalar product of two timelike vectors at the same point that both point to the past is negative. Therefore $\Xi_1$ points to the future, and so does $\Xi$. For $X_j^-$ the vector $Z$ points to the future, and $\Xi_j^-$ points to the past.

The sequences $\Xi_j^\pm$ are bounded. Otherwise the quotients of $X_j^\pm$ and the norm of $\Xi_j^\pm$ have, along a subsequence, a limit $\zeta\neq0$, which is an isotropic vector in $\mathbb W\cap\mathcal C$. By~\eqref{eq:isotropic} it is a positive multiple of an element of $\Lambda$. Since $\ang\zeta{\zeta_+}=0$, it is a multiple of $\zeta_+$ by~\eqref{eq:neg}. This is impossible, because $\zeta_+\notin\mathbb W$. After passing to a subsequence we have $X_j^\pm\to X^\pm\in\mathcal C$, $\varrho_j^\pm\to\varrho^\pm\le\frac12$ and $\Xi_j^\pm\to\Xi^\pm\in\mathbb W$, where $\Xi^+$ and $\Xi^-$ are unit timelike vectors at $\upsilon(s_0)$ that point to the future and to the past. Since $\mathbb W$ has signature $(1,1)$, this implies $\ang{\Xi^+}{\Xi^-}\ge1$, and
\[
\ang{X^+}{X^-}=-\varrho^+\varrho^-+\sqrt{1-(\varrho^+)^2}\sqrt{1-(\varrho^-)^2}\,\ang{\Xi^+}{\Xi^-}\ge-\tfrac14+\tfrac34>0 .
\]
On the other hand, $\ang{X^+}{X^-}\le0$, since $X^+$ and $X^-$ belong to $\mathcal C$. This contradiction proves~\eqref{eq:cover}.

\subsubsection*{Conclusion}
By~\eqref{eq:cover}, Fatou's lemma and Proposition~\ref{prop:sweep},
\[
\Theta\le\liminf_{j\to\infty}\bigl(|\mathcal Q_j^+\cap[0,\Theta]|+|\mathcal Q_j^-\cap[0,\Theta]|\bigr)\le40\bigl(L_c(m_+)+L_c(m_-)\bigr)+20 ,
\]
because the periods $\Theta_j^\pm$ of $\mathcal Q_j^\pm$ converge to $\Theta$. We apply this inequality to the powers $c^k$, $k\ge1$, of $c$. All lengths are multiplied by $k$. After division by $k$ we let $k\to\infty$ and obtain $\Theta\le40(L_c(m_+)+L_c(m_-))$. This is~\eqref{eq:lengthbound}.\qed
\section{Proofs of the theorems}\label{sec:Kproof}

\subsection{Two lemmas on the Morse index}
The \emph{index} $\ind(Q)$ of a symmetric matrix $Q$ is the number of its negative eigenvalues. The Morse index of a non-degenerate critical point is the index of the Hessian.

\begin{lemma}\label{lem:conley}
Let $U\subset\R^d$ be open, let $D\subset U$ be a closed ball, and let $f_\eps\colon U\to\R$, $|\eps|\le\eps_0$, be smooth functions that depend continuously on $\eps$ in the $C^2$ topology on compact sets. Suppose that for every $\eps$ the function $f_\eps$ has exactly one critical point $z_\eps$ in $D$, and that $z_0$ is in the interior of $D$. There is $\eps_1>0$ such that all non-degenerate critical points among the $z_\eps$, $|\eps|\le\eps_1$, have the same Morse index.
\end{lemma}
\begin{proof}
We may assume that $f_0(z_0)=0$. By compactness and uniqueness $z_\eps\to z_0$ as $\eps\to0$. Choose $r_0>0$ such that the ball $B_{3r_0}$ of radius $3r_0$ around $z_0$ is contained in the interior of $D$. Let $\chi_1$ and $\chi_2$ be smooth functions with values in $[0,1]$, such that $\chi_1=1$ on $B_{r_0/2}$, $\chi_1=0$ outside $B_{r_0}$, $\chi_2=1$ on $B_{2r_0}$, and the support of $\chi_2$ is contained in $B_{3r_0}$. Put
\[
F_\eps=f_0+\chi_1(f_\eps-f_0).
\]
There is $\delta>0$ with $|\nabla f_0|\ge2\delta$ on $D\setminus B_{r_0/2}$. For small $|\eps|$ we have $z_\eps\in B_{r_0/2}$ and $|\nabla F_\eps|\ge\delta$ on $D\setminus B_{r_0/2}$. Since $F_\eps=f_\eps$ on $B_{r_0/2}$, the point $z_\eps$ is the only critical point of $F_\eps$ in $D$.

\emph{Sublevel sets.} Choose $\beta>0$ with $2\beta\max|\nabla\chi_2|<\delta$, and for $|t|\le2\beta$ let
\[
X_\eps^t=\{z\in D:F_\eps(z)\le t\chi_2(z)\}.
\]
These sets increase with $t$, and near the boundary of $D$ they do not depend on $t$, because $\chi_2$ vanishes there. Outside $B_{r_0/2}$ the vector $\nabla F_\eps-t\nabla\chi_2$ is not zero, and in $B_{r_0/2}$ it is $\nabla F_\eps$. If the interval $[t_1,t_2]\subset[-2\beta,2\beta]$ does not contain $F_\eps(z_\eps)$, then the vector field
\[
v_t=\chi_2\,\frac{\nabla F_\eps-t\nabla\chi_2}{|\nabla F_\eps-t\nabla\chi_2|^2}
\]
is smooth in a neighbourhood of the set $\{F_\eps=t\chi_2\}$ for $t\in[t_1,t_2]$ and has compact support in the interior of $D$. We multiply it by a cutoff function that is equal to $1$ near this set and vanishes near $z_\eps$. Along the flow of this time-dependent field the derivative of $F_\eps-t\chi_2$ vanishes in a neighbourhood of the set where $F_\eps=t\chi_2$. Therefore $F_\eps-t\chi_2$ does not change its sign along a flow line. Hence the flow carries $X_\eps^{t_1}$ onto $X_\eps^{t_2}$, and the inclusion $X^{t_1}_\eps\subset X^{t_2}_\eps$ is a homotopy equivalence. If $z_\eps$ is non-degenerate with Morse index $i$ and $t_1<F_\eps(z_\eps)<t_2$, then $X_\eps^{t_2}$ is obtained from $X_\eps^{t_1}$, up to homotopy equivalence, by attaching a cell of dimension $i$, as in classical Morse theory; near $z_\eps$ the sets $X^t_\eps$ are the sublevel sets of $F_\eps$. Therefore the relative homology group $H_k(X_\eps^{t_2},X_\eps^{t_1};\mathbb Z/2)$ is $\mathbb Z/2$ for $k=i$ and zero for $k\ne i$.

\emph{Comparison.} Let $\eps_1>0$ be so small that the properties above hold for $|\eps|\le\eps_1$, that $|F_\eps(z_\eps)|<\beta/4$, and that $|F_\eps-F_{\eps'}|\le\beta'$ on $D$ for all $|\eps|,|\eps'|\le\eps_1$, where $\beta'=\beta/8$. Let $z_\eps$ and $z_{\eps'}$ be non-degenerate. Since $F_\eps=F_{\eps'}$ outside $B_{r_0}$ and $\chi_2=1$ on $B_{r_0}$, we have $X_\eps^t\subset X_{\eps'}^{t+\beta'}$ and $X_{\eps'}^t\subset X_\eps^{t+\beta'}$. We consider the inclusions of pairs
\[
(X_\eps^{\beta},X_\eps^{-\beta})\subset(X_{\eps'}^{\beta+\beta'},X_{\eps'}^{-\beta+\beta'})\subset(X_\eps^{\beta+2\beta'},X_\eps^{-\beta+2\beta'})\subset(X_{\eps'}^{\beta+3\beta'},X_{\eps'}^{-\beta+3\beta'}).
\]
The numbers $F_\eps(z_\eps)$ and $F_{\eps'}(z_{\eps'})$ do not belong to $[-\beta,-\beta+3\beta']$ or to $[\beta,\beta+3\beta']$. Hence the composition of the first two inclusions and the composition of the last two inclusions induce isomorphisms in relative homology. It follows that the map induced by the second inclusion is surjective and injective. The relative homology groups of the second and of the third pair are therefore isomorphic, and the Morse indices of $z_\eps$ and $z_{\eps'}$ are equal.
\end{proof}

For the Conley index, which gives a general framework for statements of this kind, see~\cite{Con78}.

\begin{lemma}\label{lem:schur}
Let $Q_\eps$, $|\eps|\le\eps_0$, be symmetric $d\times d$ matrices with $|Q_\eps-Q_0|\le C|\eps|$, and let $N'=\ker Q_0$. Suppose that there are $\kappa>0$ and a sign $\varsigma\in\{1,-1\}$ such that
\[
\frac{\varsigma}{\eps}\langle v,Q_\eps v\rangle\ge\kappa|v|^2\qquad\text{for all }v\in N'\text{ and }0<|\eps|\le\eps_0 .
\]
Then $Q_\eps$ is invertible for small $\eps\ne0$, and $|\ind(Q_\eps)-\ind(Q_{-\eps})|=\dim N'$.
\end{lemma}
\begin{proof}
With respect to the decomposition $\R^d=N'\oplus N'^\perp$ let $Q_\eps$ have the blocks $a_\eps$, $b_\eps$, $b_\eps^T$ and $c_\eps$. We have $b_\eps=O(\eps)$, and $c_\eps\to c_0$ is invertible. For small $\eps$ the index of $Q_\eps$ is the sum of the indices of $c_\eps$ and of the Schur complement $a_\eps-b_\eps c_\eps^{-1}b_\eps^T=a_\eps+O(\eps^2)$, and $Q_\eps$ is invertible if and only if the Schur complement is. By assumption $\varsigma a_\eps/\eps\ge\kappa$. Hence for small $\eps\ne0$ the Schur complement is positive definite if $\varsigma\eps>0$ and negative definite if $\varsigma\eps<0$. The index of $c_\eps$ is that of $c_0$.
\end{proof}

\subsection{Infinitesimal rigidity}

\begin{theorem}\label{thm:main2}
If $M$ is not Fuchsian, then $N=\{0\}$. Hence $dI$ is injective at $M$, and no non-zero tangent vector at $M$ preserves the bending laminations to first order.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:kernel} and the definition before Lemma~\ref{lem:bendingfirst}, it is enough to show that $N=\{0\}$. Suppose that $\dim N\geq1$. We use the notation of Section~\ref{sec:crossing}.

\emph{Generating functions.} On $\Teich\times\Teich$ we consider the symplectic form $\Omega=\omega\oplus(-\omega)$. The graphs $\mathcal A_\eps$ of $E_R^{2l_\eps}$ and $\mathcal B_\eps$ of $E_L^{2(1+\eps)\mu}$ are Lagrangian submanifolds, which depend continuously on $\eps$ in the $C^1$ topology on compact sets. They intersect in $M_\eps=(x,y_\eps)$. Choose Darboux coordinates $(\mathsf q,\mathsf p)\in\R^d\times\R^d$, $d=6g-6$, near $M=M_0$, with $\Omega=\sum d\mathsf q_i\wedge d\mathsf p_i$, such that the subspace $\{d\mathsf q=0\}$ of $T_M(\Teich\times\Teich)$ is transverse to the tangent spaces of $\mathcal A_0$ and $\mathcal B_0$. There are a closed ball $D$ around the point $\mathsf q(M)$, an open neighbourhood $D'$ of $D$ and a neighbourhood $\mathcal V$ of $M$ in the domain of the coordinates, whose image under $\mathsf q$ is $D'$, such that for small $|\eps|$ the intersections $\mathcal A_\eps\cap\mathcal V$ and $\mathcal B_\eps\cap\mathcal V$ are exactly the graphs $\{\mathsf p=df_{1,\eps}(\mathsf q),\ \mathsf q\in D'\}$ and $\{\mathsf p=df_{2,\eps}(\mathsf q),\ \mathsf q\in D'\}$. Here $f_{1,\eps}$ and $f_{2,\eps}$ are smooth functions. We normalize them to be zero at the centre of $D$; then they depend continuously on $\eps$ in the $C^2$ topology. Let $f_\eps=f_{1,\eps}-f_{2,\eps}$.

\emph{Uniqueness.} The critical points of $f_\eps$ in $D$ correspond to common points $(x',y')$ of $\mathcal A_\eps$ and $\mathcal B_\eps$ in $\mathcal V$, that is, to solutions of
\[
y'=E_R^{2l_\eps}(x')=E_L^{2(1+\eps)\mu}(x').
\]
These are spacetimes with the bending laminations $l_\eps$ and $(1+\eps)\mu$. By Theorem~\ref{thm:PSSbend}, $M_\eps$ is the only one. If $\mathcal V$ is chosen inside the neighbourhood of $M$ given by Theorem~\ref{thm:local}, this also follows from that theorem. For all small $|\eps|$ the function $f_\eps$ has exactly one critical point $z_\eps=\mathsf q(M_\eps)$ in $D$, and $z_\eps\to z_0$, the centre of $D$. The ball $D$ does not depend on $\eps$. Lemma~\ref{lem:conley} applies for a sufficiently small $\eps_0$.

\emph{Hessians.} Let $Q_{i,\eps}$ be the Hessian of $f_{i,\eps}$ at $z_\eps$, and $Q_\eps=Q_{1,\eps}-Q_{2,\eps}$. The tangent spaces of $\mathcal A_\eps$ and $\mathcal B_\eps$ at $M_\eps$ are
\[
\{(n,A_\eps n)\}=\{(v,Q_{1,\eps}v)\},\qquad\{(n,B_\eps n)\}=\{(v,Q_{2,\eps}v)\},
\]
where the left sides refer to $T_x\Teich\times T_{y_\eps}\Teich$ and the right sides to the coordinates $(\mathsf q,\mathsf p)$. By Lemma~\ref{lem:lipschitz} and since $y_\eps$ is smooth in $\eps$, we have $|Q_\eps-Q_0|\le C|\eps|$. For $\eps=0$ the intersection of the two spaces is $\{(n,An):n\in N\}$, and it is mapped isomorphically onto $\ker Q_0$ by $d\mathsf q$. In particular, $\dim\ker Q_0=\dim N$.

Let $n\in N$, and let $v_\eps$ and $v'_\eps$ be the images of $(n,A_\eps n)$ and $(n,B_\eps n)$ under $d\mathsf q$. Let $v=v_0=v_0'\in\ker Q_0$. By Lemma~\ref{lem:lipschitz}, $|v_\eps-v|+|v'_\eps-v|\le C|\eps||n|$. The value of $\Omega$ on the two vectors can be computed in two ways:
\begin{align*}
\Omega\bigl((n,A_\eps n),(n,B_\eps n)\bigr)&=\omega(n,n)-\omega(A_\eps n,B_\eps n)=-q_\eps(n),\\
\Omega\bigl((v_\eps,Q_{1,\eps}v_\eps),(v'_\eps,Q_{2,\eps}v'_\eps)\bigr)&=\langle v_\eps,Q_{2,\eps}v'_\eps\rangle-\langle Q_{1,\eps}v_\eps,v'_\eps\rangle=-\langle v_\eps,Q_\eps v'_\eps\rangle .
\end{align*}
Comparison of the two lines gives $\langle v_\eps,Q_\eps v'_\eps\rangle=q_\eps(n)$. Since $Q_0v=0$, we have $|Q_\eps v|\le C|\eps||n|$, and replacing $v_\eps$ and $v'_\eps$ by $v$ changes the left side by $O(\eps^2)|n|^2$. With Proposition~\ref{prop:crossing} we obtain
\[
-\frac1\eps\langle v,Q_\eps v\rangle=-\frac{q_\eps(n)}{\eps}+O(\eps)|n|^2\ge\kappa'|v|^2
\]
for some $\kappa'>0$, all $v\in\ker Q_0$ and all small $\eps\neq0$.

\emph{Conclusion.} By Lemma~\ref{lem:schur} with $\varsigma=-1$, the critical point $z_\eps$ of $f_\eps$ is non-degenerate for all small $\eps\ne0$, and the Morse indices of $z_\eps$ and $z_{-\eps}$ differ by $\dim N\ge1$. This contradicts Lemma~\ref{lem:conley}.
\end{proof}

\subsection{From infinitesimal to global uniqueness}

\begin{lemma}\label{lem:diagonal}
If $M$ is not Fuchsian, then $m_+\neq m_-$. Hence $I^{-1}(\Delta)=\Delta$, and $I$ is the identity on $\Delta$.
\end{lemma}
\begin{proof}
Suppose that $M=(x,y)$ is not Fuchsian and that $m_+=m_-=m$. Earthquakes along $\mu$ preserve $L_\mu$ by~\ref{E1}. From $x=E_R^\mu(m)$ and $y=E_L^\mu(m)$ we obtain $L_\mu(x)=L_\mu(m)=L_\mu(y)$. On the other hand, $x=E_L^l(m)$ and $y=E_R^l(m)$. Let $\lambda$ be a maximal geodesic lamination that contains the support of $l$. In the shear coordinates of $\lambda$ the curve $t\mapsto E_L^{tl}(m)$, $-1\le t\le1$, is the straight segment $\sigma_m+tl$ from $y$ to $x$, by~\ref{S2}, and it is not constant, since $l\ne0$. By Theorem~\ref{thm:convex} and Lemma~\ref{lem:fill}(a), $L_\mu$ is strictly convex on this segment. It takes the same value at $t=-1$, $0$ and $1$, a contradiction. The remaining statements follow from the definition of $I$ on Fuchsian spacetimes.
\end{proof}

\begin{theorem}\label{thm:main1}
The map $I\colon\Teich\times\Teich\to\Teich\times\Teich$ is a homeomorphism. It is of class $C^1$, and it restricts to a $C^1$ diffeomorphism of $(\Teich\times\Teich)\setminus\Delta$ onto itself.
\end{theorem}
\begin{proof}
The map $I$ is of class $C^1$ by Proposition~\ref{prop:C1}. Let $X=(\Teich\times\Teich)\setminus\Delta$. By Lemma~\ref{lem:diagonal}, $I^{-1}(X)=X$. The restriction $I|_X\colon X\to X$ is proper, since $I$ is proper by Corollary~\ref{cor:proper}. It is a local diffeomorphism of class $C^1$ by Theorem~\ref{thm:main2} and the inverse function theorem. A proper local homeomorphism between connected manifolds is a covering map with finitely many sheets. The set $\Delta$ is a closed submanifold of codimension $6g-6\geq6$ of $\Teich\times\Teich\cong\R^{12g-12}$, and therefore $X$ is connected and simply connected. Hence $I|_X$ is a homeomorphism from $X$ onto $X$, and its inverse is of class $C^1$. Since $I$ is the identity on $\Delta$, it is a bijection of $\Teich\times\Teich$. A continuous proper bijection between manifolds is a homeomorphism.
\end{proof}

At a Fuchsian spacetime the differential of $I$ is not injective. By Proposition~\ref{prop:C1} with $l=\mu=0$ it is $(x',y')\mapsto\frac12(x'+y',x'+y')$, and it has rank $6g-6$.

\part{Metrics with cone points}\label{part:two}
\section{Convex surfaces and the results used}\label{sec:IIback}

In this part we prove Theorem~\ref{thm:mainall} for the pairs of metrics of which at least one has a cone point, that is, the following theorem.

\begin{theorem}\label{thm:main}
Let $S$ be a closed oriented surface of genus at least two, and let $d_+$ and $d_-$ be hyperbolic metrics on $S$ with finitely many cone points, all of angle greater than $2\pi$, such that at least one of $d_+$ and $d_-$ has a cone point. Then the pair $(d_+,d_-)$ has exactly one convex realization.
\end{theorem}

In this part the letters $c$ and $C$ denote positive constants that may change from line to line; $c$ is used for lower and $C$ for upper bounds. They do not depend on the index $k$ of a sequence, and further dependences are stated where the constants are introduced. A \emph{disc} is always compact. We say that metrics on $S$ converge uniformly if their distance functions converge uniformly on $S\times S$. An index of notation for this part is in Appendix~\ref{sec:notationindex}.

\subsection{Convex surfaces}\label{sec:convexsurf}
Let $S_+\subset\Om(\theta)$ be a past-convex Cauchy surface and $\St_+\subset\Omt$ its lift. We denote by $K_+$ the closed convex hull of $\St_+\cup\Lambda$. Then $\Cb\subset K_+\subset\Omt\cup\Lambda$, and $\St_+$ is the part of the boundary of $K_+$ in $\AdS$ that lies on the future side. If $S_-$ is a future-convex Cauchy surface, $K_-$ is defined in the same way, and $\St_-$ is the past side of its boundary. A time reversal exchanges the two cases, and we often formulate statements for $S_+$ only.

A support plane of $K_+$ at a point $x\in\St_+$ is spacelike~\cite[Lemma~2.2]{TomA}. We always choose the dual $\nu$ of a support plane with $\bil\nu\cdot\le0$ on $K_+$. Since $\bil\nu x=0$, it is a unit normal vector at $x$, and it points to the side of $K_+$. We call it the \emph{inner normal}, or the \emph{support dual} at $x$. The group acts cocompactly on the set of pairs $(x,\nu)$, because the limits of support planes are support planes.

The surfaces carry the path metrics that are defined by the lengths of Lipschitz curves; for these metrics and their elementary properties we refer to~\cite[Appendix~A]{Pro25AdS} and~\cite{TomA}. They are $\CAT(-1)$ metrics on $S$. The surface $\St_+$ is locally the graph of a convex function with uniformly spacelike support planes. We use the following fact several times.

\begin{lemma}\label{lem:chord}
Let $x,y\in\St_+$ be different points. They are joined by a spacelike geodesic of $\AdS$, whose length is at least the distance of $x$ and $y$ in $\St_+$.
\end{lemma}
\begin{proof}
The surface $\St_+$ is an achronal graph with spacelike support planes, and $\Omt$ is convex, so the segment between $x$ and $y$ is spacelike. We take a timelike plane that contains the segment. It meets $\St_+$ in a spacelike curve from $x$ to $y$. In a timelike plane a spacelike curve between two points on a spacelike geodesic is not longer than the geodesic.
\end{proof}

For smooth $S_+$ let $\mathsf B$ be the shape operator with respect to the inner normal, with the sign for which $\mathsf B\ge0$. By the equation of Gauss the curvature is $-1-\det\mathsf B$. The surface is \emph{strongly convex} if $\mathsf B$ is positive definite. If its curvature is less than $-1$, a smooth convex surface is strongly convex.

\begin{lemma}\label{lem:contact}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A complete spacelike geodesic that is contained in $\St_+$ is contained in $\Ct$. Conversely, every point of $\St_+\cap\Ct$ lies on a complete spacelike geodesic contained in $\St_+$, or in the interior of an ideal triangle with vertices in $\Lambda$ that is contained in $\St_+\cup\Lambda$. In particular, $\St_+$ contains a complete spacelike geodesic if $\St_+\cap\Ct\neq\emptyset$.
\item A strongly convex surface does not meet the core.
\end{enumerate}
\end{lemma}
\begin{proof}
A complete spacelike geodesic in $\St_+$ has its ends in $K_+\cap\partial\AdS=\Lambda$, so it is contained in $\Ct$. Conversely, let $x\in\St_+\cap\Ct$, and let $P$ be a support plane of $K_+$ at $x$. It supports $\Cb$ at $x$, and $x$ belongs to the convex hull of $P\cap\Lambda$. Hence $x$ lies in the interior of a segment or of a triangle with vertices in $P\cap\Lambda$. The segment or triangle is contained in $K_+\cap P\subset\St_+\cup\Lambda$, and the sides of the triangle are complete geodesics in $\St_+$. A strongly convex surface contains no segments.
\end{proof}

\subsection{Measured laminations and pleated surfaces}\label{sec:laminations}
Let $(\Sigma,m)$ be a closed hyperbolic surface or a compact hyperbolic surface with geodesic boundary, and $\Gamma_\Sigma=\pi_1(\Sigma)$, acting on the universal cover, a convex subset of the hyperbolic plane $\mathbb H^2_m$, by a Fuchsian representation $\rho_m$. A geodesic lamination of the interior of $\Sigma$ is a closed union of disjoint simple complete geodesics, its \emph{leaves}. The components of the complement of its lift are its \emph{gaps}. A measured lamination is identified with the $\Gamma_\Sigma$-invariant Radon measure on the space of geodesics of $\mathbb H^2_m$ that is given by its lifted transverse measure; \emph{weak convergence} of measured laminations means vague convergence of these measures. The closed leaves of a measured lamination carry positive mass; we call them its \emph{atoms}. The support of a measured lamination is a finite disjoint union of minimal components, which are atoms or components without isolated leaves in which every leaf is dense.

For a geodesic $L$ of $\mathbb H^2_m$ let $\mathsf X_L\in\mathfrak{sl}_2(\R)$ be the unit infinitesimal translation along $L$, for a fixed orientation of $L$ that is carried along the leaves in a continuous way; the formulas below do not depend on it. For a measured lamination $\beta$ with compact support in the interior of $\Sigma$ and points $q',q$ in gaps, the \emph{left earthquake cocycle} $E^l_\beta(q',q)\in\PSL$ is the product integral of $\exp(\beta\,\mathsf X_L)$ over the leaves $L$ that separate $q'$ from $q$, in their order from $q'$ to $q$; the \emph{right earthquake cocycle} $E^r_\beta(q',q)$ is the same construction with $-\mathsf X_L$. They satisfy $E(q',q)E(q,q'')=E(q',q'')$, and for a base point $p_0$ in a gap the holonomies of the left and right earthquakes of $(\Sigma,m)$ along $\beta$ are
\[
\rho^l_\beta(\gamma)=E^l_\beta(p_0,\gamma p_0)\rho_m(\gamma),\qquad\rho^r_\beta(\gamma)=E^r_\beta(p_0,\gamma p_0)\rho_m(\gamma),\qquad\gamma\in\Gamma_\Sigma,
\]
with $E_\beta(p_0,\gamma q)=\rho_\beta(\gamma)E_\beta(p_0,q)\rho_m(\gamma)^{-1}$ for both factors. For $p\in\mathbb H^2_m$ let $\iota_p\in\PSL$ be the rotation by $\pi$ about $p$, a point of $\AdS$. The \emph{pleated map} of $\beta$ is
\begin{equation}\label{eq:pleat}
\mathrm{Pl}_\beta(p)=E^l_\beta(p_0,p)\,\iota_p\,E^r_\beta(p_0,p)^{-1},
\end{equation}
first for $p$ in gaps and then by continuity. It is equivariant for $\theta_\beta=(\rho^l_\beta,\rho^r_\beta)$. For a geodesic $L$ let $\mathsf R^0_L=(\mathsf X_{L},-\mathsf X_{L})\in\so$; then $\exp(w\mathsf R^0_L)$ fixes the points $\iota_p$, $p\in L$, because $\iota_p\exp(w\mathsf X_L)\iota_p=\exp(-w\mathsf X_L)$, and it is the bending of angle $w$ about the spacelike geodesic $\{\iota_p\mid p\in L\}$.

\begin{theorem}[Mess~{\cite[Proposition~22]{Mes07}}, {\cite[Remark~4.6.7, Lemma~6.6.1]{BSe20}}]\label{thm:mess}
Let $\theta$ be a pair of Fuchsian representations such that $\Om(\theta)$ is not Fuchsian. The future boundary component $\partial\Ct_+$ of $\Ct$ is a pleated surface: an isometric, for its path metric, locally convex map of a hyperbolic plane $\mathbb H^2_{m_+}$, totally geodesic off the lift of a measured lamination $\beta_+$, the \emph{bending lamination}, and bent along it with the transverse measure as bending. With the time orientation of Section~\ref{sec:notation}, $\rho_l$ and $\rho_r$ are the holonomies of the left and right earthquakes of $m_+$ along $\beta_+$, and the map is $\mathrm{Pl}_{\beta_+}$ up to one isometry of $\AdS$. For the past component $\partial\Ct_-$ the same holds with left and right exchanged. If $\theta$ is Fuchsian, $\Cb$ is a totally geodesic disc, and we put $\beta_\pm=0$.
\end{theorem}

We denote the quotients by $\partial C_\pm$ and their hyperbolic metrics by $m_\pm$. For one bending line $L=\{\mathrm{i}t\}$ of weight $w$ and a base point $p_0$ with negative real part, $E^l=\mathrm{diag}(e^{w/2},e^{-w/2})$ beyond $L$; the face beyond $L$ lies in the past of the plane of the face of $p_0$, so that the bent surface is past-convex, in accordance with the theorem.

\subsection{Results that we use}\label{sec:quoted}
We collect the results from the literature on which the proof depends. For a metric $h$ on $S$ and a non-trivial conjugacy class $c'$ in $\Gamma$ let $\ell_h(c')$ be the infimum of the lengths of the curves in the free homotopy class $c'$.

\begin{theorem}[Prosanov, Schlenker, Smith~{\cite[Theorems~1.1.2 and~1.1.4]{PSS26}}]\label{thm:PSS}
Let $h_+$ and $h_-$ be smooth metrics on $S$ of curvature less than $-1$. There is exactly one GHMC spacetime $\Om(\theta)$, up to marked isometry, that contains a smooth strongly convex past-convex Cauchy surface with the metric $h_+$ and a smooth strongly convex future-convex Cauchy surface with the metric $h_-$, up to isotopy, and the two surfaces are unique.
\end{theorem}

The existence is also contained in~\cite{Tam18}. We write $N(h_+,h_-)$ for this realization. It depends only on the isotopy classes of $h_+$ and $h_-$.

\begin{theorem}[{\cite[Theorem~1]{TomA}}]\label{thm:A1}
Let $d$ be a $\CAT(-1)$ metric on $S$ and $\rho_l$ a Fuchsian representation. There are exactly one $\rho_r$ up to conjugation and exactly one future-convex Cauchy surface in $\Om(\rho_l,\rho_r)$ with the metric $d$. The same is true for past-convex surfaces.
\end{theorem}

If $d$ is a smooth metric of curvature less than $-1$, then this surface is smooth, because Tamburelli~\cite[Proposition~6.1]{Tam18} proved the existence of a smooth surface with these properties, up to a reversal of time.

\begin{theorem}[{\cite[Proposition~5.2]{TomA}}]\label{thm:A2}
Let $\theta_n\to\theta$, and let $S^n$ be future-convex Cauchy surfaces in $\Om(\theta_n)$ whose metrics converge uniformly to a $\CAT(-1)$ metric $d$. Then, after passing to a subsequence, the convex hulls $K^n$ of $\St^n\cup\Lambda_n$ converge in $\RP^3$ in the sense of Hausdorff to the hull $K$ of $\St'\cup\Lambda$ for a future-convex Cauchy surface $S'$ of $\Om(\theta)$ with the lift $\St'$. There are $\theta$-$\theta_n$-equivariant homeomorphisms $\St'\to\St^n$ that converge to the identity locally uniformly and for which the distances converge uniformly on the quotients, and $S'$ has the metric $d$, with the marking.
\end{theorem}

The \emph{cosmological time} of a point of $\Om(\theta)$ is the supremum of the lengths of the timelike curves that end at this point. The proof in~\cite{TomA} gives the following variant, in which the convergence of the hulls is assumed instead of that of the metrics. It is contained in Step~0, the last part of Step~2 and Steps~3 to~5 without the last paragraph of that proof.

\begin{theorem}[{\cite[proof of Proposition~5.2]{TomA}}]\label{thm:A3}
Let $\theta_n\to\theta$, let $S^n\subset\Om(\theta_n)$ and $S'\subset\Om(\theta)$ be future-convex Cauchy surfaces, and suppose that the hulls $K^n$ converge to $K$ and that the cosmological times on $S^n$ are at least $t_0$ for some $t_0>0$ and all $n$. Then there are equivariant homeomorphisms $\St'\to\St^n$ that converge to the identity locally uniformly and for which the distances converge uniformly on the quotients.
\end{theorem}

For past-convex surfaces Theorems~\ref{thm:A2} and~\ref{thm:A3} hold with the time reversed.

\begin{theorem}[Diallo~{\cite[Theorem~1]{Dia13}}]\label{thm:diallo}
Let $\theta_n$ be a sequence for which the hyperbolic metrics of both boundary components of the cores of $\Om(\theta_n)$ converge in the Teichm\"uller space of $S$. Then a subsequence of $\theta_n$ converges up to conjugation.
\end{theorem}

In the Fuchsian case both boundary components are equal to $C$. See also the appendix by Diallo to~\cite{BDMS21}.

\begin{lemma}[{\cite[Lemma~5.5]{Pro25AdS}}]\label{lem:lengths}
Let $S_-$ be a future-convex Cauchy surface of $\Om(\theta)$ with the metric $h$, and $m_-$ the metric of the past boundary component of the core. Then $\ell_h(c')\le\ell_{m_-}(c')$ for all $c'$. The same is true for past-convex surfaces and the future boundary component.
\end{lemma}

In~\cite{Pro25AdS} the past boundary component, which is future-convex, is denoted by $\partial^+C$. The statement for past-convex surfaces follows by reversing the time.

\begin{lemma}[{\cite[Lemma~5.3]{TomA}}]\label{lem:lenlb}
Let $h_n$ be length metrics on $S$ that converge uniformly to a $\CAT(-1)$ metric, and $h_0$ a hyperbolic metric. There is a constant $c>0$ with $\ell_{h_n}(c')\ge c\,\ell_{h_0}(c')$ for all non-trivial $c'$ and all large $n$.
\end{lemma}

\begin{lemma}\label{lem:thurston}
Let $h_0$ be a hyperbolic metric on $S$ and $c>0$. The hyperbolic metrics $m$ with $\ell_m\ge c\,\ell_{h_0}$ form a compact set in the Teichm\"uller space.
\end{lemma}
\begin{proof}
This is a consequence of work of Thurston, see~\cite[Lemma~11]{Dia13}; we give a short proof. The systole of $m$ is at least $c\sys(h_0)$. By the theorem of Mumford~\cite{Mum71} there is a compact set $Q$ of hyperbolic metrics, which depends only on $c$ and $h_0$, such that $m=\phi^*m'$ with $m'\in Q$ and a homeomorphism $\phi$. Let $b_1,\dots,b_r$ be simple closed curves that fill $S$, and $a_i=\phi^{-1}(b_i)$. Then
\[
c\,\ell_{h_0}(a_i)\le\ell_m(a_i)=\ell_{m'}(b_i)\le C,
\]
where $C$ depends only on $Q$. So each class $a_i$ belongs to a finite set. A mapping class that fixes all classes $b_i$ has finite order, and these mapping classes form a finite group. Therefore the classes $a_i$ determine the isotopy class of $\phi$ up to finitely many choices, and $m$ belongs to the union of finitely many of the compact sets $\phi^*Q$. The condition $\ell_m\ge c\,\ell_{h_0}$ is closed.
\end{proof}

\begin{lemma}[{\cite[2.3.4 and~2.3.8]{PSS26}}]\label{lem:field}
For every cocycle $\alpha$ there are unique continuous vector fields $V_l,V_r$ on $\RP^1$ with $\alpha_l(\gamma)=V_l-\rho_l(\gamma)_*V_l$ and $\alpha_r(\gamma)=V_r-\rho_r(\gamma)_*V_r$ for all $\gamma\in\Gamma$. They are of class $C^{0,s}$ for every $s<1$.
\end{lemma}

We denote by $V_\alpha$ the vector field $(V_l,V_r)$ along $\Lambda$; it is tangent to the boundary of $\AdS$, and it is the unique continuous automorphic field of $\alpha$ on $\Lambda$. The coboundary of $A$ has the field $V_A=A|_\Lambda$. Along the graph of a monotone map the arc length between two points is at most a constant times their distance in an affine chart, so $V_\alpha$ is of class $C^{0,s}$ also for the chart distance on $\Lambda$.

\begin{theorem}[{\cite[Theorem~1.2]{TomR}}]\label{thm:bendcont}
The map that sends a marked GHMC spacetime that is not Fuchsian to the pair $(\beta_+,\beta_-)$ of its bending laminations is a homeomorphism onto the space of pairs of measured laminations that fill $S$. In particular $\beta_\pm(\theta_k)\to\beta_\pm(\theta)$ weakly if $\theta_k\to\theta$ and $\theta$ is not Fuchsian.
\end{theorem}

The bijectivity is due to Bonsante and Schlenker~\cite{BS12} (existence) and to Prosanov, Schlenker and Smith~\cite[Theorem~1.1.7]{PSS26} (uniqueness) in this case of spacetimes without particles; we use the continuity. The convergence statement, which is the part of Theorem~\ref{thm:bendcont} used below, also follows from the continuity of the bending laminations in Section~\ref{sec:core}, since the topology of the space of measured laminations is that of weak convergence, where laminations for different metrics are compared as $\Gamma$-invariant measures on the space of pairs of distinct points of the circle at infinity of $\Gamma$.

\emph{Train tracks.} Let $(\Sigma,m)$ be as in Section~\ref{sec:laminations} and $\mathcal L$ a geodesic lamination in the interior of $\Sigma$. We use the following facts; see also~\cite{PH92}.

\begin{lemma}[Thurston; Bonahon~{\cite[Sections~1, 2]{Bon97}}, {\cite[proof of Lemma~4]{Bon96}}]\label{lem:traintrack}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathcal L$ is carried by a trivalent train track $\tau$ whose ties form a neighbourhood $U(\tau)$ of $\mathcal L$, contained in any prescribed neighbourhood, such that the complementary regions of $U(\tau)$ correspond bijectively to those of $\mathcal L$; $\tau$ carries every geodesic lamination contained in a sufficiently small neighbourhood of $\mathcal L$; a measured lamination carried by $\tau$ is determined by its edge weights.
\item A geodesic lamination has Lebesgue measure zero on every tie and on every geodesic arc transverse to it, and its complementary regions are finitely many and of finite type: they have finite area, geodesic boundary and finitely many spikes.
\item There is a constant $C$, depending only on $\tau$, such that at most $C$ gaps of a given depth meet a tie, apart from the at most two gaps that contain the ends of the tie (\cite[proof of Proposition~8]{Bon97}, \cite[Lemma~4]{Bon96}; the depth is defined in Section~\ref{sec:cut}).
\end{enumerate}
\end{lemma}

\begin{lemma}[Tukia, V\"ais\"al\"a~{\cite[Theorem~3.14]{TV80}}]\label{lem:TV}
The homeomorphism $\varphi$ and its inverse are H\"older continuous for the angular metric on $\RP^1$, with an exponent $a\in(0,1]$ and a constant that depend only on $\theta$.
\end{lemma}

Indeed $\varphi$ is the boundary map of a $\theta$-equivariant bi-Lipschitz homeomorphism of the hyperbolic plane, hence quasisymmetric, and~\cite[Theorem~3.14]{TV80} gives the two-sided bound. A direct argument: a $B$-bi-Lipschitz map moves geodesics into the $R(B)$-neighbourhoods of geodesics, and visual angles at a point are comparable to $e^{-\text{distance to the geodesic}}$.

\begin{lemma}[Clarke~{\cite[Theorem~2.5.1]{Cla83}}, convex case]\label{lem:clarke}
Let $f$ be a convex function that is Lipschitz near a point $y_0\in\R^2$, and $Z$ a set of measure zero. Then the subdifferential of $f$ at $y_0$ is the convex hull of the compact set of the limits of $\nabla f(y_i)$ for sequences $y_i\to y_0$ of points outside $Z$ at which $f$ is differentiable. Its extreme points are among these limits.
\end{lemma}

In the convex case the proof is short: the subgradient inequality passes to the limit, which gives one inclusion; if a subgradient $g$ were not in the hull, a separating direction $v$ and Fubini's theorem applied to the segments $y+[0,t]v$ would give $f'(y_0;v)<\bil gv$, a contradiction.

\emph{Ergodic theory.} We use the following facts.

\begin{lemma}\label{lem:ergodic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The time-one map $g_1$ of the geodesic flow of a closed hyperbolic surface is entropy-expansive, and so the entropy $\nu\mapsto h_\nu(g_1)$ is upper semicontinuous on the $g_1$-invariant probability measures. (Entropy-expansiveness: Diaz, Fisher, Pacifico and Vieitez~\cite[Theorem~1.1]{DFPV12}, for a dominated splitting with one-dimensional centre, here the Anosov splitting with the flow direction as centre; directly, the set of points whose $g_1$-orbit stays close to that of a point $v$ for all positive times lies in the local weak-stable leaf of $v$, on which $g_1$ has zero entropy. Upper semicontinuity: Bowen~\cite{Bow72}.)
\item Let $T$ be a continuous map of a compact metric space, $\epsilon>0$, and $\mathcal Q$ a closed convex set of Borel probability measures. Let $\mathcal N(l,\epsilon,\mathcal Q)$ be the largest number of points of an $(l,\epsilon)$-separated set whose points $y$ have empirical measures $\frac1l\sum_{i<l}\delta_{T^iy}$ in $\mathcal Q$. Then $\limsup_l\frac1l\log\mathcal N(l,\epsilon,\mathcal Q)\le\sup\{h_\nu(T)\mid\nu\in\mathcal Q,\ \nu\text{ $T$-invariant}\}$. (This is Misiurewicz's argument in the proof of the variational principle, see Walters~\cite[proof of Theorem~8.6]{Wal82}: the averages of the empirical measures of a maximal separated set lie in $\mathcal Q$ by convexity, their limit points are invariant and lie in $\mathcal Q$ by closedness, and the counting of that proof applies.)
\item For a non-elementary convex cocompact Fuchsian group $G$, every invariant probability measure of the geodesic flow of $\mathbb H^2/G$ has entropy at most the critical exponent $\delta_{\rm cr}(G)$ (Sullivan~\cite{Sul84}; Otal and Peign\'e~\cite[Theorem~1]{OP04}). A finitely generated subgroup of infinite index of a cocompact Fuchsian group is convex cocompact with $\delta_{\rm cr}<1$ (it is geometrically finite~\cite[Theorem~10.1.2]{Bea83} without parabolic elements, its limit set is not the whole circle, and~\cite[Proposition~2]{DOP00} gives $\delta_{\rm cr}<1$).
\end{enumerate}
\end{lemma}

\emph{Standard tools.} We use the theorem of Poincar\'e and Hopf on a sphere of class $C^1$ for continuous tangent fields whose zero set is covered by finitely many regions with zero-free boundaries (approximate the sphere and the field), with the additivity and excision of the degree; the Baire category theorem for compact metric spaces; the mass distribution principle: if a finite measure $\nu$ on a set $E$ of an arc satisfies $\nu(I)\le C|I|^{s'}$ for all short arcs $I$, then the Hausdorff measure satisfies $\mathcal H^{s'}(E)\ge\nu(E)/C$; the outer regularity of finite Borel measures on an arc; and Gronwall's inequality for measures: if $z\ge0$ is continuous on $[d,\infty)$, $\mathsf m\ge0$ is non-decreasing, $\nu\ge0$ is a Radon measure on $[d,\infty)$ and $z(s)\le\mathsf m(s)+\int_{(d,s)}z\,d\nu$ for $s>d$, then $z(s)\le\mathsf m(s)\exp(\nu((d,s)))$. The proof is by iteration: for fixed $s$ and $\sigma\le s$ we have $z(\sigma)\le\mathsf m(s)+\int_{(d,\sigma)}z\,d\nu$; inserting this inequality $n$ times into itself gives $z(s)\le\mathsf m(s)\sum_{i<n}\nu^i(\Delta_i)+\sup_{[d,s]}z\cdot\nu^n(\Delta_n)$, where $\Delta_i=\{s>\sigma_1>\dots>\sigma_i>d\}$ and $\nu^i$ is the product measure, and $\nu^i(\Delta_i)\le\nu((d,s))^i/i!$, since the $i!$ images of $\Delta_i$ under permutations are disjoint, also if $\nu$ has atoms.

\emph{Subharmonic metrics.} Let $\sg$ be a hyperbolic metric on $S$, and let $u$ be a function on $S$ for which $\Delta_\sg u$ is a measure. We suppose that $u$ is locally the sum of a subharmonic and a continuous function. Then $e^{2u}\sg$ defines a path metric. We use two classical theorems of Reshetnyak and Huber on such metrics, see~\cite[Theorems~7.4 and~7.6]{Tro22} and~\cite{Res93}.

\begin{theorem}\label{thm:resh}
\begin{enumerate}[label=\textup{(\alph*)}]
\item On a disc $D\subset\R^2$ let $U_j$, $U$ be functions such that $\Delta U_j$ and $\Delta U$ are non-negative measures, $\Delta U_j\to\Delta U$ weakly and $U_j\to U$ in $L^1$. Then every interior point of $D$ has a neighbourhood on which the distances for the metrics $e^{2U_j}|dz|^2$ converge uniformly to those for $e^{2U}|dz|^2$.
\item An isometry between two path metrics $e^{2u}\sg$ and $e^{2u'}\sg'$ as above is conformal or anticonformal.
\end{enumerate}
\end{theorem}

In the quoted form of (a) the functions are logarithmic potentials of measures. The differences between $U_j$ and the potentials of $\Delta U_j$ on a smaller disc are harmonic and converge in $L^1$, hence locally uniformly, so that the general case follows.
\section{The set of realizations is connected}\label{sec:conn}

In this section $d_+$ and $d_-$ are arbitrary $\CAT(-1)$ metrics on $S$; cone metrics are examples. Convex realizations of $(d_+,d_-)$ are defined as in Section~\ref{sec:theorem}. Let $\F$ be the set of these realizations. A realization is given by $(\theta,K_+,K_-)$ up to conjugation. Indeed, two isometries from $(S,d_\pm)$ to $S_\pm$ that are compatible with the marking differ by an isometry of $(S,d_\pm)$ that is homotopic to the identity. Every $\CAT(-1)$ metric on $S$ is a uniform limit of smooth metrics of curvature less than $-1$~\cite[Lemma~5.4]{TomA}, and so, by the proof of Lemma~\ref{lem:paths}, $(S,d_\pm)$ is isometric to $S$ with a path metric $e^{2u}\sg$, where $\sg$ is hyperbolic. By Theorem~\ref{thm:resh}(b) the isometry is conformal or anticonformal for $\sg$, hence an isometry of $\sg$ that is homotopic to the identity, and therefore the identity. We give $\F$, and more generally the set of all triples of this kind, the topology of the convergence of $\theta$ and of the Hausdorff convergence of $K_+$ and $K_-$ in $\RP^3$, modulo conjugation. This topology is metrizable, because the conjugation can be normalized by three points of $\Lambda$. The aim of this section is the following proposition.

\begin{proposition}\label{prop:conn}
The space $\F$ is not empty, compact and connected.
\end{proposition}

\subsection{Smoothing}
\begin{lemma}\label{lem:smoothing}
Let $S_+$ be a past-convex Cauchy surface in $\Om(\theta)$ with the metric $d_+$. There are smooth strongly convex past-convex Cauchy surfaces $S^j$ in $\Om(\theta)$ whose hulls converge to $K_+$, and smooth metrics $h_j$ on $S$, isometric to $S^j$ with the marking, that converge uniformly to $d_+$.
\end{lemma}
\begin{proof}
\emph{A polyhedral approximation.} Let $\epsilon>0$ be small, and let $E_\epsilon$ be the set of the points of $\Omt$ on the future side of $K_+$ at timelike distance exactly $\epsilon$ from $K_+$. The points of $E_\epsilon$ are the end points of the timelike segments of length $\epsilon$ that start at a point of $\St_+$ in the direction of an outer normal. So $E_\epsilon$ is cocompact. A point of $E_\epsilon$ is separated from the compact convex set $K_+$ by a plane that does not meet $K_+$. This plane does not meet $\Lambda$, and it has a dual $\nu\in\Omt$ with $\bil\nu\cdot<0$ on $K_+$. By compactness there are $\nu_1,\dots,\nu_r\in\Omt$ such that the function
\[
F(y)=\max_{i,\gamma}\bil{\theta(\gamma)\nu_i}y
\]
is positive on $E_\epsilon$ and negative on $K_+$. For $\gamma\to\infty$ the directions of $\theta(\gamma)\nu_i$ converge to $\Lambda$, and by~\eqref{eq:signs}
\begin{equation}\label{eq:decay}
\bil{\theta(\gamma)\nu_i}y\le-c\,e^{c|\gamma|}
\end{equation}
locally uniformly for $y\in\Omt$, where $|\gamma|$ is the word length. So the maximum exists and is locally a maximum over a finite set. The set $\{F\le0\}$ is convex. If it contained a point $y$ on the future side of $K_+$ at distance larger than $\epsilon$ from $K_+$, it would contain the timelike segment that realizes the distance from $y$ to $K_+$, and this segment meets $E_\epsilon$, a contradiction. Hence the points of $\{F\le0\}$ on the future side of $K_+$ have at most the distance $\epsilon$ from $K_+$.

\emph{Smoothing.} For $s>0$ let
\[
F_s(y)=s\log\sum_{i,\gamma}\exp\bigl(\bil{\theta(\gamma)\nu_i}y/s\bigr).
\]
By~\eqref{eq:decay} this function is smooth on a neighbourhood of $\Omt$ in $\R^{2,2}$, and it is $\theta(\Gamma)$-invariant. In a cocompact neighbourhood of $\St_+$ there are at most $k_\epsilon$ terms with $\bil{\theta(\gamma)\nu_i}y\ge F(y)-1$, where $k_\epsilon$ does not depend on $s$, and the sum of the others is small, so that $F\le F_s\le F+C_\epsilon s$ for small $s$, with a constant $C_\epsilon$. Let $p_{i,\gamma}$ be the weights of the terms of the sum, normalized to $\sum p_{i,\gamma}=1$. Then
\[
F_s(y)=\sum p_{i,\gamma}\bil{\theta(\gamma)\nu_i}y+s\,e(p),\qquad e(p)=-\sum p_{i,\gamma}\log p_{i,\gamma},
\]
and $0\le e(p)\le C_\epsilon$ after increasing $C_\epsilon$. Since $dF_s(y)=\sum p_{i,\gamma}\bil{\theta(\gamma)\nu_i}\cdot$, this means that $dF_s(y)(y)=F_s(y)-s\,e(p)$. On $\AdS$ the Hessian of the restriction of a function $f$ on $\R^{2,2}$ is
\[
\operatorname{Hess}f(v,v)=D^2f(v,v)+\bil vv\,df(y)(y),
\]
as one sees by differentiating $f$ along geodesics, for which $y''=\bil{y'}{y'}y$. Now $F_s$ is convex on $\R^{2,2}$. On the level set $S(s)=\{F_s=2C_\epsilon s\}$ near $\St_+$ we have $dF_s(y)(y)\ge C_\epsilon s>0$, and so the Hessian of $F_s$ is positive on spacelike vectors.

The gradient of $F_s$ on $\AdS$ at $y\in S(s)$ is the sum of the vectors $p_{i,\gamma}(\nu+\bil\nu y y)$ with $\nu=\theta(\gamma)\nu_i$. For the terms with $|\bil\nu y|\le\frac12$ these vectors are timelike, since their square is $-1+\bil\nu y^2$. They have the same time orientation, because future directed timelike curves in $\Omt$ cross all the planes with these duals from the side of $\Ct$ to the other side. For the other terms $\bil\nu y\le-\frac12$, as $F(y)\le2C_\epsilon s$, and by~\eqref{eq:decay} their sum is at most $C\,e^{-c/s}$. So for small $s$ the gradient is timelike, and every future directed timelike curve near $\St_+$ crosses $S(s)$ once. Therefore $S(s)$ is a smooth spacelike Cauchy surface, and it is strongly convex and past-convex. As $F$ is bounded from below by a positive number on $E_\epsilon$ and $F<0$ on $K_+$, the surface $S(s)$ lies between $K_+$ and $E_\epsilon$ if $s$ is small. We choose $\epsilon=\epsilon_j\to0$ and then $s=s_j$ small, and we obtain surfaces $S^j$ for which $K^j\to K_+$.

\emph{The metrics.} The surfaces $S^j$ and $S_+$ are contained in a compact part of $\Om(\theta)$. So the time condition of Theorem~\ref{thm:A3}, with the time reversed, is satisfied with $\theta_n=\theta$, and there are homeomorphisms $\psi_j\colon S_+\to S^j$, compatible with the marking, for which the distances converge uniformly. We regard them as maps from $S$ to the smooth surface $S^j$. Every homeomorphism of closed surfaces is a uniform limit of diffeomorphisms that are isotopic to it. We replace $\psi_j$ by a diffeomorphism whose distance from it is at most $1/j$ in the metric of $S^j$, and define $h_j$ as the pull-back of the metric of $S^j$.
\end{proof}

\subsection{Compactness and continuity}
\begin{lemma}\label{lem:compact}
Let $h_n^\pm$ be smooth metrics of curvature less than $-1$ on $S$ that converge uniformly to $\CAT(-1)$ metrics $h^\pm$. Then a subsequence of $N(h_n^+,h_n^-)$ converges to a convex realization of $(h^+,h^-)$.
\end{lemma}
\begin{proof}
Let $m_n^\pm$ be the metrics of the boundary components of the cores and $h_0$ a hyperbolic metric. By Lemmas~\ref{lem:lengths} and~\ref{lem:lenlb}
\[
\ell_{m_n^\pm}\ge\ell_{h_n^\pm}\ge c\,\ell_{h_0}
\]
for large $n$. By Lemma~\ref{lem:thurston} and Theorem~\ref{thm:diallo} a subsequence of the representations converges. We apply Theorem~\ref{thm:A2} to both surfaces.
\end{proof}

\begin{lemma}\label{lem:cont}
Let $h_n^\pm\to h^\pm$ in $C^\infty$, where all metrics are smooth and have curvature less than $-1$. Then $N(h_n^+,h_n^-)\to N(h^+,h^-)$.
\end{lemma}
\begin{proof}
It suffices that every subsequence has a subsequence with this limit. By Lemma~\ref{lem:compact} we may assume that $N(h_n^+,h_n^-)$ converges to a convex realization of $(h^+,h^-)$, with surfaces $S_\pm$ in a spacetime $\Om(\rho_l,\rho_r)$. By Theorem~\ref{thm:A1} and the remark after it, $S_-$ is the only future-convex surface with the metric $h^-$ in a spacetime with the left holonomy $\rho_l$, and it is smooth. For the same reason $S_+$ is smooth. As the curvatures are less than $-1$, both surfaces are strongly convex, and by the uniqueness in Theorem~\ref{thm:PSS} the limit is $N(h^+,h^-)$.
\end{proof}

\subsection{Paths of metrics}
\begin{lemma}\label{lem:paths}
Let $h_j$ and $h'_j$ be smooth metrics of curvature less than $-1$ on $S$ that both converge uniformly to a $\CAT(-1)$ metric $d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are paths $h_j^t$, $t\in[0,1]$, of smooth metrics of curvature less than $-1$, continuous in $C^\infty$, such that $h_j^0=h_j$, $h_j^1$ is the image of $h'_j$ under a diffeomorphism isotopic to the identity, and $h_j^t\to d$ uniformly on $S$ and uniformly in $t$.
\item Let $K_j$ and $da_j$ be the curvature and the area element of $h_j$. The measures $(-K_j-1)\,da_j$ converge weakly to a measure $\mu_d$ that depends only on $d$. If $d$ is a smooth hyperbolic metric on an open set $O\subset S$, then $\mu_d(O)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
The argument is similar to~\cite[Section~6]{TomZ}. \emph{The equation.} We write a smooth metric of curvature $K<-1$ as $h=\Phi^*(e^{2u}\sg)$, where $\sg$ is hyperbolic and $\Phi$ is a diffeomorphism isotopic to the identity. More precisely we choose the hyperbolic metrics $\sg$ in a smooth family that represents the points of the Teichm\"uller space; then $\sg$, $\Phi$ and $u$ are determined by $h$. The curvature of $e^{2u}\sg$ is $e^{-2u}(-1-\Delta_\sg u)$. With $\mu=(-K-1)e^{2u}$, where $K$ is regarded as a function on $(S,\sg)$,
\begin{equation}\label{eq:liouville}
\Delta_\sg u=e^{2u}-1+\mu,\qquad\area(h)=4\pi(g-1)-\mu(S).
\end{equation}
Here and below we use the same letter for the function $\mu$ and the measure with this density with respect to $\sg$. Conversely let $\sg$ and a smooth positive function $\mu$ with $\mu(S)<4\pi(g-1)$ be given. Then~\eqref{eq:liouville} has exactly one smooth solution $u$, and it depends smoothly on $\sg$ and $\mu$. In fact let $v$ be a solution of $\Delta_\sg v=\mu-1+p$, where $p>0$ is the mean value of $1-\mu$. For $u=v+z$ the equation is $\Delta_\sg z=e^{2v}e^{2z}-p$. Large and small constants are super- and subsolutions, the solution is unique by the maximum principle, and the implicit function theorem gives the smooth dependence. The metric $e^{2u}\sg$ has the curvature $-1-\mu e^{-2u}<-1$.

\emph{Uniform estimates.} Let $\sg_j$, $\Phi_j$, $u_j$, $\mu_j$ belong to $h_j$. At a maximum of $u_j$ we have $0\ge\Delta u_j$, so $e^{2u_j}\le1-\mu_j\le1$. Hence
\begin{equation}\label{eq:ule0}
u_j\le0,\qquad h_j\le\Phi_j^*\sg_j .
\end{equation}
By Lemma~\ref{lem:lenlb} the lengths for $\sg_j$ are bounded from below by $c\,\ell_{h_0}$, and by Lemma~\ref{lem:thurston} the metrics $\sg_j$ stay in a compact set.

We show that the maps $\Phi_j$ and their inverses are equicontinuous with respect to $d$ and to a fixed metric. The systoles of $h_j$ are bounded from below, as $h_j\to d$. So there is $R_0>0$ such that the balls of $h_j$ of radius $r\le R_0$ are discs bounded by smooth curves, because the curvature is negative. The length $\varsigma(r)$ of the boundary satisfies $\varsigma'(r)=2\pi-\int_{B_r}K_j\,da_j\le4\pi g$ by the theorem of Gauss and Bonnet, so $\varsigma(r)\le4\pi g\,r$. Let $\hat\varsigma(r)$ be its length for the metric $\Phi_j^*\sg_j$, which is conformal to $h_j$ and has the area $4\pi(g-1)$. The inequality of Cauchy and Schwarz gives
\[
\int_{R_1}^{R_0}\frac{\hat\varsigma(r)^2}{4\pi g\,r}\,dr\le4\pi(g-1)\qquad\text{for }0<R_1<R_0 .
\]
Hence for given $\epsilon>0$ there is $R_1>0$, independent of $j$ and of the centre, such that $\hat\varsigma(r)<\epsilon$ for some $r\in(R_1,R_0)$. For small $\epsilon$ a closed curve of length less than $\epsilon$ in $(S,\sg_j)$ is contained in a ball of radius $\epsilon$, which is a disc. The image under $\Phi_j$ of the ball of radius $r$ is a disc bounded by such a curve, and since $S$ is not a sphere it is contained in this ball. Therefore points with a distance less than $R_1$ for $h_j$ have images with a distance less than $2\epsilon$ for $\sg_j$. If we exchange the roles of the metrics and use that the circles of $\sg_j$ of radius $r$ have at most the length $Cr$ and that the area of $h_j$ is at most $4\pi(g-1)$, we obtain the equicontinuity of $\Phi_j^{-1}$ in the same way.

Since $\Delta u_j$ has bounded total variation, $du_j$ is bounded in $L^p$ for every $p<2$. As $-\Delta u_j\le1$, the Green function shows that $u_j\le\bar u_j+C$ with the mean value $\bar u_j$. The areas of $h_j$ are bounded from below, because balls of radius $r\le R_0$ have at least the area $\pi r^2$. Thus $\bar u_j\ge-C$, and $u_j$ is bounded in $W^{1,p}$ for $p<2$.

\emph{The limit.} After passing to a subsequence, $\sg_j\to\sg$, $\Phi_j\to\Phi$ uniformly with a homeomorphism $\Phi$, $\mu_j\to\mu$ weakly, and $u_j\to u$ in $L^1$ and almost everywhere. Because of~\eqref{eq:ule0} the equation~\eqref{eq:liouville} holds in the limit. In local coordinates that are conformal for $\sg_j$ and converge smoothly we write $e^{2u_j}\sg_j=e^{2U_j}|dz|^2$. Then $\Delta U_j$ is the measure $e^{2u_j}da_{\sg_j}+\mu_j$, which is non-negative and converges weakly, and $U_j\to U$ in $L^1$. By Theorem~\ref{thm:resh}(a) the distances for $e^{2u_j}\sg_j$ converge to those for $e^{2u}\sg$ uniformly for points that are close to each other, and thus everywhere, since the distances between arbitrary points are determined by the local ones. So $\Phi$ is an isometry from $(S,d)$ to $S$ with the metric $e^{2u}\sg$.

Let $\sg'$, $\Phi'$, $u'$, $\mu'$ be the limits for another subsequence or for a subsequence of $h'_j$. Then $\Phi'\circ\Phi^{-1}$ is an isometry between the metrics $e^{2u}\sg$ and $e^{2u'}\sg'$. It is isotopic to the identity, so it is conformal by Theorem~\ref{thm:resh}(b), and it is an isometry from $\sg$ to $\sg'$. By the choice of the family $\sg=\sg'$, and $\Phi'=\Phi$. The metrics $e^{2u}\sg$ and $e^{2u'}\sg$ have the same distances and the same areas of open sets, so $u=u'$ almost everywhere, and by~\eqref{eq:liouville} $\mu=\mu'$. Hence the whole sequences converge, and we may define $\mu_d$ as the image of $\mu$ under $\Phi^{-1}$. If $d$ is a smooth hyperbolic metric on $O$, then $\Phi$ is conformal on $O$ for the smooth structure given by $d$, $u$ is smooth on $\Phi(O)$, the metric $e^{2u}\sg$ has the curvature $-1$ there, and $\mu=0$ on $\Phi(O)$. This proves (b).

\emph{The paths.} Let $\sg_j^t$ be a path from $\sg_j$ to $\sg'_j$ in the family that converges to the constant path $\sg$ for $j\to\infty$. We consider the positive smooth measures $\mu_j^t=(1-t)\mu_j+t\mu'_j$ on $S$, and the solutions $u_j^t$ of~\eqref{eq:liouville} for $\sg_j^t$ and $\mu_j^t$. The masses are less than $4\pi(g-1)$. We put
\[
h_j^t=\Phi_j^*(e^{2u_j^t}\sg_j^t).
\]
For $t=0$ this is $h_j$, and for $t=1$ it is the pull-back of $h'_j$ by the diffeomorphism $\Phi_j'^{-1}\circ\Phi_j$, which is isotopic to the identity. It remains to prove the uniform convergence. Suppose that there are $t_j$ for which the distances of $h_j^{t_j}$ and $d$ differ by at least $c>0$ at some points. By the maximum principle $u_j^{t_j}\le0$. The areas are $(1-t_j)\area(h_j)+t_j\area(h'_j)$ and thus bounded from below, and the estimates above show that a subsequence of $u_j^{t_j}$ converges in $L^1$ and almost everywhere to a function $\hat u\le0$. Since $\sg_j^{t_j}\to\sg$ and $\mu_j^{t_j}\to\mu$, it satisfies $\Delta_\sg\hat u=e^{2\hat u}-1+\mu$. The difference of this equation and that for $u$ is $\Delta_\sg(\hat u-u)=e^{2\hat u}-e^{2u}$. By Kato's inequality $\Delta_\sg|\hat u-u|\ge|e^{2\hat u}-e^{2u}|$, and integration over $S$ gives $\hat u=u$. By Theorem~\ref{thm:resh}(a) the distances for $e^{2u_j^{t_j}}\sg_j^{t_j}$ converge uniformly to those for $e^{2u}\sg$. As $\Phi_j\to\Phi$ uniformly, $h_j^{t_j}\to d$ uniformly, a contradiction.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:conn}}
\emph{Not empty.} By~\cite[Lemma~5.4]{TomA}, which is based on~\cite{Lab22}, there are smooth metrics of curvature less than $-1$ that converge uniformly to $d_\pm$. By Lemma~\ref{lem:compact} their realizations have a limit in $\F$.

\emph{Compact.} Let $N_n\in\F$. By Lemma~\ref{lem:smoothing}, applied to both surfaces, there are smooth strongly convex realizations $N'_n$ in the same spacetimes whose distance from $N_n$ in a fixed metric of the space of triples is at most $1/n$ and whose boundary metrics differ from $d_\pm$ by at most $1/n$. The two surfaces of $N'_n$ do not meet, as they lie on different sides of the core by Lemma~\ref{lem:contact}(b). By Lemma~\ref{lem:compact} a subsequence of $N'_n$ converges to an element of $\F$, and the same subsequence of $N_n$ has the same limit.

\emph{Connected.} Let $N,N'\in\F$. By Lemma~\ref{lem:smoothing} there are smooth strongly convex realizations $N_j\to N$ and $N'_j\to N'$ with boundary metrics that converge uniformly to $d_\pm$. We connect these metrics by paths $h_j^{\pm,t}$ as in Lemma~\ref{lem:paths}. By Lemma~\ref{lem:cont} the realizations $N(h_j^{+,t},h_j^{-,t})$, $t\in[0,1]$, form a path from $N_j$ to $N'_j$; the end points are correct by the uniqueness in Theorem~\ref{thm:PSS}. Let $c_j$ be its image, a connected compact set. By Lemma~\ref{lem:compact} every sequence $x_j\in c_j$ has a subsequence that converges to an element of $\F$. Let $\mathcal M$ be the set of all limits of subsequences of such sequences. The union of the sets $c_j$ and $\mathcal M$ is compact, and since the sequence $N_j\in c_j$ converges, the upper limit $\mathcal M$ of the connected sets $c_j$ is connected by a classical theorem on limits of connected sets in compact metric spaces, see~\cite{Kur68}. So $N$ and $N'$ are contained in the connected subset $\mathcal M$ of $\F$. \qed
\section{Structure of the surfaces}\label{sec:struct}

From now on $d_+$ and $d_-$ are cone metrics. Let $V_\pm$ be the sets of their cone points. We consider convex realizations with the isometries $x\colon(S,d_\pm)\to S_\pm$ and denote the lifts to the universal covers by the same letter. So $x$ is defined on two copies $\Sh_+$ and $\Sh_-$ of the universal cover of $S$, with the metrics $d_\pm$, and has values in $\St_+$ and $\St_-$. Let $\Vt_\pm\subset\Sh_\pm$ be the preimages of $V_\pm$; we call their points \emph{vertices}. Subsets of $S$ and of $\Sh_\pm$ are identified with their images under $x$ when no confusion is possible.

\subsection{Vertices}
We begin with a remark on arbitrary convex surfaces.
\begin{equation}\label{eq:segment}
\begin{minipage}{0.86\textwidth}
\emph{Every segment of a spacelike geodesic of $\AdS$ that is contained in $\St_+$ is a shortest path of $\St_+$.}
\end{minipage}
\end{equation}
Let $p,q$ be the ends of the segment, $P$ a support plane that contains it, and $\nu$ the inner normal of $P$. We take surfaces $\St^j$ as in Lemma~\ref{lem:smoothing} and shortest paths $c_j$ in $\St^j$ between points that converge to $p$ and $q$, parametrized by arc length. They satisfy $c_j''=c_j+\kappa_jn_j$ with $\kappa_j\ge0$ and the inner normals $n_j$. Since the distances converge, a subsequence converges to a shortest path $c$ from $p$ to $q$ in $\St_+$, and $c''=c+\mathbf a$, where $\mathbf a$ is a measure with values in the closed cone spanned by inner normals of $K_+$. The products of these normals with $\nu$ are negative. So the function $f=\bil\nu c\le0$ satisfies $f''\le f\le0$. It is concave and vanishes at the ends, hence $f=0$, and $c$ is contained in the spacelike plane $P$. There the segment is not longer than $c$.

\begin{lemma}\label{lem:bent}
Let $S_+$ be a past-convex Cauchy surface with the cone metric $d_+$. Then $K_+$ is the closed convex hull of $x(\Vt_+)\cup\Lambda$.
\end{lemma}
\begin{proof}
The compact convex set $K_+$ is the closed convex hull of its exposed points. Let $p\in\St_+$ be an exposed point and $P_0$ a plane that meets $K_+$ only in $p$. Suppose that $p\notin x(\Vt_+)$, and let $U$ be a neighbourhood of $p$ in $\St_+$ whose closure contains no point of $x(\Vt_+)$ and is mapped injectively to $S_+$. For every plane close to $P_0$, the parallel plane in an affine chart that supports $K_+$ on the same side touches $K_+$ only in points of $U$. Let $S^j$ and $h_j$ be as in Lemma~\ref{lem:smoothing}, and $U_j\subset\St^j$ the part that corresponds to $U$. For large $j$ the duals of the support planes at the points of $U_j$ contain, up to parallel displacement, those of a fixed open set of planes. The duals $\nu$ at the points of $U_j$ form a spacelike surface with the area element $\det\mathsf B\,da$, whose tangent planes have duals in a compact subset of $\AdS$, namely the points of $U_j$. So the area of this surface is bounded from below by a constant $c>0$. By the equation of Gauss it is equal to
\[
\int_{U_j}\det\mathsf B\,da=\int_{U_j}(-K_j-1)\,da_j ,
\]
where $K_j$ and $da_j$ are the curvature and the area element of $h_j$. By Lemma~\ref{lem:paths}(b) the upper limit of the right side is at most the measure $\mu_{d_+}$ of the closure of $U$, which is zero because $d_+$ is a smooth hyperbolic metric near this set. This is a contradiction, and all exposed points of $K_+$ are contained in $x(\Vt_+)\cup\Lambda$.
\end{proof}

In particular a realization is determined by $\theta$ and the points $x(v)$, $v\in\Vt_\pm$. If $V_+=\emptyset$, then $K_+=\Cb$. For $p\in\St_+$ we call the set of inner normals of $K_+$ at $p$ the \emph{normal cone} at $p$. It is a compact convex subset of the hyperbolic plane that consists of the unit timelike vectors at $p$ pointing to the past, where convex means geodesically convex.

\begin{lemma}\label{lem:extreme}
For $v\in\Vt_+$ the point $x(v)$ is an extreme point of $K_+$, the normal cone at $x(v)$ has interior points, and $x(v)\notin\Cb$.
\end{lemma}
\begin{proof}
Let $T$ be the tangent cone of $K_+$ at $p=x(v)$, a closed convex cone in the Minkowski space $T_p\AdS$. If $p$ is an interior point of a segment in $K_+$, then $T$ contains a line. The same is true if the normal cone has no interior point, because $T$ is its dual. This line is contained in every support plane at $p$, so it is spacelike, and the boundary of $T$ is a spacelike plane or the union of two spacelike half planes. Intrinsically it is a Euclidean plane.

We show that the boundary of $T$ is isometric to the Euclidean cone with the angle $\Theta$ of $d_+$ at $v$. In an affine chart with the origin $p$, in which the metric of $\AdS$ at $p$ is the Minkowski metric, $\St_+$ is near $p$ the graph of a convex function $f$. For $t\to0$ the functions $f(t\,\cdot)/t$ converge locally uniformly to the function whose graph is the boundary of $T$, and the ambient metrics, rescaled by $1/t$, converge smoothly to the Minkowski metric. All support planes are uniformly spacelike. The two semicontinuity statements for lengths in Step~3 of the proof of~\cite[Proposition~5.2]{TomA} are local, and they hold for ambient metrics that converge smoothly. Shortest paths between points of a ball stay in a larger ball of a fixed radius, because the intrinsic distances are comparable to those in the chart. Hence the distances for $d_+/t$ near $v$ converge to those of the boundary of $T$. They also converge to those of the Euclidean cone of angle $\Theta$. Since $\Theta>2\pi$, this cone is not isometric to a plane, a contradiction. Finally, an extreme point of $K_+$ that lies in $\Cb$ is an extreme point of $\Cb$, hence a point of $\Lambda$; so $x(v)\notin\Cb$.
\end{proof}

\subsection{Blocks and atoms}\label{sec:blocks}
\begin{lemma}\label{lem:nocontact}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $V_+\ne\emptyset$ and $\Om(\theta)$ is Fuchsian, then $S_+\cap C=\emptyset$.
\item If $V_+=\emptyset$, then $S_+$ is the future boundary component of the core, or $S_+=C$ if $\Om(\theta)$ is Fuchsian.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Here $\Cb$ is a disc in a plane $H$. If $\St_+$ meets $\Ct$ in a point $p$, a support plane of $K_+$ at $p$ supports a neighbourhood of $p$ in $H$, and so it is $H$. Therefore $K_+$ is on the past side of $H$. As $\St_+$ is on the future side of $\Ct$, it is contained in $H$, and it has no cone point. (b) follows from Lemma~\ref{lem:bent}.
\end{proof}

Let $N$ be a realization in $\Om(\theta)$. We formulate the statements of this subsection for $S_+$; the case of $S_-$ is the same after time reversal. Let $\beta_+=\beta_+(\theta)$ be the bending lamination of $\partial C_+$ (Theorem~\ref{thm:mess}). The atoms of $\beta_+$ are its closed leaves. A \emph{block} is a component of $\partial C_+$ minus the atoms. If $\theta$ is Fuchsian, $\beta_+=0$ and the only block is $C$. The components of $\partial\Ct_+$ minus the support of the lift of $\beta_+$ are totally geodesic; we call them \emph{flat pieces}. Through $x$ we regard blocks and atoms that meet $S_+$ as subsets of $(S,d_+)$.

\begin{lemma}\label{lem:blocks}
The set $S_+\cap C$ is the union of the closures of some blocks, the \emph{full blocks} of $N$, and of finitely many atoms.
\end{lemma}
\begin{proof}
(i) Let $p\in\St_+\cap\partial\Ct_+$. Since $\Ct\subset K_+$, every support plane of $K_+$ at $p$ supports $\Ct$.

(ii) Let $p$ be in the interior of a flat piece $R$, contained in a plane $P_R$. The only support plane of $\Ct$ at $p$ is $P_R$. So $P_R$ supports $K_+$ at $p$, with $K_+$ on its past side. The piece $R$ lies in $P_R\cap\Ct$, hence in $P_R\cap K_+$, and a point of $K_+$ in a future support plane at a point of $\St_+$ lies in the future boundary $\St_+$. Hence $R\subset\St_+$.

(iii) Let $p$ lie on a leaf $l$ of the lift of $\beta_+$ that is not closed in $S$. The support planes of $\Ct$ at $p$ form a wedge whose angle is at most the bending mass of every transverse arc through $p$. As $\beta_+$ has no atom on $l$, these masses tend to $0$ with the arc, so $\Ct$ has a unique support plane at $p$. If $R$ is a flat piece with $l$ in its closure, this plane is $P_R$.

(iv) Let $l$ be the lift of an atom that meets $\St_+$. A support plane of $\Ct$ at a point of $l$ contains $l$, since otherwise $l\subset\Ct$ would cross the plane. So $l$ lies in $\St_+$ entirely, by the argument of (ii). If one of these planes is the plane of a flat piece next to $l$, that piece is in $\St_+$ by (ii).

(v) The support of $\beta_+$ is a finite disjoint union of minimal components, atoms and components without isolated leaves in which every leaf is dense. The set $x^{-1}(C)$ is closed. Let $p$ be one of its points, on a leaf $l$ of a minimal component $\mu$ that is not closed. By (i) and (iii) the unique support plane $P$ of $\Ct$ at $p$ is the unique support plane of $K_+$ at $p$, and $P$ contains $l$ as in (iv). So $l\subset P\cap\Ct\subset P\cap K_+$, and $l\subset\St_+$ as in (ii). Hence $x^{-1}(C)$ contains $l$, and so all of $\mu$, because it is closed and every leaf is dense in $\mu$. By (iii) and (ii) it contains every flat piece with a leaf of $\mu$ in its closure. If $x^{-1}(C)$ contains a flat piece, it contains its boundary leaves.

(vi) A block $B$ is connected, and it is the union of the closures in $B$ of finitely many classes of flat pieces and of finitely many minimal components that are not closed. Two flat pieces cannot share a boundary leaf unless this leaf is isolated on both sides, that is, an atom, which is not in $B$. So the adjacency graph of these closed sets is connected, and (v) spreads the contact from any of them to all of $B$.

Finally, a contact point that is not in a full block lies on an atom: by (ii), (iii) and (v) it lies neither in a flat piece nor on a leaf that is not closed of a block that is not full. There are finitely many atoms.
\end{proof}

\begin{lemma}\label{lem:fullblocks}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A full block contains no cone point. Its closure in $(S,d_+)$ is a subsurface with geodesic boundary, isometric to a hyperbolic surface with geodesic boundary, of area $2\pi|\chi|\ge2\pi$, where $\chi$ is its Euler characteristic.
\item There are countably many isotopy classes of subsurfaces with geodesic boundary in $(S,d_+)$.
\item The contact geodesics of $N$ that are not contained in the closures of full blocks are atoms.
\item The components of the union of the closures of the full blocks, which we call the \emph{contact components}, are disjoint closed subsurfaces; a contact component is a union of closures of full blocks glued along atoms, which we call its \emph{internal atoms}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:extreme}, $x(v)\notin\Cb$ for $v\in\Vt_+$. A block of $\partial C_+$ is intrinsically hyperbolic (Theorem~\ref{thm:mess}), and its boundary consists of atoms, closed geodesics of $m_+$, which in $S_+$ are closed geodesics of $d_+$: they are straight in $\AdS$ and lie in $\St_+$, which carries the metric $d_+$. A subsurface of a closed surface with geodesic boundary is not an annulus, because distinct disjoint closed geodesics of the $\CAT(-1)$ metric $d_+$ are not homotopic, and its area is $2\pi|\chi|\ge2\pi$ by the theorem of Gauss and Bonnet. (b) A subsurface with geodesic boundary is determined by the isotopy class of its boundary multicurve and a choice of complementary components, because geodesics in homotopy classes are unique in a $\CAT(-1)$ metric. (c) This is Lemma~\ref{lem:blocks} and (iv) of its proof. (d) follows from the definition and Lemma~\ref{lem:blocks}.
\end{proof}

We denote by $\mathsf A_+(N)\subset S$ the union of the contact components of $S_+$; it is the closure of the interior of $x^{-1}(C)\cap S_+$. The contact geodesics of $S_+$ that are not contained in the interior of $\mathsf A_+(N)$ are atoms by Lemma~\ref{lem:fullblocks}(c): the boundary curves of the contact components and finitely many further atoms, which we call the \emph{outside atoms}. They are finitely many disjoint simple closed geodesics, disjoint from the interior of $\mathsf A_+(N)$.

\subsection{Outside the contact components}
The lifts to $\Sh_+$ of the outside atoms and of the boundary curves of contact components are complete geodesics. We call them \emph{leaves} when we consider them from a side that does not belong to the lift of $\mathsf A_+(N)$.

\begin{lemma}\label{lem:leaf}
Let $l\subset\Sh_+$ be the lift of an outside atom or of a boundary curve of a contact component, with the ends $\la^+$ and $\la^-$ in $\Lambda$, and let $\gamma\in\Gamma$ generate the stabilizer of $l$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Two different lifts of such curves are disjoint and have no common end.
\item The isometry $\theta(\gamma)$ is a translation along $x(l)$ by some $L>0$ and is the identity on the orthogonal complement $l^\perp\subset\R^{2,2}$ of the plane spanned by $x(l)$. It maps every plane that contains $x(l)$ to itself.
\item Let a side of $l$ be given that does not belong to the lift of $\mathsf A_+(N)$. There is a support plane $P$ of $K_+$ that contains $x(l)$ such that the part $F$ of $P\cap K_+$ on the given side of $x(l)$ is a face with only the ideal points $\la^+$ and $\la^-$. The geodesic $l$ has a neighbourhood on the given side whose image is contained in $F$.
\item Let $Q\subset\Sh_+$ be a compact set that does not meet the lift of $\mathsf A_+(N)$ and the lifts of the outside atoms. Then $Q$ meets only finitely many edges of $\St_+$, and they are compact segments between vertices. No edge of $\St_+$ outside the lift of $\mathsf A_+(N)$ crosses its boundary, and the only edges that are not compact and do not lie in the lift of $\mathsf A_+(N)$ are lifts of outside atoms.
\end{enumerate}
\end{lemma}

Here a \emph{face} of $\St_+$ is a set $P\cap K_+$, or a part of it bounded by a leaf as in (c), with interior points relative to $P$, where $P$ is a support plane. Points of a face that belong to $\Lambda$ are its \emph{ideal points}. By an \emph{edge} we mean a maximal segment or complete geodesic in $\St_+$ along which two different faces meet or whose points are not contained in the interior of a face; outside the lift of $\mathsf A_+(N)$ the exterior dihedral angle at an edge is positive. If the planes on the two sides of an outside atom agree, we regard $P\cap K_+$ as one face, which contains the atom in its interior; the faces on the two sides are then $F_1=F_2$.

\begin{proof}
(a) Different lifts of such curves are disjoint, since atoms are leaves of $\beta_+$. If two of them have a common end, then a common point of $\partial\Gamma$ is fixed by both stabilizers. In a discrete group of this kind the stabilizers then have the same axis, so the lifts coincide.

(b) The isometry $\theta(\gamma)$ acts on the span of $x(l)$ with the eigenvalues $e^{\pm(L_l+L_r)/2}$ and on $l^\perp$, which has the signature $(1,1)$, with the eigenvalues $e^{\pm(L_l-L_r)/2}$, where $L_l$ and $L_r$ are the translation lengths of $\rho_l(\gamma)$ and $\rho_r(\gamma)$. The duals of the support planes of $K_+$ that contain $x(l)$ form a compact subset of the hyperbola of the unit timelike vectors in $l^\perp$, and it is not empty and invariant under $\theta(\gamma)$. So $L_l=L_r$.

(c) No point of $x(\Vt_+)$ lies on $x(l)$ by Lemma~\ref{lem:extreme}. Let $E$ be the set of the points of $x(\Vt_+)\cup\Lambda$ on the given side of $x(l)$, without $\la^\pm$. The quotient of $E$ by $\theta(\gamma)$ is compact and not empty. By (b) the plane that contains $x(l)$ and a point of $E$ depends only on the image of the point in the quotient, and it depends continuously on the point. So there is an extremal plane $P$ with the property that all points of $E$ are on one side of $P$ or on $P$. In particular $P$ supports $K_+$ by Lemma~\ref{lem:bent}, and it contains a point $e\in E$. The convex hull of $x(l)$ and of the points $\theta(\gamma)^ne$ is contained in $F$, and it contains a neighbourhood of $x(l)$ in $P$ on the given side. Suppose that $F$ has an ideal point $\mu$ different from $\la^\pm$. Then $F$ contains the ideal triangle with the vertices $\la^+,\la^-,\mu$, which is contained in $\St_+\cap\Ct$. Its interior consists of interior points of the contact set, which lie in full blocks by Lemma~\ref{lem:blocks}, and it contains points on the given side arbitrarily close to $x(l)$. Hence the given side belongs to the lift of $\mathsf A_+(N)$, a contradiction. The statement about the neighbourhood follows.

(d) The vertices are a locally finite set. An edge outside the lift of $\mathsf A_+(N)$ cannot cross a lift of a boundary curve, because by (c) a neighbourhood of this lift on the outer side contains no edge except possibly the lift itself. An edge that is not compact contains a ray that ends at a point of $\Lambda$; by~\eqref{eq:segment} its image in $S_+$ is a geodesic ray of $d_+$. Translates of long segments of the ray converge to complete spacelike geodesics in $\St_+$, which lie in $\Ct$ by Lemma~\ref{lem:contact}(a). So the image of the ray accumulates only at contact geodesics in the closure of the complement of $\mathsf A_+(N)$, that is, at outside atoms or boundary curves. These are finitely many disjoint closed geodesics, so the ray stays near one of them from some point on, and by (c) it is contained in its lift. The end points of a compact edge are vertices by Lemma~\ref{lem:bent}. If infinitely many compact edges met $Q$, their lengths would tend to infinity, because $\Vt_+$ is locally finite, and a subsequence would converge to a complete geodesic in $\St_+$ through a point of $Q$, which is a contact geodesic outside the interior of $\mathsf A_+(N)$, that is, the lift of an outside atom or of a boundary curve. This contradicts the choice of $Q$.
\end{proof}

The proof of (b) uses only that the support planes of $K_+$ along $x(l)$ form a non-empty compact invariant set; so (b) holds for the lift of every atom that meets $\St_+$, in particular for the internal atoms.

So, away from the lift of $\mathsf A_+(N)$, the surface $\St_+$ is a locally finite polyhedral surface; every face is a convex polygon with finitely many vertices, or one of the faces next to a leaf as in (c), which are invariant under a cyclic group. We call this part the \emph{polyhedral part} of $\St_+$.

\subsection{Geodesics on pleated parts}\label{sec:heights}
Let $\Sigma\subset S$ be a contact component of $S_+$ and $\Sit\subset\Sh_+$ a lift, with the hyperbolic metric $m=d_+|_\Sigma$, and let $\beta$ be the restriction of $\beta_+$ to the interior of $\Sigma$, including the internal atoms. Let $G\colon[0,t]\to\Sit$ be a geodesic segment of $m$, parametrized by arc length. The curve $x\circ G$ is a unit-speed spacelike curve in $\AdS$ with
\begin{equation}\label{eq:accelG}
(x\circ G)''=x\circ G+\mathbf a,
\end{equation}
where the \emph{acceleration measure} $\mathbf a$ has values in the closed cones spanned by the inner normals of $K_+$. Let the \emph{curvature measure} $\kappa$ of $x\circ G$ be the measure on $[0,t]$ with an atom $2\sin\vartheta\tanh(w/2)$ at each crossing of an atom of weight $w$ under the angle $\vartheta$, and with the density $\sin\vartheta\,d\beta$ at the crossings of the leaves that are not closed, where $\vartheta$ is the crossing angle.

\begin{lemma}\label{lem:heightsode}
Let $\nu$ be a support dual of $K_+$ at $x(G(d))$, $d\in[0,t]$, and $h(s)=-\bil\nu{x(G(s))}$. Then $h\ge0$, $h(d)=0$, and
\[
h''=h+\varkappa_\nu\quad\text{in the sense of measures on }(0,t),\qquad\varkappa_\nu=-\bil\nu{\mathbf a}\ge\kappa .
\]
The same holds for geodesics of the pleated surface $\partial\Ct_\pm$ and support duals of $\Cb$ at its points, with the time reversed for $\partial\Ct_-$.
\end{lemma}
\begin{proof}
At a crossing of a bending line with exterior angle $w$ under the intrinsic angle $\vartheta$, let $e_L$ be the unit vector along the line, $a_1$ the unit vector in the plane $P_1$ of the first face normal to the line, and $\nu_1$, $\nu_2$ the duals of the two faces. Then $\nu_2=\sinh w\,a_1+\cosh w\,\nu_1$, and the tangent jumps from $t_1=\cos\vartheta\,e_L+\sin\vartheta\,a_1$ to $t_2=\cos\vartheta\,e_L+\sin\vartheta\,a_2$, where $a_2=\cosh w\,a_1+\sinh w\,\nu_1$. A direct computation gives
\[
t_2-t_1=\sin\vartheta\tanh(w/2)\,(\nu_1+\nu_2).
\]
Two spacelike support planes of $K_+$ at points of $\St_+$ meet or are asymptotic, since otherwise one of them, with its contact point, would lie strictly in the future of the other, against the support property; in $\R^{2,2}$ this means $-\bil\nu{\nu_i}\ge1$. So $-\bil\nu{t_2-t_1}\ge2\sin\vartheta\tanh(w/2)$. Bending along leaves that are not closed is the limit of this with $w\to0$, as the support plane is unique there (step (iii) of the proof of Lemma~\ref{lem:blocks}). Hence $h''=h-\bil\nu{\mathbf a}$ with $-\bil\nu{\mathbf a}\ge\kappa$. Moreover $h\ge0$ because $K_+$ lies on the side $\bil\nu\cdot\le0$, and $h(d)=0$. The same computation applies to $\partial\Ct_\pm$.
\end{proof}

\subsection{The pleated parts}\label{sec:messform}
\begin{lemma}\label{lem:messform}
Let $\Sigma$, $\Sit$, $m$ and $\beta$ be as in Section~\ref{sec:heights}, and $\Gamma_\Sigma\subset\Gamma$ the stabilizer of $\Sit$. Let $p_0$ be a point in a gap of $\beta$. Then there is an isometry $\Psi$ of $\AdS$ with
\[
x=\Psi\,\mathrm{Pl}_\beta\quad\text{on }\Sit,\qquad\theta|_{\Gamma_\Sigma}=\Psi\,\theta_\beta\,\Psi^{-1},\quad\theta_\beta=(\rho^l_\beta,\rho^r_\beta),
\]
where the pleated map and the earthquake holonomies of Section~\ref{sec:laminations} are built on $(\Sit,m)$ with the base point $p_0$. If $\theta$ is Fuchsian, then $\beta=0$, $\Sigma=S$, and $x=\Psi\,\mathrm{Pl}_0$ is a totally geodesic embedding of $\mathbb H^2_m$.
\end{lemma}
\begin{proof}
The set $x(\Sit)$ lies in $\partial\Ct_+\cap\St_+$. The boundary curves of $\Sigma$ are atoms of $\beta_+$, closed geodesics of both $d_+$ and $m_+$. The lift $\Sit$ is bounded by complete geodesics, so it is convex in both metrics, and the path metric of $\St_+$ restricted to $\Sit$, which is $d_+$ restricted, equals the path metric of $\partial\Ct_+$ restricted to the same set, since both are the length metric of curves in $x(\Sit)$. So $x$ on $\Sit$ is the pleated map of $\partial\Ct_+$ restricted to the lift of a union of blocks and internal atoms, with the intrinsic metric $m$ and the bending $\beta$; the boundary atoms do not belong to the open set. Theorem~\ref{thm:mess} gives the formula, up to a global isometry $\Psi$, and the holonomy formula is the equivariance of $\mathrm{Pl}_\beta$. If $\theta$ is Fuchsian, $\Cb$ is a totally geodesic disc and $\beta_+=0$, so the only block is $C$; as it is full, $\Sigma=S$.
\end{proof}
\section{Nearby realizations and the Baire step}\label{sec:baire}

\subsection{Convergence of the isometries}\label{sec:nearby}
Let $N_k$ and $N$ be convex realizations of $(d_+,d_-)$ such that $N_k\to N$ in $\F$. After conjugation the hulls and the representations $\theta_k$ converge. By Theorem~\ref{thm:A2}, applied to the constant sequences of metrics $d_\pm$, every subsequence has a subsequence for which there are equivariant homeomorphisms between the surfaces that converge to the identity and for which the distances converge. Let $x_k\colon\Sh_\pm\to\AdS$ be the isometries of $N_k$. The isometries of $(S,d_\pm)$ that are isotopic to the identity are trivial, since they are conformal. So the limit does not depend on the subsequence, and it follows that
\begin{equation}\label{eq:xkconv}
x_k\to x\qquad\text{locally uniformly on }\Sh_+\cup\Sh_- .
\end{equation}
We write $\St_{\pm,k}$, $K_{\pm,k}$, $\Lambda_k$, $\Ct_k$ for the objects that belong to $N_k$, and we regard faces and edges of $\St_{\pm}$ and of $\St_{\pm,k}$ as subsets of $\Sh_\pm$.

\subsection{The Baire step}\label{sec:bairestep}
For $N\in\F$ let $\mathsf A(N)=(\mathsf A_+(N),\mathsf A_-(N))$ be the pair of the unions of the contact components of $S_+$ and $S_-$ (Section~\ref{sec:blocks}). By Lemma~\ref{lem:fullblocks}, $\mathsf A_\pm(N)$ is a subsurface of $S$ with geodesic boundary for $d_\pm$, possibly empty. A \emph{type} is a pair $\mathsf s=(\mathsf s_+,\mathsf s_-)$ of isotopy classes of such subsurfaces, realized by their geodesic representatives in $(S,d_\pm)$; there are countably many by Lemma~\ref{lem:fullblocks}(b). For a type $\mathsf s$, a pair $\mathcal A=(\mathcal A_+,\mathcal A_-)$ of multicurves in the interiors of $\mathsf s_\pm$ whose curves are not isotopic to boundary curves of $\mathsf s_\pm$, and an integer $j\ge1$, let $\F(\mathsf s,\mathcal A,j)$ be the set of the $N\in\F$ such that $x(\mathsf s_\pm)\subset C$ and every curve of $\mathcal A_\pm$ is an atom of $\beta_\pm(\theta_N)$ of weight at least $1/j$, where $\theta_N$ is the holonomy of $N$, and the curves of $\mathcal A_\pm$ are realized as closed geodesics of $d_\pm$, whose images under $x$ are geodesics of $\partial C_\pm$.

\begin{lemma}\label{lem:baireclosed}
Each set $\F(\mathsf s,\mathcal A,j)$ is closed in $\F$, and $\F$ is the union of these sets.
\end{lemma}
\begin{proof}
Let $N_i\to N$ in $\F$ with $N_i\in\F(\mathsf s,\mathcal A,j)$. After conjugation $\theta_i\to\theta$, $\Lambda_i\to\Lambda$, $\Cb_i\to\Cb$ in the Hausdorff topology, and the isometries $x_i\to x$ locally uniformly by~\eqref{eq:xkconv}. If $p$ is in the lift of $\mathsf s_+$, then $x_i(p)\in\Ct_i$, so $x(p)\in\St_+\cap\Cb$; hence $x(\mathsf s_+)\subset C$. Let $c'$ be a curve of $\mathcal A_+$. The axis of $c'$ for $\theta_i$, which is the image of its lift under $x_i$, converges to the axis for $\theta$. The support planes of $\Cb_i$ along the axis form a wedge of angle at least $1/j$, and limits of support planes are support planes. So $\Cb$ has a wedge of support planes of angle at least $1/j$ along the limit axis. This axis therefore lies in $\partial\Ct_+$ and is a bending line, and it is an atom of weight at least $1/j$, since at a leaf that is not closed the wedge is trivial (step (iii) of the proof of Lemma~\ref{lem:blocks}). The second statement holds because every $N$ belongs to $\F(\mathsf A(N),\emptyset,1)$.
\end{proof}

The sets $\F(\mathsf s,\mathcal A,j)$ express the upper semicontinuity of the contact: a limit of realizations that contain $\mathsf s$ in their contact contains $\mathsf s$ in its contact.

\begin{proposition}\label{prop:baire}
Suppose that $\F$ has more than one point. There are $N\in\F$ and $N_k\in\F$ with $N_k\neq N$ and $N_k\to N$, such that for all $k$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathsf A(N_k)=\mathsf A(N)=:\mathsf s$;
\item the atoms of $\beta_\pm(\theta_k)$ in the interior of $\mathsf s_\pm$ are exactly those of $\beta_\pm(\theta)$ there;
\item the boundary curves of $\mathsf s_\pm$ are atoms of $\beta_\pm(\theta)$ and of $\beta_\pm(\theta_k)$;
\item the contact atoms of $N_k$ outside $\mathsf s$ are contact atoms of $N$ or boundary curves of $\mathsf s$.
\end{enumerate}
\end{proposition}
\begin{proof}
The space $\F$ is compact and metrizable (Proposition~\ref{prop:conn}), hence a Baire space, and by Lemma~\ref{lem:baireclosed} it is a countable union of the closed sets $\F(\mathsf s,\mathcal A,j)$. So some $\F(\mathsf s,\mathcal A,j)$ has non-empty interior. Among all triples with this property we choose one for which $\area(\mathsf s_+)+\area(\mathsf s_-)$ is maximal, and among these one for which the number of curves of $\mathcal A$ is maximal. This is possible because the areas are multiples of $2\pi$ that are bounded by the areas of $(S,d_\pm)$ (Lemma~\ref{lem:fullblocks}(a)), and a multicurve has at most $3g-3$ curves. Let $W$ be the interior of $\F(\mathsf s,\mathcal A,j)$.

For $N\in W$ the pair $\mathsf A(N)$ contains $\mathsf s$, and the curves of $\mathcal A$ are atoms. Let $W'$ be the set of the $N\in W$ with $\mathsf A(N)=\mathsf s$ for which the atoms in the interior of $\mathsf s$ are exactly the curves of $\mathcal A$. If $N\in W\setminus W'$, then either $\mathsf A(N)$ strictly contains $\mathsf s$, and $N$ lies in $\F(\mathsf A(N),\emptyset,1)$ with $\area(\mathsf A(N))>\area(\mathsf s)$, since the closure of the difference is a subsurface with geodesic boundary without cone points, of area at least $2\pi$; or $\mathsf A(N)=\mathsf s$, and $N$ lies in $\F(\mathsf s,\mathcal A',j')$ for a pair of multicurves $\mathcal A'$ that strictly contains $\mathcal A$ and some $j'$. Each of these countably many sets is closed, and by the maximal choice it has empty interior in $\F$. So $W\setminus W'$ is contained in a countable union of closed nowhere dense sets, and $W'$ contains a dense $G_\delta$ subset of $W$.

The space $\F$ is connected with more than one point (Proposition~\ref{prop:conn}), so it has no isolated point. As $W$ is open, no point of $W$ is isolated. Fix $N\in W'$. For each $k$ the set $W\cap B(N,1/k)\setminus\{N\}$ is open and not empty, so it meets the dense set $W'$, and we pick $N_k$ in the intersection. Then (i) and (ii) hold.

(iii) A boundary curve $c'$ of $\mathsf s_+$ is in the contact of $N_k$. If it were not an atom of $\beta_+(\theta_k)$, it would lie in the closure of a single block of $N_k$, since the boundaries of blocks are atoms. This block is in contact near $c'$, and hence full (Lemma~\ref{lem:blocks}); it contains points on both sides of $c'$, so $\mathsf A_+(N_k)$ would be larger than $\mathsf s_+$, against (i). The same argument applies to $N$.

(iv) A contact atom $c_k$ of $N_k$ outside $\mathsf s_+$ is disjoint from the interior of $\mathsf s_+$, because the interior is a union of blocks of $N_k$ and of internal atoms, and atoms do not enter blocks. If (iv) failed for infinitely many $k$, the curves $c_k$ would converge, in the sense of Hausdorff and after passing to a subsequence, into the contact set of $N$ minus the interior of $\mathsf s_+$, which is a finite union of disjoint closed geodesics (Lemma~\ref{lem:fullblocks}(c), and the closedness of the contact, as in the proof of Lemma~\ref{lem:baireclosed}). For large $k$ the curve $c_k$ would lie in a thin annular neighbourhood of one of them, $c'$, and it would be homotopic to a power of $c'$, hence equal to $c'$, as simple closed geodesics of the $\CAT(-1)$ metric $d_+$ are unique in their classes.
\end{proof}

If $\F$ has more than one point, we fix from now on $N$ and $N_k$ as in Proposition~\ref{prop:baire}, and the aim is a contradiction derived from this sequence. The type $\mathsf s$, the internal atoms and the configuration of the blocks are not under our control, and the following sections treat all cases; $\mathsf s$ may be empty on one or on both sides. We call the contact components of $\mathsf s_\pm$ the contact components of $N$; by (i) they are those of $N_k$. Proposition~\ref{prop:baire}(iv) and Lemma~\ref{lem:leaf}, applied to $N_k$, show that outside the lift of $\mathsf s_+$ the edges of $\St_{+,k}$ that are not compact are lifts of outside atoms of $N$ or of boundary curves of $\mathsf s_+$.

\subsection{Collars}
Let $\Sigma$ be a contact component of $\mathsf s_+$, with the hyperbolic metric $m=d_+|_\Sigma$, and let $\beta$ and $\beta_k$ be the restrictions of $\beta_+(\theta)$ and of $\beta_+(\theta_k)$ to the interior of $\Sigma$; they are measured laminations of $(\Sigma,m)$ by Lemma~\ref{lem:messform}, applied to $N$ and to $N_k$. Their atoms are the internal atoms of $\Sigma$, the same curves for $N$ and for $N_k$ by Proposition~\ref{prop:baire}(ii).

\begin{lemma}\label{lem:collar}
There is an open collar $U$ of the union of the boundary curves and of the internal atoms of $\Sigma$ such that no leaf of $\beta$, of any $\beta_k$, or of any Hausdorff limit of supports of the $\beta_k$, other than the internal atoms, meets $U$.
\end{lemma}
\begin{proof}
The leaves of $\beta$ and $\beta_k$ are simple complete geodesics of $(\Sigma,m)$, disjoint from the boundary curves, and disjoint from the internal atoms except the atoms themselves, since leaves are disjoint. Let $c_0$ be a boundary curve or an internal atom, of length $l$, with the axis $\{\mathrm i t\}$ in the upper half plane and the translation $z\mapsto e^lz$, and let $L\neq\{\mathrm it\}$ be a lift of such a leaf, lying on one side of the axis. A translation along the axis moves the end points of $L$ to $a$ and $1/a$ with $0<a<1$; then $\cosh d(L,\{\mathrm it\})=(1+a^2)/(1-a^2)$, and the image of $L$ under the translation has the end points $e^la$, $e^l/a$. So $L$ and its image cross if and only if $a^2<e^{-l}$, that is, if and only if $\sinh d(L,\{\mathrm it\})\sinh(l/2)<1$. If no end point of $L$ is fixed by the translation, then the image differs from $L$, and the two geodesics do not cross, as both project to the same simple leaf; so $\sinh d(L,\{\mathrm it\})\sinh(l/2)\ge1$. If an end point of $L$ were fixed, the leaf would spiral onto $c_0$ or be asymptotic to it, and $c_0$ would lie in the closure of the leaf. This is impossible, because the support of a measured lamination is a disjoint union of minimal components, and $c_0$ is a boundary curve or a closed leaf. Hence all these leaves avoid the open collar of half-width $w(l)$, $\sinh w(l)\sinh(l/2)=1$, about the boundary curves and the internal atoms, except the atoms themselves; the widths depend only on the lengths of these curves, which are fixed. Hausdorff limits of sets that avoid an open set avoid it.
\end{proof}

Consequently each lift of a boundary curve or of an internal atom has, on each side in $\Sit$, a strip of fixed width that is contained in a gap of $\beta$ and of every $\beta_k$. We call these strips the \emph{flat strips}.

\subsection{The bending laminations converge}
\begin{lemma}\label{lem:bendconv}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\theta$ is not Fuchsian, then $\beta_\pm(\theta_k)\to\beta_\pm(\theta)$ weakly.
\item If $d_-$ has no cone point, then $\beta_-(\theta_k)\to\beta_-(\theta)$ weakly, also if $\theta$ is Fuchsian, where the limit is $0$.
\item In both cases, on each contact component $\Sigma$ of $\mathsf s_\pm$, $\beta_k\to\beta$ weakly as measured laminations of the interior of $\Sigma$, and the atoms of $\beta_k$ and of $\beta$ are the same curves.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This is Theorem~\ref{thm:bendcont}. Here measured laminations for different hyperbolic metrics are compared as $\Gamma$-invariant measures on the space of pairs of distinct points of the circle at infinity of $\Gamma$.

(b) If $\theta$ is not Fuchsian, this is (a). Let $\theta$ be Fuchsian, so $\beta_-(\theta)=0$. We show that $\beta^k:=\beta_-(\theta_k)$ tends to $0$ weakly; $\beta^k=0$ if $\theta_k$ is Fuchsian. For every element of $\F$ we have $S_-=\partial C_-$, with the intrinsic metric $d_-$, by Lemma~\ref{lem:nocontact}(b). By~\eqref{eq:xkconv}, $x_k\to x$ locally uniformly on $\Sh_-$, where $x(\Sh_-)=D$ is the totally geodesic disc $\Ct$ in a spacelike plane $H$ with the dual $\nu_H$.

\emph{Step 1: heights.} Let $c\colon[0,2]\to\Sh_-$ be a geodesic of $d_-$ parametrized by arc length, $\nu_k$ a support dual of $\Cb_k$ at $x_k(c(0))$, and $h_k(s)=-\bil{\nu_k}{x_k(c(s))}$. By Lemma~\ref{lem:heightsode} for the pleated surface $\partial\Ct_{-,k}$, $h_k''=h_k+\varkappa_k$ with $\varkappa_k\ge\kappa_k$, where $\kappa_k$ is the curvature measure of $x_k\circ c$ for the lamination $\beta^k$. Now $h_k\ge0$ and $h_k(0)=0$, so $h_k'(0+)\ge0$. The variation of constants formula gives
\[
h_k(s)=h_k'(0+)\sinh s+\int_{(0,s)}\sinh(s-\sigma)\,d\varkappa_k(\sigma),\qquad0<s\le2,
\]
and both terms are non-negative. Hence
\[
h_k(2)\ge\int_{(0,1)}\sinh(2-\sigma)\,d\kappa_k(\sigma)\ge\sinh(1)\,\kappa_k((0,1)).
\]
\emph{Step 2: the heights tend to zero.} The points $x_k(c(0))$ converge to $x(c(0))$, an interior point of $D$, which lies in $\Omt$. Support duals at points of a compact subset of $\Omt$ of convex sets close to $\Cb$ lie in a compact set of spacelike duals, since a null limit dual would be a point of $\Lambda$, which pairs strictly negatively with $\Omt$. Limits of support planes of $\Cb_k$ at $x_k(c(0))$ support $\Cb=\overline D$ at an interior point of $D$, so they are equal to $H$. Hence $h_k(2)\to-\bil{\nu_H}{x(c(2))}=0$, and $\kappa_k((0,1))\to0$.

\emph{Step 3: weak convergence.} Let $O(c)$ be the open set of geodesics of $\mathbb H^2_{d_-}$ that cross $c((0,1))$ under an angle larger than $\pi/4$. Once $\kappa_k((0,1))<1/2$, every atom of $\beta^k$ that crosses $c((0,1))$ under such an angle has $\tanh(w/2)<1/2$, so $w<2$ and $2\tanh(w/2)\ge c_1w$ with $c_1=\tanh1$. Hence $\beta^k(O(c))\le(\sqrt2/c_1)\,\kappa_k((0,1))\to0$. Every compact set of geodesics of the hyperbolic plane is covered by finitely many sets $O(c)$; for a geodesic take a segment $c$ of length one that crosses it orthogonally at its midpoint. So $\beta^k(\mathcal K)\to0$ for every compact set $\mathcal K$ of geodesics, that is, $\beta^k\to0$ weakly.

(c) By Lemma~\ref{lem:collar} no leaf of $\beta_\pm(\theta_k)$ other than the boundary curves meets a fixed collar of the boundary of $\Sigma$, so no mass is lost or gained at the boundary when we restrict to the interior of $\Sigma$. The statement on the atoms is Proposition~\ref{prop:baire}(ii).
\end{proof}

\subsection{The pleated parts of nearby realizations}
Let $\Sigma$ be a contact component of $\mathsf s_+$ and $\Sit$ a lift, with the stabilizer $\Gamma_\Sigma$. We choose the base point $p_0$ as follows. If $\Sigma$ has boundary curves or internal atoms, $p_0$ is a point in a fixed flat strip. If $\Sigma=S$ is closed without internal atoms, we pass to a subsequence for which the supports of $\beta_k$ converge in the sense of Hausdorff to a geodesic lamination $\mathcal L$, and let $p_0$ be a point of a gap of $\mathcal L$; for large $k$ it lies in a gap of $\beta_k$, and a fixed neighbourhood of $p_0$ plays the role of the strip. By Lemma~\ref{lem:messform}, applied to $N$ and to $N_k$ with the same metric $m$ and the same marking,
\begin{equation}\label{eq:messk}
x=\Psi\,\mathrm{Pl}_\beta,\qquad x_k=\Psi_k\,\mathrm{Pl}_{\beta_k}\qquad\text{on }\Sit
\end{equation}
for isometries $\Psi,\Psi_k$ of $\AdS$, and $\theta|_{\Gamma_\Sigma}=\Psi\theta_\beta\Psi^{-1}$, $\theta_k|_{\Gamma_\Sigma}=\Psi_k\theta_{\beta_k}\Psi_k^{-1}$. Hence $x_k=B_k\,x$ on $\Sit$, where the \emph{relative cocycle}
\[
B_k(p)=\Psi_k\bigl(E^l_{\beta_k}(p_0,p)E^l_\beta(p_0,p)^{-1},\,E^r_{\beta_k}(p_0,p)E^r_\beta(p_0,p)^{-1}\bigr)\Psi^{-1}
\]
is constant on the common gaps of $\beta$ and $\beta_k$.

\subsection{Nearby realizations on the polyhedral parts}
\begin{lemma}\label{lem:nearby}
For all sufficiently large $k$ the following is true.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The compact edges of $\St_\pm$ outside the lifts of $\mathsf s_\pm$ are edges of $\St_{\pm,k}$.
\item Let $D\subset\Sh_+$ be a disc that does not meet the lift of $\mathsf s_+$. Then there is a finite triangulation of a neighbourhood of $D$ whose triangles are contained in faces of $\St_+$ and of $\St_{+,k}$, so that $x$ and $x_k$ are linear on the cones over the triangles. The planes of the faces of $\St_{+,k}$ that meet a neighbourhood of a point of a face, of a compact edge or of a vertex of $\St_+$ in $D$, at a positive distance from the lifts of the outside atoms, are close to those of the faces of $\St_+$ that contain this point.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $e$ be a compact edge of $\St_+$ outside the lift of $\mathsf s_+$, and let $P$ be a support plane with $P\cap K_+=e$. The end points of $e$ have a positive distance from the other points of $x(\Vt_+)\cup\Lambda$, and $P$ has a positive distance from these other points. For large $k$ there is a plane close to $P$ that contains the corresponding two vertices of $\St_{+,k}$ and has all the other points of $x_k(\Vt_+)\cup\Lambda_k$ on one side.

(b) By Lemma~\ref{lem:leaf}(c) and~(d), applied to $N$ and to $N_k$, with Proposition~\ref{prop:baire}(i) and~(iv), both surfaces have finitely many edges in a neighbourhood of $D$: compact edges and segments of lifts of outside atoms of $N$, near which the faces are those of Lemma~\ref{lem:leaf}(c); this gives the triangulation. Suppose that edges $e_k\neq e$ of $\St_{+,k}$ come arbitrarily close to an interior point of a compact edge $e$ of $\St_+$, or to a vertex. They do not cross $e$, which is an edge of $\St_{+,k}$ by (a), so their limits contain a segment of $e$, and by the local finiteness of $\Vt_+$ the edge $e_k$ runs past an end point $v$ of $e$. The limit is a straight segment in $\St_+$ with $x(v)$ in its interior, which contradicts Lemma~\ref{lem:extreme}. So near such points the faces of $\St_{+,k}$ contain points of the faces of $\St_+$ at a fixed distance from $e$, and their planes tend to the planes of these faces.
\end{proof}

\subsection{Frames}
For $q\in\Sh_+$ and large $k$ let $R_q^k$ be the isometry of $\AdS$ that maps $(x(q),dx(q))$ to $(x_k(q),dx_k(q))$, where these are defined, with the one-sided versions at points of edges and of bending lines. On a common gap in a lift of a contact component, $R^k_q=B_k(q)$.

\begin{lemma}\label{lem:frames}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $R_q^k\to\id$ uniformly for $q$ in compact subsets of $\Sh_+$ that avoid the vertices, the compact edges and the lifts of all atoms, internal, boundary and outside ones.
\item At compact edges and vertices $R_q^k\to\id$, for the one-sided versions. At the lift of an atom every limit of $R_q^k$, for both one-sided versions, is a boost about its image whose angle is at most the angle between the two support planes $P_1$, $P_2$ that contain it.
\item $B_k\to\id$ uniformly on compact subsets of a lift $\Sit$ of a contact component minus the lifts of the internal atoms, and uniformly up to these lifts from each side.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $q_k\to q$, where $q$ is not a vertex and not on a compact edge or on the lift of an atom, and let $A'$ be a limit of $dx_k(q_k)$, one-sided if needed; these differentials are bounded, because $x_k$ is $1$-Lipschitz into uniformly spacelike surfaces. Let $u$ be a unit tangent vector at $q$ and $c_k$ the geodesic of $(\Sh_+,d_+)$ through $q_k$ in the direction parallel to $u$. As in~\eqref{eq:accelG}, $x_k\circ c_k$ has the acceleration $x_k\circ c_k+\mathbf a_k$ with a measure $\mathbf a_k$ with values in the cones of inner normals. We integrate over $[0,\epsilon]$, let $k\to\infty$ and then $\epsilon\to0$, and obtain
\[
dx(u)=A'u+\tau_+,\qquad dx(-u)=-A'u+\tau_-,
\]
with $\tau_\pm$ in the closed convex cone $\mathcal C(q)$ generated by the inner normals of $K_+$ at $x(q)$, by the upper semicontinuity of normal cones. If $q$ is in the interior of a face or of a flat piece, or on a leaf that is not closed, $\mathcal C(q)$ is a single ray $\R_{\ge0}\nu$ (steps (iii) and (i) of the proof of Lemma~\ref{lem:blocks}). The one-sided derivatives $dx(\pm u)$ exist, since $x$ along the geodesic through $q$ in the direction $u$ has an acceleration measure. They are orthogonal to $\nu$: $K_+$ has only one support plane at $x(q)$, so its tangent cone there is a half space, and one-sided derivatives of curves in $\St_+$ lie in the boundary of this half space. The image of $A'$ is contained in a limit of support planes of $K_{+,k}$ at $x_k(q_k)$, which is the support plane of $K_+$ at $x(q)$, hence it is orthogonal to $\nu$ as well. So $\tau_\pm\in\nu^\perp\cap\R_{\ge0}\nu=\{0\}$, as $\nu$ is timelike, and $A'u=dx(u)$; in particular $x$ is differentiable at $q$. As $u$ is arbitrary, $A'=dx(q)$, and $(x_k(q_k),dx_k(q_k))\to(x(q),dx(q))$. An isometry is determined continuously by a point and an orthonormal basis of a spacelike tangent plane, so the frames tend to the identity. Uniformity on compact sets follows by contradiction.

(b) \emph{Compact edges and vertices.} Let $q_k\to q$, where $q$ is a point of a compact edge or a vertex. By Proposition~\ref{prop:baire}(iv) and Lemma~\ref{lem:leaf}(d), $\St_{+,k}$ has no edges near $q$ that are not compact, so the edges of $\St_{+,k}$ near $q$ end at vertices; the compact edges of $\St_+$ near $q$ are edges of $\St_{+,k}$ by Lemma~\ref{lem:nearby}(a).

We claim that an edge $e_k$ of $\St_{+,k}$ that comes arbitrarily close to $q$ and converges near $q$ into an edge $e$ of $\St_+$ is equal to $e$ for large $k$. The edges $e_k$ and $e$ do not cross, so the limit of $e_k$ is a segment or ray that lies along $e$ near $q$. It cannot contain a vertex in its interior, because it is straight in $\AdS$ and vertices are mapped to extreme points of $K_+$ (Lemma~\ref{lem:extreme}). Hence it is $e$, and by the local finiteness of $\Vt_+$ the edge $e_k$ has the end points of $e$ for large $k$, so $e_k=e$.

If $q$ is a vertex, the same argument shows that every edge of $\St_{+,k}$ that comes arbitrarily close to $q$ ends at $q$.

Now let $F$ be the face of $\St_+$ on the given side that contains $q_k$, and $T_k$ the maximal face of $\St_{+,k}$ on this side that contains $q_k$. The set $T_k\cap F$ is convex. It does not converge to the point $q$, because the vertices of $T_k$ are vertices and $\Vt_+$ is locally finite. It does not converge into an edge $e$ of $F$, since then two different boundary edges of $T_k$ near $q$, or two edges of $T_k$ that end at $q$ if $q$ is a vertex, would converge into $e$, and by the claim both would be equal to $e$. So $T_k\cap F$ contains a point $q'_k$ in a fixed compact part of the interior of $F$; the set $T_k$ may be long and thin. As $x$ and $x_k$ are linear on the cone over $T_k\cap F$, the frame is constant there, and at $q'_k$ it tends to the identity by (a).

\emph{Atoms.} At the lift of an atom the computation of (a), for the direction $u$ of the atom, gives $A'u=dx(u)$, because $\mathcal C(q)$ contains no line. So every limit of $R^k_{q_k}$ fixes $x(q)$ and the direction of the atom and maps a support plane at $x(q)$ to another one; it is a boost about the atom whose angle is bounded by the angle between $P_1$ and $P_2$.

(c) On a common gap $R_q^k=B_k(q)$. The flat strips next to an internal atom are common gaps (Lemma~\ref{lem:collar}), so (a) applies up to the atom from each side.
\end{proof}

The lemma provides what the edge computation of Lemma~\ref{lem:midpoint} needs: frames close to the identity away from atoms, at compact edges and at vertices, and boosts with $\tanh(|\psi|/2)\le q_0<1$ at atoms, since the angle is bounded by that of the wedge.
\section{First-order variation of the bending}\label{sec:bending}

In this section we prove a statement about earthquakes and pleated maps of a fixed hyperbolic surface, which is independent of the rest of the paper. The tangent vectors of the space of measured laminations are transverse H\"older distributions with a positivity property~\cite[Theorem~19]{Bon97}, and for pleated surfaces in hyperbolic space the derivative of the holonomy is given by such a cocycle~\cite[Proposition~5, Corollary~6]{Bon98}. Theorem~\ref{thm:bend} is a statement of this kind. It is applied in Section~\ref{sec:transfer} to the contact components.

\subsection{Setting and statement}\label{sec:bendsetting}
Let $(\Sigma,m)$ be a compact hyperbolic surface with geodesic boundary, possibly empty, that is not an annulus, and $\Gamma_\Sigma=\pi_1(\Sigma)$. We use the notation of Section~\ref{sec:laminations}. Let $\beta_k\to\beta$ weakly, where $\beta_k$ and $\beta$ are measured laminations with compact support in the interior of $\Sigma$. Closed leaves of $\beta$ are allowed, and $\beta=0$ is allowed. By the collar argument in the proof of Lemma~\ref{lem:collar}, applied to the boundary curves, all supports lie in a fixed compact subset of the interior of $\Sigma$. We pass to a subsequence for which the supports of $\beta_k$ converge in the sense of Hausdorff to a geodesic lamination $\mathcal L$; it contains the support of $\beta$.

We fix a point $p_0$ in a gap of $\mathcal L$, at the distance $d_0>0$ from $\mathcal L$, and a trivalent train track $\tau$ as in Lemma~\ref{lem:traintrack}(a) that carries $\mathcal L$, and hence $\beta$ and $\beta_k$ for large $k$. Its ties form a neighbourhood $U(\tau)$ of $\mathcal L$ inside the $d_0/2$-neighbourhood of $\mathcal L$ and disjoint from a neighbourhood of the boundary curves.

We take $U(\tau)$ to be the union of finitely many \emph{rectangles} $R_e$, one for each edge $e$ of $\tau$, each foliated by ties. The two \emph{horizontal sides} of a rectangle are piecewise geodesic and lie in the boundary of $U(\tau)$, and two rectangles meet only along subarcs of their end ties: at a switch the end tie of the large branch is the union of the end ties of the two small branches, which meet at the \emph{cusp point}. By compactness a geodesic arc of length at most $1$ meets at most $C$ lifts of rectangles, each in at most $C$ subarcs. We write $\tau$, $U(\tau)$ and so on also for the lifts to the universal cover. We put
\[
s_k=\max_e|\beta_k(e)-\beta(e)|,
\]
where $e$ runs over the edges of $\tau$ and $\beta(e)$ is the weight of $e$. A measured lamination carried by $\tau$ is determined by its edge weights, so $s_k=0$ if and only if $\beta_k=\beta$.

In this section the constants $C$ and $c$ depend only on $\tau$, $m$, $p_0$ and a bound for the masses of $\beta$ and $\beta_k$ on ties.

For a geodesic $L$ of $\mathbb H^2_m$ let $L^l$ and $L^r$ be its images under the left and the right earthquake along $\beta$, normalized at $p_0$, and
\[
\mathsf R_L=(\mathsf X_{L^l},-\mathsf X_{L^r})\in\so .
\]
This is the unit infinitesimal bending about the spacelike geodesic $\mathrm{Pl}_\beta(L)$ of $\AdS$: for $p\in L$ we have $\mathrm{Pl}_\beta(p)=E^l\iota_pE^{r\,-1}$ with $E^{l,r}=E^{l,r}_\beta(p_0,p)$, and $\iota_p\exp(w\mathsf X_L)\iota_p=\exp(-w\mathsf X_L)$ gives $\mathsf R_L\mathrm{Pl}_\beta(p)=0$. So $\mathsf R_L$ vanishes on $\mathrm{Pl}_\beta(L)$, and at the other points of the plane of a face that contains $\mathrm{Pl}_\beta(L)$ the vector $\mathsf R_L\,y$ is normal to the plane.

\begin{theorem}\label{thm:bend}
Suppose that there are $\psi_k\in\PSL$ and $\eps_k>0$, $\eps_k\to0$, with
\[
|\psi_k\rho^l_{\beta_k}(\gamma)\psi_k^{-1}-\rho^l_\beta(\gamma)|\le C\eps_k
\]
for $\gamma$ in a fixed finite generating set of $\Gamma_\Sigma$, and suppose the same for the right earthquakes with elements $\psi'_k$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $s_k=O(\eps_k)$, $|\psi_k-1|=O(\eps_k)$ and $|\psi'_k-1|=O(\eps_k)$.
\item For a subsequence, $(\beta_k(\mathsf p)-\beta(\mathsf p))/\eps_k$ converges to a number $\mathfrak a(\mathsf p)$ for every finite edge path $\mathsf p$ of $\tau$, where $\beta(\mathsf p)$ is the mass of the leaves that follow $\mathsf p$. The function $\mathfrak a$ is finitely additive, $|\mathfrak a(\mathsf p)|\le Cn$ for a path of $n$ edges, $\mathfrak a(\mathsf p)=0$ unless $\mathsf p$ is followed by leaves of $\mathcal L$, and $\mathfrak a(\mathsf p)\ge0$ if $\mathsf p$ is not followed by leaves of the support of $\beta$. We call $\mathfrak a$ the \emph{transverse cocycle}; it may be zero. If $\beta=0$, then $\mathfrak a\ge0$ is a transverse measure on $\mathcal L$.
\item For a subsequence, $(\mathrm{Pl}_{\beta_k}-\mathrm{Pl}_\beta)/\eps_k$ converges uniformly on compact subsets of $\mathbb H^2_m$, points on leaves included, to the continuous extension of $q\mapsto A(q)\mathrm{Pl}_\beta(q)$ from the gaps of $\mathcal L$. Here $A$ is a map from the set of gaps of $\mathcal L$ to $\so$ with $A(p_0)=0$ and
\begin{equation}\label{eq:Aint}
A(q)-A(q')=\int_\omega\mathsf R_L\,d\mathfrak a(L)
\end{equation}
for every arc $\omega$ from $q'$ to $q$ with end points in gaps, where the integral is defined in Section~\ref{sec:PB}. Moreover
\[
A(\gamma q)=\mathsf c(\gamma)+\Ad(\theta_\beta(\gamma))A(q),\qquad\mathsf c(\gamma)=\lim_k\bigl(\theta_{\beta_k}(\gamma)-\theta_\beta(\gamma)\bigr)\theta_\beta(\gamma)^{-1}/\eps_k,
\]
for $\gamma\in\Gamma_\Sigma$, where $\mathsf c$ is a cocycle, in general not a coboundary.
\item The pairing bound of Proposition~\ref{prop:PB} holds for $\mathfrak a$.
\end{enumerate}
\end{theorem}

The proof occupies Sections~\ref{sec:comb} to~\ref{sec:proofbend}. The pleated maps are those of~\eqref{eq:pleat}. We first treat the left earthquakes; the right ones are the same construction with $\mathsf X_L$ replaced by $-\mathsf X_L$.

\subsection{Combinatorial facts}\label{sec:comb}
An edge path is \emph{centred of depth $r$} at a lifted edge $e$ if it has $r$ edges on each side of $e$; such a path is a \emph{word of depth $r$}, and $\mathcal W_r$ is the finite set of all of them. For a lamination $\beta^1$ carried by $\tau$ let $\mathcal W_r(\beta^1)$ be the set of the words of depth $r$ that are followed by leaves of $\beta^1$, and $\beta^1(\mathsf p)$ the mass of the leaves that follow $\mathsf p$. The tie $\mathsf k_e$ of $e$ is oriented, and both of its ends lie in complementary regions of $U(\tau)$, hence in gaps of every carried lamination. Let $l_{\min}>0$ and $l_{\max}$ be a lower and an upper bound for the length of the passage of a carried geodesic through a rectangle. For a carried geodesic $L$ let $\mathbf p(L)$ be its bi-infinite train path.

\emph{(a)} For measured laminations $\beta^1,\beta^2$ carried by $\tau$ and a path $\mathsf p$ of $n$ edges, $|\beta^1(\mathsf p)-\beta^2(\mathsf p)|\le Cn\max_e|\beta^1(e)-\beta^2(e)|$. More generally, the mass of the set of the leaves that follow words of $\mathcal W_n$ that are not larger than a given word, in the order of Section~\ref{sec:order}, is $Cn$-Lipschitz in the edge weights.

\begin{proof}
We follow a leaf by its cumulative mass $u$ in the first edge. At each switch the leaf goes to one side or the other according to whether $u$ is below or above a linear form in the weights with coefficients $0$ and $\pm1$, and $u$ is shifted by such a form. So $\beta^1(\mathsf p)=\max(0,\min_iR_i-\max_jL_j)$ with linear forms $R_i$, $L_j$ of norm at most $Cn$, and this is $Cn$-Lipschitz in the weights. For the second statement we fix the word and process the thresholds $\theta_i$ of its turns, which are linear forms of norm at most $Cn$, in the order of Definition~\ref{def:order}, where at each depth the forward turn comes first. The leaves that follow the word up to a given step form an interval $[l_i,r_i]$ of values of $u$. A turn to the upper side replaces it by $[\min(r_i,\max(l_i,\theta_i)),r_i]$, a turn to the lower side by $[l_i,\max(l_i,\min(r_i,\theta_i))]$, and an interval that has become a point stays unchanged. By Lemma~\ref{lem:order}(b) the leaves in question are those with $u$ below the last upper end. Minimum and maximum preserve Lipschitz constants, so this value is $Cn$-Lipschitz in the weights.
\end{proof}

\emph{(b)} For each $r$ at most $C$ words of $\mathcal W_r(\beta^1)$ have two or more extensions in $\mathcal W_{r+1}(\beta^1)$; hence $\#\mathcal W_r(\beta^1)\le C(1+r)$.

\begin{proof}
Let $\mathsf p,\mathsf p'$ be different paths of the same length that end at the same lifted switch, both followed by leaves of $\beta^1$ that branch both ways there. Going backwards from the switch, $\mathsf p$ and $\mathsf p'$ separate, say with $\mathsf p$ on the left. Then the leaf that follows $\mathsf p$ and turns right crosses the leaf that follows $\mathsf p'$ and turns left. So there is at most one branching path for each length and each oriented switch. We apply this at both ends of centred paths.
\end{proof}

\emph{(c)} Two geodesics $L,L'$ carried by $\tau$ that follow the same edges $e_{-a},\dots,e_b$ satisfy $|\mathsf X_L-\mathsf X_{L'}|\le Ce^{-c\min(a,b)}$ in the frame of a point of $\mathsf k_{e_0}$, and they are $Ce^{-c\min(a,b)}$-close on $\mathsf k_{e_0}$. Indeed, carried geodesics are uniform quasi-geodesics, and $\tau$ is compact.

\emph{Divergence data and linking.} Let $L,L'$ be carried geodesics that meet $\mathsf k_e$ and have different train paths. Their \emph{divergence data} are $(a,b)$, $a,b\in\{0,1,\dots\}\cup\{\infty\}$, such that $\mathbf p(L)$ and $\mathbf p(L')$ agree on $e_{-a},\dots,e_b$ and differ at $e_{-a-1}$ if $a<\infty$ and at $e_{b+1}$ if $b<\infty$. At a finite divergence the two paths take the two small branches of a switch that is entered from its large side, and $L'$ turns \emph{lower} or \emph{upper} relative to $L$, for the orientation of $\mathsf k_e$ carried along the strip of the common edges. We say that $L$ and $L'$ are \emph{linked} if $a,b<\infty$ and $L'$ turns to opposite sides at the two divergences. Two words of depth $r$ are linked if they differ at both ends within the depth $r$ and turn to opposite sides there.

\emph{(d)} (i) Two distinct carried geodesics cross if and only if they are linked, and then exactly once; two words that are followed by leaves of one geodesic lamination are not linked. (ii) If carried geodesics $L$, $L'$ follow the same edges $e_0,\dots,e_b$ and cross at a point $z$ of $L$ on the backward side of $\mathsf k_e$, then their distance on $\mathsf k_e$ is at most $Ce^{-l_{\min}b}$; the same holds with backward and forward exchanged.

\begin{proof}
(i) Carried geodesics are uniform quasi-geodesics that follow their train paths, and the lift of $\tau$ has no bigons. (ii) Let $s_0$ be the arc length along $L$ from $z$ to $\mathsf k_e$ and $\vartheta$ the angle at $z$. At the arc length $s$ from $z$ the distance from $L$ to $L'$ is $\operatorname{arsinh}(\sin\vartheta\sinh s)$. The geodesics lie in the same rectangles, hence within the distance $D_\tau$, a bound for the lengths of the ties, up to the arc length $s_0+l_{\min}b$ from $z$. So $\sin\vartheta\le\sinh(D_\tau)/\sinh(s_0+l_{\min}b)$, and at $\mathsf k_e$ the distance is at most $C\sinh(s_0)/\sinh(s_0+l_{\min}b)\le Ce^{-l_{\min}b}$.
\end{proof}

\emph{(e) Tie families and tie paths.} A \emph{tie path} from $q'$ to $q$, points in gaps of $\mathcal L$ or outside $U(\tau)$, is a finite concatenation of segments of ties whose end points lie in gaps of $\mathcal L$ or outside $U(\tau)$, consecutive segments being joined by paths inside gaps of $\mathcal L$. For every geodesic lamination carried by $\tau$ and every one of its leaves, the algebraic number of crossings of a tie path with the leaf, with signs given by the direction of travel, is $1$ or $0$ according to whether the leaf separates $q'$ from $q$ or not, since the leaf is a properly embedded line and the joining paths do not meet it; for $k\ge k(\text{path})$ the joining paths, which are compact subsets of open gaps of $\mathcal L$, meet no leaf of $\beta_k$ either.

(i) \emph{Families.} The leaves of $\mathcal L$ that cross a geodesic arc $\omega$ of length at most $l$ with end points in gaps split into at most $C(1+l)$ consecutive families, in the order along $\omega$, each of which consists of the leaves that cross a subarc of one tie. The corresponding subarcs, joined in order by paths inside the gaps of $\omega$ that separate consecutive families, form a tie path from one end of $\omega$ to the other.

(ii) \emph{Tie paths with shallow junctions.} If $q'$ and $q$ lie in gaps of $\mathcal L$ with $d(q',q)\le l$, there is a tie path from $q'$ to $q$ that consists of a segment of the tie through $q'$ from $q'$ to an end of this tie (absent if $q'$ is outside $U(\tau)$), of at most $C(1+l)$ full ties, and of a segment of the tie through $q$ from an end of this tie to $q$ (absent if $q$ is outside $U(\tau)$). All its intermediate junctions lie outside $U(\tau)$.

\begin{proof}
(i) The arc $\omega$ meets at most $C(1+l)$ rectangles, each in at most $C$ subarcs, and crosses no leaf outside $U(\tau)$. In a rectangle $R$ the plaques of $\mathcal L$ are arcs that join the two end ties, ordered along every tie in the same way. A subarc of $\omega$ in $R$ crosses each plaque at most once, so it crosses exactly the plaques that separate its end points in $R$, that is, those that cross the subarc of a tie of $R$ between the levels of its end points. The subdivision points may lie on leaves; since $\mathcal L$ has measure zero on $\omega$ (Lemma~\ref{lem:traintrack}(b)), they can be moved into gaps. A point on the end tie shared by a large branch and a small branch is moved slightly into the small branch, whose plaques near the point continue into the large one, so the modified pieces still cross tie families. Consecutive families meet in the gap that contains the subdivision point.

(ii) Let $Y_0$ be the complementary region of $U(\tau)$ at the end of the tie through $q'$ that is reached from $q'$ by moving along the tie, towards its lower end, say, or the region that contains $q'$. We follow $\omega=[q',q]$ through the rectangles that it meets and keep track of the complementary region $Y$ below $\omega$. It changes only (1) when $\omega$ passes a switch from the large branch into the upper small branch, where the region below changes from the region below the large branch to the cusp region between the two small branches, both adjacent to the lower small branch, so that they are joined by a full tie of the lower small branch; (2) when $\omega$ passes a switch from a small branch into the large branch, symmetrically; (3) when $\omega$ leaves or enters $U(\tau)$ through a horizontal side, where the regions on the two sides of the rectangle are joined by a full tie of it. In each case we insert the full tie; between such events we move inside the closure of one complementary region, which is connected, and cross no leaf. At the end we move along the tie through $q$ from its lower end to $q$. The number of events is at most $C(1+l)$, and the path stays within the distance $C$ from $\omega$, since it runs along the horizontal sides of the rectangles met by $\omega$.
\end{proof}

Only algebraic crossings enter below: transverse masses of arcs are computed, with signs, along any tie path from one end to the other, and integrals over arcs are defined along a tie path (Proposition~\ref{prop:PB}). The order of the leaves along an arc is used only through the families of (i), in Lemma~\ref{lem:normalization}(b).

\subsection{The direction cocycle and the cut bound}\label{sec:cut}
By (a), $|\beta_k(\mathsf p)-\beta(\mathsf p)|\le Cns_k$ for a path of $n$ edges. If $s_k=0$ for infinitely many $k$, we pass to these $k$. Then $\beta_k=\beta$, and Theorem~\ref{thm:bend} holds with $\mathfrak a=0$ and $A=\mathsf c=0$, once $|\psi_k-1|=O(\eps_k)$ is shown, which is done in Section~\ref{sec:holonomy}. Otherwise $s_k>0$ for large $k$. A diagonal subsequence gives
\[
(\beta_k(\mathsf p)-\beta(\mathsf p))/s_k\to\mathfrak a_0(\mathsf p)
\]
for all of the countably many paths $\mathsf p$. The function $\mathfrak a_0$ is finitely additive, $|\mathfrak a_0(\mathsf p)|\le Cn$, and $\max_e|\mathfrak a_0(e)|=1$. If $\mathfrak a_0(\mathsf p)\ne0$, then $\mathsf p$ is followed by leaves of $\beta_k$ for infinitely many $k$ or by leaves of $\beta$, hence by a leaf of $\mathcal L$, by the compactness of the space of infinite carried paths and the Hausdorff convergence. If $\mathsf p$ is not followed by leaves of the support of $\beta$, then $\beta(\mathsf p)=0$ and $\mathfrak a_0(\mathsf p)\ge0$.

\emph{The depth of a gap.} The following notion is taken from~\cite[proof of Proposition~8]{Bon97}. Let $\mathfrak g$ be a gap of $\mathcal L$ that meets the tie $\mathsf k_e$. Its \emph{depth} $r(\mathfrak g)$ in this tie is the largest $r$ such that both sides $L_-,L_+$ of $\mathfrak g$ at $\mathsf k_e$ follow one word $\mathsf p^r$ of depth $r$; we put $r(\mathfrak g)=0$ if $\mathfrak g$ contains an end of $\mathsf k_e$. At the depth $r(\mathfrak g)+1$ the sides follow different words $\mathsf p'_-<\mathsf p'_+$, and $L_-$ is the top leaf of $\mathcal L$ in $\mathsf p'_-$, since leaves of $\mathcal L$ above $L_-$ in $\mathsf p'_-$ would lie in $\mathfrak g$.

\emph{The cut bound.} Let $\mathsf k_e^{\mathfrak g}$ be the part of $\mathsf k_e$ below $\mathfrak g$. For $k\ge k(\mathfrak g)$ the leaves of $\beta_k$ that meet $\mathsf k_e$ inside $\mathfrak g$ lie within the $Ce^{-cr}$-neighbourhoods of $L_\pm$ in which the leaves follow the words of $L_\pm$ to a depth $r\gg r(\mathfrak g)$, by the Hausdorff convergence. So, for $k\ge k(\mathfrak g)$, the leaves of $\beta$ and of $\beta_k$ below $\mathfrak g$ are exactly those that follow the words of $\mathcal W_{r(\mathfrak g)+1}$ that are not larger than $\mathsf p'_-$, in the order of Section~\ref{sec:order}. By (a),
\begin{equation}\label{eq:cut}
|(\beta_k-\beta)(\mathsf k_e^{\mathfrak g})|\le C(1+r(\mathfrak g))s_k\quad(k\ge k(\mathfrak g)),\qquad\text{hence}\quad|\mathfrak a_0(\mathsf k_e^{\mathfrak g})|\le C(1+r(\mathfrak g)).
\end{equation}
The constant does not depend on $\mathfrak g$; only $k(\mathfrak g)$ does, and only limits enter later. The factor $1+r(\mathfrak g)$ is the source of the end terms in the pairing bound.

\subsection{A total order and the first-order expansion on ties}\label{sec:order}
\emph{Carried orientation and turns.} We carry the orientation of $\mathsf k_e$ along a word $\mathsf p$ through the rectangles of $\mathsf p$; they form a strip, so the transport is unique. Let $v_+$ be the switch at the far end of $e_r$. If $\mathsf p$ enters $v_+$ through its large side, the two possible next edges are called \emph{lower} and \emph{upper} for the carried orientation; if it enters through a small side, there is one possible next edge, called \emph{forced}. The same applies at the switch $v_-$ at the far end of $e_{-r}$, traversed backwards. An extension $\mathsf p'\in\mathcal W_{r+1}$ of $\mathsf p$ is coded by its turns $(\sigma_+,\sigma_-)\in\{\mathrm{lo},\mathrm{up},\mathrm{fo}\}^2$, and we put $\mathrm{lo}<\mathrm{up}$.

\begin{definition}\label{def:order}
The order $<$ on $\mathcal W_r$ is defined by induction: $\mathcal W_0=\{e\}$, and for $\mathsf p_1\ne\mathsf p_2$ in $\mathcal W_{r+1}$, if their truncations to the depth $r$ differ, then $\mathsf p_1<\mathsf p_2$ if and only if the truncations compare so; if the truncations agree, then $\mathsf p_1<\mathsf p_2$ if and only if $(\sigma_+(\mathsf p_1),\sigma_-(\mathsf p_1))$ precedes $(\sigma_+(\mathsf p_2),\sigma_-(\mathsf p_2))$ lexicographically, with the forward turn first and $\mathrm{lo}<\mathrm{up}$ in both coordinates.
\end{definition}

\begin{lemma}\label{lem:order}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The relation $<$ is a total order on $\mathcal W_r$; the truncation $\mathcal W_{r+1}\to\mathcal W_r$ is monotone, and the extensions of a word form an interval.
\item For every geodesic lamination $\beta^1$ carried by $\tau$, in particular for $\mathcal L$, $\beta$ and $\beta_k$, the order $<$ on $\mathcal W_r(\beta^1)$ is the order along $\mathsf k_e$ of the corresponding sets of points of $\beta^1\cap\mathsf k_e$.
\item If $\mathsf p<\mathsf p'$ are words of depth $r$ that are not linked, and $L$, $L'$ are carried geodesics that follow them, then $L'\ge L-Ce^{-cr}$ on $\mathsf k_e$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) follows from the definition. (b) For $\mathsf p\in\mathcal W_r(\beta^1)$ let $I(\mathsf p)$ be the set of the points of $\beta^1\cap\mathsf k_e$ whose leaf follows $\mathsf p$. These sets are disjoint and convex: if $y_1<y_2<y_3$ are points of $\beta^1\cap\mathsf k_e$ with $y_1,y_3\in I(\mathsf p)$, the leaf through $y_2$ stays between those through $y_1$ and $y_3$ along the strip of $\mathsf p$. We use induction on $r$. If the truncations of $\mathsf p_1\neq\mathsf p_2$ differ, both orders compare the truncations. Otherwise both extend $\mathsf p$. The holonomy along the strip is increasing for the carried orientation, so there is a point $f$ of $I(\mathsf p)$ such that the leaves below $f$ turn lower at $v_+$ and those above $f$ turn upper, and a point $b$ with the same property at $v_-$. The extensions that occur, in the order along $\mathsf k_e$, are $(\mathrm{lo},\mathrm{lo})$, $(\mathrm{up},\mathrm{lo})$, $(\mathrm{up},\mathrm{up})$ if $f\le b$, and $(\mathrm{lo},\mathrm{lo})$, $(\mathrm{lo},\mathrm{up})$, $(\mathrm{up},\mathrm{up})$ if $b\le f$; some of them may be absent, and at a forced end only one coordinate varies. Each list is increasing in the product order, hence lexicographically. (c) The word $\mathsf p'$ turns upper relative to $\mathsf p$ at every divergence within the depth $r$. If they differ at both ends and $L'$ were below $L$ on $\mathsf k_e$, then $L'$ would cross $L$ on both sides of $\mathsf k_e$, which is impossible by (d)(i). If they differ at one end only, say the forward one, and $L'$ were below $L$ at the distance $\delta'$, then $L'$ would cross $L$ on the forward side, and (d)(ii) gives $\delta'\le Ce^{-l_{\min}r}$.
\end{proof}

For every word $\mathsf p$ that is followed by some carried geodesic we fix once and for all a representative $L_{\mathsf p}$ that follows it, in $\mathcal L$ if $\mathsf p$ is followed by $\mathcal L$. For finitely additive $w\ge0$ on words let
\[
\mathcal P_r(w)=\prod_{\mathsf p\in\mathcal W_r}\exp\bigl(w(\mathsf p)\mathsf X_{L_{\mathsf p}}\bigr),
\]
the product being taken in the order $<$. For $w=\beta$ and $w=\beta_k$ only the words of $\mathcal W_r(w)$ contribute, in their order along the tie (Lemma~\ref{lem:order}(b)), and by (c) we have $|\mathcal P_r(w)-E_w(\mathsf k_e)|\le Ce^{-cr}$, uniformly in $k$, where $E_w(\mathsf k_e)$ is the earthquake cocycle between the two ends of the tie.

\begin{lemma}\label{lem:onedepth}
$|(\mathcal P_{r+1}-\mathcal P_r)(\beta_k)-(\mathcal P_{r+1}-\mathcal P_r)(\beta)|\le Cs_k(1+r)^2e^{-cr}$.
\end{lemma}
\begin{proof}
Let $\delta_k=\beta_k-\beta$ and $w^t=\beta+t\delta_k$, $0\le t\le1$; then $w^t$ is finitely additive and non-negative. For a word $\mathsf p$ of depth $r$ with the extensions $\mathsf p_1,\mathsf p_2,\dots$, which are consecutive by Lemma~\ref{lem:order}(a), let
\[
\mathcal G_{\mathsf p}(w)=\prod_i\exp\bigl(w(\mathsf p_i)\mathsf X_{L_{\mathsf p_i}}\bigr)-\exp\bigl(w(\mathsf p)\mathsf X_{L_{\mathsf p}}\bigr).
\]
Telescoping block by block,
\[
\mathcal P_{r+1}(w)-\mathcal P_r(w)=\sum_{\mathsf p}\mathrm{Pre}_{\mathsf p}(w)\,\mathcal G_{\mathsf p}(w)\,\mathrm{Post}_{\mathsf p}(w),
\]
where $\mathrm{Pre}_{\mathsf p}$ is the product of the refined blocks before $\mathsf p$ and $\mathrm{Post}_{\mathsf p}$ that of the unrefined blocks after $\mathsf p$; both are bounded, with their inverses, in terms of the bound for the masses. By (c) and $\sum_iw(\mathsf p_i)=w(\mathsf p)$ we have $|\mathcal G_{\mathsf p}|\le Cw(\mathsf p)e^{-cr}$, so $\sum_{\mathsf p}|\mathcal G_{\mathsf p}|\le Ce^{-cr}$, and $|d\mathcal G_{\mathsf p}/dt|\le Ce^{-cr}\sum_i|\delta_k(\mathsf p_i)|$. By (a) and (b), $D_r:=\sum|\delta_k|$ over the words of depth $r+1$ is at most $C(1+r)^2s_k$: at most $C(1+r)$ words of each of $\mathcal W_{r+1}(\beta)$ and $\mathcal W_{r+1}(\beta_k)$ carry weight, two partitions of $\mathsf k_e$ into $a'$ and $b'$ intervals have a common refinement with at most $a'+b'-1$ pieces, and each word has $|\delta_k|\le C(1+r)s_k$. This bounds $|d\,\mathrm{Pre}/dt|$ and $|d\,\mathrm{Post}/dt|$ by $C(1+r)^2s_k$. Hence $|\frac d{dt}(\mathcal P_{r+1}-\mathcal P_r)(w^t)|\le C(1+r)^2s_ke^{-cr}$, and we integrate over $t$.
\end{proof}

\emph{Consequences.} For fixed $R$ we have $|\mathcal P_R(\beta_k)-\mathcal P_R(\beta)|\le C(1+R)^2s_k$, since $\mathcal P_R$ is Lipschitz in the finitely many weights, of which at most $C(1+R)$ are not zero. Summing Lemma~\ref{lem:onedepth} from $R$ on, we obtain
\begin{equation}\label{eq:tieexp}
|E_{\beta_k}-E_\beta|(\mathsf k_e)\le Cs_k,\qquad\lim_k\frac{(E_{\beta_k}-E_\beta)(\mathsf k_e)}{s_k}=\lim_RD\mathcal P_R(\beta)\cdot\mathfrak a_0,
\end{equation}
where the limit exists because for fixed $R$ the map $\mathcal P_R$ is a smooth function of finitely many weights and the error is $O((1+R)^2e^{-cR})$ uniformly in $k$.

\emph{Cuts.} For the part $\mathsf k_e^{\mathfrak g}$ of a tie below a gap $\mathfrak g$ of $\mathcal L$ and $k\ge k(\mathfrak g)$ we telescope from the depth $0$ with the cut described in Section~\ref{sec:cut}: for the depths above $r(\mathfrak g)$ we use the words of depth $r(\mathfrak g)+1$ that are not larger than $\mathsf p'_-$, and for the depths $r\le r(\mathfrak g)$ the word $\mathsf p^r$ that contains $\mathfrak g$, whose factor is $\exp(w(\text{part of $\mathsf p^r$ below $\mathfrak g$})\mathsf X_{L})$. The first factor has the error $C(1+r(\mathfrak g))s_k$ by~\eqref{eq:cut}, and the later factors give $C(1+r)^2e^{-cr}s_k+C(1+r(\mathfrak g))e^{-cr}s_k$. Summing, we get $|E_{\beta_k}-E_\beta|(\mathsf k_e^{\mathfrak g})\le C(1+r(\mathfrak g))s_k$ for $k\ge k(\mathfrak g)$. Points $q'$, $q$ in gaps at a distance at most $1$ are joined by a tie path as in (e)(ii): two partial ties below or above the end gaps $\mathfrak g'$, $\mathfrak g$ in the ties through $q'$ and $q$, and at most $C$ full ties, where the junctions lie outside $U(\tau)$ and hence in common gaps of $\beta$ and $\beta_k$. The cocycle $E_{\beta^1}(q',q)$ is the ordered product of the factors of the pieces, inverted for pieces traversed against their orientation, because the factor of a leaf that is crossed twice in opposite directions cancels. So for $k\ge k(q',q)$,
\[
|E_{\beta_k}(q',q)-E_\beta(q',q)|\le C(1+r(\mathfrak g)+r(\mathfrak g'))s_k .
\]

\emph{The form of the limit.} Let $B^0_k(q)=E_{\beta_k}(p_0,q)E_\beta(p_0,q)^{-1}$ for $q$ in a gap, and $A^0=\lim(B^0_k-1)/s_k$, which exists by~\eqref{eq:tieexp} and the version for cuts; $A^0(p_0)=0$. In $D\mathcal P_R(\beta)\cdot\mathfrak a_0$ the factor in front of the word $\mathsf p$ is $E_\beta$ up to the mass of $\mathsf p$ on its left; this moves $L_{\mathsf p}$ by $O(e^{-cR})$ and conjugates $\mathsf X_{L_{\mathsf p}}$ into $\mathsf X_{\hat L_{\mathsf p}}$, where $\hat L$ is the image of $L$ under the earthquake. Summing with (a) and (b), we obtain
\[
A^0(q)-A^0(q')=\lim_R\sum_{\mathsf p}\mathfrak a_0(\mathsf p)\,\mathsf X_{\hat L_{\mathsf p}}=:\int\mathsf X_{\hat L}\,d\mathfrak a_0(L).
\]
The images $\hat L$ form a geodesic lamination that is carried by a train track isotopic to $\tau$, so (c) and (d) hold for them.

\subsection{The pleated maps converge uniformly}
\begin{proposition}\label{prop:pleatconv}
The quotients $(\mathrm{Pl}_{\beta_k}-\mathrm{Pl}_\beta)/s_k$ converge uniformly on compact subsets of $\mathbb H^2_m$, points on leaves included. The limit is the continuous extension of $q\mapsto A^0(q)\mathrm{Pl}_\beta(q)$ from the gaps of $\mathcal L$, where $A^0$ acts by its left and right components and the right component is built with $-\mathsf X$.
\end{proposition}
\begin{proof}
\emph{Reduction to one tie.} We have $\mathrm{Pl}_{\beta^1}(p)=E^l_{\beta^1}(p_0,q_e)\,B_{\beta^1}(p)\,E^r_{\beta^1}(p_0,q_e)^{-1}$, where
\[
B_{\beta^1}(p)=E^l_{\beta^1}(q_e,p)\,\iota_p\,E^r_{\beta^1}(q_e,p)^{-1}
\]
is the bending of $\iota_p$ by the leaves of $\beta^1$ that cross $\mathsf k_e$ below $p$, in their order along $\mathsf k_e$, and $q_e$ is the lower end of $\mathsf k_e$. Leaves through $p$ act trivially, because $\mathsf R^0_L\iota_p=0$ for $p\in L$. By compactness, equivariance and~\eqref{eq:tieexp} for the full ties that are met before $\mathsf k_e$, it suffices to treat $B_{\beta^1}(p)$ uniformly for $p\in\mathsf k_e$. We write $\exp(w\mathsf R^0_L)$ for the bending of angle $w$ about $\iota(L)$, with the left factor $\exp(w\mathsf X_L)$ and the right factor $\exp(-w\mathsf X_L)$. For a word $\mathsf p$ let $\mathbf 1_{\mathsf p}(p)=1$ if $L_{\mathsf p}$ meets $\mathsf k_e$ at or below $p$ and $\mathbf 1_{\mathsf p}(p)=0$ otherwise, and
\[
\mathcal Q_r(w;p)=\Bigl[\prod_{\mathsf p\in\mathcal W_r}\exp\bigl(\mathbf 1_{\mathsf p}(p)w(\mathsf p)\mathsf R^0_{L_{\mathsf p}}\bigr)\Bigr]\iota_p ,
\]
the product in the order $<$, acting on $\iota_p$.

\emph{Step 1: one lamination.} For $\beta^1=\beta$ or $\beta^1=\beta_k$ we have $|\mathcal Q_r(\beta^1;p)-B_{\beta^1}(p)|\le Ce^{-cr}$. We call a word $\mathsf p\in\mathcal W_r(\beta^1)$ \emph{near $p$} if some leaf of $\beta^1$ that follows $\mathsf p$ lies on the other side of $p$ than $L_{\mathsf p}$. These leaves and $L_{\mathsf p}$ follow $\mathsf p$, so they are $Ce^{-cr}$-close by (c), and every leaf of a word near $p$ lies within $Ce^{-cr}$ of $p$. Going through $\mathcal W_r(\beta^1)$ in the order $<$, which is the order of $\beta^1$ along the tie (Lemma~\ref{lem:order}(b)), the pattern of the values $\mathbf 1_{\mathsf p}(p)$ consists of an initial block of words that lie entirely below $p$, which are not near $p$ and have $\mathbf 1_{\mathsf p}(p)=1$, a middle block that starts and ends with words near $p$, every word of which is within $Ce^{-cr}$ of $p$, and a final block of words entirely above $p$, with $\mathbf 1_{\mathsf p}(p)=0$. In both $B_{\beta^1}(p)$ and $\mathcal Q_r(\beta^1;p)$ the factors of the middle block act on $\iota_p$ first; they are bendings about geodesics within $Ce^{-cr}$ of $p$, so they move $\iota_p$ by at most $C\,(\text{mass})\,e^{-cr}$. For each word of the initial block the ordered product of the bendings of its leaves differs from $\exp(\beta^1(\mathsf p)\mathsf R^0_{L_{\mathsf p}})$ by at most $C\beta^1(\mathsf p)e^{-cr}$.

\emph{Step 2: linking.} Let $l$ be a leaf of $\mathcal L$ that meets $\mathsf k_e$, and $a,b\ge0$ such that along $\mathbf p(l)$ the switches at the far ends of $e_{-a}$ and $e_b$ are entered from their large sides and the branches not taken by $\mathbf p(l)$ lie on opposite sides of $l$. Let $\mathsf p_{a,b}(l)$ be the edge path that consists of the branch not taken at the backward switch, the edges of $\mathbf p(l)$ on $[-a,b]$, and the branch not taken at the forward switch. Then every carried geodesic that is linked with $l$ with the divergence data $(a,b)$ follows $\mathsf p_{a,b}(l)$; $\beta(\mathsf p_{a,b}(l))=0$; and $\beta_k(\mathsf p_{a,b}(l))\le C(a+b+3)s_k$. In terms of words: if $\mathsf p\in\mathcal W_r(\beta)$ and $\mathsf p'\in\mathcal W_r(\beta_k)$ are linked, then $\beta_k(\mathsf p)=\beta(\mathsf p')=0$ and $\beta(\mathsf p),\beta_k(\mathsf p')\le C(2r+1)s_k$. Indeed, a leaf of the support of $\beta$ that follows $\mathsf p_{a,b}(l)$ would be linked with $l$, hence it would cross $l$ by (d)(i); but the support of $\beta$ is contained in $\mathcal L$, which contains $l$. The bound follows from (a). For words: if $\beta_k(\mathsf p)>0$, then $\mathsf p$ and $\mathsf p'$ would be linked words that are both followed by $\beta_k$, against (d)(i); similarly $\beta(\mathsf p')=0$, and the bounds follow from (a) and $\beta_k(\mathsf p)=0$, $\beta(\mathsf p')=0$.

\emph{Step 3: one depth.} Uniformly for $p\in\mathsf k_e$,
\[
|(\mathcal Q_{r+1}-\mathcal Q_r)(\beta_k;p)-(\mathcal Q_{r+1}-\mathcal Q_r)(\beta;p)|\le Cs_k(1+r)^3e^{-cr}+Cs_k^2(1+r)^5 .
\]
Let $\delta_k=\beta_k-\beta$, $w^t=\beta+t\delta_k$, and $D_r$ as in the proof of Lemma~\ref{lem:onedepth}, so $D_r\le C(1+r)^2s_k$. By Lemma~\ref{lem:order}(a), $\mathcal Q_{r+1}-\mathcal Q_r=\sum_{\mathsf p}\mathrm{Pre}_{\mathsf p}\,\tilde{\mathcal G}_{\mathsf p}\,\mathrm{Post}_{\mathsf p}\,\iota_p$ with
\[
\tilde{\mathcal G}_{\mathsf p}=\Bigl[\prod_i\exp\bigl(\mathbf 1_{\mathsf p_i}w(\mathsf p_i)\mathsf R^0_{L_{\mathsf p_i}}\bigr)\Bigr]-\exp\bigl(\mathbf 1_{\mathsf p}w(\mathsf p)\mathsf R^0_{L_{\mathsf p}}\bigr),
\]
where $\mathsf p_i$ are the extensions of $\mathsf p$, $\mathrm{Pre}_{\mathsf p}$ is the product of the refined factors before $\mathsf p$ and $\mathrm{Post}_{\mathsf p}$ that of the unrefined factors after $\mathsf p$; all partial products and their inverses are bounded.
\begin{itemize}
\item[(B1)] Suppose that $\mathbf 1_{\mathsf p_i}=\mathbf 1_{\mathsf p}$ for all $i$. Then $\tilde{\mathcal G}_{\mathsf p}=0$, or $|\tilde{\mathcal G}_{\mathsf p}|\le Cw(\mathsf p)e^{-cr}$ and $|\partial\tilde{\mathcal G}_{\mathsf p}/\partial w(\mathsf p_i)|\le Ce^{-cr}$, as in Lemma~\ref{lem:onedepth}. The $t$-derivative of the term is at most $Ce^{-cr}(w(\mathsf p)D_r+\sum_i|\delta_k(\mathsf p_i)|)$.
\item[(B2)] Otherwise the representatives of $\mathsf p$ and of its extensions lie on both sides of $p$ and follow $\mathsf p$, so they lie within $Ce^{-cr}$ of $p$. Let $\mathsf p'>\mathsf p$ be a word of depth $r$ with $\mathbf 1_{\mathsf p'}=1$ and positive weight. If $\mathsf p'$ is not linked with $\mathsf p$, Lemma~\ref{lem:order}(c) gives $L_{\mathsf p'}\ge L_{\mathsf p}-Ce^{-cr}$, and $L_{\mathsf p'}\le p$, so $L_{\mathsf p'}$ lies within $Ce^{-cr}$ of $p$. If $\mathsf p'$ is linked with $\mathsf p$, both are light by Step~2: $w^t\le C(1+r)s_k$ on both, for all $t$. A bending of weight $w$ about a geodesic within the distance $\eta'$ of $p$ moves $\iota_p$ by at most $Cw\eta'$. Hence $|\mathrm{Post}_{\mathsf p}\iota_p-\iota_p|\le Ce^{-cr}+C(1+r)^2s_k$ and $|\tilde{\mathcal G}_{\mathsf p}\mathrm{Post}_{\mathsf p}\iota_p|\le Cw(\mathsf p)(e^{-cr}+(1+r)^2s_k)$. For the $t$-derivative: $\mathrm{Pre}_{\mathsf p}$ contributes at most $CD_rw(\mathsf p)(e^{-cr}+(1+r)^2s_k)$; $\tilde{\mathcal G}_{\mathsf p}$ contributes at most $C(|\delta_k(\mathsf p)|+\sum_i|\delta_k(\mathsf p_i)|)(e^{-cr}+(1+r)^2s_k)$; $\mathrm{Post}_{\mathsf p}\iota_p$ contributes, through the near factors, at most $CD_rw(\mathsf p)(e^{-cr}+(1+r)^2s_k)$, and through the light linked factors, which exist only when $\mathsf p$ is light, at most $Cw(\mathsf p)D_r\le C(1+r)s_kD_r$. There are at most $C(1+r)$ words of type (B2).
\end{itemize}
Summing over $\mathsf p$ and integrating over $t$ gives the claim.

\emph{Step 4: conclusion.} Let $r_k=\lceil K_0\log(1/s_k)\rceil$ with $cK_0\ge2$. For $R\le r_k$, Steps~1 and~3 give, uniformly for $p\in\mathsf k_e$,
\[
B_{\beta_k}(p)-B_\beta(p)=\mathcal Q_R(\beta_k;p)-\mathcal Q_R(\beta;p)+O\Bigl(s_k\sum_{r\ge R}(1+r)^3e^{-cr}\Bigr)+O(s_k^2r_k^6)+O(s_k^2).
\]
For fixed $R$, $\mathcal Q_R(w;p)$ is a smooth function of the finitely many weights for each of the finitely many patterns $(\mathbf 1_{\mathsf p}(p))$, and continuous in $p$ within a pattern; so $(\mathcal Q_R(\beta_k;p)-\mathcal Q_R(\beta;p))/s_k$ converges uniformly in $p$. Hence $(B_{\beta_k}-B_\beta)/s_k$ is uniformly Cauchy on $\mathsf k_e$, and with~\eqref{eq:tieexp} the quotients $(\mathrm{Pl}_{\beta_k}-\mathrm{Pl}_\beta)/s_k$ converge uniformly on compact sets. The quotients are continuous, so the limit is continuous. For $p$ in a gap of $\mathcal L$ and large $k$, $p$ lies in a gap of $\beta_k$ and $\mathrm{Pl}_{\beta_k}(p)=B^0_k(p)\mathrm{Pl}_\beta(p)$, acting by both factors, with $B^0_k(p)=1+s_kA^0(p)+o(s_k)$; so the limit is $A^0(p)\mathrm{Pl}_\beta(p)$.
\end{proof}

\subsection{The pairing bound}\label{sec:PB}
\begin{proposition}\label{prop:PB}
Let $l_0>0$. There are constants $C=C(l_0)$ and $C_3$, depending also on $\tau$, with the following property. Let $\omega$ be an arc of length at most $l_0$ in $\mathbb H^2_m$ whose end points lie in gaps $\mathfrak g_1$, $\mathfrak g_2$ of $\mathcal L$, and $\mathcal T$ a tie path from one end to the other as in Section~\ref{sec:comb}(e)(ii). Let $f$ be a function on the carried geodesics that meet the $C_3$-neighbourhood $U_3$ of $\omega$, which contains $\mathcal T$, with $|f|\le\bar f\le1$ and $|f(L)-f(L')|\le d_H(L\cap U_3,L'\cap U_3)$. Let $r(\mathfrak g_i)$ be the depth of $\mathfrak g_i$ in the tie through the corresponding end, and $r(\mathfrak g_i)=0$ if this end lies outside $U(\tau)$. Define $\int_\omega f\,d\mathfrak a_0$ as the signed sum, over the tie segments of $\mathcal T$, of the limits over $r$ of the sums over words as in Section~\ref{sec:order}. Then
\begin{equation}\label{eq:PB}
\Bigl|\int_\omega f\,d\mathfrak a_0\Bigr|\le C\bigl(\bar f\log^2(2/\bar f)+\bar f\bigr)+C\sum_{i=1,2}|f(L_i)|\,(1+r(\mathfrak g_i)),
\end{equation}
where $L_i$ is a side of $\mathfrak g_i$ at the tie through the corresponding end.
\end{proposition}
\begin{proof}
(a) \emph{Full ties.} We have
\[
\int f\,d\mathfrak a_0=f(L_0)\mathfrak a_0(e)+\sum_r\sum_{\mathsf p}\sum_{\mathsf p'}\bigl(f(L_{\mathsf p'})-f(L_{\mathsf p})\bigr)\mathfrak a_0(\mathsf p'),
\]
where $\mathsf p'$ runs over the extensions of $\mathsf p$ and $L_0$ is the representative of the edge. Representatives are kept when the extension is unique, so only branching words of $\mathcal L$ contribute: at most $C$ at each depth by (b), each with at most $9$ extensions, and each term is at most $C(1+r)\min(2\bar f,Ce^{-cr})$. Splitting the sum at $r=c^{-1}\log(1/\bar f)$, the total is at most $C\bar f\log^2(2/\bar f)+C\bar f$.

(b) \emph{The part $\zeta$ of a tie below a gap $\mathfrak g$.} For $r\le r(\mathfrak g)$ let $\mathsf p^r$ be the word that contains both sides of $\mathfrak g$, and use one side $L$ of $\mathfrak g$ as its representative for all $r\le r(\mathfrak g)$. Then
\[
\int_\zeta f\,d\mathfrak a_0=f(L)\mathfrak a_0(\zeta)+\sum_r\sum_{\mathsf p}\sum_{\mathsf p'}\mathfrak a_0(\mathsf p'\cap\zeta)\bigl(f(L_{\mathsf p'})-f(L_{\mathsf p})\bigr),
\]
with $\mathsf p$ over the words of depth $r$ that meet $\zeta$ and $\mathsf p'$ over their extensions that meet $\zeta$; a representative is kept when the extension is unique or contains the cut. Terms that are not zero come only from branching words, at most $C$ at each depth, each at most $C(1+r)\min(2\bar f,Ce^{-cr})$, since $|\mathfrak a_0(\mathsf p')|\le C(1+r)$ for the words $\mathsf p'$ that do not contain $\mathfrak g$, and a word that contains $\mathfrak g$ keeps the representative $L$, so that its term is $0$. Hence $|\int_\zeta f\,d\mathfrak a_0-f(L)\mathfrak a_0(\zeta)|\le C(\bar f\log^2(2/\bar f)+\bar f)$, and $|\mathfrak a_0(\zeta)|\le C(1+r(\mathfrak g))$ by~\eqref{eq:cut}. The part above $\mathfrak g$ is the full tie minus the part below.

(c) The tie path $\mathcal T$ consists of at most $C$ full ties and two partial ties, whose end gaps are $\mathfrak g_1,\mathfrak g_2$; the intermediate junctions lie outside $U(\tau)$ and carry no end term. If both ends lie on one tie, we write the segment as a difference of two parts below gaps. We sum (a) and (b).

(d) \emph{Segments inside one word.} Let $\zeta$ be a segment of a tie bounded by two gaps $\mathfrak g_1,\mathfrak g_2$, let all leaves of $\mathcal L$ that cross it follow one word $\mathsf p$ of depth $n$, and let $L_i$ be the side of $\mathfrak g_i$ that bounds $\zeta$. Then~\eqref{eq:PB} holds for $\zeta$ with these $L_i$ and with $\bar f$ the supremum of $|f|$ over the carried geodesics that follow $\mathsf p$. To see this, let $r(\mathfrak g_1)\ge r(\mathfrak g_2)$; otherwise we exchange the two gaps. By~\eqref{eq:cut}, $|\mathfrak a_0(\zeta)|\le C(2+r(\mathfrak g_1)+r(\mathfrak g_2))$, since $\zeta$ is a difference of two parts below gaps. We start the sum of (b) at the depth $n$, with the first term $f(L_1)\mathfrak a_0(\zeta)$, which is at most $2C|f(L_1)|(1+r(\mathfrak g_1))$. A word that contains $\mathfrak g_1$ keeps the representative $L_1$, and a word that contains $\mathfrak g_2$ but not $\mathfrak g_1$ gets the representative $L_2$. The other terms are as in (b), with one exception: if a word that contains both gaps has different extensions that contain $\mathfrak g_1$ and $\mathfrak g_2$, the extension $\mathsf p'$ that contains $\mathfrak g_2$ contributes $(f(L_2)-f(L_1))\mathfrak a_0(\mathsf p'\cap\zeta)$. By~\eqref{eq:cut}, $|\mathfrak a_0(\mathsf p'\cap\zeta)|\le C(1+r(\mathfrak g_2))$, so this term is at most $C\sum_i|f(L_i)|(1+r(\mathfrak g_i))$. All values of $f$ that occur are values at geodesics that follow $\mathsf p$.
\end{proof}

For a constant $f=\bar f$ the integral is $\bar f\mathfrak a_0(\omega)$, which is controlled only by~\eqref{eq:cut}; this is the reason for the end terms. For $f=\mathsf X_{\hat L}$, and for the bending fields $\mathsf R_L$, the integral over $\mathcal T$ is the difference of the values of $A^0$ at the ends, so it does not depend on the tie path.

\begin{corollary}\label{cor:PB}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $|f(L_i)|\le C_2e^{-cr(\mathfrak g_i)}$ for $i=1,2$, then $|\int_\omega f\,d\mathfrak a_0|\le C'(\bar f\log^2(2/\bar f)+\bar f)$, where $C'$ depends on $C$ and $C_2$.
\item \emph{Ends on leaves.} Let $\omega$ end at a point $q$ of a leaf $l$ of $\mathcal L$, let $\mathsf k$ be the tie through $q$, and suppose that $f(l)=0$. For $n\ge1$ let $\mathfrak g_n$ be the gap of $\mathcal L$ at $\mathsf k$ that bounds, on the side of $\omega$, the set $I_n$ of the leaves that follow the restriction of $\mathbf p(l)$ to depth $n$; if $l$ is isolated on that side, $\mathfrak g_n$ is the gap adjacent to $l$ for large $n$. Then $r(\mathfrak g_n)<n$, and the side $h_n$ of $\mathfrak g_n$ adjacent to $I_n$ satisfies $\operatorname{dist}(h_n,l)\le Ce^{-cn}$. Let $\omega_n$ be $\omega$ with its end moved into $\mathfrak g_n$ along $\mathsf k$. The integrals over $\omega_n$ converge; their limit is by definition $\int_\omega f\,d\mathfrak a_0$, and~\eqref{eq:PB} holds for it with the end term at $q$ replaced by $0$. The limit is the same along every sequence of gaps $\mathfrak g\to l$ with $(1+r(\mathfrak g))\operatorname{dist}(L_{\mathfrak g},l)\to0$, where $L_{\mathfrak g}$ is the side of $\mathfrak g$ towards $l$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) $|f(L_i)|(1+r(\mathfrak g_i))\le\sup_r(1+r)\min(\bar f,C_2e^{-cr})\le C\bar f\log(2/\bar f)+C\bar f$. (b) The set $I_n$ is an open and closed convex part of $\mathcal L\cap\mathsf k$ that contains $l$ (Lemma~\ref{lem:order}(b)). Its extreme leaf $h_n$ on the side of $\omega$ bounds a gap $\mathfrak g_n$, one side of which follows the restriction of $\mathbf p(l)$ to depth $n$ and the other does not, so $r(\mathfrak g_n)<n$. The leaves $h_n$ and $l$ follow this restriction, so $\operatorname{dist}(h_n,l)\le Ce^{-cn}$ and $|f(h_n)|\le Ce^{-cn}$. For $n'>n$ the leaves between $\mathfrak g_n$ and $\mathfrak g_{n'}$ follow the restriction to depth $n$, so $|f|\le Ce^{-cn}$ on them, and Proposition~\ref{prop:PB}, with (d) of its proof, gives
\[
\Bigl|\int_{\omega_{n'}}-\int_{\omega_n}\Bigr|\le Cn^2e^{-cn}+C(1+n)e^{-cn}+C(1+r(\mathfrak g_{n'}))e^{-cr(\mathfrak g_{n'})}\to0 .
\]
The last term is the end term at the outer side of $\mathfrak g_{n'}$, which follows $\mathbf p(l)$ to the depth $r(\mathfrak g_{n'})$; if the segment between $\mathfrak g_n$ and $\mathfrak g_{n'}$ is not empty, both sides of $\mathfrak g_{n'}$ follow the restriction to depth $n$, so $r(\mathfrak g_{n'})\ge n$. The same estimate compares two sequences of gaps with $(1+r(\mathfrak g))\operatorname{dist}(L_{\mathfrak g},l)\to0$.
\end{proof}

\subsection{Holonomy}\label{sec:holonomy}
By the equivariance of earthquake cocycles,
\[
E_{\beta^1}(p_0,\gamma q)=\rho_{\beta^1}(\gamma)E_{\beta^1}(p_0,q)\rho_m(\gamma)^{-1},
\]
we have $B^0_k(\gamma q)=\rho_{\beta_k}(\gamma)B^0_k(q)\rho_\beta(\gamma)^{-1}$. Let $\mathsf c_0(\gamma)=\lim(\rho_{\beta_k}(\gamma)-\rho_\beta(\gamma))\rho_\beta(\gamma)^{-1}/s_k$, which exists by~\eqref{eq:tieexp}. Expanding to first order in $s_k$, $A^0(\gamma q)=\mathsf c_0(\gamma)+\Ad(\rho_\beta(\gamma))A^0(q)$.

\emph{The elements $\psi_k$.} Both $\rho_{\beta_k}$ and $\psi_k\rho_{\beta_k}\psi_k^{-1}$ converge to $\rho_\beta$, which is non-elementary, since $\Sigma$ is not an annulus. Conjugation acts properly on non-elementary representations, so $\psi_k$ is bounded, and its limit points centralize $\rho_\beta(\Gamma_\Sigma)$; so $\psi_k\to1$. Now $|\psi_k\rho_\beta\psi_k^{-1}-\rho_\beta|\le C(s_k+\eps_k)$ on the generators, and the orbit map $\psi\mapsto\psi\rho_\beta\psi^{-1}$ is an immersion at $1$, because the centralizer in $\mathfrak{sl}_2(\R)$ is trivial; so $|\psi_k-1|\le C(s_k+\eps_k)$. If $s_k=0$ for the chosen $k$, this gives $|\psi_k-1|=O(\eps_k)$, which completes the case left open in Section~\ref{sec:cut}.

\emph{If $\eps_k/s_k\to0$ along a subsequence.} Then $|\psi_k-1|=O(s_k)$; let $\dot\psi=\lim(\psi_k-1)/s_k$ after passing to a subsequence. From $\psi_k\rho_{\beta_k}(\gamma)\psi_k^{-1}=\rho_\beta(\gamma)+o(s_k)$ we get $\dot\psi+\mathsf c_0(\gamma)-\Ad(\rho_\beta(\gamma))\dot\psi=0$, that is, $\mathsf c_0(\gamma)=\Ad(\rho_\beta(\gamma))\dot\psi-\dot\psi$. Replacing $A^0$ by $A^0+\dot\psi$ we obtain
\begin{equation}\label{eq:inv}
A^0(\gamma q)=\Ad(\rho_\beta(\gamma))A^0(q)\quad\text{for all }\gamma\in\Gamma_\Sigma,\qquad A^0(q)-A^0(q')=\int\mathsf X_{\hat L}\,d\mathfrak a_0 .
\end{equation}

\subsection{Injectivity}\label{sec:inject}
\begin{lemma}\label{lem:inject}
\eqref{eq:inv} implies $\mathfrak a_0=0$.
\end{lemma}
This contradicts $\max_e|\mathfrak a_0(e)|=1$. So $\eps_k/s_k$ does not tend to $0$, and $s_k=O(\eps_k)$.
\begin{proof}
We work in the metric $m_1$ obtained from $m$ by the earthquake along $\beta$; the gaps are isometric to those of $m$, and the leaves $\hat L$ form a lamination that is carried by the corresponding train track. The map $A^0$ is constant on each component $\mathcal U$ of the complement of the lift of $\mathcal L$; we call its value $A_{\mathcal U}$, a Killing field of the hyperbolic plane.

\emph{Vanishing at spikes.} Let $\xi$ be an ideal vertex, or spike, of $\mathcal U$, and $p_t\in\mathcal U$ the point at the distance $t$ along a ray from a fixed point of $\mathcal U$ to $\xi$. We choose $\gamma_t\in\Gamma_\Sigma$ such that $\gamma_t^{-1}p_t$ lies in a compact fundamental domain. The two sides of $\mathcal U$ near $p_t$ fellow-travel towards $\xi$ and, going back along the ray, leave a common tie after at most $t+C$ edges; so the gap $\gamma_t^{-1}\mathcal U$ has the depth at most $C(1+t)$ in the local tie at the base point. By~\eqref{eq:inv} and Proposition~\ref{prop:PB} with $f=\mathsf X_{\hat L}$, which is bounded and Lipschitz near the base point, $|\Ad(\rho_\beta(\gamma_t))^{-1}A_{\mathcal U}|=|A_{\gamma_t^{-1}\mathcal U}|\le C(1+t)$. If $A_{\mathcal U}$ does not vanish at $\xi$, its norm in the frame at $p_t$ is at least $ce^t$: in the upper half plane with $\xi=\infty$, a Killing field $a_0+a_1z+a_2z^2$ with $a_2\ne0$ is conjugated by $z\mapsto e^{-t}z$ into $e^{-t}a_0+a_1z+a_2e^tz^2$. So $A_{\mathcal U}(\xi)=0$.

\emph{Stabilizers.} By~\eqref{eq:inv}, $A_{\mathcal U}$ commutes with $\rho_\beta(\mathrm{Stab}\,\mathcal U)$.

\emph{$A_{\mathcal U}=0$.} The quotient of $\mathcal U$ by its stabilizer has finite area, geodesic boundary and finitely many spikes (Lemma~\ref{lem:traintrack}(b)). If the stabilizer is trivial, $\mathcal U$ is an ideal polygon with at least three spikes, and a Killing field that vanishes at three ideal points is zero. If the stabilizer is non-elementary, its centralizer in $\mathfrak{sl}_2(\R)$ is zero. If the stabilizer is generated by one element $\gamma'$, then $A_{\mathcal U}$ is a multiple of the generator of $\gamma'$, which vanishes only at the two fixed points of $\gamma'$. The quotient annulus has a spike, since otherwise it would be bounded by two homotopic distinct closed geodesics, and a spike $\xi$ of $\mathcal U$ is not fixed by $\gamma'$, since otherwise the translates by $\gamma'^n$ of its two sides would be infinitely many frontier leaves of $\mathcal U$ ending at $\xi$. So $A_{\mathcal U}$ vanishes at a point that is not fixed, and $A_{\mathcal U}=0$.

\emph{$\mathfrak a_0=0$.} So $\int\mathsf X_{\hat L}\,d\mathfrak a_0=0$ between any two gaps. For $\mathsf p\in\mathcal W_r(\mathcal L)$ the leaves that follow $\mathsf p$ form an open and closed convex part of the tie, bounded by two gaps of depth less than $r$ whose sides follow $\mathsf p$. Writing the integral over this part as $\mathfrak a_0(\mathsf p)\mathsf X_{\hat L_{\mathsf p}}+\int(\mathsf X_{\hat L}-\mathsf X_{\hat L_{\mathsf p}})\,d\mathfrak a_0$ and using Corollary~\ref{cor:PB}(a) with step (d) of the proof of Proposition~\ref{prop:PB}, with $\bar f\le Ce^{-cr}$ and end values at most $Ce^{-cr}$, we get $0=\mathfrak a_0(\mathsf p)\mathsf X_{\hat L_{\mathsf p}}+O((1+r)^2e^{-cr})$; as $|\mathsf X_{\hat L_{\mathsf p}}|=1$, $|\mathfrak a_0(\mathsf p)|\le C(1+r)^2e^{-cr}$. With $\#\mathcal W_r(\mathcal L)\le C(1+r)$ and $\mathfrak a_0=0$ on words that are not followed by $\mathcal L$, $\mathfrak a_0(e)=\sum_{\mathsf p\in\mathcal W_r(\mathcal L)}\mathfrak a_0(\mathsf p)=O((1+r)^3e^{-cr})\to0$. Hence $\mathfrak a_0(e)=0$ for all edges.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:bend}}\label{sec:proofbend}
(a) We have $s_k=O(\eps_k)$ by Lemma~\ref{lem:inject}, and $|\psi_k-1|\le C(s_k+\eps_k)=O(\eps_k)$ by Section~\ref{sec:holonomy}. (b)--(d) We pass to a subsequence with $s_k/\eps_k\to\bar s\in[0,C]$, and put $\mathfrak a=\bar s\mathfrak a_0$ ($\mathfrak a=0$ if $\bar s=0$ or $s_k=0$), $A=\bar sA^0$ with $A^0$ normalized by $A^0(p_0)=0$, without the correction by $\dot\psi$, since $B^0_k(p_0)=1$, and $\mathsf c=\bar s\mathsf c_0$. Then
\[
\frac{\mathrm{Pl}_{\beta_k}-\mathrm{Pl}_\beta}{\eps_k}=\frac{s_k}{\eps_k}\cdot\frac{\mathrm{Pl}_{\beta_k}-\mathrm{Pl}_\beta}{s_k}\to A\,\mathrm{Pl}_\beta
\]
uniformly on compact sets by Proposition~\ref{prop:pleatconv}; \eqref{eq:Aint} holds with $\mathfrak a$, and $A(\gamma q)=\mathsf c(\gamma)+\Ad(\theta_\beta(\gamma))A(q)$ by Section~\ref{sec:holonomy}, applied to each factor. The right factor is the same construction with $\mathsf X$ replaced by $-\mathsf X$ and with the same weights, the same $s_k$ and the same $\mathfrak a_0$; Sections~\ref{sec:comb} to~\ref{sec:inject} apply to it verbatim, and the pair $(\mathsf X_{\hat L^l},-\mathsf X_{\hat L^r})$ is $\mathsf R_L$. If $\beta=0$, then $\mathfrak a\ge0$ by (b), and a non-negative finitely additive function that is bounded on ties is a transverse measure. \qed
\section{Isometric vector fields on polyhedral surfaces}\label{sec:index}

\subsection{The affine chart}\label{sec:chart}
We fix a unit timelike vector $e_0\in\Ct$ and coordinates $(y_0,y_1,y_2,y_3)$ of $\R^{2,2}$ for an orthonormal basis with the first vector $e_0$, such that
\[
\bil yy=-y_0^2+y_1^2+y_2^2-y_3^2 .
\]
Since $e_0$ belongs to $\Omt$ and to $\Cb$, we have $\bil{e_0}\cdot<0$ on $\Omt$ and on $\Lambda$ by~\eqref{eq:signs}. So $y_0>0$ there, and $\St_+$, $\St_-$ and $\Lambda$ are contained in the affine chart
\[
M(y)=\frac1{y_0}(y_1,y_2,y_3)\in\R^3 .
\]
We denote the vector $(y_1,y_2,y_3)$ by $y'$, the \emph{spatial part} of $y$, and put $J=\operatorname{diag}(1,1,-1)$. A plane $\{\bil\nu\cdot=0\}$ has in the chart the Euclidean normal vector $J\nu'$. If $\bil\nu\cdot\le0$ on a convex set, then $J\nu'$ is an exterior normal vector of the support plane. We write $\cdot$ for the Euclidean product, $|\cdot|$ for Euclidean norms, and $n$ for Euclidean unit normals.

\begin{lemma}\label{lem:sphere}
Let $N$ be a convex realization of $(d_+,d_-)$, where $d_+$ or $d_-$ has a cone point. The set
\[
\Kb=\conv\bigl(M(\St_+)\cup M(\St_-)\cup M(\Lambda)\bigr)
\]
is a compact convex body with the boundary $M(\St_+)\cup M(\Lambda)\cup M(\St_-)$, which is a sphere. Every support plane of $K_\pm$ at a point of $\St_\pm$ supports $\Kb$, and the normal cones of $\Kb$ at the points of $M(\St_\pm)$ are those of $M(K_\pm)$. For $v\in\Vt_\pm$ the point $M(x(v))$ is an extreme point of $\Kb$.
\end{lemma}
\begin{proof}
First we show that $\St_+$ and $\St_-$ are disjoint. If they had a common point, it would belong to $\Ct$, because the surfaces lie on different sides of $\Ct$. If one of the surfaces does not meet $\Ct$, this is impossible. If $\Om(\theta)$ is Fuchsian, a surface with cone points does not meet $\Ct$ by Lemma~\ref{lem:nocontact}(a). So we may assume that $\Om(\theta)$ is not Fuchsian. We show that in this case there is no point $p\in\Ct$ at which $\Cb$ has support planes $P_+$ and $P_-$ from the future side and from the past side. Suppose that there is one. As in the proof of Lemma~\ref{lem:contact}, $p$ is an interior point of a segment or of a triangle in $P_+\cap\Cb$ with vertices in $\Lambda$. This segment or triangle is contained in $P_-$, since $P_-$ supports $\Cb$ at $p$. In the case of a triangle $P_-=P_+$, and $\Cb$ is contained in a plane, against the assumption. Hence there is a complete geodesic $l\subset P_+\cap P_-\cap\Ct$ that contains $p$. The duals $\nu_+$ and $\nu_-$ of the two planes, with $\bil{\nu_\pm}\cdot\le0$ on $\Cb$, are timelike vectors in the orthogonal complement $l^\perp$ of the span of $l$ with opposite time orientations. If $\nu_-=-\nu_+$, then $\Cb$ is contained in a plane, against the assumption. Otherwise the cone $\{y\in l^\perp\mid\bil{\nu_\pm}y\le0\}$ is contained in $\{y\in l^\perp\mid\bil zy\ge0\}$ for a spacelike vector $z\in l^\perp$. Thus $\Lambda$ is on one side of the timelike plane $\{\bil z\cdot=0\}$. The boundary of a timelike plane is the graph of an orientation reversing homeomorphism of $\RP^1$, and $\Lambda$ crosses it in exactly two points. This is a contradiction.

Let $\nu$ be the dual of a support plane $P$ of $K_+$ at a point of $\St_+$, and suppose that $\bil\nu y\ge0$ for some $y\in\St_-$. The set $P\cap\Omt$ is connected and spacelike, and future directed timelike curves in $\Omt$ cross it in the same direction everywhere. At the point of $\St_+$ they cross it from $\{\bil\nu\cdot<0\}$ to $\{\bil\nu\cdot>0\}$. There is a future directed causal curve in $\Omt$ from $y$ to a point of $\Ct$, where $\bil\nu\cdot\le0$. It follows that $y\in P\cap\Ct$. If $\Om(\theta)$ is Fuchsian, $y$ is an interior point of the disc $\Ct$ in a plane $H$, so $P=H$; then $K_+$ lies on the past side of $H$, and $\St_+\subset H$, so that $V_+=\emptyset$; hence $V_-\ne\emptyset$, and $\St_-$ does not meet $\Ct$ by Lemma~\ref{lem:nocontact}(a), against $y\in\St_-\cap\Ct$. If $\Om(\theta)$ is not Fuchsian, the plane $P$ supports $\Cb$ at $y$ from the future side, and a support plane of $K_-$ at $y$ supports $\Cb$ from the past side, which we have excluded. So $\bil\nu\cdot<0$ on $\St_-$. In particular $P$ supports $\Kb$, and $M(\St_+)$ is contained in the boundary of $\Kb$. The same is true for $\St_-$. The union of the three sets is a sphere in the boundary of $\Kb$, and thus the whole boundary. The statement on the normal cones follows as well.

Let $v\in\Vt_+$, and let $\nu$ be an interior point of the normal cone at $x(v)$, see Lemma~\ref{lem:extreme}. If the plane with the dual $\nu$ contained another point of $K_+$, a small change of $\nu$ within the normal cone would give a contradiction. So $\bil\nu\cdot<0$ on $K_+\setminus\{x(v)\}$, and also on $\St_-$. Hence $M(x(v))$ is an extreme point of $\Kb$.
\end{proof}

\subsection{The transformation}
\begin{lemma}\label{lem:pogorelov}
Let $m'$ and $\xi$ be linear maps on a cone in a linear space of dimension $3$ with values in $\R^{2,2}$, such that $m'$ is injective, $m'_0>0$, $\bil{m'}\xi=0$ and $\bil{dm'}{d\xi}=0$ as a quadratic form. Let $\Zh=J\xi'/m'_0$, and let $M=M(m')$ be the projection of $m'$ to the chart. Then $\Zh$ is an affine function of $M$, and
\[
dM\cdot d\Zh=0 .
\]
Moreover, for a map $x$ with values in $\AdS$ and a vector field $\zeta$ along it with $\bil x\zeta=0$, the field $\Zh=J\zeta'/x_0$ satisfies $\bil{dx}\zeta=x_0^2\,dM(x)\cdot\Zh$.
\end{lemma}
\begin{proof}
A linear function divided by the linear function $m'_0$ is an affine function of $M$. Let $\zeta_1=\xi'/m'_0$ and write $\bil\cdot\cdot'$ for the form $y_1^2+y_2^2-y_3^2$ on $\R^3$. From $\bil{m'}\xi=0$ we get $\xi_0=\bil M{\xi'}'=m'_0\bil M{\zeta_1}'$. With $(m')'=m'_0M$ and $\xi'=m'_0\zeta_1$ a computation gives
\[
\bil{dm'}{d\xi}=-dm'_0\,d\xi_0+\bil{d(m'_0M)}{d(m'_0\zeta_1)}'=(m'_0)^2\bil{dM}{d\zeta_1}'=(m'_0)^2\,dM\cdot d\Zh .
\]
In the same way, for $x$ and $\zeta$, $\bil{dx}\zeta=-dx_0\,\zeta_0+\bil{d(x_0M)}{\zeta'}'=x_0^2\bil{dM}{\zeta'/x_0}'=x_0^2\,dM\cdot\Zh$.
\end{proof}

If $\xi=Am'$ with $A\in\so$, then $\Zh$ is the restriction of a vector field $\eta_A(M)=a+a'\times M$ on $\R^3$ with $a,a'\in\R^3$, that is, of a Euclidean Killing field. The map $A\mapsto\eta_A$ is linear and injective, so it is an isomorphism onto the space of Killing fields, since both spaces have dimension $6$.

This transformation combines the two transformations of Pogorelov that are used in~\cite{PSS26}, from $\AdS$ to the Minkowski space and from there to the Euclidean space.

\subsection{The normal bundle}
Let $\mathcal S\subset\R^3$ be a convex surface, that is, an open subset of the boundary of a convex set with interior points, or more generally a surface that is locally of this kind, with a continuous choice of the exterior side. Let
\[
\GG(\mathcal S)=\{(p,n)\mid p\in\mathcal S,\ n\text{ is an exterior unit normal vector of a support plane at }p\}.
\]
The map $(p,n)\mapsto p+n$ identifies $\GG(\mathcal S)$ locally with the parallel surface at distance one, which is a surface of class $C^{1,1}$ with the normal vector $n$ at $p+n$. For a continuous map $\Zh\colon\mathcal S\to\R^3$ we define
\begin{equation}\label{eq:w}
w(p,n)=\Zh(p)-(\Zh(p)\cdot n)\,n=\pr_n\Zh(p),
\end{equation}
where $\pr_n$ is the orthogonal projection to the plane orthogonal to $n$. This is a continuous tangent vector field on the parallel surface. We denote by $w^\eta$ the field that belongs to $\Zh-\eta$ for a Killing field $\eta$. If $U\subset\GG(\mathcal S)$ is open with compact closure and $w$ has no zero on $\partial U$, let $\deg(U,w)$ be the sum of the indices of the zeros of a generic small perturbation of $w$ in $U$. It is invariant under homotopies without zeros on $\partial U$. The index of a zero does not depend on the orientation of the surface. The set $\{p\}\times N$ of the normals at a point $p$ is called the \emph{cell} over $p$.

\begin{lemma}\label{lem:positive}
Let $\mathcal S$ be a locally convex polyhedral surface, locally finite, and $\Zh\colon\mathcal S\to\R^3$ a continuous map that is affine on the triangles of a locally finite triangulation of $\mathcal S$, with $dM\cdot d\Zh=0$ on each triangle, where $M$ denotes the position vector. Let $U\subset\GG(\mathcal S)$ be open with compact closure and suppose that $w$ has no zero on $\partial U$. Then $\deg(U,w)\ge0$. If there are $j$ different vertices $v_i$ of $\mathcal S$ and vectors $n_i$ in the interior of their normal cones with $(v_i,n_i)\in U$, $w(v_i,n_i)=0$ and $\Zh(v_i)\neq0$, then $\deg(U,w)\ge j$.
\end{lemma}
\begin{proof}
The surface $\GG(\mathcal S)$ is the union of the sets $F\times\{n_F\}$ for the faces $F$, the strips $e\times N_e$ for the edges $e$, where $N_e$ is an arc, and the vertex cells $\{v\}\times N_v$, where $N_v$ is a convex spherical polygon with interior points. Only finitely many of them meet $U$.

On a triangle in a face $F$ the field $w$ is the tangential part of $\Zh$, and the condition says that it is the restriction of a Killing field of the plane. On adjacent triangles in the same face these Killing fields agree along a segment, so they are equal. Therefore $w(p)=a_F+r_F\,\mathrm i\,p$ on $F$, where $\mathrm i$ is the rotation by $\pi/2$ and $p$ is the position in the plane. On a strip $e\times N_e$ the product of $w$ and the direction $u$ of $e$ is $\Zh\cdot u$, which is constant. On $\{v\}\times N_v$ the field $w$ is the orthogonal projection of the fixed vector $\Zh(v)$ to the tangent planes of the sphere, that is, the gradient of the function $n\mapsto\Zh(v)\cdot n$.

Let us add a small Killing field $\eta=a+a'\times M$ of $\R^3$ to $\Zh$. For generic $\eta$ we have $r_F\neq0$ for the finitely many faces, $\Zh\cdot u\ne0$ for the edges, $\Zh(v)\neq0$ for the vertices, and no zero of $w$ lies on the boundary of one of the sets above. The degree does not change if $\eta$ is small. Now $w$ has no zeros on the strips. On a face it has at most one zero, and there the determinant of its derivative is $r_F^2>0$. In the interior of $\{v\}\times N_v$ the zeros are the points $n=\pm\Zh(v)/|\Zh(v)|$, where the function $\Zh(v)\cdot n$ on the sphere has a non-degenerate maximum or minimum. So all zeros have the index $1$, and $\deg(U,w)\ge0$. The zeros at $(v_i,n_i)$ are non-degenerate, because $\Zh(v_i)\neq0$, and there are zeros close to them after a small perturbation.
\end{proof}

\subsection{The midpoint surface}\label{sec:midpoint}
\begin{lemma}\label{lem:edge}
Let $y_1,y_2\colon T_1\cup T_2\to\AdS$ be two maps on two adjacent triangles, each linear on the cones over $T_1$ and $T_2$, isometric for a common metric, and with the same inner side, and let $R,\hat R\in\mathrm{SO}(2,2)$ be the isometries with $y_2=Ry_1$ on $T_1$ and $y_2=\hat Ry_1$ on $T_2$. Let $\vartheta_e,\vartheta'_e\ge0$ be the exterior dihedral angles of $y_1$ and $y_2$ at the common edge, $n_1$ the inner normal of $y_1$ on $T_1$, and suppose that $1+R$ is invertible and that the vector $\nu=(1+R^{-1})^{-1}n_1$ satisfies $|\bil{c_1}\nu|\le q_0/2$ for a constant $q_0<1$, where $c_1$ is the unit vector in the plane of $y_1(T_1)$ orthogonal to the edge that points into $T_1$. Then the map $\frac12(y_1+y_2)$ maps $T_2$ to the side $\{\bil\nu\cdot<0\}$ of the plane of $\frac12(y_1+y_2)(T_1)$, or into this plane if $\vartheta_e=\vartheta'_e=0$. If $R$ is a boost of angle $\psi$ about a line in the plane of $y_1(T_1)$, then $|\bil{c_1}\nu|\le\frac12\tanh(|\psi|/2)$.
\end{lemma}
\begin{proof}
Let $c_2$ be the unit vector in the plane of $y_1(T_2)$ orthogonal to the edge that points into $T_2$. Then
\[
c_2=-\cosh\vartheta_e\,c_1+\sinh\vartheta_e\,n_1 .
\]
For $y_2$ the corresponding vectors are $Rn_1$, $Rc_1$ and $\hat Rc_2=-\cosh\vartheta'_e\,Rc_1+\sinh\vartheta'_e\,Rn_1$. The vector $\nu$ is orthogonal to the image of $\frac12(1+R)$ on the cone over $y_1(T_1)$, since $\bil{(1+R)y}\nu=\bil y{(1+R^{-1})\nu}=\bil y{n_1}$. We have $(1+R^{-1})^{-1}=\frac12+K_R$ with a skew-symmetric $K_R$, so
\[
\bil{n_1}\nu=\bil{Rn_1}\nu=-\tfrac12,\qquad\bil{Rc_1}\nu=-\bil{c_1}\nu,
\]
where we have used that $\bil{y+Ry}\nu=\bil y{n_1}$. Therefore
\begin{equation}\label{eq:edge}
\bil{c_2+\hat Rc_2}\nu=-\tfrac12(\sinh\vartheta_e+\sinh\vartheta'_e)-(\cosh\vartheta_e-\cosh\vartheta'_e)\bil{c_1}\nu .
\end{equation}
Since $|\cosh\vartheta_e-\cosh\vartheta'_e|=\tanh(|\vartheta_e-\vartheta'_e|/2)\,(\sinh\vartheta_e+\sinh\vartheta'_e)$ for non-negative angles, the right side of~\eqref{eq:edge} is negative, unless $\vartheta_e=\vartheta'_e=0$, and then it is zero. If $R$ is a boost with the angle $\psi$ about a line in the plane of $y_1(T_1)$, a computation gives $\nu=\frac12n_1+\frac12\tanh(\psi/2)c$, where $c$ is a unit vector in this plane, and so $|\bil{c_1}\nu|\le\frac12\tanh(|\psi|/2)$.
\end{proof}

Let $N_k\to N$ be as in Proposition~\ref{prop:baire}. We put
\[
\bar x_k=\tfrac12(x+x_k),\qquad\xi_k=x_k-x\qquad\text{on }\Sh_+\cup\Sh_- .
\]
We extend $x$ and $x_k$ linearly to the cones over triangles that are contained in faces of both surfaces, when a face is identified with a subset of the hyperbolic plane. Since $\bil xx=\bil{x_k}{x_k}$ and $\bil{dx}{dx}=\bil{dx_k}{dx_k}$,
\[
\bil{\bar x_k}{\xi_k}=0,\qquad\bil{d\bar x_k}{d\xi_k}=0 ,
\]
and we can apply Lemma~\ref{lem:pogorelov} to $\bar x_k$ and to multiples of $\xi_k$.

\begin{lemma}\label{lem:midpoint}
Let $D\subset\Sh_+$ be a disc that does not meet the lift of $\mathsf s_+$. For all large $k$ the map $M(\bar x_k)$ is an embedding of a neighbourhood of $D$ as a locally convex polyhedral surface, whose vertices in $D$ include those of $\St_+$. For $k\to\infty$ these surfaces converge to $M(\St_+)$, with $M(\bar x_k)\to M(x)$ uniformly, and their normal bundles converge to that of $M(\St_+)$, in the sense that the parallel surfaces converge in $C^1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:nearby}(b) there is a finite triangulation of a neighbourhood of $D$ whose triangles are contained in faces of both surfaces. On a triangle the isometry $R=R^k_q$ of Lemma~\ref{lem:frames} is constant, $x_k=Rx$ and $\bar x_k=\frac12(1+R)x$. By Lemma~\ref{lem:frames}, $R^k_q\to\id$ uniformly on $D$ outside neighbourhoods of the lifts of outside atoms with $P_1\ne P_2$, and near such a lift every limit of $R^k_q$ is a boost about it whose angle is bounded by the exterior dihedral angle of $\St_+$ there. In particular $1+R^k_q$ is invertible for large $k$ and all $q\in D$, with bounded inverse, and the hypothesis of Lemma~\ref{lem:edge} holds at every edge with a constant $q_0<1$.

\emph{The surface.} By Lemma~\ref{lem:edge} the vector $\nu$ there is timelike with the time orientation of $n_1$, and the planes of $\bar x_k(T)$ are uniformly spacelike. So the projection of $M(\bar x_k)$ to a fixed plane, near a point and in the direction of an interior point of $\Kb$, is a piecewise affine map with positive determinants. It converges uniformly to the corresponding projection of $M(x)$, which is a homeomorphism onto its image. The degree of the projection is therefore one, and since all local degrees are positive, it is injective. Hence $M(\bar x_k)$ is locally a graph. By Lemma~\ref{lem:edge} this graph is convex across every edge, and thus locally convex. The same argument with the radial projection from an interior point of $\Kb$ shows that $M(\bar x_k)$ is injective on a neighbourhood of $D$. The uniform convergence follows from~\eqref{eq:xkconv}, and for locally uniformly convergent convex functions the parallel surfaces of the graphs converge in $C^1$. For $v\in\Vt_+$ the normal cones of $M(\bar x_k)$ converge to that of $M(\St_+)$, which has interior points, so $v$ is a vertex.
\end{proof}

The proof shows that the edges of the midpoint surface are the edges of $x$ and of $x_k$ at which $\vartheta_e+\vartheta'_e>0$.
\section{Estimates near the limit curve}\label{sec:infinity}

In this section $\theta$ is in a compact set of pairs of representations, and $Y_0$ and $\nu$ denote vectors of $\R^{2,2}$ in compact sets. The constants depend only on these sets. For $\gamma\in\Gamma$ we write $|\gamma|$ for the word length with respect to a fixed finite set of generators, $\gamma_l=\rho_l(\gamma)$ and $\gamma_r=\rho_r(\gamma)$ for matrices of determinant one, and $|\cdot|$ for the operator norm of matrices. We have $|\gamma_l|,|\gamma_r|\ge c\,e^{c|\gamma|}$ and put
\[
\delta(\gamma)=\max(|\gamma_l|^{-2},|\gamma_r|^{-2})\le C\,e^{-c|\gamma|}.
\]
By the singular value decomposition there are unit vectors $a_l$, $b_l$, $a_r$, $b_r$ of $\R^2$, depending on $\gamma$, with
\begin{equation}\label{eq:svd}
\gamma_l=|\gamma_l|\,a_l\otimes b_l+O(|\gamma_l|^{-1}),\qquad\gamma_r^{-1}=|\gamma_r|\,a_r\otimes b_r+O(|\gamma_r|^{-1}).
\end{equation}
For a matrix $Y_0$ the number $b_l^\top Y_0a_r$ is a multiple of $\bil{Y_0}{\mu(\gamma)}$, where $\mu(\gamma)$ is the matrix of rank one, unique up to its sign, with $|b_l^\top Y_0a_r|=|\bil{Y_0}{\mu(\gamma)}|$ for all $Y_0$. We call $\mu(\gamma)$ the \emph{repelling point} of $\gamma$. The directions $[a_l]$ and $[b_r^\perp]$ are close to the points of $\RP^1$ that correspond to one point of $\partial\Gamma$, namely the end of a geodesic ray in $\Gamma$ that starts at $1$ and passes at a bounded distance from $\gamma$. More precisely, there is a point $\la(\gamma)\in\Lambda$ with
\begin{equation}\label{eq:lagamma}
\bigl|[a_l\otimes b_r]-\la(\gamma)\bigr|\le C\,\delta(\gamma)^c
\end{equation}
in the chart. In the same way $\mu(\gamma)$ is close to a point of $\Lambda$, up to its sign, when $|\gamma|\to\infty$. We choose the sign such that $\mu(\gamma)$ is close to the lift of $\Lambda$. If $Y_0$ is in a compact subset of $\Omt$, then~\eqref{eq:signs} implies $\bil{Y_0}{\mu(\gamma)}\le-c$ for large $|\gamma|$.

\begin{lemma}\label{lem:infinity}
Let $\bil{Y_0}{\mu(\gamma)}\le-c_0<0$ and $Y=\theta(\gamma)Y_0=\gamma_lY_0\gamma_r^{-1}$. For large $|\gamma|$ the following is true, with constants that depend on $c_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c|\gamma_l||\gamma_r|\le|Y|\le C|\gamma_l||\gamma_r|$, and $Y/|Y|=U+O(\delta(\gamma))$ with $U=\pm a_l\otimes b_r$.
\item Let $\alpha$ be a cocycle in a bounded set. Then
\[
\frac{\alpha(\gamma)Y}{|Y|}=V+\varsigma U+O(|\gamma|\delta(\gamma)),\qquad|V|\le C,\quad|\varsigma|\le C|\gamma|,
\]
where $V$ is in the span of $a_l^\perp\otimes b_r$ and $a_l\otimes b_r^\perp$, for unit vectors $a_l^\perp\perp a_l$ and $b_r^\perp\perp b_r$. If $\gamma\to\infty$ and $\la(\gamma)\to\la\in\Lambda$, then $V$ converges modulo $U$ to the vector that represents $V_\alpha(\la)$.
\item Let $\zeta_0$ be a vector in a bounded set of $\R^{2,2}$. Then $\theta(\gamma)\zeta_0/|Y|=\varsigma U+O(\delta(\gamma))$ with $|\varsigma|\le C$.
\item Let $\nu$ be a vector with $\bil\nu{Y_0}=0$ and $|\bil\nu{\mu(\gamma)}|\ge c_0$. Then the exterior or interior Euclidean unit normal of the plane with the dual $\theta(\gamma)\nu$ in the chart differs from $\pm J\la'/|J\la'|$ by $O(\delta(\gamma)^c)$, where $\la=\la(\gamma)$.
\end{enumerate}
The same holds if $Y_0$ is not in $\Omt$, as long as it is bounded and $\bil{Y_0}{\mu(\gamma)}\le-c_0$.
\end{lemma}

Here a tangent vector of $\RP^1\times\RP^1$ at the point $[a\otimes b]$ is, with the identification of Section~\ref{sec:notation}, regarded as an element of $U^\perp/\R U$, where $U=a\otimes b$. The orthogonal complement $U^\perp$ for $\bil\cdot\cdot$ is spanned by $U$, $a^\perp\otimes b$ and $a\otimes b^\perp$. If $a(t)\otimes b(t)$ is a curve of rank one matrices, its velocity is represented by the derivative modulo $U$.

\begin{proof}
(a) By~\eqref{eq:svd} $\gamma_lY_0\gamma_r^{-1}=|\gamma_l||\gamma_r|\,(b_l^\top Y_0a_r)\,a_l\otimes b_r+O(|\gamma_l|^{-1}|\gamma_r|+|\gamma_l||\gamma_r|^{-1})$, and $|b_l^\top Y_0a_r|\ge c_0$. For the second singular value it suffices that $|\det Y_0|\le C$.

(c) and (d). The same formula, applied to $\zeta_0$, gives (c). For $\nu$ we see that $\theta(\gamma)\nu$ divided by its norm is $\pm a_l\otimes b_r+O(\delta(\gamma))$. The normal of the plane with the dual $\nu$ is a multiple of $J\nu'$, and $\la'\ne0$. With~\eqref{eq:lagamma} we obtain (d).

(b) Let $\gamma=\gamma^{(1)}\cdots\gamma^{(n)}$ be a word of length $n=|\gamma|$ in the generators, and $g_i=\rho_l(\gamma^{(1)}\cdots\gamma^{(i)})$. By the cocycle relation
\begin{equation}\label{eq:cocycle}
\alpha_l(\gamma)=\sum_{i=1}^ng_{i-1}A_ig_{i-1}^{-1},\qquad A_i=\alpha_l(\gamma^{(i)}),
\end{equation}
and the matrices $A_i$ are bounded. The sequence $g_i$ defines a quasi-geodesic in the hyperbolic plane with uniform constants, so $|g_i||g_i^{-1}\gamma_l|\le C|\gamma_l|$ for all $i$. With (a) we get
\begin{equation}\label{eq:morse}
|g_i||g_i^{-1}Y|\le C|g_i||g_i^{-1}\gamma_l||\gamma_r|\le C|Y| .
\end{equation}
So the summands $g_{i-1}A_ig_{i-1}^{-1}Y$ of $\alpha_l(\gamma)Y$ are bounded by $C|Y|$. The same is true for $Y\alpha_r(\gamma)$, and hence $|\alpha(\gamma)Y|\le C\,n|Y|$.

Let $Y=|Y|(a\otimes b_Y+s'\,\hat a\otimes\hat b)$ be the singular value decomposition, with orthonormal bases $(a,\hat a)$ and $(b_Y,\hat b)$ and $s'=|\det Y||Y|^{-2}\le C|Y|^{-2}$. Then
\[
\frac{\alpha_l(\gamma)Y}{|Y|}=\alpha_l(\gamma)a\otimes b_Y+s'\,\alpha_l(\gamma)\hat a\otimes\hat b .
\]
By~\eqref{eq:cocycle} $|\alpha_l(\gamma)|\le C\,n|\gamma_l|^2$, so the last term is $O(n|\gamma_r|^{-2})$. The component of $\alpha_l(\gamma)a$ in the direction $\hat a$ is the value of the vector field $\alpha_l(\gamma)$ on $\RP^1$ at $[a]$. For the summand with the index $i$ this value is $dg_{i-1}(A_i)$ at $[a]$, where $A_i$ is evaluated at $[g_{i-1}^{-1}a]$. The derivative of the projective map $g_{i-1}$ at this point is $|g_{i-1}^{-1}a|^2$. Since $Yb_Y=|Y|a$, we have
\[
|g_{i-1}^{-1}a|=|Y|^{-1}|g_{i-1}^{-1}Yb_Y|\le|Y|^{-1}|g_{i-1}^{-1}Y|\le C|g_{i-1}|^{-1}
\]
by~\eqref{eq:morse}. So the summands are bounded by $C|g_{i-1}|^{-2}\le C\,e^{-ci}$, and their sum is bounded. By (a) the vectors $a$ and $a_l$ and the vectors $b_Y$ and $b_r$ differ by $O(\delta(\gamma))$, up to the sign, and this changes $\alpha_l(\gamma)Y/|Y|$ in the decomposition by terms of size $O(n\delta(\gamma))$. The factor on the right side is treated in the same way. This proves the first part of (b).

By Lemma~\ref{lem:field} the value of $\alpha_l(\gamma)$ at $[a]$ is $V_l(a)-(\gamma_{l*}V_l)(a)$, and $(\gamma_{l*}V_l)(a)=d\gamma_l(V_l(\gamma_l^{-1}a))$ is bounded by $C|\gamma_l^{-1}a|^2\le C|\gamma_l|^{-2}$. Since $V_l$ is continuous and $[a]$ converges to the first component of $\la$, the second part follows.
\end{proof}

\begin{lemma}\label{lem:projection}
Let $U$ be a representative of a point of $\Lambda$, and $V\in U^\perp$. If $JV'$ is a multiple of $JU'$, then $V$ is a multiple of $U$.
\end{lemma}
\begin{proof}
If $V'=tU'$, then $V-tU=s'e_0$ for some $s'\in\R$, and $0=\bil{V-tU}U=s'\bil{e_0}U$. Since $\bil{e_0}U\neq0$, we have $s'=0$.
\end{proof}
\section{The normalized field}\label{sec:field}

\subsection{Definition}
Let $N$ and $N_k$ be as in Proposition~\ref{prop:baire}. Let $\gamma^{(1)},\dots,\gamma^{(r)}$ be generators of $\Gamma$ and $V^0\subset\Vt_+\cup\Vt_-$ a finite set of representatives of the vertices modulo $\Gamma$. We fix norms and consider
\[
\sum_i|\theta_k(\gamma^{(i)})-\theta(\gamma^{(i)})|+\sum_{v\in V^0}|x_k(v)-x(v)| .
\]
Here $N_k$ can be replaced by its image under an isometry of $\AdS$ close to the identity. Let $\eps_k$ be the minimum of the sum over these isometries, and let us choose $N_k$ such that the minimum is attained at the identity. Then $\eps_k\to0$. If $\eps_k=0$, then $\theta_k=\theta$ and $x_k=x$ on $\Vt_\pm$. By Lemma~\ref{lem:bent} the hulls $K_\pm$ are then equal; if $V_-=\emptyset$, then $S_-$ is determined by $\theta$ by Lemma~\ref{lem:nocontact}(b). So $N_k=N$, and hence $\eps_k>0$. We put
\[
\zeta_k=\frac{x_k-x}{\eps_k}=\frac{\xi_k}{\eps_k}.
\]
After passing to a subsequence, $(\theta_k(\gamma^{(i)})-\theta(\gamma^{(i)}))/\eps_k$ converges and defines a cocycle $\alpha$, and $\zeta_k(v)$ converges to a vector $\zeta(v)$ for all $v\in\Vt_\pm$. From $x_k(\gamma v)=\theta_k(\gamma)x_k(v)$ we get
\begin{equation}\label{eq:equiv}
\zeta(\gamma v)=\theta(\gamma)\zeta(v)+\alpha(\gamma)\theta(\gamma)x(v).
\end{equation}
We say that $(\alpha,\zeta)$ is \emph{trivial} if there is an $A\in\so$ such that $\alpha$ is the coboundary of $A$ and $\zeta=Ax$ on $\Vt_+\cup\Vt_-$.

\begin{lemma}\label{lem:nontrivial}
The pair $(\alpha,\zeta)$ is not trivial.
\end{lemma}
\begin{proof}
If it is trivial, we replace $N_k$ by its image under $\exp(-\eps_kA)$. Then the sum above becomes $o(\eps_k)$, against the choice of $N_k$.
\end{proof}

\subsection{The bound}
\begin{proposition}\label{prop:bound}
Suppose that $V_+\ne\emptyset$. For every compact set $Q\subset\Sh_+$ there is a constant $C$ with $|\zeta_k|\le C$ on $Q$ for all $k$. The same holds for $\Sh_-$ if $V_-\ne\emptyset$.
\end{proposition}

The proof, for an arbitrary position of the surfaces relative to the core, occupies the rest of this subsection. We consider $\Sh_+$.

\emph{Step 1: the hulls.} We show that in the affine chart of Section~\ref{sec:chart}
\begin{equation}\label{eq:gen}
|M(x_k(\gamma v))-M(x(\gamma v))|\le C\,\eps_k\qquad\text{for all }\gamma\in\Gamma,\ v\in V^0 .
\end{equation}
We connect $\theta$ with $\theta_k$ by a smooth path $\theta_t$, $t\in[0,1]$, of pairs of representations with velocities of size at most $C\eps_k$, and $x(v)$ with $x_k(v)$ by a path $X_t$ in $\AdS$ with the same bound. For large $k$ these data are in compact sets, and $X_t$ is in the domain of dependence of $\theta_t$. Let $Y_t=\theta_t(\gamma)X_t$. Its derivative is $\alpha^t(\gamma)Y_t+\theta_t(\gamma)\dot X_t$, where $\alpha^t=\dot\theta_t\theta_t^{-1}$ is a cocycle of size $C\eps_k$. By Lemma~\ref{lem:infinity}(b) and (c), $\dot Y_t/|Y_t|$ is the sum of a vector of size $C\eps_k$ and of a multiple of $U$. By (a), up to a vector of size $C\,\eps_k|\gamma|\delta(\gamma)\le C\,\eps_k$, the multiple of $U$ is a multiple of $Y_t/|Y_t|$. A multiple of $Y_t$ does not contribute to the velocity of $M(Y_t)$, and the coordinate $(Y_t)_0$ is at least $c|Y_t|$. So the velocity of $M(Y_t)$ is at most $C\eps_k$, for large $|\gamma|$ and trivially for the other $\gamma$, and~\eqref{eq:gen} follows. As the orbits of the vertices accumulate at all points of the limit curves, the Hausdorff distance of $M(\Lambda_k)$ and $M(\Lambda)$ is at most $C\eps_k$, and by Lemma~\ref{lem:bent} that of $M(K_{+,k})$ and $M(K_+)$ as well. Let $o$ be an interior point of $M(K_+)$, which exists since $S_+$ has vertices. Then
\begin{equation}\label{eq:homothety}
M(K_{+,k})\subset H_kM(K_+),\qquad M(K_+)\subset H_kM(K_{+,k}),
\end{equation}
where $H_k$ is the homothety with the centre $o$ and the factor $1+C\eps_k$, for a suitable constant $C$.

\emph{Step 2: intrinsic distances.}
\begin{lemma}\label{lem:retraction}
Let $W$ and $W'$ be past-convex spacelike surfaces in $\AdS$, given as graphs over a fixed domain in an affine chart, with inner normals in a fixed compact set. Suppose that $W'$ is contained in the closed convex side of $W$ and that its points have at most the timelike distance $\epsilon$ from $W$, where $\epsilon$ is small. For $p\in W'$ let $r(p)\in W$ be the point in the future of $p$ with the largest timelike distance from $p$. Let $p,q$ be points in a compact subset such that the shortest paths between $p$ and $q$ in $W'$ stay in a larger compact subset. Then
\[
d_W(r(p),r(q))\le d_{W'}(p,q)+C\,\epsilon .
\]
\end{lemma}
\begin{proof}
\emph{Reduction to smooth surfaces.} The point $r(p)$ is unique. In fact, for small $s$ the points in the future of $p$ at timelike distance at least $s$ from $p$ form a strictly convex set in the chart, since its boundary is a sheet of a hyperboloid in the chart with the centre $p$. For the largest $s$ for which this set meets the convex side of $W$, the two convex sets have exactly one common point.

In the chart let $W$ be the graph of a concave function $f$, with the convex side below. For small $\delta'>0$ let $f_{\delta'}=f*j_{\delta'}-\delta'|y|^2-\delta''$ on a slightly smaller domain, with a smooth mollifier $j_{\delta'}$ and a constant $\delta''$ that tends to zero with $\delta'$. These functions are smooth with negative definite Hessian and converge to $f$ locally uniformly. Their support planes converge to support planes of $W$, so the inner normals stay in a compact set. The graphs are strongly convex in $\AdS$, because the sign of the second fundamental form is invariant under projective maps. We do the same for $W'$ and choose the constants such that the graph for $W'$ is in the interior of the convex side of the graph for $W$, at a distance of at most $\epsilon+o(1)$. The statements on the semicontinuity of lengths in Step~3 of the proof of~\cite[Proposition~5.2]{TomA} are local, so the distances between points of a compact subset converge, and by the uniqueness the points $r(p)$ converge as well. So we may assume that $W$ and $W'$ are smooth and strongly convex, and that $W'$ is in the interior of the convex side.

\emph{The estimate.} Let $n$ be the inner normal of $W$ and $\mathsf B\ge0$ its shape operator. The parallel surfaces $\{\cos t\,y+\sin t\,n(y)\mid y\in W\}$ have the metrics $|(\cos t+\sin t\,\mathsf B)dy|^2$, so the normal exponential map to the convex side has no critical points for $0\le t<\pi/2$, and $r$ is smooth. Let $c\colon[0,\ell]\to W'$ be a shortest path from $p$ to $q$, parametrized by arc length. Then
\[
c=\cos\phi\,r+\sin\phi\,n,\qquad 0<\phi\le\epsilon,
\]
with $r=r(c)$, $n=n(r(c))$ and a function $\phi$ on $[0,\ell]$, and $\bil{r'}{n'}=\bil{r'}{\mathsf Br'}\ge0$. Since $r'$ and $n'$ are orthogonal to $r$ and $n$,
\[
1=\bil{c'}{c'}=|\cos\phi\,r'+\sin\phi\,n'|^2-\phi'^2\ge\cos^2\phi\,|r'|^2-\phi'^2 .
\]
So the length of $r\circ c$ is at most $\frac1{\cos\epsilon}\int_0^\ell\sqrt{1+\phi'^2}\,ds\le(1+C\epsilon^2)\bigl(\ell+\frac12\int_0^\ell\phi'^2\,ds\bigr)$, and it remains to show that $\int_0^\ell\phi'^2ds\le C\epsilon$.

Let $\nu=-\sin\phi\,r+\cos\phi\,n$, a unit timelike vector that is orthogonal to $c$. We have $\phi'=-\bil{c'}\nu$, and $\phi'$ is bounded because $c'$ and $\nu$ are in compact sets. The curve satisfies $c''=c+\kappa'n_c$ with $\kappa'\ge0$ and the inner normal $n_c$ of $W'$ at $c$. Using $\nu'=-\phi'c-\sin\phi\,r'+\cos\phi\,n'$ we obtain
\[
\phi''=-\kappa'\bil{n_c}\nu-(1-2\sin^2\phi)\bil{r'}{n'}-\sin\phi\cos\phi\bigl(|n'|^2-|r'|^2\bigr).
\]
The vectors $n_c$ and $\nu$ are timelike with the same time orientation, so the first term is non-negative. The vectors $n_c$ are in a compact subset of the open cone of timelike vectors of one orientation, and $\int_0^\ell\kappa'n_c\,ds=c'(\ell)-c'(0)-\int_0^\ell c\,ds$ is bounded, thus $\int_0^\ell\kappa'\,ds$ is bounded and the integral of the first term as well. The other terms are at most $C$, because $|r'|$ is bounded. Since the integral of $\phi''$ is bounded, the integral of $|\phi''|$ is bounded, and
\[
\int_0^\ell\phi'^2ds=\bigl[\phi\phi'\bigr]_0^\ell-\int_0^\ell\phi\phi''ds\le C\epsilon .\qedhere
\]
\end{proof}

By~\eqref{eq:homothety} the surface $\St_{+,k}$ is in the convex side of the image of $\St_+$ under $H_k$, at a timelike distance of at most $C\eps_k$ on compact sets. The maps $H_k$ change the lengths of spacelike curves with uniformly spacelike tangent planes in a compact set by factors $1+O(\eps_k)$. We apply Lemma~\ref{lem:retraction} to these surfaces, and then with the roles of $\St_+$ and $\St_{+,k}$ exchanged. The distances in the surfaces between points at a distance $O(\eps_k)$ in the chart are $O(\eps_k)$. The result is the following statement.
\begin{equation}\label{eq:distances}
\begin{minipage}{0.86\textwidth}
\emph{Let $p,q\in\St_+$ and $p',q'\in\St_{+,k}$ be in a compact set, with $|p-p'|\le C\eps_k$ and $|q-q'|\le C\eps_k$. Then the distances of $p$ and $q$ in $\St_+$ and of $p'$ and $q'$ in $\St_{+,k}$ differ by at most $C'\eps_k$, where $C'$ depends on $C$ and the compact set.}
\end{minipage}
\end{equation}

\emph{Step 3: location.} Let $q\in Q$. By Step 1 there is $\hat q\in\Sh_+$ with $|x_k(\hat q)-x(q)|\le C\eps_k$. We have $\hat q\to q$ uniformly for $k\to\infty$, since $x_k\to x$ and $x$ is injective. Let $v\in\Vt_+$ be a vertex near $Q$. We apply~\eqref{eq:distances} to the points $x(q)$, $x(v)$ and $x_k(\hat q)$, $x_k(v)$. Since $x$ and $x_k$ are isometries, it follows that
\begin{equation}\label{eq:locate}
|d_+(\hat q,v)-d_+(q,v)|\le C\,\eps_k .
\end{equation}

We claim that there are finitely many vertices $v_1,\dots,v_s$ and constants $c,r_*>0$ with
\begin{equation}\label{eq:bilip}
\max_i|d_+(q',v_i)-d_+(q,v_i)|\ge c\,d_+(q,q')\qquad\text{for }q\in Q,\ d_+(q,q')\le r_* .
\end{equation}
By compactness it suffices to prove this for $q$ and $q'$ in a neighbourhood of a given point $q_0$. We fix a geodesic triangulation of $(S,d_+)$ with the set of vertices $V_+$. Let $q_0$ be in a triangle $T$ of the lifted triangulation. If $q_0\notin\Vt_+$, there are two vertices of $T$ that are seen from $q_0$ in directions that are neither equal nor opposite, along segments in $T$ without cone points in the interior. Near $q_0$ the distances to these vertices are smooth functions with linearly independent differentials, and~\eqref{eq:bilip} follows.

Let $q_0=v\in\Vt_+$ and let $\Theta>2\pi$ be the cone angle at $v$. We use polar coordinates $(r,\phi)$ around $v$, with $\phi\in\R/\Theta\mathbb Z$. The distance to $v$ gives $r$. Let $\phi_1,\dots,\phi_s$ be the directions of the edges of the triangulation at $v$ in cyclic order, with the end points $v_i$. The angles between consecutive directions are less than $\pi$. By hyperbolic trigonometry, for $r\to0$
\[
d_+((r,\phi),v_i)=d_+(v,v_i)-r\cos\bigl(\min(\pi,|\phi-\phi_i|)\bigr)+O(r^2),
\]
where $|\cdot|$ is the distance in $\R/\Theta\mathbb Z$, and the estimate can be differentiated with respect to $\phi$ after division by $r$ as long as $|\phi-\phi_i|\neq\pi$. We claim that the map $\phi\mapsto(\min(\pi,|\phi-\phi_i|))_i$ is injective. Let $\phi$ be between $\phi_1$ and $\phi_2$, and let $\phi'$ have the same image. Then $\phi'$ has the same distances from $\phi_1$ and $\phi_2$, which are less than $\pi$ and have the sum $\phi_2-\phi_1$. If $\phi'\ne\phi$, then $\phi'$ lies on the other side of $\phi_1$ and on the other side of $\phi_2$, and $\Theta=2(\phi_2-\phi_1)<2\pi$, a contradiction. Moreover, one of the two distances is in $(0,\pi)$ and has a non-zero derivative after taking the cosine. By compactness the values of the functions $\cos(\min(\pi,|\phi-\phi_i|))$ determine $\phi$ in a bi-Lipschitz way. Together with the formula for the distances we get~\eqref{eq:bilip} for points with comparable values of $r$; if $r'\notin[r/2,2r]$, the distance to $v$ alone is sufficient.

From~\eqref{eq:locate} and~\eqref{eq:bilip} we get $d_+(q,\hat q)\le C\eps_k$, and hence
\[
|x_k(q)-x(q)|\le|x_k(q)-x_k(\hat q)|+|x_k(\hat q)-x(q)|\le C\,\eps_k .
\]
This proves Proposition~\ref{prop:bound}. \qed

\subsection{The field on the contact components}\label{sec:transfer}
Let $\Sigma$ be a contact component of $\mathsf s_+$, with $\beta$, $\beta_k$ as in Lemma~\ref{lem:bendconv}, the base point $p_0$ and the isometries $\Psi$, $\Psi_k$ and $B_k$ of~\eqref{eq:messk}. Let $\mathcal L$, $\tau$ and $\mathfrak a$ be as in Section~\ref{sec:bendsetting} and Theorem~\ref{thm:bend}, for a subsequence; by Lemma~\ref{lem:collar} the point $p_0$ lies in a gap of $\mathcal L$, at a positive distance $d_0$ from $\mathcal L$. For a leaf $L$ of the lift of $\mathcal L$ let $\mathsf R_{x(L)}=\Ad(\Psi)\mathsf R_L$; it is the unit infinitesimal bending about the geodesic $x(L)$ of $\AdS$.

\begin{corollary}\label{cor:transfer}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The hypothesis of Theorem~\ref{thm:bend} holds for both factors, with $\psi_k$ and $\psi'_k$ the two factors of $\Psi^{-1}\Psi_k$, and $|\Psi_k-\Psi|=O(\eps_k)$.
\item $|x_k-x|\le C\eps_k$ on compact subsets of $\Sit$.
\item $\zeta_k\to\zeta:=A^\Sigma x$ uniformly on compact subsets of $\Sit$, points on leaves included, where $A^\Sigma=\Psi'+\Ad(\Psi)A$ with $\Psi'=\lim(\Psi_k-\Psi)\Psi^{-1}/\eps_k$ and the map $A$ of Theorem~\ref{thm:bend}. The map $A^\Sigma$ is constant on the gaps of $\mathcal L$, satisfies~\eqref{eq:Aint} with $\mathsf R_{x(L)}$ in place of $\mathsf R_L$, and it is equivariant:
\[
A^\Sigma(\gamma q)=\alpha(\gamma)+\Ad(\theta(\gamma))A^\Sigma(q)\qquad\text{for }\gamma\in\Gamma_\Sigma .
\]
Across an internal atom $c'$ it jumps by $\mathfrak a(\{c'\})\mathsf R_{x(c')}$, where $\mathfrak a(\{c'\})=\lim(a_k-a)/\eps_k$, and $a_k$, $a$ are the weights of $c'$ in $\beta_k$ and $\beta$.
\item Corollary~\ref{cor:PB} holds for $\mathfrak a$ in the frame of any point of $\Sit$, with the same constants.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) By the definition of $\eps_k$, $\theta_k$ and $\theta$ differ by $O(\eps_k)$ on the generators of $\Gamma$, hence on a finite generating set of $\Gamma_\Sigma$. By~\eqref{eq:messk}, $\theta|_{\Gamma_\Sigma}=\Psi\theta_\beta\Psi^{-1}$ and $\theta_k|_{\Gamma_\Sigma}=\Psi_k\theta_{\beta_k}\Psi_k^{-1}$. So $(\Psi^{-1}\Psi_k)\theta_{\beta_k}(\Psi^{-1}\Psi_k)^{-1}-\theta_\beta=O(\eps_k)$, and Theorem~\ref{thm:bend}(a) gives $|\Psi^{-1}\Psi_k-1|=O(\eps_k)$ for both factors.

(b) $x_k-x=(\Psi_k-\Psi)\mathrm{Pl}_{\beta_k}+\Psi(\mathrm{Pl}_{\beta_k}-\mathrm{Pl}_\beta)=O(\eps_k)$ by (a) and Theorem~\ref{thm:bend}(c).

(c) We divide by $\eps_k$: $\zeta=\Psi'x+\Psi(A\,\mathrm{Pl}_\beta)=(\Psi'+\Ad(\Psi)A)x$. Equivariance: $\theta_k(\gamma)=(1+\eps_k\Psi'+o(\eps_k))\Psi(1+\eps_k\mathsf c(\gamma)+o(\eps_k))\theta_\beta(\gamma)\Psi^{-1}(1-\eps_k\Psi'+o(\eps_k))$, so $\alpha(\gamma)=\Psi'+\Ad(\Psi)\mathsf c(\gamma)-\Ad(\theta(\gamma))\Psi'$, and
\[
A^\Sigma(\gamma q)=\Psi'+\Ad(\Psi)\bigl(\mathsf c(\gamma)+\Ad(\theta_\beta(\gamma))A(q)\bigr)=\alpha(\gamma)+\Ad(\theta(\gamma))A^\Sigma(q).
\]
At an internal atom $c'$ the transverse cocycle has the atom $\mathfrak a(\{c'\})$. No other leaf of $\mathcal L$ meets the collar of $c'$ (Lemma~\ref{lem:collar}), so the two flat strips next to the lift of $c'$ are gaps, and $A^\Sigma$ jumps by exactly $\mathfrak a(\{c'\})\mathsf R_{x(c')}$. As $\mathsf R_{x(c')}x=0$ on $x(c')$, the field $A^\Sigma x$ is continuous.

(d) This follows from the $\Gamma_\Sigma$-equivariance: the frame at a point of $\Sit$ is a $\Gamma_\Sigma$-translate of a frame at a point of a compact set, up to a bounded isometry.
\end{proof}

From now on we write $A$ for $A^\Sigma$, and $\mathsf R_L$ for $\mathsf R_{x(L)}$. The field $\zeta=Ax$ is continuous and locally bounded. The values $A(\mathfrak g)$ on gaps $\mathfrak g$ near a leaf that is not isolated contain the cut term $\mathfrak a(\mathsf k^{\mathfrak g})\mathsf R_{L_{\mathfrak g}}$, which is controlled only by $C(1+r(\mathfrak g))$ by~\eqref{eq:cut}. No bound on $|A|$ near a leaf is used below: we use only $Ax$, the values of $A$ on flat strips, and differences of values of $A$ in which the cut terms cancel, namely the normalized values $A_D$ and $A^q$ of Section~\ref{sec:ucoef}.

\begin{corollary}\label{cor:cutvalues}
For a gap $\mathfrak g$ of $\mathcal L$ and a point $z$ of $\mathfrak g$ let $\mathfrak n(\mathfrak g)=\mathfrak a([p_0,z])=\lim(\beta_k-\beta)([p_0,z])/\eps_k$, the transverse cocycle of the geodesic arc. The limit exists, it does not depend on $z\in\mathfrak g$, and
\[
|\mathfrak n(\mathfrak g)|\le C(1+d(p_0,z))+C\,r_z(\mathfrak g),
\]
where $r_z(\mathfrak g)$ is the depth of $\mathfrak g$ in the tie through $z$, and $r_z(\mathfrak g)=0$ if $z$ lies outside $U(\tau)$. In particular $|\mathfrak n(\mathfrak g)|\le C(1+d(p_0,z))^2+C\,r_z(\mathfrak g)$.
\end{corollary}
\begin{proof}
\emph{Independence.} Two points $z,z'\in\mathfrak g$ are joined by a compact path in the open gap $\mathfrak g$, which for large $k$ meets no leaf of $\beta_k$; transverse measures of arcs depend only on the gaps of the end points. \emph{Bound.} Let $t=d(p_0,z)$. The point $p_0$ lies outside $U(\tau)$. By Section~\ref{sec:comb}(e)(ii) there is a tie path from $p_0$ to $z$ that consists of at most $C(1+t)$ full ties, of the segment $\zeta_z$ of the tie through $z$ between an end of that tie and $z$, which is the part of the tie below or above $\mathfrak g$, and of paths outside $U(\tau)$. For each $k$, $(\beta_k-\beta)([p_0,z])$ is the signed sum of $(\beta_k-\beta)$ over these tie segments, by the algebraic crossings of Section~\ref{sec:comb}(e). After division by $\eps_k$, the full tie of an edge $e'$ contributes $\mathfrak a(e')=\lim(\beta_k-\beta)(e')/\eps_k$, of modulus at most $C$, because $|\mathfrak a_0(e')|\le1$ and $s_k=O(\eps_k)$; the segment $\zeta_z$ contributes at most $C(1+r_z(\mathfrak g))$ by~\eqref{eq:cut}, for $k\ge k(\mathfrak g)$ and after multiplication by $s_k/\eps_k$. So the limit exists, and $|\mathfrak n(\mathfrak g)|\le C(1+t)+C(1+r_z(\mathfrak g))$.
\end{proof}

\begin{corollary}\label{cor:nocone}
Suppose that $d_-$ has no cone point. Then $S_-=\partial C_-$ is one contact component, $\Sigma=S$, closed, with the metric $m=d_-$, and (b), (c) of Corollary~\ref{cor:transfer} hold on all of $\Sh_-$. In particular the conclusion of Proposition~\ref{prop:bound} holds on $\Sh_-$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:bendconv}(b) gives $\beta_k=\beta_-(\theta_k)\to\beta=\beta_-(\theta)$ weakly, with $\beta=0$ if $\theta$ is Fuchsian. Lemma~\ref{lem:messform} holds with $\Sigma=S$, and in the Fuchsian case $x=\Psi\,\mathrm{Pl}_0$. Theorem~\ref{thm:bend} includes closed surfaces, so Corollary~\ref{cor:transfer} applies.
\end{proof}
\section{The limit field over compact parts}\label{sec:limitfield}

We keep the notation of Section~\ref{sec:field} and pass to subsequences as needed. Let
\[
\Zh_k=\frac{J\zeta_k'}{(\bar x_k)_0},\qquad\bar x_k=\tfrac12(x+x_k),
\]
and let $w_k$ be the field~\eqref{eq:w} that belongs to $\Zh_k$, on the normal bundle $\GG_k$ of the surface $M(\bar x_k)$ wherever this surface is locally convex. Over discs in $\Sh_\pm$ that avoid the lifts of $\mathsf s_\pm$ this is the case for large $k$ by Lemma~\ref{lem:midpoint}, and over the other discs by Lemma~\ref{lem:finitek} below. On the polyhedral parts $\Zh_k$ satisfies the hypothesis of Lemma~\ref{lem:positive} by Lemma~\ref{lem:pogorelov}. By Proposition~\ref{prop:bound} and Corollaries~\ref{cor:transfer} and~\ref{cor:nocone} it is uniformly bounded on compact sets. Let $\GG_\pm=\GG(M(\St_\pm))$. In this section we construct a limit $w$ of the fields $w_k$ on $\GG_+\cup\GG_-$. We formulate the statements for $\St_+$.

At a vertex $v$ and at a point of a compact edge $e$ with the end points $v,v'$ of the polyhedral part we define
\begin{equation}\label{eq:Zlimit}
\Zh=\lim_{k\to\infty}\Zh_k .
\end{equation}
At $v$ this is $J\zeta(v)'/x(v)_0$. By Lemma~\ref{lem:nearby}(a) $e$ is an edge of $\St_+$ and of $\St_{+,k}$. So $\Zh_k$ is an affine function of $M(\bar x_k)$ on $e$, and the limit exists and is affine on $M(x(e))$. On the lifts of the contact components we put $\Zh=J\zeta'/x_0$ with $\zeta=Ax$ from Corollary~\ref{cor:transfer}.

\subsection{Faces}
\begin{lemma}\label{lem:faces}
Let $F$ be a face of the polyhedral part of $\St_+$, $P$ its plane and $n_F$ the exterior unit normal of $M(P)$. After passing to a subsequence there is a Killing field $w_F$ of the Euclidean plane $M(P)$ with the following property. If $(p_k,n_k)\in\GG_k$, $p_k=M(\bar x_k(q_k))$, where the points $q_k\in F$ stay in a compact set with a positive distance from the leaves on the boundary of $F$, and if $n_k\to n_F$, then $w_k(p_k,n_k)-w_F(M(x(q_k)))\to0$. At the points of compact edges and at the vertices of $F$ the field $w_F$ is the projection of~\eqref{eq:Zlimit} to $M(P)$.
\end{lemma}
\begin{proof}
Let $Q\subset F$ be a compact convex set with interior points at a positive distance from the leaves on the boundary of $F$; it may contain compact edges and vertices of $F$. The part of the surface $M(\bar x_k)$ that corresponds to $Q$ is polyhedral, and by Lemma~\ref{lem:nearby}(b) and Lemma~\ref{lem:frames}(a), (b) its planes converge to $M(P)$ uniformly, also near an outside atom in the interior of $F$, where the limit boosts of Lemma~\ref{lem:frames}(b) have the angle $0$. Let $c_k$ be a shortest path of bounded length between two points in this part of the surface, for the metric induced by $\R^3$, parametrized by arc length. It is contained in the part of the surface that belongs to a slightly larger compact subset of $F$. In fact the compact edges of $F$ are segments in $M(\bar x_k)$ and thus the only shortest paths between their points, so $c_k$ does not cross them, and it does not bend along them. On each triangle on which $\Zh_k$ is affine, $\Zh_k\cdot c_k'$ is constant, since $dM\cdot d\Zh_k=0$. At an edge $c_k'$ changes by a non-negative combination of the interior normals, which converge to $-n_F$. The sum of the changes, multiplied by $n_F$, is the difference of the products of $c'_k$ with $n_F$ at the end points, which converges to zero. So the total variation of $c_k'$ tends to zero, and since $\Zh_k$ is bounded,
\begin{equation}\label{eq:killing}
\Zh_k\cdot c_k'\big|_{\text{end}}-\Zh_k\cdot c_k'\big|_{\text{start}}\to0
\end{equation}
uniformly. Moreover $c_k$ is close to a segment.

Let $q_1,q_2,q_3$ be fixed points of $F$, not on a line, such that every point of $Q$ is seen from two of them in directions with an angle that is bounded from below. After passing to a subsequence the vectors $\Zh_k(q_i)$ converge. By~\eqref{eq:killing} the products of the tangential part of $\Zh_k$ at a point $q\in Q$ with the directions of two of the segments from $q$ to $q_1,q_2,q_3$ converge, uniformly in $q$, and the limits depend continuously on $q$. So the fields $w_k$ converge uniformly on $Q$ in the sense of the lemma, and the limit $w_F$ is a continuous field with the property that its product with the direction of a segment is constant along the segment. Such a field is a Killing field of the plane. We exhaust $F$ by compact sets. The last statement follows from the uniform convergence up to the compact edges and the vertices.
\end{proof}

The normal component of $\Zh_k$ need not converge in the interior of a face.

\subsection{Atoms}\label{sec:leaves}
Let $l\subset\Sh_+$ be the lift of an outside atom or of a boundary curve of a contact component, considered from a side that does not belong to the lift of $\mathsf s_+$, or the lift of an internal atom. Let $\gamma$, $L$, $\la^\pm$ be as in Lemma~\ref{lem:leaf}. Let $F_1$, $F_2$ be the faces on the two sides of $x(l)$, with the planes $P_1$, $P_2$ and the duals $\nu_1$, $\nu_2$, that is, the inner normals of $K_+$ on $F_i$: for an outside atom these are the faces of Lemma~\ref{lem:leaf}(c); for a boundary curve $F_1$ is the face on the side of the contact component, which contains the flat strip of Lemma~\ref{lem:collar}; leaves of $\mathcal L$ in $F_1$ change $A$ by multiples of $\mathsf R_{x(L')}$, which map the linear space of $P_1$ to $\R\nu_1$ and do not change the tangential field; and $F_2$ is the face of Lemma~\ref{lem:leaf}(c) on the other side; for an internal atom both faces contain flat strips. It is possible that $P_1=P_2$. The vectors $\nu_i$ lie in $l^\perp$.

Let $\mathsf R=\mathsf R_{x(l)}$ be the unit infinitesimal rotation about $x(l)$, which is zero on the span of $x(l)$ and non-zero on $l^\perp$, and let $\mathsf T\in\so$ be an infinitesimal translation along $x(l)$, which is zero on $l^\perp$.

For $A\in\so$ and a face $F$ we say that a tangent field on $M(F)$ \emph{is given by $A$} if it is the tangential part of the field $\eta_A$ along $M(F)$. Every Killing field of a plane in $\R^3$ is given by some $A$. If $l$ is a boundary curve or an internal atom and $F_1$ meets a flat strip, the field on $M(F_1)$ is the tangential part of $\eta_{A_1}$, where $A_1$ is the value of $A$ on the strip (Corollary~\ref{cor:transfer}(c)); we put $w_{F_1}=$ this field. For an outside atom, $w_{F_i}$ is the field of Lemma~\ref{lem:faces}.

\begin{lemma}\label{lem:twofaces}
There are $A\in\so$ and $a\in\R$ with
\begin{equation}\label{eq:alphagamma}
\alpha(\gamma)=A-\Ad(\theta(\gamma))A+a\mathsf R,
\end{equation}
such that $w_{F_1}$ and $w_{F_2}$ are both given by $A$. For every vertex $v$ of $F_i$ the vector $\zeta(v)-Ax(v)$ is a multiple of $\nu_i$. If $l$ is a boundary curve or an internal atom, one can take $A=A_1$; then $a=0$, and for an internal atom the value of $A$ on the second strip is $A_1+\mathfrak a(\{l\})\mathsf R$.
\end{lemma}
\begin{proof}
\emph{One face.} Let $w_{F_i}$ be given by $A_i\in\so$. Let $H_i\subset\R^{2,2}$ be the linear space of $P_i$, of dimension three. A field is given by $A$ and by $\hat A$ if and only if $(A-\hat A)H_i\subset\R\nu_i$, by the second formula of Lemma~\ref{lem:pogorelov} and since $\bil{Ay}y=0$. The maps in $\so$ with this property are determined by the linear form $\chi_i$ on $H_i$ with $Ay=\chi_i(y)\nu_i$, and every linear form occurs.

By~\eqref{eq:equiv}, which holds with $x_k$, $\theta_k$ and an error $o(1)$ for all points of $\Sh_+$ if $\zeta$ is replaced by $\zeta_k$, the limit field on $F_i$ has the following equivariance. The tangential part of $\zeta_k$ at $\gamma q$ is, up to $o(1)$, that of $\theta(\gamma)\zeta_k(q)+\alpha(\gamma)x(\gamma q)$. As $\theta(\gamma)$ maps $P_i$ to itself and fixes $\nu_i$, the field on $F_i$ is also given by $\Ad(\theta(\gamma))A_i+\alpha(\gamma)$. Hence
\[
E_i=\alpha(\gamma)-A_i+\Ad(\theta(\gamma))A_i
\]
is one of the maps described above, with a linear form $\chi_i$. If $F_1$ meets a flat strip and $A_1$ is the value of $A$ on it, then $E_1=0$ exactly, by the equivariance of Corollary~\ref{cor:transfer}(c), since $\gamma$ maps the strip to itself. The map $\Ad(\theta(\gamma))$ acts on the three-dimensional space of these maps, and it corresponds to the action of $\theta(\gamma)$ on the linear forms on $H_i$. By Lemma~\ref{lem:leaf}(b) its eigenvalues are $e^L$, $e^{-L}$ and $1$, and an eigenvector for the eigenvalue $1$ is $\mathsf R$, since $\mathsf R$ maps the span of $x(l)$ to zero and $l^\perp\cap H_i$ to $\R\nu_i$. We may add to $A_i$ a map of this space. On the eigenspaces for $e^{\pm L}$ the map $1-\Ad(\theta(\gamma))$ is invertible, so we can achieve that $E_i=a_i\mathsf R$, keeping $A_1$ unchanged if $E_1=0$.

\emph{Both faces.} Let $D'=A_2-A_1$. Then $D'-\Ad(\theta(\gamma))D'=(a_1-a_2)\mathsf R$. Since $\Ad(\theta(\gamma))$ is diagonalizable and fixes $\mathsf R$, both sides are zero. So $a_1=a_2$, and $D'$ commutes with $\theta(\gamma)$, which implies $D'=t\mathsf T+a'\mathsf R$ with $t,a'\in\R$.

We show that $t=0$. If $P_1=P_2$ and $l$ is an outside atom, then $F_1=F_2$ and we can take $A_1=A_2$. For an internal atom $D'=\mathfrak a(\{l\})\mathsf R$ by Corollary~\ref{cor:transfer}(c), so $t=0$. In the remaining cases, for small $s>0$ let $q_i=q_i(s)\in F_i$ be points at distance $s$ from $l$ whose distance from each other is between $1$ and $2$ and that converge to two points of $l$ for $s\to0$; for a boundary curve we take $q_1$ in the flat strip. Let $c_k$ be the shortest path from $q_1$ to $q_2$ in the surface $M(\bar x_k)$, for the metric of $\R^3$, parametrized by arc length. For $k\to\infty$ these paths converge, after passing to a subsequence, to a shortest path $c$ in $M(\St_+)$, which consists of a segment in $M(F_1)$ and a segment in $M(F_2)$ that form angles of size $O(s)$ with $M(x(l))$. At the end points $c_k'\to c'$, because near $q_i$ in $F_i$ the total variation of $c_k'$ tends to zero, as in the proof of Lemma~\ref{lem:faces}; in the flat strip $M(\bar x_k)$ is a plane, since $x_k=B_kx$ with a constant $B_k$ there. At the edges that it crosses, $c_k'$ changes by non-negative combinations of the interior normals. For small $s$ and large $k$ these normals are in a compact subset of an open half space, since they are close to the normal cone of $\Kb$ at points of $M(x(l))$. So the total variation of $c'_k$ is at most $C\,|c_k'(q_2)-c_k'(q_1)|$, which converges to $C\,|c'(q_2)-c'(q_1)|=O(s)$. As $\Zh_k\cdot c_k'$ is constant on the triangles and $\Zh_k$ is bounded,
\[
|w_{F_1}(q_1)\cdot c'(q_1)-w_{F_2}(q_2)\cdot c'(q_2)|\le C\,s .
\]
For $s\to0$ we get $w_{F_1}(p_1)\cdot u=w_{F_2}(p_2)\cdot u$ for two points $p_1,p_2$ of $M(x(l))$ and the direction $u$ of $M(x(l))$. Since a Killing field has a constant product with $u$ along a line, this holds for $p_1=p_2$. By Lemma~\ref{lem:pogorelov} it means that $\bil{A_1y}{y'}=\bil{A_2y}{y'}$ for a parametrization $y$ of $x(l)$, thus $\bil{D'y}{y'}=0$. But $\mathsf R y=0$, and $\bil{\mathsf Ty}{y'}\neq0$. Hence $t=0$.

Finally let $A=A_1$. Then $A_2=A+a'\mathsf R$, and since $\mathsf R$ maps $H_2$ to $\R\nu_2$, the field $w_{F_2}$ is given by $A$ as well. At a vertex of $F_i$ the projection of $\Zh$ to $M(P_i)$ is $w_{F_i}$, and the statement on vertices follows. If $E_1=0$, then $a=a_1=0$.
\end{proof}

\begin{lemma}\label{lem:atleaf}
Let $q_k\in\Sh_+$ converge to a point $p\in l$. Then $\zeta_k(q_k)\to Ax(p)$, with $A$ as in Lemma~\ref{lem:twofaces}, in each of the following cases: $l$ is an outside atom with $P_1\ne P_2$; $l$ is a boundary curve of a contact component; $l$ is an internal atom.
\end{lemma}
\begin{proof}
For an internal atom, and for the side of the contact component at a boundary curve, this is Corollary~\ref{cor:transfer}(c), since the flat strips are gaps and the convergence holds up to their boundary leaves, with $Ax=A_1x$ on $x(l)$. It remains to consider the side of $F_2$ for a boundary curve, and both sides for an outside atom.

\emph{The case $P_1\ne P_2$.} We replace $N_k$ by its image under $\exp(-\eps_kA)$. This changes $\zeta_k$ by $-Ax+o(1)$ on compact sets. So we may assume that $A=0$, although $N_k$ is no longer the realization for which the minimum in the definition of $\eps_k$ is attained. Now $\alpha(\gamma)=a\mathsf R$. The isometry $\theta_k(\gamma)$ is equal to $\theta(\gamma)+\eps_ka\mathsf R\theta(\gamma)+o(\eps_k)$, and since $\mathsf R$ commutes with $\theta(\gamma)$ and vanishes on the span of $x(l)$, its axis has the distance $o(\eps_k)$ from $x(l)$ on compact sets. After a further change of $N_k$ by an isometry $\id+o(\eps_k)$ the axis is $x(l)$. Then $x(l)$ has its ends in $\Lambda_k$, so $x(l)\subset K_{+,k}$, and $\theta_k(\gamma)$ is the product of a translation along $x(l)$ by $L_k=L+o(\eps_k)$ and a rotation about $x(l)$ with the angle $\beta'_k$, $|\beta'_k|\le C\eps_k$.

\emph{Step 1. The distance of $x(q_k)$ from $\St_{+,k}$ is $o(\eps_k)$.} We may assume that $q_k$ lies on the side of $F_1$ or on $l$; the other side is the same with the indices exchanged. Let $z\in l^\perp$ be the unit vector in $H_1\cap l^\perp$ that points from $x(l)$ to the side of $F_1$. The plane $\{\bil z\cdot=0\}$ is timelike and contains $x(l)$. It meets $\Lambda$ only in $\la^\pm$, and $\St_+$ only in $x(l)$, so $\bil z\cdot>0$ on the side of $F_1$ and $\bil z\cdot<0$ on the other side. We call $\bil{\nu_1}y$ the \emph{height} of $y$. It is at most zero on $K_+$. Because $P_1\ne P_2$, the points of $x(\Vt_+)\cup\Lambda$ on the side of $F_2$ have negative heights.

The set $(x_k(\Vt_+)\cup\Lambda_k)\setminus\{\la^\pm\}$ has representatives modulo $\theta_k(\gamma)$ in a compact subset of the chart that does not depend on $k$; these generators of $K_{+,k}$ satisfy $|\bil z\cdot|\ge c$, also on the side of a contact component, where they are points of $\Lambda_k$ and vertices beyond other boundary lifts, since a timelike plane through $x(l)$ meets $\Lambda$ only at the ends of $x(l)$. We represent them by vectors with $y_0=1$ and extend this choice by the action of $\theta_k(\gamma)$. Let $E_k$ be the set of all these vectors, one on the ray of each point. So the elements of $E_k$ are the vectors $\theta_k(\gamma)^je$ with $j\in\mathbb Z$ and $e$ in a compact set $E_k^0$, and the distance of $E_k^0$ from the corresponding set for $N$ is at most $C\eps_k$ by~\eqref{eq:gen}. By~\eqref{eq:signs} the products of $e\in E^0_k$ with $\la^+$ and $\la^-$ are at most $-c$. Also $|\bil ze|\ge c$ for large $k$. The rotation in $\theta_k(\gamma)^j$ has the angle $j\beta'_k$. Hence for $|j|\le c/\eps_k$ and $y=\theta_k(\gamma)^je$ we have, with $r=|\bil zy|$,
\begin{equation}\label{eq:heights}
\begin{aligned}
\bil{\nu_1}y&\le C\,\eps_k(1+|j|)\,r&&\text{on the side of }F_1,\\
\bil{\nu_1}y&\le-c\,r+C\,\eps_k(1+|j|)\,r&&\text{on the side of }F_2 .
\end{aligned}
\end{equation}
Let $y\in\St_{+,k}$ be a point near $x(p)$ with $\bil zy=r_0\ge0$. The point $y$ is in the convex hull of $E_k\cup\{\la^\pm\}$ by Lemma~\ref{lem:bent}. By Carath\'eodory's theorem it is a sum of at most four vectors $t_iy_i$, $t_i>0$, with $y_i$ from this set. For $y_i=\theta_k(\gamma)^{j_i}e_i$ the product with $\la^+$ or $\la^-$ is at most $-c\,e^{L_k|j_i|}$, and all products of the vectors $y_i$ with $\la^\pm$ are non-positive. As $y$ is in a compact set, it follows that
\[
t_i\le C\,e^{-c|j_i|}.
\]
The terms with $|j_i|>c/\eps_k$ contribute at most $C\,e^{-c/\eps_k}=o(\eps_k)$ to $\bil{\nu_1}y$ and to $\bil zy$. These products depend only on the components of the vectors $y_i$ in $l^\perp$, on which $\theta_k(\gamma)^j$ acts as a rotation whose norm is at most $e^{C\eps_k|j|}$. The ends $\la^\pm$ contribute neither to the height nor to $\bil zy$. Let $s_1$ and $s_2$ be the sums of $t_i|\bil z{y_i}|$ over the other terms on the side of $F_1$ and of $F_2$. Then $s_1-s_2=r_0+o(\eps_k)$. Since $t_i\le C\,e^{-c|j_i|}$ and $|\bil z{y_i}|\ge c$, each term satisfies $1+|j_i|\le C\log(C/(t_i|\bil z{y_i}|))$, and because $s\mapsto s\log(C/s)$ is increasing for small $s$,~\eqref{eq:heights} gives
\begin{equation}\label{eq:height}
\bil{\nu_1}y\le C\,\eps_k\Bigl(s_1\log\frac C{s_1}+s_2\log\frac C{s_2}\Bigr)-c\,s_2+o(\eps_k),
\end{equation}
where $0\log(C/0)=0$, and $C$ is so large that all logarithms are at least one. On the other hand $K_{+,k}$ contains $x(l)$ and the points $x_k(q)$ with $q\in F_1$ near $p$ at a fixed small distance from $l$, whose heights are at least $-C\eps_k$ by Proposition~\ref{prop:bound} and Corollary~\ref{cor:transfer}(b). The point $y$ is in the part of the boundary of $K_{+,k}$ on the future side, where the height is larger. So
\begin{equation}\label{eq:heightlow}
\bil{\nu_1}y\ge-C\,\eps_kr_0-o(\eps_k).
\end{equation}
From~\eqref{eq:height} and~\eqref{eq:heightlow} we see that $s_2\to0$ for $k\to\infty$ and $r_0\to0$, then $s_1\to0$, and that the right side of~\eqref{eq:height} is at most $o(\eps_k)$. Hence $|\bil{\nu_1}y|=o(\eps_k)$ for $r_0\to0$. We apply this to the point $y$ of $\St_{+,k}$ on the timelike geodesic through $x(q_k)$ in the direction $\nu_1$. Since $x(q_k)$ has the height zero, the claim follows. If $q_k\in l$, the same argument applies with $r_0=0$.

\emph{Step 2. Position on the surface.} Let $\hat q_k\in\Sh_+$ with $|x_k(\hat q_k)-x(q_k)|=o(\eps_k)$. We show that $d_+(\hat q_k,q_k)=o(\eps_k)$. Since $x_k$ has bounded derivatives, this implies $x_k(q_k)-x(q_k)=o(\eps_k)$ and thus the lemma.

Let $y$ be a point in the interior of $F_i$ at a fixed positive distance from $l$, and suppose that $q_k\in F_i$. By Lemma~\ref{lem:faces}, or by Corollary~\ref{cor:transfer}(c) in a flat strip, and since the field on $F_i$ is given by $A=0$, the tangential part of $\zeta_k(y)$ tends to zero, uniformly for $y$ in compact sets; so $\zeta_k(y)$ is a multiple of $\nu_i$ up to $o(1)$. The points $x(q_k)$ and $x(y)$ are in $P_i$, and therefore
\[
\bil{x_k(\hat q_k)}{x_k(y)}=\bil{x(q_k)}{x(y)}+\eps_k\bil{x(q_k)}{\zeta_k(y)}+o(\eps_k)=\bil{x(q_k)}{x(y)}+o(\eps_k).
\]
The segment from $q_k$ to $y$ is contained in $F_i$, so $\bil{x(q_k)}{x(y)}=-\cosh d_+(q_k,y)$. By Lemma~\ref{lem:chord}
\begin{equation}\label{eq:oneside}
d_+(\hat q_k,y)\le d_+(q_k,y)+o(\eps_k).
\end{equation}
Near $l$ the metric $d_+$ is a smooth hyperbolic metric. Let $\hat q_k=\exp_{q_k}(z_k)$. The function $d_+(\cdot,y)$ is convex, and its derivative at $q_k$ is $-\bil{\cdot}{u_y}$ with the unit vector $u_y$ at $q_k$ in the direction of $y$. So~\eqref{eq:oneside} implies
\begin{equation}\label{eq:halfplane}
\bil{z_k}{u_y}\ge-o(\eps_k).
\end{equation}

First let $q_k\in l$. Then~\eqref{eq:halfplane} is true for points $y$ of $F_1$ and of $F_2$. We choose two points in $F_1$ and two points in $F_2$ such that the four directions $u_y$ are not contained in a half plane, uniformly in $k$. Then $|z_k|=o(\eps_k)$. So $\zeta_k\to0$ uniformly on compact subsets of $l$.

Now let $q_k\in F_i\setminus l$ be arbitrary. We have~\eqref{eq:halfplane} for the points $y$ of $F_i$. Let $y_k$ be the foot of the perpendicular from $q_k$ to $l$. By the first case $x_k(y_k)=x(y_k)+o(\eps_k)$. The vector $x_k(\hat q_k)-x_k(y_k)$ differs from $x(q_k)-x(y_k)$ by $o(\eps_k)$, and the latter is a vector in the space $H_i$ whose directions are uniformly spacelike. For the distance $d'$ of two points $y,y'$ of $\AdS$ we have $\bil{y-y'}{y-y'}=4\sinh^2(d'/2)$. Hence $d'$ changes by at most $o(\eps_k)$, also if $q_k$ is very close to $l$, and with Lemma~\ref{lem:chord}
\[
d_+(\hat q_k,y_k)\le d_+(q_k,y_k)+o(\eps_k).
\]
By convexity we obtain~\eqref{eq:halfplane} for the direction of $y_k$. This direction and those of two suitable points in $F_i$ are not contained in a half plane, uniformly in $k$, and we get $|z_k|=o(\eps_k)$ again.

\emph{The case $P_1=P_2$ at a boundary curve.} We conjugate $N_k$ by $1+O(\eps_k)$ such that $A_1=0$. The boundary curve lies in the contact of $N_k$ (Proposition~\ref{prop:baire}(i)), and on the side of the contact component $\zeta_k\to0$ uniformly up to $l$ (Corollary~\ref{cor:transfer}(c)). On the strip $x_k=B_kx$ with a constant $B_k$, so $B_k=1+o(\eps_k)$, and the plane $P_1^k$ of the strip of $x_k$ is $o(\eps_k)$-close to $P_1$; it supports $K_{+,k}$. So near a point of $l$ the height of $\St_{+,k}$ over $P_1$ on the side of $F_2$ is at most $o(\eps_k)$. On the other hand $K_{+,k}$ contains the points of $x_k(l)$, of height $o(\eps_k)$, and points within $C\eps_k$ of the points of $F_2$ at a fixed distance $r_1$ from $x(l)$; by convexity the height at the distance $r_0$ from $x(l)$ is at least $-C\eps_kr_0/r_1-o(\eps_k)$. Hence it is $o(\eps_k)$ for $r_0\to0$, which is Step~1. By Lemma~\ref{lem:twofaces} with $A=A_1=0$ the field on $F_2$ is zero, so $\zeta_k(y)$ is normal to $P_2$ up to $o(1)$ for $y$ in the interior of $F_2$. With this, Step~2 applies unchanged.
\end{proof}

\subsection{Summary}
At the points of the lifts of atoms considered in Lemma~\ref{lem:atleaf} we define $\Zh=\eta_A$ with $A$ as in Lemma~\ref{lem:twofaces}, in the coordinates of the chart; this is the limit of $\Zh_k$ by Lemma~\ref{lem:atleaf}. We define a field $w$ on $\GG_+$ by
\[
w(p,n)=\begin{cases}w_F(p)&\text{if $p$ is a point of a face $F$ of the polyhedral part and $n=n_F$},\\ \pr_n\Zh(p)&\text{otherwise.}\end{cases}
\]
If both cases apply, the definitions agree by Lemmas~\ref{lem:faces} and~\ref{lem:twofaces}; for the atoms we use that $w_{F_1}$ and $w_{F_2}$ are given by $A$. On the lifts of the contact components the second case applies everywhere, with $\Zh=J(Ax)'/x_0$. On $\GG_-$ we define $w$ in the same way.

\begin{lemma}\label{lem:convergence}
The field $w$ is continuous. If $(p_k,n_k)\in\GG_k$ converges to $(p,n)\in\GG_+$, then $w_k(p_k,n_k)\to w(p,n)$, uniformly on compact sets.
\end{lemma}
\begin{proof}
Continuity follows from the definition, from Lemma~\ref{lem:twofaces}, and from the continuity of $Ax$ (Corollary~\ref{cor:transfer}(c)). Let $p_k=M(\bar x_k(q_k))$, and let $q_k\to q$ with $M(x(q))=p$. If $p$ is in the interior of a face of the polyhedral part, the assertion is Lemma~\ref{lem:faces}. If $p$ is on the lift of an atom as in Lemma~\ref{lem:atleaf}, it follows from that lemma. If $p$ is in a lift of a contact component, it follows from Corollary~\ref{cor:transfer}(c), points on leaves included. Let $p$ be a vertex or on a compact edge. If $q_k$ is this vertex or a point of a compact edge, then $\Zh_k(q_k)$ converges to $\Zh(p)$ by~\eqref{eq:Zlimit}. If $q_k$ is a point of a face $F$ of $\St_+$ that is not on such an edge, then $n_k\to n_F$ by Lemma~\ref{lem:frames}(b), and the assertion follows from Lemma~\ref{lem:faces}. The uniformity follows by a compactness argument.
\end{proof}

\subsection{Positivity}
\begin{lemma}\label{lem:finitek}
Let $D\subset\Sh_+$ be a disc that is convex for $d_+$. There is $k_0$ such that for $k\ge k_0$ the surface $M(\bar x_k)$ is locally convex over a neighbourhood of $D$, and the following holds. Let $U$ be open with compact closure in the part of $\GG_k$ over $D$, $\eta$ a Killing field, and $w_k^\eta\ne0$ on $\partial U$. Then $\deg(U,w_k^\eta)\ge0$, and $\deg(U,w_k^\eta)\ge j$ if $U$ contains $j$ non-degenerate zeros in vertex cells $\{v\}\times N_v$ with $\Zh_k(v)\neq\eta(v)$.
\end{lemma}
\begin{proof}
(1) \emph{Approximation.} The disc $D$ meets finitely many lifts $\Sit_i$ of contact components and finitely many lifts of atoms. The regions that they cut out of $D$ form a tree, because $D$ is convex and each lift of a boundary curve is a geodesic that separates $\Sh_+$; so $D\cap\Sit_i$ is convex, and every leaf meets $D$ in at most one arc.

On $D\cap\Sit_i$ the map $x$ is a pleated disc with the bending $\beta$ restricted to $D$, a family of disjoint geodesic arcs with a transverse measure. We choose finite atomic measures $\beta^{(j)}$ on finitely many arcs of the support of $\beta$ in $D$, avoiding the flat strips and keeping the internal atoms with their weights, that converge weakly to the restriction of $\beta$, with the arcs converging in the sense of Hausdorff; likewise $\beta_k^{(j)}$ for $\beta_k$. Bending the hyperbolic disc $D\cap\Sit_i$ along finitely many disjoint arcs with non-negative weights gives an isometric locally convex polyhedral map $x^{(j)}$, respectively $x_k^{(j)}$. We normalize it to agree with $x$, respectively $x_k$, on the flat strip at the boundary lift through which $D\cap\Sit_i$ is entered from the root of the tree.

Beyond each further boundary lift $\tilde c$ we continue by $C_jx$, respectively $C_{k,j}x_k$, where $C_j$ is the isometry with $x^{(j)}=C_jx$ on the flat strip of $\tilde c$; this is well defined because the approximating arcs avoid the strips. On the polyhedral part $x^{(j)}=x$ and $x_k^{(j)}=x_k$ up to these isometries.

The result is consistent, because the regions form a tree, it is isometric for $d_+$, it has the same wedges at the boundary lifts, since both sides of $\tilde c$ near $\tilde c$ are moved by the same $C_j$, and $x^{(j)}\to x$, $x_k^{(j)}\to x_k$, $C_j\to\id$, $C_{k,j}\to\id$ uniformly on $D$ as $j\to\infty$, since product integrals of finitely many bendings converge to the bending of the measure. The vertex cells of the polyhedral part are unchanged up to $C_j$ and $C_{k,j}$.

(2) \emph{Midpoint surface.} Let $\bar x^{(j)}=\frac12(x^{(j)}+x_k^{(j)})$ and $\xi^{(j)}=x_k^{(j)}-x^{(j)}$. Both maps are isometric immersions of the same disc with the same metric, so $\bil{x^{(j)}}{x^{(j)}}=\bil{x_k^{(j)}}{x_k^{(j)}}$ and $\bil{dx^{(j)}}{dx^{(j)}}=\bil{dx_k^{(j)}}{dx_k^{(j)}}$ give $\bil{\bar x^{(j)}}{\xi^{(j)}}=0$ and $\bil{d\bar x^{(j)}}{d\xi^{(j)}}=0$. On each cell of the common refinement of the two finite systems of arcs and of the triangulation of the polyhedral part (Lemma~\ref{lem:nearby}(b)), $x^{(j)}$ is planar and $x_k^{(j)}=B'x^{(j)}$ with a constant $B'$, so $\bar x^{(j)}$ and $\xi^{(j)}$ are linear on the cone over the cell and Lemma~\ref{lem:pogorelov} applies. Arcs of the two systems may cross; crossings are vertices of the refinement.

(3) \emph{Local convexity.} Fix $k$. For $j\ge j_0(k)$, on each cell of the refinement away from the atoms, the isometry between $x^{(j)}$ and $x_k^{(j)}$ is within any given distance of the isometry $R^k_q$ between $x$ and $x_k$ there; at an arc of only one system it jumps by a bending of the small weight of that arc. The isometries $R^k_q$ are close to the identity for large $k$ away from atoms and at compact edges and vertices, and close to boosts of bounded angle at atoms (Lemma~\ref{lem:frames}). So Lemma~\ref{lem:edge} gives strict convexity of $\bar x^{(j)}$ across every edge where $\vartheta_e+\vartheta'_e>0$, and the graph argument of Lemma~\ref{lem:midpoint} makes $M(\bar x^{(j)})$ a graph over a fixed spacelike plane of a continuous piecewise linear function that is convex across each edge; at crossing points we restrict to segments that avoid the vertices and take limits. Such a function is convex, so $M(\bar x^{(j)})$ is locally convex.

(4) \emph{Degree.} Lemma~\ref{lem:positive} gives $\deg\ge0$, and $\deg\ge j'$ with $j'$ vertex zeros, for $\bar x^{(j)}$ on every open set with compact closure and no zero on its boundary. As $j\to\infty$, the parallel surfaces of $M(\bar x^{(j)})$, which have a uniform $C^{1,1}$ bound and converge in the sense of Hausdorff, converge in $C^1$ to that of $M(\bar x_k)$, which is therefore locally convex; the normal bundles converge under homeomorphisms close to the identity, and the fields of $\bar x^{(j)}$ converge to $w_k$ uniformly over $D$. Since $w_k^\eta\ne0$ on $\partial U$, the degree is stable. Vertex zeros with $\Zh_k(v)\ne\eta(v)$ are non-degenerate and persist, as the vertex cells are unchanged up to $C_j$. We take $j\to\infty$ first, at fixed $k\ge k_0$.
\end{proof}

\begin{corollary}\label{cor:posdeg}
Let $\eta$ be a Killing field of $\R^3$ and $w^\eta$ the field that is defined like $w$ for $\Zh-\eta$. Let $U\subset\GG_+$ be open with compact closure such that $w^\eta$ has no zero on $\partial U$. Then $\deg(U,w^\eta)\ge0$. If there are $j$ different vertices $v_i$ and vectors $n_i$ in the interior of their normal cones such that $(M(x(v_i)),n_i)\in U$ is a zero of $w^\eta$ and $\Zh(v_i)\neq\eta(M(x(v_i)))$, then $\deg(U,w^\eta)\ge j$. The same is true for $\GG_-$.
\end{corollary}
\begin{proof}
The set $U$ lies over a compact convex disc $D$. By Lemma~\ref{lem:midpoint} and step (4) of the proof of Lemma~\ref{lem:finitek} there are homeomorphisms from a neighbourhood of the closure of $U$ to open subsets of $\GG_k$ that converge to the identity, and by Lemma~\ref{lem:convergence} the fields $w_k^\eta$ converge to $w^\eta$ under these homeomorphisms. So for large $k$ the degree of $w^\eta$ on $U$ is that of $w^\eta_k$ on the image $U_k$ of $U$, and it is non-negative by Lemma~\ref{lem:finitek}. The zeros at the vertices $v_i$ are zeros of the gradient of a linear function on the sphere, and they are non-degenerate. Hence $w_k^\eta$ has zeros $(M(\bar x_k(v_i)),n_{i,k})$ with $n_{i,k}\to n_i$, and the second statement follows from Lemma~\ref{lem:finitek}.
\end{proof}
\section{Normals and the field near the limit set of a contact component}\label{sec:normals}

Let $N$ and $N_k$ be as in Proposition~\ref{prop:baire}, and $\zeta=Ax$ on each lift of a contact component (Corollary~\ref{cor:transfer}). Let $\Sigma$ be a contact component of $\mathsf s_+$; the case of $\mathsf s_-$ is the same after time reversal. Let $\Sit$ be a lift with the stabilizer $\Gamma_\Sigma$ and the limit set $\Lambda_\Sigma\subset\Lambda$, which is the set of the end points of $x(\Sit)$ in $\Lambda$, and let $\mathcal L$, $\tau$, $p_0$ and $d_0$ be as in Section~\ref{sec:transfer}. For $q\in\Sit$ let $G=G_q=[p_0,q]$, which is contained in the convex set $\Sit$, and $t=d(p_0,q)$, where $d$ is the distance of $m$. For $\la\in\Lambda_\Sigma$ let $r_\la=[p_0,\la)$ be the ray. For a leaf $L$ of the lift of $\mathcal L$ let $d_L=d(p_0,L)$; then $d_L\ge d_0$. We denote by $\beta$ also the bending measure of the restriction of $\beta_+$ to the interior of $\Sigma$, internal atoms included. Let $\mathrm{Sep}(p_0,q)$ be the set of the leaves of the lift of $\mathcal L$ that separate $p_0$ from $q$, each of which crosses $G$ exactly once, and $\mathrm{Sep}(p_0,\la)$ the set of the leaves that separate $p_0$ from $\la$, that is, $\la$ lies in the open arc of the circle beyond the leaf.

Let $D_\Sigma$ be a compact fundamental domain of $\Sit$ for $\Gamma_\Sigma$. For a point $z\in\Sit$ let $k_z\in\theta(\Gamma_\Sigma)$ with $k_z^{-1}z\in D_\Sigma$. By \emph{the frame at $z$} we mean that the isometry $k_z^{-1}$ is applied, and \emph{normalized} means divided by the Euclidean norm. For $d\in[0,t]$ the frame at $d$ is the frame at $G(d)$. By the compactness of $D_\Sigma$, the support duals of $K_+$ at the points of $x(D_\Sigma)$ form a compact set of spacelike duals, since a null support dual at a point of $\Omt$ would pair with $\Lambda$ with both signs or be a point of $\Lambda$, which pairs strictly negatively with $\Omt$; and the points of $x(D_\Sigma)$ pair with every point of $\Lambda$ by at most $-c$.

In this section and in the next two the constants $C$ and $c$ depend only on $N$, that is, on $\theta$, the surfaces $S_\pm$ and the marking, on the contact component $\Sigma$ and its lift, on the train track $\tau$, on the base point $p_0$, and on the choices stated where they are made. They do not depend on $k$, on points $q$ or $\la$, on depths $d$, $D$, $t$ or $r$, or on Killing fields $\eta$, unless this is written, as in $C(S_0)$, $C(\varrho)$ or $C(\eta)$.

\subsection{One-sidedness of cells}\label{sec:onesided}
For $\la\in\Lambda$ let $\mathbb W_\la=\la^\perp/\R\la$, a Lorentzian plane. Every dual $\nu\in\la^\perp$ is written as $\nu=s\la+w$ with $w\in\mathbb W_\la$; only the class of $w$ matters. Let $N^*_\la$ be the closed convex cone of the duals $\nu$ of the support planes of $\Kb$ at $M(\la)$, with $\bil\nu\cdot\le0$ on $\Kb$, and $N_\la$ the corresponding set of exterior unit normals, the \emph{cell} over $\la$. For $\la\in\Lambda$ let
\[
n_\la=\frac{J\la'}{|J\la'|},
\]
the exterior chart normal of the plane $\la^\perp$; it belongs to $N_\la$, because $\bil\la\cdot\le0$ on the closure of $\Omt$.

\begin{lemma}\label{lem:onesided}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\nu\in N^*_\la$ the class $w$ is $0$ or timelike.
\item Limits of support duals at points of $\St_+$ that tend to $\la$ have $w$ past-timelike or $0$; limits from $\St_-$ have $w$ future-timelike or $0$.
\item Either all $w$ in $N^*_\la$ are past or $0$, and we call the cell \emph{one-sided for $S_+$}; it is a compact convex subset of the sphere with $n_\la$ as an extreme point (by Lemmas~\ref{lem:uvector}(c), \ref{lem:corner} and~\ref{lem:joining} it is a point, a segment or a triangle). Or all are future or $0$, and the cell is one-sided for $S_-$. Or $N^*_\la$ is the cone spanned by $\nu_-$ and $\nu_+$ with $w(\nu_\pm)=\pm cw_0$ and $\nu_-+\nu_+=s\la$, $s>0$: the cell is a segment $[n_-,n_+]$ with $n_\la$ in its interior, $[n_\la,n_+]$ is approached only from $\GG_+$, and $[n_\la,n_-]$ only from $\GG_-$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A plane $\nu^\perp$ with $\bil\nu\nu>0$, that is, a timelike plane, meets the boundary of $\AdS$ in the graph of an orientation reversing projective map, which crosses $\Lambda$, the graph of an orientation preserving homeomorphism, and $\bil\nu\cdot$ changes sign there; so it is not a support plane. A null vector $\nu\ne0$ gives the two light lines through $[\nu]$; if $[\nu]$ is not in $\Lambda$, then $\Lambda$ crosses them and $\bil\nu\cdot$ changes sign; so $[\nu]\in\Lambda$, and since $\bil\nu\la=0$ and $\Lambda$ is acausal, $[\nu]=\la$, that is, $w=0$. So support duals with $w\ne0$ have $\bil ww=\bil\nu\nu<0$.

(b) For $q\in\Sh_+$ the support dual $\nu_q$ at $x(q)$ is past directed, as $\St_+$ is the future boundary, so $\bil{\nu_q}{\mathcal Kx(q)}>0$, where $\mathcal K$ is the field of Section~\ref{sec:notation}. In the limit, after normalization, $\bil w{\mathcal K\la}\ge0$. Here $\mathcal K\la\in\la^\perp$, since $\mathcal K$ is skew, and the pairing is well defined modulo $\la$. As $\mathcal K$ is an isometry, $\bil{\mathcal K\la}{\mathcal K\la}=0$; for $\la=a\otimes b$ we have $\mathcal K\la=(J_0a)\otimes b$, which is not a multiple of $\la$. So $\mathcal K\la$ is a non-zero null vector of $\mathbb W_\la$, and it is future directed, as a limit of the future timelike vectors $\mathcal KX$. A timelike $w$ has $\bil w{\mathcal K\la}\ne0$, and $\bil w{\mathcal K\la}>0$ if and only if $w$ is past directed. Hence a timelike limit $w$ is past directed. For $S_-$ we reverse the time.

(c) Near $M(\la)$ the boundary of $\Kb$ is the graph of a convex Lipschitz function $f$ over a plane transverse to the segment from $M(\la)$ to an interior point of $\Kb$; in general not over a support plane, since the projection along a normal on the boundary of the normal cone can collapse a face. The curve $\Lambda$ is the graph of a monotone map, hence rectifiable, and its projection to the base plane is a set $Z$ of measure zero. By Lemma~\ref{lem:clarke} with this $Z$, the subdifferential of $f$ at the base point of $M(\la)$ is the convex hull of the limits of gradients at differentiability points outside $Z$. Since $(g,-1)$ is normal to the epigraph if and only if $g$ is in the subdifferential, $N^*_\la$ is the closed convex cone generated by the limits of duals at points of $M(\St_+)\cup M(\St_-)$ near $M(\la)$ at which the boundary of $\Kb$ has a unique support plane. By (b) such limits from $\St_+$ have $w$ past or $0$, and those from $\St_-$ have $w$ future or $0$; convex combinations of past vectors are past or $0$, and the same for future vectors. If a past $w_1$ and a future $w_2$ both occur among the limits, the segment between them in $\mathbb W_\la$ passes from the past cone to the future cone; by (a) it passes through $0$, so $w_1$ and $w_2$ are opposite. Hence the three cases. In the third, $\nu_-+\nu_+$ has $w=0$, so it is $s\la$, and $s>0$ since $\Kb$ has interior points; $n_\la$ is then an interior point of the segment. The statement on the approach is (b).
\end{proof}

Every extreme ray of $N^*_\la$ is a limit of duals at regular points of $\St_+\cup\St_-$, by the last statement of Lemma~\ref{lem:clarke}.

\subsection{Heights and normals}
For $q\in\Sit$ let
\[
S_1(q)=\int_{\mathrm{Sep}(p_0,q)}\sinh(d_L)\,d\beta(L),\qquad S_1(\la)=\int_{\mathrm{Sep}(p_0,\la)}\sinh(d_L)\,d\beta(L)
\]
for $\la\in\Lambda_\Sigma$. From now on $\kappa$ denotes the curvature measure of $x\circ G$ (Section~\ref{sec:heights}) on the open arc $G((0,t))$, so an atom through the end point $q$ is not counted.

\begin{lemma}\label{lem:heights}
Let $\nu$ be a support dual of $K_+$ at $x(q)$ and $h(s)=-\bil\nu{x(G(s))}$ for $s\in[0,t]$. Then
\[
h(s)\ge\int_{[s,t)}\sinh(\sigma-s)\,d\kappa(\sigma)\qquad\text{and}\qquad h(0)\ge c\,S_1(q).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:heightsode}, $h''=h+\varkappa_\nu$ with $\varkappa_\nu\ge\kappa$, $h\ge0$ and $h(t)=0$. The function $g(s)=\int_{[s,t)}\sinh(\sigma-s)\,d\kappa(\sigma)$ solves $g''=g+\kappa$ with $g(t)=g'(t)=0$, and $h-g$ satisfies $(h-g)''\ge h-g$, $(h-g)(t)=0$ and $(h-g)'(t-)\le0$; so $h\ge g$. At $s=0$ a crossing at the distance $s_c$ from $p_0$ contributes $\sinh(s_c)\sin(\vartheta)\,2\tanh(w/2)/w$ per unit of weight, and in the hyperbolic right triangle with the vertices $p_0$, the foot of the perpendicular from $p_0$ to $L$, and the crossing point, which lies in the convex region $\Sit$, we have $\sin\vartheta=\sinh(d_L)/\sinh(s_c)$. With $2\tanh(w/2)/w\ge c$ for bounded $w$ we obtain $h(0)\ge c\,S_1(q)$.
\end{proof}

Let $a\in(0,1]$ be the H\"older exponent of Lemma~\ref{lem:TV}, and put $a'=2a/(1+a)$ and $a''=a/(1+a)$.

\begin{lemma}\label{lem:normals}
There are $C,a_1>0$ such that for $q\in\Sit$ and every support dual at $x(q)$
\[
\sin\angle(n,n_{\la_q})\le C\bigl((1+S_1(q))^{-a_1}+e^{-a_1t}\bigr),
\]
where $n$ is the exterior chart normal of the dual, and $\la_q$ is a point of $\Lambda$ with $|x(q)/|x(q)|-\la_q|\le Ce^{-ct}$, which exists by Lemma~\ref{lem:infinity}(a) and~\eqref{eq:lagamma}. Here $a_1=\min(a'a'',c\,a'')$, with $c$ the rate in Lemma~\ref{lem:infinity}(a) and~\eqref{eq:lagamma}.
\end{lemma}
\begin{proof}
Let $\nu$ be the dual with $\bil\nu\nu=-1$ and $K=|\nu|$ its Euclidean norm as a matrix, in the base chart.

(1) $K\ge c\,S_1(q)-C$. Indeed $|\bil\nu{x(p_0)}|\le CK$, and $-\bil\nu{x(p_0)}=h(0)\ge c\,S_1(q)$ by Lemma~\ref{lem:heights}.

(2) \emph{Quasi-tangency.} Let $\nu^\circ=\nu/K$. Then $\det\nu^\circ=1/K^2$, so its smaller singular value is at most $C/K^2$, and $\nu^\circ=\xi^\circ+O(K^{-2})$ with $\xi^\circ=\pm a\otimes b$ of rank one, where $a$ and $b$ are unit vectors with the angles $\vartheta_a$ and $\vartheta_b$. For $z\in\Lambda$ we write $z=a(\sigma)\otimes b(\varphi(\sigma))$. For rank one matrices, $\bil{a\otimes b}{a^\dagger\otimes b^\dagger}=-\frac12\sin(\vartheta_a-\vartheta_a^\dagger)\sin(\vartheta_b-\vartheta_b^\dagger)$. The acausality of $\Lambda$, that is, $\bil z{z'}<0$ for $z\ne z'$ in $\Lambda$, with $\varphi$ increasing, fixes the sign: for $\xi^\circ=+a\otimes b$ the support condition $\bil{\nu^\circ}z\le0$ gives
\[
\sin(\vartheta_a-\sigma)\sin(\vartheta_b-\varphi(\sigma))\ge-CK^{-2}\qquad\text{for all }\sigma .
\]
The sign $\xi^\circ=-a\otimes b$ is impossible for large $K$: then the support condition would give $\sin(\vartheta_a-\sigma)\sin(\vartheta_b-\varphi(\sigma))\le CK^{-2}$ for all $\sigma$, but for every $(\vartheta_a,\vartheta_b)$ the left side is positive on an arc, and its maximum is bounded from below by a constant $c_0>0$ that depends only on $\varphi$, by compactness. Suppose that $\vartheta_b=\varphi(\vartheta_a)-D'$ with $0<D'\le\pi/2$; the other sign is symmetric. For $\sigma$ between $\varphi^{-1}(\varphi(\vartheta_a)-D'/2)$ and $\vartheta_a$ the two factors have opposite signs, and the second has a modulus of at least $\sin(D'/2)$; by Lemma~\ref{lem:TV}, $\vartheta_a-\varphi^{-1}(\varphi(\vartheta_a)-D'/2)\ge c\,D'^{1/a}$. Taking $\sigma$ at the left end gives $c\,D'^{1+1/a}\le CK^{-2}$. So $\xi^\circ$ is within $CK^{-a'}$ of the point $\la_*=(\vartheta_a,\varphi(\vartheta_a))$ of $\Lambda$.

(3) $\bil{\nu^\circ}{x(q)/|x(q)|}=0$ and $|x(q)/|x(q)|-\la_q|\le Ce^{-ct}$ give $|\bil{\la_*}{\la_q}|\le C(K^{-a'}+e^{-ct})$. With $\la_q=(\sigma_q,\varphi(\sigma_q))$, $y_1=|\vartheta_a-\sigma_q|$ and $y_2=|\varphi(\vartheta_a)-\varphi(\sigma_q)|$, this says $y_1y_2\le C(K^{-a'}+e^{-ct})$; with $y_2\le Cy_1^a$ and $y_1\le Cy_2^a$ (Lemma~\ref{lem:TV}) the larger of $y_1,y_2$ is at most $C(K^{-a'}+e^{-ct})^{a''}$. So $|\la_*-\la_q|\le C(K^{-a'}+e^{-ct})^{a''}$.

(4) The chart normal of $(\nu^\circ)^\perp$ is $J(\nu^\circ)'/|J(\nu^\circ)'|$, and the spatial part of a null vector of unit norm has a norm of at least $c$. So $n$ is within $CK^{-a'}$ of $n_{\la_*}$, which is within $C|\la_*-\la_q|$ of $n_{\la_q}$, since $\la\mapsto n_\la$ is Lipschitz. With (1) this is the claim.
\end{proof}

The same argument, applied in any frame, gives the following statement, in which only $\bil\nu z\le0$ on $\Lambda$ is used.
\begin{equation}\label{eq:Q}
\begin{minipage}{0.86\textwidth}
\emph{If $\nu$ is a support dual of $K_+$ with Euclidean norm $K\ge K_0$, then $\nu/K$ is within $CK^{-a'}$ of a point of $\Lambda$.}
\end{minipage}
\end{equation}

\begin{lemma}\label{lem:normalscons}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\sin\angle(n,n_{\la_q})\ge c'$ for a support dual at $x(q)$ and $t\ge t_0(c')$, then $S_1(q)\le C(c')$; for $t\le t_0$, trivially $S_1(q)\le C(t_0)$.
\item If $q_j\to\la$ in $\Sit\cup\Lambda_\Sigma$ with $q_j\in\Sit$, or $\la_j\to\la$ in $\Lambda_\Sigma$, then $S_1(\la)\le\liminf S_1(q_j)$, respectively $S_1(\la)\le\liminf S_1(\la_j)$.
\item Let $b(R)$ be the $\beta$-mass of the leaves $L\in\mathrm{Sep}(p_0,q)$, or $\mathrm{Sep}(p_0,\la)$, with $d_L\in[R,R+1)$. Then $b(R)\le\min(C,CS_1e^{-R})$, with $S_1=S_1(q)$ or $S_1(\la)$, and the total crossed mass is at most $C(1+\log(1+S_1))$. Moreover $S_1(q)\le C(1+t)e^t$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) follows from Lemma~\ref{lem:normals}. (ii) Every leaf that separates $p_0$ from $\la$ separates $p_0$ from $q_j$, respectively from $\la_j$, for large $j$; we apply the lemma of Fatou. (iii) The leaves in question are nested, each separating $p_0$ from the next; let $L_1$ be the last of them. The perpendicular segment from $p_0$ to $L_1$ has a length less than $R+1$ and crosses all of them, each at a point at the distance at least $R$ from $p_0$, since otherwise $d_L<R$; so they all cross a geodesic arc of length at most $1$, and $b(R)\le C$. Also $b(R)\le S_1/\sinh(\max(R,d_0))$, as $d_L\ge d_0$ for all leaves. Hence $b(R)\le\min(C,CS_1e^{-R})$, and summing over $R$ the total crossed mass is at most $C(1+\log(1+S_1))$. Finally the mass crossed by $G$ is at most $C(1+t)$, and $\sinh d_L\le e^t$ for the leaves that cross $G$.
\end{proof}

\subsection{Shadows, curvature, the earthquake inequality, heights in a window}
\begin{lemma}\label{lem:shadows}
Let $o\in\Sit$ and $a_\circ,b_\circ\in\Sit\cup\Lambda_\Sigma$ with the Gromov product $(a_\circ|b_\circ)_o\ge r$ for the metric $m$. Then, in the frame at $o$, the normalized chart points of $x(a_\circ)$ and $x(b_\circ)$, or of $a_\circ$ and $b_\circ$ if they are ideal, are within $Ce^{-cr}$ of each other.
\end{lemma}
\begin{proof}
We may assume that $r\ge C_0$. Let $z$ be the point of $[o,a_\circ)$ at the distance $r-C_0$ from $o$, and $\gamma\in\Gamma_\Sigma$ with $\theta(\gamma)=k_o^{-1}k_z$. Then $(a_\circ|o)_z\le C$ and $(b_\circ|o)_z\le C$, because triangles are thin, so in the frame at $z$ the points $a_\circ,b_\circ$ lie at a visual angle of at least $c$ from the direction of $o$. The repelling point $\mu(\gamma)\in\Lambda$ of $\theta(\gamma)$ is, up to $Ce^{-c|\gamma|}$, the boundary point in that direction. The boundary map from the visual circle at a point of $D_\Sigma$ to $\Lambda_\Sigma$ is a homeomorphism, uniformly, since there is one map and $D_\Sigma$ is compact. So the normalized points $X_a,X_b$ of $k_z^{-1}x(a_\circ)$ and $k_z^{-1}x(b_\circ)$ lie in a compact set of normalized points of the closure of $x(\Sit)\cup\Lambda_\Sigma$ at a distance of at least $c$ from $\mu(\gamma)$, on which $\bil X{\mu(\gamma)}\le-c$, because points of $\Omt$ and points of $\Lambda$ other than $\mu(\gamma)$ pair negatively with $\mu(\gamma)$. By Lemma~\ref{lem:infinity}(a), with $X_a$ and $X_b$ in place of $Y_0$, we have $\theta(\gamma)X/|\theta(\gamma)X|=U+O(e^{-c|\gamma|})$ for both, and $|\gamma|\ge cr$.
\end{proof}

\begin{lemma}\label{lem:window}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $d\in[0,t]$, $\kappa([d-1,d+1])\le C\,S_1(q)e^{-d}$.
\item \emph{(Earthquake inequality.)} Let $\mathrm{Eq}$ be the left or the right earthquake map of $(\mathbb H^2_m)$ along $\beta$, normalized on a gap. For $p,q$ in gaps, $|d(\mathrm{Eq}\,p,\mathrm{Eq}\,q)-d(p,q)|$ is at most the $\beta$-mass of the leaves that cross $[p,q]$.
\item If $a_\circ,b_\circ\in\Sit$ and the $\beta$-mass of the leaves that cross $[a_\circ,b_\circ]$ is at most $M_0$, then in the frame at $a_\circ$, $|x(b_\circ)|\ge c\,e^{d(a_\circ,b_\circ)-M_0}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A leaf $L$ of weight $w$ crossed at the depth $s\in[d-1,d+1]$, $s<t$, has $s\ge d_L\ge d_0$ and $\sin\vartheta=\sinh(d_L)/\sinh(s)$, so its contribution to $\kappa$ is at most $w\sinh(d_L)/\sinh(s)\le Cw\sinh(d_L)e^{-d}$. Summing over the leaves of $\mathrm{Sep}(p_0,q)$ gives $\kappa([d-1,d+1])\le C\,S_1(q)e^{-d}$. An atom at $q$ is never needed: \eqref{eq:gronwall} below involves only open intervals and $\kappa(\{d\})$ with $d<t$, and the function $f_q$ of Section~\ref{sec:ucoef} vanishes on leaves through $x(q)$.

(b) For finitely many leaves $L_i$ that cross $[p,q]$ at points $c_i$ with weights $w_i$, the map $\mathrm{Eq}$ maps the pieces of $[p,q]$ between the crossings isometrically, and consecutive images are offset by the translation of length $w_i$ along $\mathrm{Eq}(L_i)$ at the point $\mathrm{Eq}(c_i)$ of the axis. So $d(\mathrm{Eq}\,p,\mathrm{Eq}\,q)\le d(p,q)+\sum w_i$. The inverse map is an earthquake along the image lamination with the same weights, which gives the reverse inequality. General measures are treated by approximation.

(c) Let $\gamma\in\Gamma_\Sigma$ with $\theta(\gamma)=k_{a_\circ}^{-1}k_{b_\circ}$. Then $x(b_\circ)$ in the frame at $a_\circ$ is $\theta(\gamma)$ applied to the point $k_{b_\circ}^{-1}x(b_\circ)$ of $x(D_\Sigma)$, and by Lemma~\ref{lem:infinity}(a) its norm is at least $c|\gamma_l||\gamma_r|\ge c\exp((d_l+d_r)/2)$, where $d_l$ and $d_r$ are the displacements of a base point under the two factors of $\theta(\gamma)$. By Lemma~\ref{lem:messform} these factors are conjugate to $\rho^{l,r}_\beta(\gamma)=E^{l,r}_\beta(p'_0,\gamma p'_0)\rho_m(\gamma)$, whose displacement at a point $p'_0\in D_\Sigma$ is the distance between $\mathrm{Eq}^{l,r}(p'_0)$ and $\mathrm{Eq}^{l,r}(\gamma p'_0)$. By (b) this is at least $d(p'_0,\gamma p'_0)-\beta(\text{leaves crossing }[p'_0,\gamma p'_0])\ge d(a_\circ,b_\circ)-M_0-C$.
\end{proof}

\begin{lemma}\label{lem:Fbound}
Let $d\in[0,t)$, and let $\nu$ be a support dual of $K_+$ at $x(G(d))$ such that one of the one-sided derivatives $h'(d-)$, $h'(d+)$ of $h=-\bil\nu{x(G(\cdot))}$ vanishes: $\nu$ is the dual of the plane of a face that contains $G(d)$ in its interior or on one side, or the unique support dual at a leaf through $G(d)$ that is not closed, or one of the two face duals at an atom through $G(d)$. In the frame at $d$ let $\hat x_q$ and $\hat y$ be the normalized points of $x(q)$ and $x(p_0)$. Then
\[
|\bil\nu{\hat x_q}|+|\bil\nu{\hat y}|\le\mathsf F_d:=C\min\bigl(1,(1+d)^2((1+S_1(q))e^{-d})^{b_0}\bigr),\qquad b_0=\min(1/2,c/4),
\]
with $c$ the rate of Lemma~\ref{lem:shadows}. If $S_1(q)\le S_0$, the left side is also at most $C(S_0)(1+d)^2e^{-d}$; on $\{S_1\le S_0\}$ we use $\mathsf F_d:=C(S_0)(1+d)^2e^{-d}$ instead, and all statements below that use $\mathsf F_d$ hold with either choice. The same holds if $q$ is replaced by $\la\in\Lambda_\Sigma$, with the ray in place of $G$ and $S_1(\la)$ in place of $S_1(q)$. Moreover $\mathsf F_{d'}\le C\mathsf F_d$ for $d'\ge d$.
\end{lemma}
\begin{proof}
Heights are bounded by $C$ in every frame, because $\Kb$ is bounded in the chart of every frame by invariance and compactness, and $\nu$ is bounded in the frame at $d$; this gives the bound $C$.

\emph{Step 1: $\varkappa_\nu\le C(1+h)\kappa$.} Let $\sigma\in[0,t]$ and $\nu_i$ a support dual at $x(G(\sigma))$. In the frame at $\sigma$ the vector $\tilde\nu=k_\sigma^{-1}\nu$, a support dual of $K_+$ since $\theta(\Gamma_\Sigma)$ preserves $K_+$, has a Euclidean norm $K$; the point $X_\sigma=k_\sigma^{-1}x(G(\sigma))$ lies in $x(D_\Sigma)$, and $k_\sigma^{-1}\nu_i$ lies in a compact set. If $K\ge K_0$, then by~\eqref{eq:Q} $\tilde\nu/K$ is within $CK^{-a'}$ of a point $\la_*$ of $\Lambda$, and $-\bil{\la_*}{X_\sigma}\ge c_0$; so $h(\sigma)=-\bil{\tilde\nu}{X_\sigma}\ge K(c_0-CK^{-a'})\ge c_0K/2$ for $K\ge K_1$. Hence $K\le C(1+h(\sigma))$ and $-\bil\nu{\nu_i}=-\bil{\tilde\nu}{k_\sigma^{-1}\nu_i}\le C(1+h(\sigma))$. With the formula for the jumps in the proof of Lemma~\ref{lem:heightsode}, $\varkappa_\nu\le C(1+h)\kappa$.

\emph{Step 2: Gronwall.} On $[d,t]$ we have $h(d)=0$, $h\ge0$ and $h'(d+)-h'(d-)=\varkappa_\nu(\{d\})$; as one of $h'(d\pm)$ is $0$ and $h'(d-)\le0\le h'(d+)$, we get $h'(d+)\le\varkappa_\nu(\{d\})\le C\kappa(\{d\})$. The variation of constants formula gives $h(d+u)=h'(d+)\sinh u+\int_{(d,d+u)}\sinh(d+u-\sigma)\,d\varkappa_\nu(\sigma)$; an atom of $\varkappa_\nu$ at $d+u$ does not contribute. With the continuous function $z(s)=e^{-(s-d)}h(s)$ and $\sinh(s-\sigma)e^{-(s-d)}\le e^{-(\sigma-d)}/2$,
\[
z(s)\le C\kappa(\{d\})+C\int_{(d,s)}e^{-(\sigma-d)}\,d\kappa(\sigma)+C\int_{(d,s)}z(\sigma)\,d\kappa(\sigma).
\]
The first two terms are non-decreasing in $s$, so Gronwall's inequality for measures, with integrals over $(d,s)$, gives
\begin{equation}\label{eq:gronwall}
h(d+u)\le e^u\Bigl[C\kappa(\{d\})+C\int_{(d,d+u)}e^{-(\sigma-d)}\,d\kappa(\sigma)\Bigr]\exp\bigl(C\kappa((d,d+u))\bigr).
\end{equation}
The same holds backwards on $[0,d]$.

\emph{Step 3: window.} Let $r=(d-\log(1+S_1))/4$. If $r<r_0$, a fixed constant, then $\mathsf F_d=C$ is the trivial bound. Otherwise, by Lemma~\ref{lem:window}(a), $M_w:=\kappa([d-r,d+r])\le C(1+d)^2(1+S_1)e^{-d}e^r=C(1+d)^2((1+S_1)e^{-d})^{3/4}$. If $M_w>1$, then $(1+d)^2((1+S_1)e^{-d})^{1/2}\ge1/C$, and $\mathsf F_d=C$ is the trivial bound. If $M_w\le1$, \eqref{eq:gronwall} gives $h(d\pm r)\le Ce^rM_w\le C(1+d)^2((1+S_1)e^{-d})^{1/2}$; if $d+r>t$ or $d-r<0$, we replace $G(d\pm r)$ by $q$ or $p_0$, and the bound for these points follows in the same way. Every point of $\AdS$ has a Euclidean norm of at least $1$, so the normalized heights of $G(d\pm r)$ in the frame at $d$ are bounded by the same quantity.

\emph{Step 4: far points.} We have $(q|G(d+r))_{G(d)}=r$ and $(p_0|G(d-r))_{G(d)}=r$, so by Lemma~\ref{lem:shadows} the points $\hat x_q$ and $\hat y$ are within $Ce^{-cr}$ of the normalized points of $G(d+r)$ and $G(d-r)$ in the frame at $d$. Heights are Lipschitz, since $\nu$ is bounded in this frame, so $|\bil\nu{\hat x_q}|+|\bil\nu{\hat y}|\le C(1+d)^2((1+S_1)e^{-d})^{1/2}+C((1+S_1)e^{-d})^{c/4}$. This is the claim.

\emph{Step 5: bounded $S_1$.} If $S_1(q)\le S_0$, then $\kappa([0,t])\le CS_0$ by Lemma~\ref{lem:window}(a), and the $\beta$-mass crossed by $G$ is $M_0\le C(1+\log(1+S_0))$ by Lemma~\ref{lem:normalscons}(iii). By~\eqref{eq:gronwall} with $u=t-d$ and Lemma~\ref{lem:window}(c),
\[
\begin{aligned}
|\bil\nu{\hat x_q}|=h(t)/|x(q)|&\le C(S_0)\int_{[d,t]}e^{-(\sigma-d)}\,d\kappa(\sigma)\\
&\le C(S_0)\sum_{j\ge0}e^{-j}(1+d+j)S_0e^{-(d+j)}\le C(S_0)(1+d)e^{-d};
\end{aligned}
\]
backwards, $|\bil\nu{\hat y}|\le C(S_0)\int_{[0,d]}e^{-(d-\sigma)}\,d\kappa\le C(S_0)(1+d)^2e^{-d}$.

\emph{Rays.} Let $q\to\la$ along $r_\la$. Then $S_1(q)\le S_1(\la)$, and the bounds pass to the limit. The last statement holds because $(1+d)^2e^{-b_0d}$ is bounded by $C$ times its value at any smaller $d$.
\end{proof}

\subsection{The coefficient along the attracting direction}\label{sec:ucoef}
For $X=\hat x_q=x(q)/|x(q)|$, normalized in the base chart, or $X=\la\in\Lambda_\Sigma$, and $\hat y=x(p_0)$, let
\[
\mathcal U_X(Z)=\frac{\bil Z{\hat y}}{\bil X{\hat y}},\qquad\text{so that }Z=\mathcal U_X(Z)\,X+Z^\perp\text{ with }\bil{Z^\perp}{\hat y}=0,
\]
and $f_X(L)=\mathcal U_X(\mathsf R_LX)$; we write $f_q=f_{\hat x_q}$. The value $f_X(L)$ is invariant under simultaneous isometries. With $\mathsf R_L=\nu_L\wedge v_L$, where $\nu_L$ is a dual as in Lemma~\ref{lem:Fbound} at the point where $G$ crosses $L$, that of a face next to $L$ if $L$ is an atom or lies in a flat piece and the unique support dual otherwise, $P_L$ is its plane, which contains $x(L)$, and $v_L$ is the unit spacelike vector of $P_L$ orthogonal to $x(L)$, we have $f_X(L)=\pm(\bil X{v_L}\bil{\nu_L}{\hat y}-\bil X{\nu_L}\bil{v_L}{\hat y})/\bil X{\hat y}$. In the frame at the crossing depth $d$ of $L$ all these vectors are bounded and $|\bil X{\hat y}|\ge c$ by Lemma~\ref{lem:shadows}, as $X$ and $\hat y$ are close to distinct points; so by Lemma~\ref{lem:Fbound}
\begin{equation}\label{eq:fbound}
|f_X(L)|\le C(|\bil X{\nu_L}|+|\bil{\nu_L}{\hat y}|)\le C\mathsf F_d .
\end{equation}
The function $f_X$ vanishes on leaves through $x(q)$, since $\mathsf R_Lx(q)=0$, and on leaves that end at $\la$ if $X=\la$. In the frame at $d$, $f_X$ is $C$-Lipschitz in $L$ for the distance of geodesics through a compact set, and $(\mathsf R_LX)^\perp$ has a norm of at most $Ce^{-cd}$ in the base chart, because pushing forward from the frame at $d$ contracts all directions transverse to the attracting one (Lemma~\ref{lem:infinity}(a)).

\emph{Gaps along $G$.} Let $\mathfrak g$ be a gap of $\mathcal L$ that $G$ enters through its \emph{entry side} $\mathfrak g^-$ at the depth $d^-$ and leaves through its \emph{exit side} $\mathfrak g^+$ at the depth $d^+\ge d^-$; see Figure~\ref{fig:gap}. The \emph{depth} of a point $z$ of a gap is the depth of the gap in the tie through $z$, and $0$ outside $U(\tau)$. We fix a constant $C_1\ge1$, large enough in terms of $\tau$; this is used in the proof of Lemma~\ref{lem:gapterms}(II). Points of depth larger than $C_1$ of a gap lie in strips of $U(\tau)$, each bounded by exactly two leaves, which are the two sides of the gap at every tie through the strip.
\begin{itemize}
\item[(I)] The gap is of \emph{type (I)} if every point of $G\cap\mathfrak g$ has a depth larger than $C_1$. Then $G\cap\mathfrak g$ lies in one strip, and $\mathfrak g^-$, $\mathfrak g^+$ are the two sides of $\mathfrak g$ at the tie through the entry point; let $r(\mathfrak g)$ be the depth there.
\item[(II)] The gap is of \emph{type (II)} if $G\cap\mathfrak g$ contains a point of depth at most $C_1$; let $z$ be the first one, at the depth $d_z\in[d^-,d^+]$.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1]
\draw[thick] (-0.3,0.3) -- (6.6,0.3) node[right] {$\mathfrak g^-$};
\draw[thick] (-0.3,2.2) -- (6.6,2.2) node[right] {$\mathfrak g^+$};
\draw[thin,dashed] (5.6,0.3) -- (5.6,2.2);
\node[right] at (5.6,1.25) {\small tie};
\draw[->,thick] (0.5,-0.5) -- (5.3,2.86) node[above right] {$G$};
\fill (1.64,0.3) circle (1.4pt) node[below right] {\small entry, depth $d^-$};
\fill (4.36,2.2) circle (1.4pt) node[above left] {\small exit, depth $d^+$};
\fill (3.0,1.25) circle (1.4pt) node[right] {\small\ $z$, depth $\le C_1$};
\node at (0.6,1.25) {$\mathfrak g$};
\end{tikzpicture}
\caption{A gap $\mathfrak g$ of $\mathcal L$ crossed by the geodesic $G$ from $p_0$: the entry side $\mathfrak g^-$, the exit side $\mathfrak g^+$, and, for a gap of type (II), the first point $z$ of small depth.}\label{fig:gap}
\end{figure}

\begin{lemma}\label{lem:gapterms}
Let $X=\hat x_q$ or $X=\la$, $\Delta f(\mathfrak g)=f_X(\mathfrak g^+)-f_X(\mathfrak g^-)$ and $\Delta R(\mathfrak g)=(\mathsf R_{\mathfrak g^+}-\mathsf R_{\mathfrak g^-})X$.
\begin{itemize}
\item[(I)] For a gap of type (I): $|\mathfrak n(\mathfrak g)|\le C(1+d^-)^2+Cr(\mathfrak g)$, $|\Delta f(\mathfrak g)|\le C\min(\mathsf F_{d^-},e^{-cr(\mathfrak g)})$, and $|\Delta R(\mathfrak g)^\perp|\le Ce^{-cd^-}e^{-cr(\mathfrak g)}$.
\item[(II)] For a gap of type (II): $|\mathfrak n(\mathfrak g)|\le C(1+d_z)^2$, $|\Delta f(\mathfrak g)|\le C\min(\mathsf F_{d^-},e^{-c(d_z-d^-)})+C\mathsf F_{d_z}$, and $|\Delta R(\mathfrak g)^\perp|\le Ce^{-cd_z}$.
\item[(III)] At most $C$ gaps of type (I) are entered in a given unit interval of depths with a given $r(\mathfrak g)$; at most $C$ gaps of type (II) have their point $z$ in a given unit interval of depths.
\end{itemize}
\end{lemma}
\begin{proof}
The bounds for $\mathfrak n(\mathfrak g)$ follow from Corollary~\ref{cor:cutvalues}, with the entry point for type (I) and with $z$ for type (II).

(I) In the frame at $d^-$ the sides $\mathfrak g^-$ and $\mathfrak g^+$ follow a common word of depth $r(\mathfrak g)$ at the entry tie, so they are within $Ce^{-cr(\mathfrak g)}$ of each other on a neighbourhood of the tie (Section~\ref{sec:comb}(c); $x$ is isometric on the flat piece that contains $\mathfrak g$), and $f_X$ is $C$-Lipschitz there; also $|f_X(\mathfrak g^\pm)|\le C\mathsf F_{d^-}$ by~\eqref{eq:fbound} and the monotonicity of $\mathsf F$. The vector $(\mathsf R_{\mathfrak g^+}-\mathsf R_{\mathfrak g^-})X$ has a norm of at most $Ce^{-cr(\mathfrak g)}$ in the frame at $d^-$, and pushing forward gives the factor $e^{-cd^-}$ for the transverse part.

(II) Before $z$, the geodesic $G$ runs in one strip of $\mathfrak g$ bounded by $\mathfrak g^-$ and another leaf, and the width of this strip is at most $Ce^{-cC_1}\le1$ for large $C_1$. The geodesic $G$ crosses $\mathfrak g^-$ at $d^-$ under an angle $\vartheta$, and $\sinh d(G(d^-+l),\mathfrak g^-)=\sinh(l)\sin\vartheta$; as this distance is at most $1$ for $l=d_z-d^-$, we get $\sin\vartheta\le C/\sinh(d_z-d^-)$, so $d(G(d^-+l),\mathfrak g^-)\le Ce^{-(d_z-d^--l)}$ for $l\in[0,d_z-d^-]$. Hence $G$ and $\mathfrak g^-$ fellow-travel on a length of at least $d_z-d^--C$ after $G(d^-)$, the Gromov product at $G(d^-)$ of the forward end of $\mathfrak g^-$ with $q$, or with $\la$, is at least $d_z-d^--C$, and by Lemma~\ref{lem:shadows}, in the frame at $d^-$, $X$ is within $Ce^{-c(d_z-d^-)}$ of the forward end of $\mathfrak g^-$, which is annihilated by $\mathsf R_{\mathfrak g^-}$. So $|\mathsf R_{\mathfrak g^-}X|\le Ce^{-c(d_z-d^-)}$ in that frame, which gives the bound for $f_X(\mathfrak g^-)$, together with~\eqref{eq:fbound}, and $|(\mathsf R_{\mathfrak g^-}X)^\perp|\le Ce^{-cd^-}e^{-c(d_z-d^-)}\le Ce^{-c'd_z}$. For $\mathfrak g^+$, crossed at $d^+\ge d_z$, we have $|f_X(\mathfrak g^+)|\le C\mathsf F_{d_z}$ and $|(\mathsf R_{\mathfrak g^+}X)^\perp|\le Ce^{-cd_z}$. If $q$ lies on $\mathfrak g^+=l$, the lift of an internal atom or of a boundary curve, and $X=\hat x_q$, then $\mathsf R_{x(l)}X=0$ and both quantities vanish, with $d^+=t$. If $l$ is the lift of a boundary curve, the gap is of type (II), because the points of $\mathfrak g$ near $l$ lie outside $U(\tau)$ (Section~\ref{sec:bendsetting}). If $l$ is an internal atom, it is a leaf of $\mathcal L$, both types are possible, and the estimates above apply.

(III) A unit piece of $G$ meets at most $C$ rectangles, each in at most $C$ subarcs, and at most $C$ complementary regions of $U(\tau)$ (Section~\ref{sec:bendsetting}). Within a rectangle the depth of a gap is the same at all ties, and it changes by at most one from a rectangle to the next one along a strip. Type (I): the entry point of $\mathfrak g$ lies in a subarc of the unit piece in a rectangle; the gaps met by such a subarc meet one tie of the rectangle, with depths within $C$ of their depths at the entry ties, and at most $C$ gaps of a given depth meet a tie (Lemma~\ref{lem:traintrack}(c)). Type (II): $z$ lies either in one of the at most $C$ complementary regions met by the unit piece, each of which is contained in one gap, or in a subarc in a rectangle, at a gap of depth at most $C_1$ that meets a tie of that rectangle; there are at most $C(1+C_1)+2$ such gaps per tie (Lemma~\ref{lem:traintrack}(c)).
\end{proof}

\emph{Normalized values of $A$.} Let $q\in\Sit$ be a \emph{regular} point, that is, a point in a gap or on the lift of an atom. We define $\mathfrak g_q$ and $A^q$ as follows.
\begin{itemize}
\item If $q$ is in a gap $\mathfrak g_q$ of $\mathcal L$, not on a boundary lift, with $\mathfrak g_q\ne\mathfrak g_{p_0}$, let $\mathfrak g_q^-$ be the leaf through which $G$ enters $\mathfrak g_q$, and $A^q=A(\mathfrak g_q)-\mathfrak n(\mathfrak g_q)\mathsf R_{\mathfrak g_q^-}$.
\item If $q$ is on the lift $l$ of an internal atom or of a boundary curve, let $\mathfrak g_q$ be the gap that contains $G$ just before $q$, and $A^q=A(\mathfrak g_q)-\mathfrak n(\mathfrak g_q)\mathsf R_{x(l)}$; in this case $l$ is regarded as the exit side $\mathfrak g_q^+$ of $\mathfrak g_q$. Below, ``$q$ is on an atom'' includes the boundary lifts.
\item If $q$ is in $\mathfrak g_{p_0}$ or on an atom that bounds $\mathfrak g_{p_0}$, with $\mathfrak g_q=\mathfrak g_{p_0}$, let $A^q=A(p_0)$; this agrees with the previous rule, since $\mathfrak n(\mathfrak g_{p_0})=0$.
\end{itemize}
For $D\in(0,t)$ such that $G(D)$ lies in a gap $\mathfrak g_D$ of $\mathcal L$, which holds for almost every $D$ by Lemma~\ref{lem:traintrack}(b) and which we call \emph{admissible}, we define
\begin{itemize}
\item $A_D=A(\mathfrak g_q)$ if $\mathfrak g_D=\mathfrak g_q$, that is, if no leaf of $\mathcal L$ is crossed by $G$ after $G(D)$;
\item $A_D=A(\mathfrak g_D)-\mathfrak n(\mathfrak g_D)\mathsf R_{\mathfrak g_D^+}$ otherwise, where $\mathfrak g_D^+$ is the first leaf of $\mathcal L$ crossed by $G$ after $G(D)$.
\end{itemize}
For the ray $r_\la$ the same definitions apply, with $A_D=A(\mathfrak g)$ if the ray stays in the gap $\mathfrak g$ from $G(D)$ on.

\begin{lemma}\label{lem:normalization}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For regular $q$, the vector $A^qx(q)-\zeta(q)$ is a multiple of the dual of the face plane at $x(q)$, and it is $0$ if $q$ is on an atom. Hence $w(q,n)=\pr_nJ(A^qx(q))'/x_0(q)$ for every exterior normal $n$ at $M(x(q))$.
\item \emph{(Abel summation.)} For regular $q$ and admissible $D$ with $\mathfrak g_D\ne\mathfrak g_q$,
\[
(A^q-A_D)X=-\sum_{\mathfrak g\in\mathfrak G(D,q)}\mathfrak n(\mathfrak g)(\mathsf R_{\mathfrak g^+}-\mathsf R_{\mathfrak g^-})X,
\]
where $\mathfrak G(D,q)$ is the set of the gaps of $\mathcal L$ that $G$ enters and leaves after $\mathfrak g_D$, with $\mathfrak g_q$ included if $q$ is on an atom, and the series converges absolutely. For admissible $D<D'$ on $G$ or on a ray, the same formula holds for $(A_{D'}-A_D)X$, with the gaps after $\mathfrak g_D$ up to $\mathfrak g_{D'}$ included, if $G$ leaves $\mathfrak g_{D'}$; if $G$, or the ray, stays in $\mathfrak g_{D'}$, there is in addition the end term $\mathfrak n(\mathfrak g_{D'})\mathsf R_{\mathfrak g_{D'}^-}X$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $y$ in a plane that contains $x(L)$ the vector $\mathsf R_Ly$ is a multiple of the dual of that plane, and $J$ of the spatial part of the dual is a multiple of the exterior normal; so the tangential parts at $x(q)$ agree. At an atom $l$, internal or boundary, $\mathsf R_{x(l)}x(q)=0$ and $\zeta=A(\mathfrak g_q)x$ on the closed strip next to $l$, so $A^qx(q)=\zeta(q)$, and the formula holds for all normals $n$ in the wedge at $x(q)$.

(b) For finitely many leaves this is discrete Abel summation: with leaves $L_1,\dots,L_{n'}$ crossed in this order and separated by the gaps $\mathfrak g_0=\mathfrak g_D,\mathfrak g_1,\dots,\mathfrak g_{n'}=\mathfrak g_q$,
\[
A(\mathfrak g_q)-A(\mathfrak g_D)=\sum_i\mathfrak a(L_i)\mathsf R_{L_i}=\sum_i(\mathfrak n(\mathfrak g_i)-\mathfrak n(\mathfrak g_{i-1}))\mathsf R_{L_i},
\]
which rearranges to $\mathfrak n(\mathfrak g_{n'})\mathsf R_{\mathfrak g_{n'}^-}-\mathfrak n(\mathfrak g_0)\mathsf R_{\mathfrak g_0^+}-\sum_{0<i<n'}\mathfrak n(\mathfrak g_i)(\mathsf R_{\mathfrak g_i^+}-\mathsf R_{\mathfrak g_i^-})$. In general we use~\eqref{eq:Aint} along the tie path given by the families of Section~\ref{sec:comb}(e)(i), applied to $G$ between $G(D)$ and $q$, with the integral defined by words. At the depth $r$, consecutive words of $\mathcal W_r(\mathcal L)$ within each family are separated by gaps of $\mathcal L$, consecutive families are separated by a gap crossed by $G$, and the same rearrangement holds with the representatives $L_{\mathsf p}$ in place of the sides.

As $r\to\infty$ the representatives of the words adjacent to a gap $\mathfrak g$ tend to $\mathfrak g^\pm$ (Section~\ref{sec:comb}(c)), and each gap eventually appears. On the compact arc between $G(D)$ and $q$, at the depth $r$ at most $C'(1+r)$ gaps separate consecutive words, $|\mathfrak n(\mathfrak g)|\le C'(1+r)$ for each of them, and the representatives of the two adjacent words are within $C'e^{-cr}$ of $\mathfrak g^\pm$, with $C'$ depending on the arc. So the sum at the depth $r$ differs from the corresponding partial sum of the series by at most $C'(1+r)^2e^{-cr}$. The series converges absolutely by the bounds of Lemma~\ref{lem:gapterms}, so the limit is the stated series.

The start term $\mathfrak n(\mathfrak g_D)\mathsf R_{\mathfrak g_D^+}X$ and, if $q$ is in a gap, the end term $\mathfrak n(\mathfrak g_q)\mathsf R_{\mathfrak g_q^-}X$ cancel against the normalizations. If $q$ is on an atom $l=\mathfrak g_q^+$, the normalization of $A^q$ is $\mathfrak n(\mathfrak g_q)\mathsf R_{\mathfrak g_q^+}$, and the end term becomes $\mathfrak n(\mathfrak g_q)(\mathsf R_{\mathfrak g_q^-}-\mathsf R_{\mathfrak g_q^+})X$, the summand of $\mathfrak g_q$.
\end{proof}

\begin{proposition}\label{prop:R}
For regular $q$ and admissible $D<t$ let $\mathcal S_q=\sum_{\mathfrak g\in\mathfrak G(D,q)}|\mathfrak n(\mathfrak g)||\Delta f(\mathfrak g)|$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\upsilon_D(q):=\mathcal U_X((A^q-A_D)X)$ satisfies $|\upsilon_D(q)|\le\mathcal S_q\le\mathcal E_1(D;S_1(q))$, where
\[
\mathcal E_1(D;\mathsf S)=C\sum_{j\ge D}(1+j)^2\bigl[\mathsf F_j(1+\log(1/\mathsf F_j))^2+\Phi_j\bigr],\qquad\Phi_j=\sup_{D<d\le j+1}\min(\mathsf F_d,e^{-c(j-d)}),
\]
with $\mathsf F_j$ computed with $\mathsf S$ in place of $S_1(q)$; and $|((A^q-A_D)X)^\perp|\le\mathcal E_2(D):=C(1+D)^2e^{-cD}$.
\item $\mathcal E_1(D;\mathsf S)\to0$ as $D\to\infty$, uniformly for $\mathsf S\le e^{D/2}$; and $\mathcal E_1(D;\mathsf S)\le C(1+\log(1+\mathsf S))^{10}$ for all $D$ and $\mathsf S$.
\item Uniformly for regular $q\in\Sit$ and the exterior normals $n$ at $M(x(q))$,
\begin{equation}\label{eq:R}
\bigl|w(q,n)-\pr_nJ(A_DX)'/X_0\bigr|\le\mathcal E(D),\qquad\mathcal E(D)\to0\text{ as }D\to\infty,
\end{equation}
where $\mathcal E(D)$ depends only on $N$, $\Sigma$, $p_0$ and $\tau$. If $\mathfrak g_D=\mathfrak g_q$, the left side is $0$.
\item $\upsilon(q):=\mathcal U_X(A^qX)$ satisfies $|\upsilon(q)|\le C(1+\log(1+S_1(q)))^{10}$ and $|\upsilon(q)|\sin\angle(n,n_{\la_q})\le C$ for all exterior normals $n$ at $M(x(q))$, and $A^qX=\upsilon(q)X+Z_q^\perp$ with $|Z_q^\perp|\le C$.
\end{enumerate}
Here $X=\hat x_q$.
\end{proposition}
\begin{proof}
(a) By Lemma~\ref{lem:normalization}(b), $\upsilon_D(q)=-\sum\mathfrak n(\mathfrak g)\Delta f(\mathfrak g)$, and the bounds follow from Lemma~\ref{lem:gapterms}. For type (I), $\sum_r(C(1+j)^2+Cr)\min(\mathsf F_j,e^{-cr})\le C(1+j)^2\mathsf F_j(1+\log(1/\mathsf F_j))^2$, with at most $C$ gaps for each pair $(j,r)$; for type (II), at most $C$ gaps per unit interval of $d_z$, each contributing at most $C(1+j)^2(\Phi_j+\mathsf F_j)$, since $d^->D$ for the gaps after $\mathfrak g_D$. The transverse parts: $\sum_{j\ge D}C(1+j)^2e^{-cj}$, also summing over $r$ for type (I).

(b) If $\mathsf S\le e^{D/2}$ and $j>D$, then $(1+\mathsf S)e^{-j}\le2e^{-j/2}$, $\mathsf F_j\le C(1+j)^2e^{-b_0j/2}$, and $\Phi_j\le C(1+j)^2e^{-c'j}$, splitting at $d=j/2$; so $\mathcal E_1\le C(1+D)^7e^{-c''D}$. For general $\mathsf S$ let $L'=\log(1+\mathsf S)$; then $\mathsf F_j\le C$ for all $j$, $\mathsf F_j\le C(1+j)^2e^{-b_0(j-L')}$ for $j\ge L'$, and $\Phi_j\le C\mathsf F_{j/2}+e^{-cj/2}$; summing gives at most $C(1+L')^{10}$.

(c) By Lemma~\ref{lem:normalization}(a), $w(q,n)-\pr_nJ(A_DX)'/X_0=\pr_nJZ'/X_0$ with $Z=(A^q-A_D)X=\upsilon_D(q)X+Z^\perp$, and $JX'/X_0=JM(X)$. So the difference is at most $C|\upsilon_D(q)|(\sin\angle(n,n_{\la_q})+e^{-ct})+C\mathcal E_2(D)$, because $X$ is within $Ce^{-ct}$ of $\la_q$, $\la\mapsto n_\la$ is Lipschitz, and $X_0\ge c$ on $\Kb$. If $S_1(q)\le e^{D/2}$, we use (b). If $S_1(q)>e^{D/2}$, by Lemma~\ref{lem:normals} and (b) the first term is at most $C(1+\log(1+S_1))^{10}((1+S_1)^{-a_1}+e^{-\min(a_1,c)t})$, and $t\ge\log S_1-C\log(2+\log S_1)$ by Lemma~\ref{lem:normalscons}(iii); this tends to $0$ as $D\to\infty$, uniformly. If $\mathfrak g_D=\mathfrak g_q$, then $A_D=A(\mathfrak g_q)$, and $A(\mathfrak g_q)x(q)-\zeta(q)=0$, because $\zeta=A(\mathfrak g_q)x$ on the closure of $\mathfrak g_q$.

(d) For an admissible $D_0\in[L',L'+1]$, $L'=\log(1+S_1(q))$, or $q$ itself if $t<L'+1$, Lemma~\ref{lem:normalization}(b) from $\mathfrak g_{p_0}$ to $\mathfrak g_{D_0}$ gives $|\mathcal U_X(A_{D_0}X)|\le C+\sum_{j\le D_0}C(1+j)^4\le C(1+L')^5$, using $\mathsf F\le C$. Here all gaps in the sum are entered before the depth $L'+1$; at most the last one is left later, and if it is of type (II) with $d_z>L'+1$, its term is at most $C(1+d_z)^2(e^{-c(d_z-L'-1)}+\mathsf F_{d_z})\le C(1+L')^4$. If $\mathfrak g_{D_0}=\mathfrak g_q$, we apply Lemma~\ref{lem:normalization}(b) directly from $\mathfrak g_{p_0}$ to $A^q$; the same bound holds for $\mathcal U_X(A^qX)$. With (a) and (b), $|\upsilon(q)|\le C(1+L')^{10}$. The bound for the product follows from Lemma~\ref{lem:normals} and $S_1\le C(1+t)e^t$. The transverse part is bounded by (a) with $D=D_0$ and the same argument from $p_0$.
\end{proof}

\subsection{The limit vector}\label{sec:uvector}
Let $E^*_\Sigma=\{\la\in\Lambda_\Sigma\mid S_1(\la)<\infty\}$, and let $E^*$ be the union over all lifts of all contact components on both sides, where for the lift $\gamma\Sit$ the base point is $\gamma p_0$. For a cocycle $\alpha$ let $X(\la)=JV'/\la_0$ for $V\in\la^\perp$ representing $V_\alpha(\la)$, defined modulo $n_\la$, and $\pr_{\perp n_\la}X(\la)$ its well defined component orthogonal to $n_\la$. An end of the lift of an internal atom or of a boundary curve in $\Lambda_\Sigma$ is called a \emph{corner}.

\begin{lemma}\label{lem:uvector}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\la\in\Lambda_\Sigma$ the components orthogonal to $n_\la$ of $J(A_D\la)'/\la_0$ converge as $D\to\infty$ (admissible, along $r_\la$), with the limit $\pr_{\perp n_\la}X(\la)$. For $\la\in E^*_\Sigma$ the limit
\[
u(\la)=\lim_{D\to\infty}J(A_D\la)'/\la_0\qquad(A_D\text{ along }r_\la)
\]
exists, $u(\la)-X(\la)$ is parallel to $n_\la$, and for $S_1(\la)\le S_0$ and admissible $D$
\[
|u(\la)-J(A_D\la)'/\la_0|\le\mathcal E_{S_0}(D),\qquad\mathcal E_{S_0}(D)\to0\text{ as }D\to\infty .
\]
\item If $\la\in E^*_\Sigma$, then $w(q,n)-\pr_nu(\la)\to0$ as $q\to\la$ in $\Sit$, uniformly in the exterior normals $n$ at $M(x(q))$. If $S_1(\la)=\infty$, then all normals at $M(x(q))$ tend to $n_\la$ and $w(q,n)\to\pr_{\perp n_\la}X(\la)$.
\item If $N_\la$ contains a normal $n\ne n_\la$ that is a limit of normals at points $q_j\to\la$ of $\Sit$, then $S_1(\la)<\infty$; the support duals at $\la$ obtained in this way have proportional classes in $\mathbb W_\la$, so that the part of the cell seen from $\Sit$ is a segment $[n_\la,n^{\rm tip}_\la]$, unless $\la$ is a corner.
\item The map $u$ is continuous on $\{S_1\le S_0\}\cap\Lambda_\Sigma$ for every $S_0$, hence uniformly continuous there; the set $\{S_1\le S_0\}$ is closed by Lemma~\ref{lem:normalscons}(ii).
\item If $\la$ is a corner, the ray $r_\la$ eventually stays in the flat strip next to the atom, and $u(\la)=J(A_1\la)'/\la_0$ with the value $A_1$ of $A$ on that strip; at an internal atom both strips give the same value, as $\mathsf R_{x(l)}\la=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For admissible $D<D'$ along $r_\la$, Lemma~\ref{lem:normalization}(b) expresses $(A_{D'}-A_D)\la$ as a series over the gaps after $\mathfrak g_D$, plus the end term $\mathfrak n(\mathfrak g_{D'})\mathsf R_{\mathfrak g_{D'}^-}\la$ if the ray stays in $\mathfrak g_{D'}$. The series is bounded by Proposition~\ref{prop:R}(a) with $X=\la$, for the coefficient $\mathcal U_\la$ with $\mathsf F$ computed with $S_1(\la)$, and by $\mathcal E_2(D)$ for the transverse parts, for every $\la$.

\emph{The end term.} Let $\mathfrak g=\mathfrak g_{D'}$ be the final gap of the ray, entered at $d^->D$. If no point of $r_\la\cap\mathfrak g$ has a depth at most $C_1$, the ray stays in one strip of $\mathfrak g$, so $\la$ is the common end of its two sides; then $\mathsf R_{\mathfrak g^-}\la=0$. Otherwise let $z$ be the first such point, at the depth $d_z\ge d^-$. As in Lemma~\ref{lem:gapterms}(II), $|\mathfrak n(\mathfrak g)|\le C(1+d_z)^2$, $|\mathcal U_\la(\mathsf R_{\mathfrak g^-}\la)|\le C\min(\mathsf F_{d^-},e^{-c(d_z-d^-)})$ and $|(\mathsf R_{\mathfrak g^-}\la)^\perp|\le Ce^{-cd_z}$; this is at most $C(1+d_z)^2(\Phi_{d_z}+e^{-cd_z})$. So the family is Cauchy, with the stated bound, where
\[
\mathcal E_{S_0}(D)=\mathcal E_1(D;S_0)+\mathcal E_2(D)+C\sup_{j>D}(1+j)^2(\Phi_j+e^{-cj}),
\]
and on $\{S_1\le S_0\}$ we have $\mathsf F_d\le C(S_0)(1+d)^2e^{-d}$; the transverse parts converge for every $\la$.

\emph{The transverse limit is $X(\la)$.} If the ray stays in a final gap $\mathfrak g$, then $A_D=A(\mathfrak g)$ for large $D$ and $\zeta(q)=A(\mathfrak g)x(q)$ for $q$ in $\mathfrak g$ on the ray. Otherwise we choose $q_j$ on the ray, $q_j\to\la$, in gaps $\mathfrak g_j$ just after their entry sides, so close to $\mathfrak g_j^-$ that $|\mathfrak n(\mathfrak g_j)\mathsf R_{\mathfrak g_j^-}x(q_j)|/|x(q_j)|<1/j$; then $\zeta(q_j)/|x(q_j)|$ and $A^{q_j}\hat x_{q_j}$ differ by less than $1/j$. By Proposition~\ref{prop:R}(a) the transverse parts of $A^{q_j}\hat x_{q_j}$ and of $A_D\hat x_{q_j}$ differ by at most $\mathcal E_2(D)$, and $A_D$ along $G_{q_j}$ equals $A_D$ along the ray. By the equivariance of $\zeta=Ax$ (Corollary~\ref{cor:transfer}(c)) and Lemma~\ref{lem:infinity}(b), writing $q_j=\gamma_jq'_j$ with $q'_j\in D_\Sigma$, the transverse part of $\zeta(q_j)/|x(q_j)|$ tends to the vector that represents $V_\alpha(\la)$. Hence the transverse limit of $J(A_D\la)'/\la_0$ is $\pr_{\perp n_\la}X(\la)$, and $u-X$ is parallel to $n_\la$.

(b) Let $S_1(\la)\le S_0$ and $\epsilon>0$. We choose an admissible $D$ along $r_\la$ with $\mathcal E(D)+\mathcal E_{S_0}(D)<\epsilon$ and $r_\la(D)$ in an open gap $\mathfrak g$.

\emph{Case 1: the ray leaves $\mathfrak g$}, through $\mathfrak g^+$ at the depth $D_1$. For $q$ near $\la$, $G_q\to r_\la$ uniformly on $[0,D_1+1]$, $G_q(D)$ lies in $\mathfrak g$, and $G_q$ leaves $\mathfrak g$ through $\mathfrak g^+$, since the crossing is transverse and at a finite point of $\mathfrak g^+$ the other boundary leaves of $\mathfrak g$ are at a positive distance. So $A_D$ along $G_q$ equals $A_D$ along the ray. By~\eqref{eq:R}, $|w(q,n)-\pr_nu(\la)|\le\epsilon+|J(A_D\hat x_q)'/(\hat x_q)_0-J(A_D\la)'/\la_0|$, and the last term tends to $0$ as $q\to\la$, as $A_D$ is fixed.

\emph{Case 2: the ray stays in $\mathfrak g$.} If $\mathfrak g_q=\mathfrak g$, that is, $q$ is in $\mathfrak g$ or on an atom next to $\mathfrak g$, then $A_D$ along $G_q$ is $A(\mathfrak g)$, as along the ray. Otherwise $G_q$ leaves $\mathfrak g$ through a boundary leaf $\mathfrak g_q^+$, and $A_D$ along $G_q$ is $A(\mathfrak g)-\mathfrak n(\mathfrak g)\mathsf R_{\mathfrak g_q^+}$. Since the ray stays in $\mathfrak g$ from $G(D)$ on and $G_q\to r_\la$ uniformly on compact sets, the depth $d_q^+$ at which $G_q$ crosses $\mathfrak g_q^+$ tends to infinity as $q\to\la$. The boundary leaves of $\mathfrak g$ form a locally finite family, because the quotient of $\mathfrak g$ by its stabilizer has finite type (Lemma~\ref{lem:traintrack}(b)), so only finitely many of them meet a given ball about $p_0$.

Hence, for $q$ near $\la$, either $\mathfrak g_q^+$ is one of the at most two boundary leaves of $\mathfrak g$ that end at $\la$, and then $\mathsf R_{\mathfrak g_q^+}\hat x_q\to\mathsf R_{\mathfrak g_q^+}\la=0$; or $d(p_0,\mathfrak g_q^+)\to\infty$, since a fixed boundary leaf that does not end at $\la$ cannot be crossed by $G_q$ at depths that tend to infinity, as its crossing points would then converge to $\la$.

In the second case both ends of $\mathfrak g_q^+$ tend to $\la$, and $\mathsf R_{\mathfrak g_q^+}\hat x_q=f_q(\mathfrak g_q^+)\hat x_q+O(e^{-cd_q^+})$ with $|f_q|\le C\mathsf F_{d_q^+}$, computed with $S_1(q)$. So the extra term $\mathfrak n(\mathfrak g)\pr_nJ(\mathsf R_{\mathfrak g_q^+}\hat x_q)'/(\hat x_q)_0$ is at most $C|\mathfrak n(\mathfrak g)|(\mathsf F_{d_q^+}\sin\angle(n,JM(\hat x_q))+e^{-cd_q^+})$, which tends to $0$: if $S_1(q)\le e^{d_q^+/2}$, then $\mathsf F_{d_q^+}\to0$; otherwise $S_1(q)\to\infty$, and the angle tends to $0$ by Lemma~\ref{lem:normals}. We conclude as in Case~1.

If $S_1(\la)=\infty$, then $S_1(q)\to\infty$ as $q\to\la$ by Lemma~\ref{lem:normalscons}(ii), so all normals at $M(x(q))$ tend to $n_\la$ by Lemma~\ref{lem:normals}, as $\la_q\to\la$, and $|\upsilon(q)|\sin\angle\to0$ by Proposition~\ref{prop:R}(d) and Lemma~\ref{lem:normals}. By Lemma~\ref{lem:normalization}(a), $w(q,n)=\pr_n[\upsilon(q)JM(\hat x_q)+J(Z_q^\perp)'/(\hat x_q)_0]$; the transverse part $Z_q^\perp$ is within $\mathcal E_2(D)$ of that of $A_D\hat x_q$ along $G_q$, which tends, with the same case distinction, the extra term now being $O(|\mathfrak n(\mathfrak g)|e^{-cd_q^+})$ or tending to $0$, to that of $A_D\la$; and this tends to the transverse part of $X(\la)$ by (a). So $w(q,n)\to\pr_{\perp n_\la}X(\la)$.

(c) A normal $n\ne n_\la$ in $N_\la$ that is a limit of normals $n(q_j)$, $q_j\to\la$ in $\Sit$, has $\angle(n(q_j),n_{\la_{q_j}})\ge c'$ for large $j$; then $S_1(q_j)\le C(c')$ by Lemma~\ref{lem:normalscons}(i), and $S_1(\la)\le C(c')$ by Lemma~\ref{lem:normalscons}(ii).

\emph{Segment.} Suppose that $N^*_\la$ contains two such support duals $\nu$, $\nu^\dagger$ with non-proportional classes $w$, $w^\dagger$ in $\mathbb W_\la$. We translate by the frames $k_s$ along the ray. The total mass crossed by the ray is bounded (Lemma~\ref{lem:normalscons}(iii)), so by Lemma~\ref{lem:window}(b) the left and right displacements of $k_s$ differ by a bounded amount, $k_s^{-1}$ maps $\mathbb W_\la$ to $\mathbb W_{k_s^{-1}\la}$ by boosts of bounded rapidity, and the classes of the normalized duals $k_s^{-1}\nu$, $k_s^{-1}\nu^\dagger$ stay in a compact set and stay apart.

The duals themselves stay in a compact set: $h(s)=-\bil\nu{x(r_\la(s))}$ satisfies $h\ge0$ and $h''\ge h$, and $h(s)/|x(r_\la(s))|\to0$ because $\bil\nu\la=0$, while $|x(r_\la(s))|$ is comparable to $e^s$ (Lemma~\ref{lem:window}(b), (c), bounded mass); if $h'$ were positive somewhere, $h$ would grow at least like a multiple of $e^s$; so $h$ is non-increasing, $h\le h(0)$, and by the argument of Step~1 of the proof of Lemma~\ref{lem:Fbound} the Euclidean norm of $k_s^{-1}\nu$ is at most $C(1+h(0))$. The same holds for $\nu^\dagger$. The backward point $k_s^{-1}x(p_0)$ has a height of at most $|\bil\nu{x(p_0)}|/|k_s^{-1}x(p_0)|\to0$ (Lemma~\ref{lem:window}(c)).

For any $s_j\to\infty$ a subsequence of the translated configurations converges, by the compactness of $D_\Sigma$: the limit planes are two distinct support planes of $\Kb$ that contain both ends $\xi_-$, $\xi_+$ of a complete geodesic $G_\infty$ of $\St_+$, the limit of the translated rays. The segment $(\xi_-,\xi_+)$ lies in $\Kb$ and in a support plane, hence in $\St_+$; it is a complete geodesic with the ends of $G_\infty$, hence equal to it; it joins two points of $\Lambda$, so it lies in $\Cb$ by convexity, and it is a contact geodesic with two support planes, hence the lift of an atom, internal or boundary, by step (iii) of the proof of Lemma~\ref{lem:blocks}.

So for every $\epsilon>0$ and $R$ there is $s_0$ such that for $s\ge s_0$ the ray is $\epsilon$-close on $[s-R,s+R]$ to the lift of an atom. Distinct lifts of atoms fellow-travel only for a bounded length, so for large $R$ consecutive windows give the same lift, and the ray is asymptotic to the lift of one atom: $\la$ is a corner.

(d) Let $\la_j\to\la$ in $\{S_1\le S_0\}\cap\Lambda_\Sigma$ and $\epsilon>0$. We choose an admissible $D$ along $r_\la$ with $\mathcal E_{S_0}(D)<\epsilon$ and $r_\la(D)$ in an open gap $\mathfrak g$. By (a), $|u(\la')-J(A_D^{r_{\la'}}\la')'/\la'_0|<\epsilon$ for $\la'=\la$ and $\la'=\la_j$, each with its own ray. \emph{Case 1: $r_\la$ leaves $\mathfrak g$} through $\mathfrak g^+$. For large $j$, $r_{\la_j}(D)$ is in $\mathfrak g$ and $r_{\la_j}$ leaves $\mathfrak g$ through $\mathfrak g^+$, so $A_D^{r_{\la_j}}=A_D^{r_\la}$ and $J(A_D\la_j)'/(\la_j)_0\to J(A_D\la)'/\la_0$. \emph{Case 2: $r_\la$ stays in $\mathfrak g$.} Either $r_{\la_j}$ stays in $\mathfrak g$, with the same $A_D=A(\mathfrak g)$, or it leaves $\mathfrak g$ through a boundary leaf $L_j$; then $A_D^{r_{\la_j}}=A(\mathfrak g)-\mathfrak n(\mathfrak g)\mathsf R_{L_j}$, and $\mathfrak n(\mathfrak g)\mathsf R_{L_j}\la_j\to0$ as in (b), Case~2, with $S_1(\la_j)\le S_0$, so that $\mathsf F_{d_j}\le C(S_0)(1+d_j)^2e^{-d_j}$. So $\limsup|u(\la_j)-u(\la)|\le2\epsilon$. Uniform continuity follows by compactness.

(e) The collar of the atom contains no leaf of $\mathcal L$ (Lemma~\ref{lem:collar}), and the ray to an end of the lift of the atom is asymptotic to it, so it ends in the strip, which lies in one gap $\mathfrak g$; so $A_D=A(\mathfrak g)=A_1$ for large $D$.
\end{proof}

Lemma~\ref{lem:uvector}(b) holds also for $q$ on a leaf of $\mathcal L$ that is not an atom, where the normal is unique by step (iii) of the proof of Lemma~\ref{lem:blocks}, by the continuity of $w$ on $\GG_+$ and of the normal there.
\section{Corners, and points far from the contact components}\label{sec:corners}

We keep the notation of the previous sections. The normal bundle $\GG(\Kb)$ of the boundary of the convex body $\Kb$ from Lemma~\ref{lem:sphere} is identified with the parallel surface, a sphere of class $C^{1,1}$. It is the union of $\GG_+$, $\GG_-$ and the cells $\{M(\la)\}\times N_\la$, $\la\in\Lambda$. The plane with the exterior normal $n_\la$ through $M(\la)$ has the dual $\la$ and supports $\Kb$.

\subsection{Corners}
In this subsection $l$ is the lift of an atom as in Lemma~\ref{lem:atleaf}, or the lift of an outside atom with $P_1=P_2$: an outside atom, a boundary curve or an internal atom. We call the ends of these lifts \emph{corners}; this extends the definition of Section~\ref{sec:uvector} to the outside atoms. Two such lifts with a common end coincide, also if one is in $\Sh_+$ and the other in $\Sh_-$: by Lemma~\ref{lem:leaf}(a) and discreteness, as in its proof, and since $\St_+\cap\St_-=\emptyset$. So every corner is the end of exactly one lift. Let $\la=\la^+$ be a corner, and let $\gamma$, $F_i$, $P_i$, $\nu_i$ be as in Section~\ref{sec:leaves}, where $\gamma$ is chosen such that $\theta(\gamma)^m\to\la^+$ on $\Omt$ for $m\to\infty$. Let $n_1,n_2$ be the exterior normals of $\Kb$ on $M(F_1)$ and $M(F_2)$, and let $A$ be as in Lemma~\ref{lem:twofaces}, also if $P_1=P_2$.

\begin{lemma}\label{lem:cornervector}
The vector $A\la$ is the same for all elements $A$ as in Lemma~\ref{lem:twofaces}.
\end{lemma}
\begin{proof}
Let $A$ and $\hat A$ be two such elements and $B=\hat A-A$. Both give the field on $F_1$, so $B$ maps the linear space of $P_1$ to $\R\nu_1$, and $B-\Ad(\theta(\gamma))B\in\R\mathsf R$ by~\eqref{eq:alphagamma}. On the space of these maps $\Ad(\theta(\gamma))$ is diagonalizable with the eigenvalues $e^{\pm L}$ and $1$, and $\R\mathsf R$ is the eigenspace for $1$ (proof of Lemma~\ref{lem:twofaces}). So $B\in\R\mathsf R$, and $\mathsf R\la=0$.
\end{proof}

If $P_1=P_2$, the field on $F_1$ alone does not determine $A\la$, and the relation~\eqref{eq:alphagamma} is needed. By Lemma~\ref{lem:cornervector} we can define
\[
u(\la)=\eta_A(M(\la))=J(A\la)'/\la_0,
\]
the value of the Killing field $\eta_A$ at the corner. If $l$ is a boundary curve or an internal atom, this is the vector of Lemma~\ref{lem:uvector}(e).

\begin{lemma}\label{lem:corner}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N_\la$ is the spherical triangle with the vertices $n_\la$, $n_1$, $n_2$. If $P_1=P_2$, it is a segment. The cell is one-sided for $S_+$.
\item Let $(p_j,n^j)\in\GG_+$, $p_j=M(x(\gamma^{m_j}q_j))$, where $q_j$ is in a compact subset of $F_1\cup F_2\cup l$, and $m_j\to\infty$. Then the limits of $n^j$ are on the sides of $N_\la$, and
\[
w(p_j,n^j)-\pr_{n^j}u(\la)\to0 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\nu$ be a dual of a support plane of $\Kb$ at $M(\la)$, with $\bil\nu\cdot\le0$ on $\Kb$. Since $\bil\nu\la=0$, we have $\nu=s\la+z$ with $z\in l^\perp$, and $\bil\nu{\la^-}\le0$ gives $s\ge0$. The body $\Kb$ is invariant under $\theta(\gamma)$. By Lemma~\ref{lem:leaf}(b), $\theta(\gamma)^m\nu=se^{mL}\la+z$ defines a support plane as well. For $m\to-\infty$ we see that $z$ is zero or the dual of a support plane that contains $x(l)$. So $z$ is a non-negative combination of $\nu_1$ and $\nu_2$. Conversely $\la$, $\nu_1$ and $\nu_2$ define support planes of $\Kb$ at $M(\la)$, by Lemma~\ref{lem:sphere}. Hence the duals at $M(\la)$ form the convex cone spanned by $\la,\nu_1,\nu_2$. The classes of $\nu_1$, $\nu_2$ in $\mathbb W_\la$ are past directed, by Lemma~\ref{lem:onesided}(b).

(b) \emph{The normals.} Let $\nu^j$ be the duals of the planes with the normals $n^j$, moved back by $\theta(\gamma)^{-m_j}$; they are inner normals of $K_+$ at $x(q_j)$, so they are in a compact set, and we may assume that they converge to $\nu$, and $q_j\to q$. If $q\in l$, then $\nu$ is between $\nu_1$ and $\nu_2$. Let $q\in F_i\setminus l$ and $\nu\neq\nu_i$. Then the plane of $\nu$ does not contain $\la^-$: otherwise it contains the ray from $x(q)$ to $\la^-$, which lies in $K_+$ and in the plane, hence in $\St_+$; for an outside atom this ray consists of interior points of $F_i$ apart from $x(q)$, and for a face $F_1$ in a contact component it is an intrinsic geodesic ray with the end $\la^-$, since the ideal boundary of $(\Sh_+,d_+)$ maps injectively to $\Lambda$, so it stays in the convex set $\Sit$ near $l$, hence in the flat strip; in both cases the plane is $P_i$. In general we write $\nu^j=s_j\la+s_j^-\la^-+z_j$ with $z_j\in l^\perp$. Since $\bil{\nu^j}{\la^\pm}\le0$, we have $s_j,s_j^-\ge0$, and
\[
\theta(\gamma)^{m_j}\nu^j=e^{m_jL}s_j\la+e^{-m_jL}s_j^-\la^-+z_j .
\]
If $\nu$ is between $\nu_1$ and $\nu_2$, then $z_j\to\nu$ and $s_j\to0$, and if $\nu\ne\nu_i$ is as above, then $s_j\ge c$. In the first case the limits of the normalized vectors are in the cone spanned by $\la$ and $\nu$. If $\nu\in\{\nu_1,\nu_2\}$, this is a side of the triangle. If $q\in l$ and $\nu$ is strictly between $\nu_1$ and $\nu_2$, then $q_j\in l$ and $s_j=0$ for large $j$, because $\nu_i$ is the only inner normal at the points of $F_i\setminus l$ near $q$, and the limit is on the side from $n_1$ to $n_2$. In the second case the limit is $n_\la$. This proves the first statement.

\emph{The field.} On the faces $F_1$ and $F_2$ the field $w$ is given by $A$. Let $F_1$ lie in a contact component. Then $\zeta=A_1x=Ax$ exactly on the strip. The Hausdorff limit $\mathcal L$ can have further leaves in $F_1$, and at other points $q$ of $F_1$ the vector $(\zeta-A_1x)(q)$ is an integral of vectors $\mathsf R_{x(L')}x(q)$ over leaves $L'$ with $x(L')\subset P_1$; so it is a multiple of $\nu_1$, bounded for $q$ in a compact set. By the equivariance in Corollary~\ref{cor:transfer}(c), applied to $A$ and to $A_1$, it is the same multiple of $\nu_1$ at $\gamma^mq$, and after division by $|x(\gamma^mq)|\ge c\,e^{mL}$ it tends to $0$. So $\Zh(p_j)-\eta_A(p_j)\to0$ for points of $F_1$. Let $p_j$ be a vertex or a point of a compact edge of a face $F_i$ of the polyhedral part. By~\eqref{eq:equiv} and~\eqref{eq:alphagamma} the difference $\zeta-Ax$ satisfies on the vertices
\begin{equation}\label{eq:drift}
(\zeta-Ax)(\gamma v)=\theta(\gamma)\bigl((\zeta-Ax)(v)\bigr)+a\,\mathsf R\,x(\gamma v),
\end{equation}
and by Lemma~\ref{lem:twofaces} it is a multiple of $\nu_i$ at each vertex of $F_i$. So $\zeta-Ax=O(1+m)\nu_i$ at the vertices $\gamma^mv$ for $v$ in a finite set; these vectors lie in $l^\perp$ and have no component along $\la$. Since $x(\gamma^mv)$ has a length of at least $c\,e^{mL}$, the contribution to $\Zh$ is $O((1+m)e^{-mL})$. On the compact edges $\Zh$ is an affine function of the position. It follows that $\Zh(p_j)-\eta_A(p_j)\to0$, and $\eta_A(p_j)\to u(\la)$. On $l$ we have $\Zh=\eta_A$. This proves the second statement.
\end{proof}

The coboundary of $A$ and the multiple of $\mathsf R$ in~\eqref{eq:alphagamma} show that $\alpha(\gamma^m)x(\gamma^mq)/|x(\gamma^mq)|$ converges to a multiple of $\la$ plus $A\la$, so by Lemma~\ref{lem:infinity}(b) the vector $A\la$ represents $V_\alpha(\la)$. Consequently
\begin{equation}\label{eq:uV}
u(\la)-X(\la)\in\R n_\la .
\end{equation}

The cells at corners whose cell has a large angle can accumulate: if a flat face $F_1$ in a contact component is bounded by infinitely many lifts of atoms, its normal $n_1$ is a vertex of the cells at all their ends. Only the following weaker property of them enters: the cells at the corners of lifts $\gamma\Sit$ and of lifts $\gamma l$ of outside atoms tend to $n_\la$ as $|\gamma|\to\infty$; see Lemma~\ref{lem:joining} and~\eqref{eq:thin}.

\subsection{Points of the polyhedral parts near the limit curve}
Let $D_0\subset\Sh_+$ be a compact set whose translates cover $\Sh_+$. For $(p,n)\in\GG_+$ with $p=M(x(\gamma q))$, $q\in D_0$, let $\nu$ be the dual of the plane with the normal $n$, moved back by $\theta(\gamma)^{-1}$; it is a unit vector in a compact set with $\bil\nu{x(q)}=0$ and $\bil\nu\cdot\le0$ on $K_+$.

If $q$ is in the polyhedral part, we choose a vector $\zeta(q)$ that represents the field at $q$, as follows. At vertices it is $\zeta(v)$. At a point $q$ of a compact edge or of the lift of an atom of Lemma~\ref{lem:atleaf}, the vector $\Zh(q)$ determines a vector $\zeta(q)\in\R^{2,2}$ with $\Zh=J\zeta'/x_0$ and $\bil x\zeta=0$, which depends linearly on the point in the cone over the edge or the lift and satisfies~\eqref{eq:equiv}, and it is bounded on $D_0$. If $q$ is an interior point of a face $F$, we replace $\zeta$ on $F$ by $A_Fx$, where the field $w_F$ is given by $A_F\in\so$, since only the tangential part matters. We choose the $A_F$ for representatives of the finitely many faces modulo $\Gamma$ and put $A_{\gamma F}=\Ad(\theta(\gamma))A_F+\alpha(\gamma)$. As in the proof of Lemma~\ref{lem:twofaces} the field on $\gamma F$ is given by $A_{\gamma F}$, and $\zeta(\gamma q)=A_{\gamma F}x(\gamma q)$ satisfies~\eqref{eq:equiv}. For the faces next to atoms, where the representative of a point is not unique, any choice is possible; for the two faces at the lift of an atom we take the element $A$ of Lemma~\ref{lem:twofaces}.

\begin{lemma}\label{lem:far}
Let $(p_j,n^j)\in\GG_+$ with $p_j=M(x(\gamma_jq_j))\to M(\la)$, $q_j\in D_0$ in the polyhedral part, $|\gamma_j|\to\infty$, and let $\nu^j$ be the duals moved back as above. After passing to a subsequence one of the following holds.
\begin{itemize}
\item[(A)] $n^j\to n_\la$, and $w(p_j,n^j)\to\pr_{\perp n_\la}X(\la)$. This holds if $|\bil{\nu^j}{\mu(\gamma_j)}|\ge c$ for all $j$.
\item[(B)] $\la$ is a corner of the lift of an outside atom, and $(p_j,n^j)$ is a sequence as in Lemma~\ref{lem:corner}(b) for this lift.
\item[(C)] $q_j\to q$, $\nu^j\to\nu$, and the plane with the dual $\nu$ is the plane of a face $F$ next to the lift $\tilde c$ of a boundary curve, on the side away from the contact component, or, if $P_1=P_2$ at $\tilde c$, the part of $P_2\cap K_+$ beyond $\tilde c$; the points $q_j$ lie on $F$ for large $j$, and the duals at $q_j$ tend to $\nu_F$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Case 1:} $|\bil{\nu^j}{\mu(\gamma_j)}|\ge c$ for all $j$. We use Lemma~\ref{lem:infinity} with $Y_0=x(q_j)$, which is in a compact subset of $\Omt$. By (d), $n^j-n_{\la(\gamma_j)}=O(e^{-c|\gamma_j|})$, and $\la(\gamma_j)\to\la$. By~\eqref{eq:equiv} for the representative $\zeta$ and by (b) and (c),
\begin{equation}\label{eq:asymp}
\frac{\zeta(\gamma_jq_j)}{|x(\gamma_jq_j)|}=V^j+\varsigma_jU^j+O\bigl(|\gamma_j|e^{-c|\gamma_j|}\bigr),\qquad|\varsigma_j|\le C|\gamma_j|,
\end{equation}
where $V^j$ is bounded and represents $V_\alpha(\la)$ in the limit, and $U^j\to\pm\la/|\la|$. If we divide by the coordinate with the index zero, we see that $\Zh(p_j)$ is the sum of a vector that converges to $X(\la)$ modulo $n_\la$, of a vector $\varsigma_j'n_{\la(\gamma_j)}$ with $|\varsigma'_j|\le C|\gamma_j|$, and of an error that tends to zero. The component of $\varsigma_j'n_{\la(\gamma_j)}$ orthogonal to $n^j$ is $O(|\gamma_j|e^{-c|\gamma_j|})$. So (A) holds. On faces only the tangential part enters, so the representative $A_Fx$ may be used.

\emph{Case 2:} $\bil{\nu^j}{\mu(\gamma_j)}\to0$ for a subsequence. We may assume that $q_j\to q$, $\nu^j\to\nu$ and $\mu(\gamma_j)\to\mu\in\Lambda$. Then $\nu$ is the dual of a support plane $P$ of $K_+$ at $x(q)$ that contains $\mu$. The ray from $x(q)$ to $\mu$ is contained in $P\cap K_+$, thus in $\St_+$, and by~\eqref{eq:segment} its preimage is a geodesic ray of $d_+$. Its image in $S_+$ accumulates only at complete geodesics of $S_+$ that are contained in the contact, as in the proof of Lemma~\ref{lem:leaf}(d).

If the ray stays outside the lifts of the contact components, these are outside atoms or boundary curves; they are finitely many and disjoint, so the ray stays near one of them from some point on, $l_0$ say, and by Lemma~\ref{lem:leaf}(c) it is eventually contained in one of the two faces next to $l_0$ or in $l_0$. So $\mu$ is an end of $l_0$, and $x(q)$ is on $l_0$ or the ray contains interior points of a face $F$ next to $l_0$. In the second case $P$ is the plane of $F$. In the first case $P$ contains $x(l_0)$, and it is between the planes of the two faces next to $l_0$. In both cases $q_j$ is, for large $j$, a point of one of the two faces next to $l_0$ or of $l_0$. For $x(q)\in x(l_0)$ this follows from Lemma~\ref{lem:leaf}(c). Otherwise $\nu$ is the inner normal of the face $F$, and among the finitely many faces, edges and vertices near $q$ only those contained in $F$ have normals close to $\nu$. If $l_0$ is a boundary curve, we are in case (C), also if $q\in l_0$: the points $q_j$ do not lie on the lift of the contact component, so they are in $F\setminus l_0$ near $l_0$, where $\nu_F$ is the only inner normal, and $\nu=\nu_F$.

If the ray enters the lift of a contact component, it crosses its boundary lift $\tilde c$ transversally; then $P$ contains points on both sides of $\tilde c$ near $\tilde c$, so $P_1=P_2=P$ at $\tilde c$, and we are again in case (C).

It remains to consider an outside atom $l_0$. By compactness there are finitely many possibilities for it, and we can pass to a subsequence with a fixed $l_0$. Let $F_1$, $F_2$ be the faces next to $l_0$, $P_1$, $P_2$ their planes with the duals $\nu_1$, $\nu_2$, and let $\gamma_0$ be a generator of the stabilizer of $l_0$. We write
\[
\gamma_j=\gamma_j'\gamma_0^{m_j}
\]
with $m_j\in\mathbb Z$ such that $|\gamma_j'|$ is minimal. If $|\gamma_j'|$ is bounded, we may assume that it is constant. Then $|m_j|\to\infty$, $\la$ is an end of the lift $\gamma_j'l_0$, and (B) holds, for this lift and its stabilizer.

Suppose that $|\gamma_j'|\to\infty$. The repelling points $\mu(\gamma'_j)$ have a positive distance from the ends $\la^\pm$ of $x(l_0)$: if $\mu(\gamma_j')\to\la^\pm$, then the geodesics from $1$ to $\gamma_j'^{-1}$ in $\Gamma$ follow the powers of $\gamma_0$ or $\gamma_0^{-1}$ for a time that tends to infinity, and $|\gamma_j'\gamma_0^{m}|<|\gamma_j'|$ for some $m$. Since $\la^\pm$ are the only points of $\Lambda$ in the planes $P_i$ and in the planes between them, and by~\eqref{eq:signs} and acausality, we have
\begin{equation}\label{eq:away}
\bil{\nu'}{\mu(\gamma'_j)}\le-c\quad\text{for all $\nu'$ between $\nu_1$ and $\nu_2$},\qquad\bil{\la^\pm}{\mu(\gamma'_j)}\le-c .
\end{equation}
Let $\hat\nu^j=\theta(\gamma_0)^{m_j}\nu^j$. If $m_j$ is bounded, the limits of $\hat\nu^j$ are between $\nu_1$ and $\nu_2$. If $|m_j|\to\infty$, for instance $m_j\to\infty$ and $\theta(\gamma_0)^m\to\la^+$, we decompose $\nu^j$ as in the proof of Lemma~\ref{lem:corner}(b) and see that the limits of $\hat\nu^j$, after normalization, are in the cone spanned by $\la^+$ and by a vector between $\nu_1$ and $\nu_2$. So $\bil{\hat\nu^j}{\mu(\gamma_j')}\le-c|\hat\nu^j|$ in all cases. In the same way let $X_j=x(\gamma_0^{m_j}q_j)/|x(\gamma_0^{m_j}q_j)|$. The limits of $X_j$ are, up to factors, points of $F_1\cup F_2$ or ends of $x(l_0)$, and $\bil{X_j}{\mu(\gamma'_j)}\le-c$.

Now we apply Lemma~\ref{lem:infinity} to $\gamma'_j$, $Y_0=X_j$ and $\hat\nu^j/|\hat\nu^j|$; the lemma holds for these bounded vectors by its last statement. We obtain $n^j-n_{\la(\gamma_j')}=O(e^{-c|\gamma_j'|})$. Let $\hat\zeta_j=\zeta(\gamma_0^{m_j}q_j)/|x(\gamma_0^{m_j}q_j)|$, with the representative $\zeta=Ax$ on the faces $F_1$ and $F_2$. By~\eqref{eq:drift}, $\hat\zeta_j$ is bounded. From
\[
\zeta(\gamma_jq_j)=\theta(\gamma_j')\zeta(\gamma_0^{m_j}q_j)+\alpha(\gamma'_j)x(\gamma_jq_j)
\]
and Lemma~\ref{lem:infinity}(b) and (c) we get~\eqref{eq:asymp} with $|\gamma_j'|$ in place of $|\gamma_j|$, and (A) follows as in Case~1.
\end{proof}

\subsection{Joining}
For $\la\in\Lambda_\Sigma$ let $N^\Sigma_\la$ be the closed convex hull of $n_\la$ and of the limits of normals $n(q_j)$ at points $q_j\to\la$ of $\Sit$. By Lemma~\ref{lem:uvector}(c), if it is not $\{n_\la\}$ and $\la$ is not a corner, it is a segment $[n_\la,n^{\rm tip}_\la]$; we call $n^{\rm tip}_\la$ its \emph{tip} and $r^{\rm tip}(\la)=\angle(n_\la,n^{\rm tip}_\la)$. The tip is an extreme point of the closed convex hull of $n_\la$ and of the compact set of limits, hence itself a limit of normals $n(q_j)$, $q_j\to\la$ in $\Sit$. Interior points of the segment need not be such limits, and they are never used as such.

The next lemma compares a support plane with the plane dual to a point of $\Lambda$, and shows how an isometry $\theta(\gamma')$ with large $|\gamma'|$ contracts the angle between them. It is used for points of $x(\Sit)$ and for points of the faces beyond the boundary lifts.

\begin{lemma}\label{lem:contraction}
Let $\hat x=x(q)/|x(q)|$ for a point $q\in\Sh_+$, $t=d_+(p_0,q)$, and suppose that $|x(q)|^{-2}\le Ce^{-ct}$ and $|\hat x-\la_q|\le Ce^{-ct}$ for a point $\la_q$ of $\Lambda$, normalized to norm one. Let $\nu$ be a support dual at $x(q)$ with the exterior normal $n$, $\nu^\circ=\nu/|\nu|$ and $s=\sin\angle(n,n_{\la_q})$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\nu^\circ-\hat x|\le C(s+e^{-ct})$.
\item Let $\gamma'\in\Gamma$ with large $|\gamma'|$, and suppose that $\bil{\nu^\circ}{\mu(\gamma')}\le-c_0$ and $\bil{\hat x}{\mu(\gamma')}\le-c_0$ with $c_0>0$. Let $p=M(\theta(\gamma')x(q))$, and let $n'$ be the exterior normal at $p$ of the plane with the dual $\theta(\gamma')\nu$. Then
\begin{equation}\label{eq:contraction}
\sin\angle\bigl(n',JM(p)\bigr)\le C\,\delta(\gamma')\,(s+e^{-ct}),
\end{equation}
with a constant that depends also on $c_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We may assume that $s$ and $e^{-ct}$ are small. Then $n$ is close to $n_{\la_q}$ and not to $-n_{\la_q}$: both are exterior normals of $\Kb$ at points close to each other, and $\Kb$ has interior points. So $(\nu^\circ)'=c_1\hat x'+O(s+e^{-ct})$ with $c_1>0$. Since $\bil{\nu^\circ}{\hat x}=0$ and $\hat x_0$ is bounded away from $0$, $|(\nu^\circ)_0|\le C|(\nu^\circ)'|$, so $|(\nu^\circ)'|\ge c$ and $c_1\ge c$.

From $\bil{\nu^\circ}{\hat x}=0$ and $\bil{\hat x}{\hat x}=-|x(q)|^{-2}=O(e^{-ct})$ we get $(\nu^\circ)_0=c_1\hat x_0+O(s+e^{-ct})$. Both vectors have norm one, so $c_1=1+O(s+e^{-ct})$, and (a) follows.

(b) Let $\delta=\delta(\gamma')$. The proof of Lemma~\ref{lem:infinity}(a) gives $\theta(\gamma')Y_0=|\gamma'_l||\gamma'_r|\bigl(\ell_\circ(Y_0)\,a_l\otimes b_r+R_\circ(Y_0)\bigr)$ for all $Y_0\in\R^{2,2}$, where $\ell_\circ$ and $R_\circ$ are linear, $|\ell_\circ(Y_0)|=|\bil{Y_0}{\mu(\gamma')}|$ and $|R_\circ(Y_0)|\le C\delta|Y_0|$. For $Y_1=\nu^\circ$ and $Y_2=\hat x$ the numbers $\ell_\circ(Y_i)$ have the same sign and modulus at least $c_0$. So the vectors $\theta(\gamma')Y_i/(|\gamma'_l||\gamma'_r|\ell_\circ(Y_i))$ differ from each other by at most $C\delta|Y_1-Y_2|$. Their spatial parts have norms of at least $c$, and their images under $J$ are multiples of $n'$ and of $JM(p)$. With (a) this gives~\eqref{eq:contraction}.
\end{proof}

\begin{lemma}\label{lem:joining}
Let $(p_j,n_j)\in\GG_+$ with $p_j\to M(\la)$, $\la\in\Lambda$. For a subsequence one of the following holds.
\begin{itemize}
\item[(A)] $n_j\to n_\la$ and $w(p_j,n_j)\to\pr_{\perp n_\la}X(\la)$; for $w^\eta$, with $X^\eta(\la)=X(\la)-\eta(M(\la))$ in place of $X(\la)$, this limit is not zero if $V_\alpha-\hat A|_\Lambda$ has no zero on $\Lambda$, where $\eta=\eta_{\hat A}$.
\item[(B)] $\la\in\Lambda_{\gamma\Sit}$, with $S_1(\la)<\infty$ for this lift, for one of finitely many translates $\gamma\Sit$ of lifts of contact components, with $|\gamma|$ bounded, and $w(p_j,n_j)-\pr_{n_j}u(\la)\to0$, where $u$ is the vector of Lemma~\ref{lem:uvector} for this lift; or $\la$ is a corner of the lift of an outside atom, and Lemma~\ref{lem:corner}(b) applies.
\end{itemize}
Moreover the cells over $\Lambda_{\gamma\Sit}$ for $|\gamma|\to\infty$ are within $o(1)$ of $\{n_\la\}$, with values $o(1)$-close to $\pr_{\perp n_\la}X(\la)$. For $\la\in\Lambda_\Sigma$, the part of $N_\la$ that is one-sided for $S_+$ is $N^\Sigma_\la$.
\end{lemma}
\begin{proof}
For a lift of one of the finitely many contact components $\Sigma$ let $\gamma'\in\Gamma/\Gamma_\Sigma$ be such that the lift is $\gamma'\Sit$ and the nearest point projection of $p_0$ to it lies in $\gamma'$ applied to a compact set. For a subsequence the points $p_j$ lie in lifts $\gamma'\Sit$ of one $\Sigma$, and we write $p_j=M(x(\gamma'q))$ with $q\in\Sit$; or they lie outside all lifts.

\emph{The repelling point.} In this step $|\gamma'|$ is large. The point $\mu(\gamma')$ stays away from $\Lambda_\Sigma$, by the choice of $\gamma'$ through the projection to a convex set in a $\CAT(-1)$ surface. We claim that $-\bil\nu{\mu(\gamma')}\ge c|\nu|$ for all support duals $\nu$ at points of $x(\Sit)$. Otherwise, in a limit, a support plane contains a point $\xi$ of $x(\Sit)\cup\Lambda_\Sigma$ and a point $\mu\notin\Lambda_\Sigma$ of $\Lambda$. The limit sets of distinct lifts of contact components are disjoint, and no lift of an outside atom has an end in $\Lambda_\Sigma$. Indeed the contact components and the outside atoms are finitely many pairwise disjoint compact subsets of $(S,d_+)$, whose lifts are convex, so the distances between different lifts are at least a constant $c>0$; but two geodesic rays of the $\CAT(-1)$ space $\Sh_+$ with the same end have, after a shift of the parameter, a distance that tends to $0$.

If $\xi\in\Lambda_\Sigma$, the segment $(\xi,\mu)$ lies in $\St_+$ and is a contact geodesic, so it is the lift of an outside atom or lies in one lift of a contact component. The first is impossible, as $\xi\in\Lambda_\Sigma$; in the second case the lift is $\Sit$, and $\mu\in\Lambda_\Sigma$, a contradiction. If $\xi$ is a point of $x(\Sit)$, the ray from $\xi$ to $\mu$ leaves $x(\Sit)$ through a boundary lift $\tilde c$ into the part of the face $P_2\cap K_+$ beyond $\tilde c$, which has no ideal points other than the ends of $\tilde c$ (Lemma~\ref{lem:leaf}(c)): a contradiction. A null limit plane at a point $\xi\ne\mu$ pairs with $\mu$ by at least $c$.

\emph{If $q$ is in $\Sit$.} By Lemma~\ref{lem:normalization}(a) we may replace $\zeta(q)$ by $\zeta'(q)=A^qx(q)$; for $q$ on a leaf of $\mathcal L$ that is not an atom, where the normal is unique, we approximate $q$ by regular points, whose normals converge to that at $q$, and use the continuity of $w$ on $\GG_+$. This changes $\zeta$ at $q$ by a vector normal to the face plane at $x(q)$ if $q$ is in a gap, and not at all if $q$ is on an internal or boundary atom, where $n(q)$ may be any normal of the wedge. Hence $\zeta(p_j)=\theta(\gamma')\zeta(q)+\alpha(\gamma')\theta(\gamma')x(q)$ changes by a vector normal to the face plane at $x(\gamma'q)$, and $w(p_j,n_j)$ is unchanged. By Proposition~\ref{prop:R}(d), $\zeta'(q)/|x(q)|=\upsilon(q)\hat x_q+Z_q^\perp$ with $|Z_q^\perp|\le C$ and $|\upsilon(q)|s_q\le C$, where $s_q=\sin\angle(n(q),n_{\la_q})$.

Let $t=d(p_0,q)$ and $\delta=\delta(\gamma')$. For large $|\gamma'|$ Lemma~\ref{lem:contraction}(b) applies to $q$ and to the support dual at $x(q)$ with the normal $n(q)$, and gives $\sin\angle(n_j,JM(p_j))\le C\delta(s_q+e^{-ct})$: the dual pairs with $\mu(\gamma')$ as required by the claim above, and $\hat x_q$ does, because the limits of the points $\hat x_q$ are multiples of points of $\Omt$ or points of $\Lambda_\Sigma$, while $\mu(\gamma')$ stays away from $\Lambda_\Sigma$.

By Proposition~\ref{prop:R}(d), $|\upsilon(q)|s_q\le C$, and $|\upsilon(q)|e^{-ct}\le C(1+t)^{10}e^{-ct}\le C$, as $S_1(q)\le C(1+t)e^t$. So, for large $|\gamma'|$, the term $\upsilon(q)\hat x_q$ contributes at most $C\delta$ to $w(p_j,n_j)$. The vectors $\theta(\gamma')Z_q^\perp/|\theta(\gamma')\hat x_q|$ and $\alpha(\gamma')\theta(\gamma')\hat x_q/|\theta(\gamma')\hat x_q|$ are sums of a multiple of size $O(1+|\gamma'|)$ of the attracting direction, of a vector that tends to a representative of $V_\alpha(\la)$ if $|\gamma'|\to\infty$, and of an error $O((1+|\gamma'|)\delta)$ (Lemma~\ref{lem:infinity}(b), (c)); by Lemma~\ref{lem:infinity}(d) the multiples of the attracting direction contribute at most $C(1+|\gamma'|)\delta^c$. If $|\gamma'|\to\infty$, all these bounds tend to $0$, and $n_j\to n_\la$, which gives (A). If $|\gamma'|$ is bounded, it is constant for a subsequence, $\la\in\Lambda_{\gamma'\Sit}$, and Lemma~\ref{lem:uvector}(b) applies in the frame of $\gamma'$: this is (B) if $S_1(\la)<\infty$, and (A) if $S_1(\la)=\infty$.

\emph{If $p_j$ lies outside all lifts.} We apply Lemma~\ref{lem:far}. In the cases (A) and (B) there we are done; note that (A) holds also when $\la$ lies in some $\Lambda_{\gamma\Sit}$, since the components orthogonal to $n_\la$ of $u(\la)$ and $X(\la)$ agree. It remains to treat case (C) of Lemma~\ref{lem:far}.

\emph{Setting.} We work in the frame of $\gamma'$, where now $\gamma'\Sit$ is the lift next to the face $F$ of case (C). We call the point $p$ in $F$ and its dual $\nu'$, and let $\tilde c$ be a boundary lift of $\Sit$, $F=F_2$, and $p_0\in\Sit$ the base point. If $P_1=P_2$, $F$ means the part of $P_2\cap K_+$ beyond $\tilde c$, and $P$ may contain ideal points of $F_1$ other than the ends of $\tilde c$; the argument uses only that $\nu'\to\nu_F$. As $\nu'=(1-a_j)\nu_F+a_j\nu''$ with $a_j\to0$ and a support dual $\nu''$ at $p$, and $\nu_F$, $\nu''$ pair with $K_+$ by at most $0$, we have $|\bil{\nu'}\cdot|\ge\frac12|\bil{\nu_F}\cdot|$ on $K_+$.

\emph{The geodesic to $p$.} Let $G'=[p_0,p]$ in $\Sh_+$, and $t'$ its length. It crosses $\tilde c$ at one point $q$, at the depth $t_c$; it lies in $\Sit$ before $q$ and in $F$ after $q$. Let $w_c\ge0$ be the angle between $P_1$ and $P_2$, which is the bending of $S_+$ at $\tilde c$ and not the weight of the atom in $\beta_+(\theta)$; it may be $0$. We count $\tilde c$ as one more leaf, of weight $w_c$, and put $S'=S_1(q)+w_c\sinh(d(p_0,\tilde c))$. The proofs of Lemmas~\ref{lem:heights} to~\ref{lem:Fbound} use only $x''=x+\mathbf a$ along the geodesic, the crossing angles $\sin\vartheta=\sinh(d_L)/\sinh(s)$, and that the end point is $\theta(\gamma)$ applied to a bounded vector with $\gamma\in\Gamma_\Sigma$; the last property holds for $p$, because $F$ is compact modulo the stabilizer of $\tilde c$ away from the ends of $\tilde c$. So these lemmas hold for $p$ with $S'$ in place of $S_1$. In particular
\[
\sin\angle(n',n_{\la_p})\le C\bigl((1+S')^{-a_1}+e^{-a_1t'}\bigr),
\]
the mass $M'$ crossed by $G'$ is at most $C(1+\log(1+S'))$, and~\eqref{eq:fbound} holds at every leaf crossed by $G'$, $\tilde c$ included. Hence Lemmas~\ref{lem:gapterms} and~\ref{lem:normalization}(b) and Proposition~\ref{prop:R} hold, (c) up to the term $E'$ below, for $X'=x(p)/|x(p)|$ and $A'=A_h-\mathfrak n(\mathfrak g_q)\mathsf R_{x(\tilde c)}$, where $A_h=A(\mathfrak g_q)$ is the value on the flat strip next to $\tilde c$ and $\tilde c$ is the exit side of the gap $\mathfrak g_q$. This gap is of type (II); $\mathsf R_{x(\tilde c)}X'$ is not $0$ now, but it is bounded as in Lemma~\ref{lem:gapterms}(II). If $\mathfrak g_D=\mathfrak g_q$, then $A_D=A'$, as $\tilde c$ is the first leaf crossed after $G'(D)$.

\emph{The remaining term.} By Lemma~\ref{lem:twofaces}, $\zeta(p)/|x(p)|=A'X'+E'$, up to a multiple of the dual of the face if $p$ is interior to $F$, with
\[
E'=\mathfrak n(\mathfrak g_q)\mathsf R_{x(\tilde c)}X'+\tau'\nu_F/|x(p)|=O((1+t')^2)\,\nu_F/|x(p)|,
\]
because $\mathsf R_{x(\tilde c)}x(p)$ is a bounded multiple of $\nu_F$, the coefficient $\tau'$ is bounded in the local frame since $\zeta-Ax$ is equivariant under the stabilizer of $\tilde c$ (by~\eqref{eq:drift} with $a=0$), and $|\mathfrak n(\mathfrak g_q)|\le C(1+t')^2$ by Corollary~\ref{cor:cutvalues}. The transverse part of $E'$ is $O((1+t')^2e^{-ct'})$. Its coefficient along $X'$ is at most $C(1+t')^2v$, where $v=|\bil{\nu_F}{\hat y_p}|$ and $\hat y_p$ is the normalized point $x(p_0)$ in the frame at $p$. In that frame $|x(p_0)|\ge ce^{t'-M'}$ by Lemma~\ref{lem:window}(c), so $\nu'$ has a base norm $K\ge cve^{t'-M'}$, and by the proof of Lemma~\ref{lem:normals}, $\sin\angle(n',n_{\la_p})\le C(ve^{t'-M'})^{-a_1}+Ce^{-a_1t'}$. As $a_1<1$ and $v\le C$, the product of the coefficient and the sine is at most
\[
C(1+t')^2e^{-a_1(t'-M')}.
\]
If $S'\le e^{\epsilon t'}$, with a small fixed $\epsilon>0$, then $M'\le C+C\epsilon t'$, and this tends to $0$ as $t'\to\infty$; if $S'>e^{\epsilon t'}$, we use instead that the sine is at most $Ce^{-a_1\epsilon t'}$. So $E'$ contributes $o(1)$ to $w(p,n')$ as $t'\to\infty$, uniformly, and a bounded amount always.

\emph{$|\gamma'|\to\infty$.} We have $-\bil{\nu'}{\mu(\gamma')}\ge c|\nu'|$. Otherwise a limit support plane contains the limit of $\mu(\gamma')$, which is not in $\Lambda_\Sigma$, and a limit $\xi$ of the points $p$. If $\xi\in\Lambda_\Sigma$, the argument for the repelling point gives a contradiction. If $\xi\in F$, the limit plane is that of $F$, whose ideal points all lie in $\Lambda_\Sigma$: a contradiction. So the argument for $q\in\Sit$ applies to $p$ with $A'X'+E'$ and $S'$ in place of $A^q\hat x_q$ and $S_1$. The limits of the points $X'$ are multiples of points of $\Omt$ or points of $\Lambda_\Sigma$, so $\bil{X'}{\mu(\gamma')}\le-c$ as for $\hat x_q$. Hence Lemma~\ref{lem:contraction}(b) applies to $p$ and $\nu'$, with $X'$, $t'$ and $s'_p=\sin\angle(n',n_{\la_p})$ in place of $\hat x$, $t$ and $s$. The coefficient $\upsilon'$ of $A'X'$ along $X'$ satisfies $|\upsilon'|s'_p\le C$ and $|\upsilon'|e^{-ct'}\le C(1+t')^{10}e^{-ct'}\le C$. The coefficient of $E'$ is at most $C(1+t')^2v$; its product with $s'_p$ is bounded by the preceding estimate, and its product with $e^{-ct'}$ is bounded as well. So both terms contribute at most $C\delta(\gamma')$, the transverse parts and the term with $\alpha(\gamma')$ are treated as before, and we obtain (A).

\emph{$|\gamma'|$ bounded.} Then $\gamma'$ is constant for a subsequence, and $\la\in\Lambda_{\gamma'\Sit}$. If $t_c$ stays bounded, $\tilde c$ is one of finitely many lifts and $\la$ is an end of it: Lemma~\ref{lem:corner}(b). If $t_c\to\infty$, then $q\to\la$ as well, so $S'\ge S_1(q)\to\infty$ if $S_1(\la)=\infty$ (Lemma~\ref{lem:normalscons}(ii)), and the proof of Lemma~\ref{lem:uvector}(b) applies to $p$ with $A'$ and $S'$ in place of $A^q$ and $S_1$, where $\tilde c$ may be the first boundary leaf of $\mathfrak g$ crossed after $G'(D)$, which is Case~2 there, and with the additional term $E'$, which contributes $o(1)$. This gives (B) if $S_1(\la)<\infty$, and (A) if $S_1(\la)=\infty$.

\emph{The limits of $n'$ lie in $N^\Sigma_\la$.} We write $\nu'$ as a combination with non-negative coefficients of $\nu_F$ and of the duals of the other faces at $p$. The plane of another face at $p$ does not contain, in the limit, the limit $\mu_0$ of $\mu(\gamma_j)$. Otherwise the ray from $p$ to $\mu_0$ would lie in $K_+$ and in two support planes, that of $F$ and that of the other face, hence in $\St_+$ without a unique support plane at its points; near $p$ it would be part of an edge outside the lifts of the contact components that is not compact (Lemma~\ref{lem:leaf}(d)), or, if $P_1=P_2$ and it crosses $\tilde c$, it would run in the interior of a flat face, where the support plane is unique; both are impossible. So these duals, moved by $\theta(\gamma_j)$ and normalized, tend to $\la$ with the sign of a support dual (Lemma~\ref{lem:infinity}(d)), and the limits of the normalized $\nu'$ lie in the cone spanned by $\la$ and the limits of the normalized $\nu_F$. As $\nu_F$ is a support dual at $q$, and $q\in\Sit$ tends to $\la$, this cone belongs to $N^\Sigma_\la$.

If $t_c$ stays bounded, $\la$ is an end of $\tilde c$, and $N^\Sigma_\la$ is the whole cell: it contains $n_\la$ and the normals $n_1$, $n_2$ at the points of $\tilde c$, which span $N_\la$ by Lemma~\ref{lem:corner}(a). Points of $\St_+$ that tend to $\la$ in other lifts $\gamma''\Sit$ give only $n_\la$, by the case $|\gamma''|\to\infty$, since limit sets of distinct lifts are disjoint. Hence for $\la\in\Lambda_\Sigma$ the part of $N_\la$ that is one-sided for $S_+$ is $N^\Sigma_\la$, by Lemma~\ref{lem:clarke} as in Lemma~\ref{lem:onesided}(c).

\emph{The cells over $\Lambda_{\gamma\Sit}$ for $|\gamma|\to\infty$.} Let $\la_i\in\Lambda_{\gamma_i\Sit}$, $|\gamma_i|\to\infty$, $\la_i\to\la$, and suppose that the part of the cell over $\la_i$ that is one-sided for $S_+$ is not $\{n_{\la_i}\}$. By the preceding statement this part is the set $N^\Sigma_{\la_i}$ of the lift $\gamma_i\Sit$, where $\gamma_i$ is the representative chosen at the beginning of the proof. So its extreme points $n^i\ne n_{\la_i}$ are limits of normals at points of $x(\gamma_i\Sit)$ that tend to $\la_i$, and by what we have shown the values of $w$ there tend to $\pr_{n^i}u(\la_i)$. Choosing such points close enough to $\la_i$, we obtain a sequence of points in the lifts $\gamma_i\Sit$ with $|\gamma_i|\to\infty$, to which (A) applies; so $n^i\to n_\la$ and $\pr_{n^i}u(\la_i)\to\pr_{\perp n_\la}X(\la)$. As $u(\la_i)-\pr_{\perp n_{\la_i}}X(\la_i)$ is a multiple $\upsilon_in_{\la_i}$, this means that $|\upsilon_i|\sin\angle(n^i,n_{\la_i})\to0$. The angle to $n_{\la_i}$ is largest at an extreme point of this compact convex part, so the same holds on the whole part. If $V_\alpha-\hat A|_\Lambda$ has no zero, then $\pr_{\perp n_\la}X^\eta(\la)\ne0$ by Lemma~\ref{lem:projection}.
\end{proof}

For the corners of the lifts $\gamma'l_0$ of outside atoms with $|\gamma'|\to\infty$ we need in addition the following estimate. By Lemma~\ref{lem:infinity}(a) and (d), applied to $\gamma'$, to $Y_0=\la^\pm$ and to the duals $\nu_1$, $\nu_2$ of the two planes at $l_0$, with~\eqref{eq:away}, the vertices of $N_{\la_j}$ at a corner $\la_j$ of $\gamma'_jl_0$ have distances of at most $C\,e^{-c|\gamma_j'|}$ from each other. By (b) and (c) of the same lemma $|u(\la_j)|\le C(1+|\gamma'_j|)$, because, if $A_0$ is the element of Lemma~\ref{lem:twofaces} for $l_0$, then $\Ad(\theta(\gamma'_j))A_0+\alpha(\gamma'_j)$ is such an element for $\gamma'_jl_0$; by the cocycle relation it satisfies~\eqref{eq:alphagamma} for $\gamma'_j\gamma\gamma_j'^{-1}$. Hence
\begin{equation}\label{eq:thin}
\max_{n\in N_{\la_j}}|n-n_{\la_j}|\,(1+|u(\la_j)|)\to0\qquad\text{as }|\gamma'_j|\to\infty .
\end{equation}
The same holds for the corners of lifts $\gamma'\Sit$ of contact components, by the last statement of Lemma~\ref{lem:joining} and Lemma~\ref{lem:uvector}(e).
\section{Whiskers and generic Killing fields}\label{sec:generic}

We keep the notation of Sections~\ref{sec:normals} and~\ref{sec:corners}. On $\Lambda$ we use the chart metric; it is locally bi-Lipschitz to the product of the angular metrics on $\RP^1\times\RP^1$, and to the arc length along $\Lambda$, since each coordinate is monotone along an arc. Intervals $I$ of $\Lambda$ are closed arcs, and $|I|$ is their arc length. For $\la\in\Lambda_\Sigma$ that is not a corner and for which $N^\Sigma_\la\ne\{n_\la\}$, we call the segment $N^\Sigma_\la=[n_\la,n^{\rm tip}_\la]$ the \emph{whisker} at $\la$. By Lemma~\ref{lem:joining} the part of the cell $N_\la$ that is one-sided for $S_+$ is $N^\Sigma_\la$; it is a point, a whisker, or, at a corner, the triangle of Lemma~\ref{lem:corner}; see Figure~\ref{fig:whiskers}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0]
\draw[thick,domain=-4.2:4.2,samples=50] plot (\x,{0.12*sin(40*\x)}) node[right] {$\{(\la,n_\la)\}$};
\draw (-3.600,-0.071) -- (-3.699,0.420);
\draw (-3.100,-0.099) -- (-3.226,0.893);
\draw (-2.700,-0.114) -- (-2.710,0.186);
\draw (-2.200,-0.120) -- (-2.081,1.175);
\draw (-1.600,-0.108) -- (-1.311,1.364);
\draw (-1.000,-0.077) -- (-0.687,1.492);
\draw (-0.400,-0.033) -- (-0.263,1.360);
\draw (0.300,0.025) -- (0.233,0.922);
\draw (0.900,0.071) -- (0.826,0.464);
\draw (1.500,0.104) -- (1.259,1.279);
\draw (2.000,0.118) -- (1.906,0.812);
\fill[gray!25] (3.0,{0.12*sin(120)}) -- ++(75:1.4) -- ++(-15:0.8) -- cycle;
\draw (3.0,{0.12*sin(120)}) -- ++(75:1.4) -- ++(-15:0.8) -- cycle;
\node at (3.7,1.75) {\small corner};
\draw[dashed] (-1.465,0.579) -- (-0.331,0.664) -- (-0.277,1.211) -- (-1.359,1.119) -- cycle;
\fill (-0.808,0.884) circle (1.5pt);
\node at (-0.2,1.85) {\small zero};
\node at (-2.9,1.75) {\small whiskers};
\end{tikzpicture}
\caption{Cells over an arc of the limit curve, drawn as segments issuing from the section $\la\mapsto n_\la$: whiskers of varying length and slope, a triangle at a corner, and a zero of the field on a whisker surrounded by a rectangle bounded by two whiskers and two transverse arcs (Lemma~\ref{lem:onezero}).}\label{fig:whiskers}
\end{figure}

\subsection{Dimension of the set of long whiskers}
\begin{lemma}\label{lem:proper}
Let $\Sigma$ be a contact component with $\Sigma\ne S$. Then $\Gamma_\Sigma$ acts convex-cocompactly through both factors, and the Hausdorff dimension of $\Lambda_\Sigma$ is at most $\max(\delta_l,\delta_r)<1$, where $\delta_l$ and $\delta_r$ are the critical exponents of $\rho_l(\Gamma_\Sigma)$ and $\rho_r(\Gamma_\Sigma)$.
\end{lemma}
\begin{proof}
The group $\Gamma_\Sigma$ is finitely generated of infinite index in $\Gamma$, since $\Sigma\ne S$, hence convex cocompact through each factor with $\delta_{\rm cr}<1$ (Lemma~\ref{lem:ergodic}(c)). We cover $\Lambda_\Sigma$ by the images of a fixed small set under the elements $\gamma\in\Gamma_\Sigma$: their diameters are at most $C\exp(-\min(d_l(\gamma),d_r(\gamma)))$, where $d_l$ and $d_r$ are the displacements of a base point. The sum of $\exp(-s'\min(d_l,d_r))\le\exp(-s'd_l)+\exp(-s'd_r)$ converges for $s'>\max(\delta_l,\delta_r)$, and the partial sums over $|\gamma|\ge n$ tend to $0$.
\end{proof}

If both metrics have cone points, every contact component is a proper subsurface, since $S_\pm$ has cone points, which lie outside the contact by Lemma~\ref{lem:fullblocks}(a).

\begin{theorem}\label{thm:entropy}
Let $Y$ be a closed hyperbolic surface, and $\beta\ne0$ a measured lamination on $Y$. Let $E^0$ be the set of the points $\la$ of the circle at infinity for which $\beta_\la([\mathsf r,2\mathsf r])/\mathsf r\to0$ as $\mathsf r\to\infty$, where $\beta_\la(I)$ is the $\beta$-mass crossed by the ray from $p_0$ to $\la$ in the time interval $I$. Then $\dim_HE^0\le\delta_\beta:=\max(0,\max_{\mathcal U}\delta_{\rm cr}(\Gamma_{\mathcal U}))<1$, where $\mathcal U$ runs over the complementary components of the support of $\beta$ and $\Gamma_{\mathcal U}$ is the stabilizer of a lift. The same bound holds, in the chart metric of $\Lambda$, for the image of the subsets of $E^0$ on which the total mass crossed by the ray is bounded, if $Y=(S,m_-)$ and $\Lambda$ is the limit curve of a spacetime whose past boundary of the core is bent along $\beta$.
\end{theorem}
\begin{proof}
\emph{The observable.} We fix a continuous function $\chi_0\ge0$ supported in $[0,1]$, positive on $(0,1)$, of integral $1$. For a unit tangent vector $v$ of the universal cover let
\[
\mathsf o(v)=\int\chi_0(t_v(l))\,\mathbf 1[l\text{ crosses }\gamma_v\text{ transversally}]\,d\tilde\beta(l),\qquad\mathsf o_1=\int_0^1\mathsf o\circ g_t\,dt,
\]
where $\gamma_v$ is the geodesic of $v$, $t_v(l)$ is the crossing time, $\tilde\beta$ the lift of $\beta$ and $g_t$ the geodesic flow. (a) $0\le\mathsf o\le C_3$, and $\mathsf o$, $\mathsf o_1$ are lower semicontinuous: if $v_i\to v$ and $l$ crosses $\gamma_v$ at the time $\tau_0$, it crosses $\gamma_{v_i}$ at times that tend to $\tau_0$ and the integrand converges, as $\chi_0$ vanishes at $0$ and $1$; otherwise the integrand at $v$ is $0$ and there is nothing to show; only geodesics that meet a fixed ball matter, and they have finite mass; we apply the lemma of Fatou. (b) $|\int_0^l\mathsf o(g_tv)\,dt-\beta_v([0,l])|\le2C_3$. (c) The map $\nu\mapsto\int\mathsf o_1\,d\nu$ is lower semicontinuous and affine on probability measures, as an increasing limit of continuous functions, so $\mathcal Q_\eta=\{\int\mathsf o_1\,d\nu\le\eta\}$ is closed and convex; a segment of integer length $l$ with mass at most $\eta l$ has its empirical measure, for the time-one map $g_1$, in $\mathcal Q_{2\eta}$ once $l\ge2C_3/\eta$.

\emph{Lemma A.} Let $\mathsf M_\eta(l)$ be the number of cells $\gamma D'$, $D'$ a fundamental domain, that are reached by geodesic segments of length $l$ that start in $D'$ and cross a mass of at most $\eta l$. Then $\limsup\frac1l\log\mathsf M_\eta(l)\le h^*(2\eta):=\sup\{h_\nu(g_1)\mid\nu\text{ $g_1$-invariant},\ \int\mathsf o_1\,d\nu\le2\eta\}$, and $h^*(\eta)\to h^*(0)\le\delta_\beta$ as $\eta\to0$.

(i) Starts in $D'$ that are close in $Y$ through a side pairing lie in a finite set of patterns, and for $\epsilon<\mathrm{inj}(Y)/(e+1)$ closeness at integer times keeps the same lift; so each Bowen ball contains the starts of at most $C$ chosen segments, one for each end cell. Hence $\mathsf M_\eta(l)\le C\,\mathsf N(l,\epsilon,\mathcal Q_{2\eta})$, and Lemma~\ref{lem:ergodic}(b) applies. For real $l$ we use $\lfloor l\rfloor$: the mass does not increase, the end cell moves by a bounded amount, and $\mathcal Q_{2\eta}$ absorbs the change.

(ii) We choose $\nu_\eta$ with $h_{\nu_\eta}\ge h^*(\eta)-\eta$, and a limit point $\nu_0$: then $\int\mathsf o_1\,d\nu_0=0$ by lower semicontinuity, and $h_{\nu_0}\ge\limsup h_{\nu_\eta}$ by Lemma~\ref{lem:ergodic}(a). So $\lim h^*(\eta)=h^*(0)$.

(iii) For a $g_1$-invariant $\nu$, the measure $\nu'=\int_0^1(g_s)_*\nu\,ds$ is invariant under the flow, with the same $g_1$-entropy, and $\int\mathsf o\,d\nu'=\int\mathsf o_1\,d\nu$. Let $\nu'$ be ergodic for the flow with $\int\mathsf o\,d\nu'=0$. Then for almost every $v$, $\mathsf o(g_tv)=0$ for almost every $t$, so $\gamma_v$ crosses no leaf of the support of $\tilde\beta$ transversally: it is a leaf, or it stays in one complementary component $\tilde{\mathcal U}$. Leaves: the number of leaf paths of length $n$ is at most $C(1+n)$ (Section~\ref{sec:comb}(b)), so the lamination has topological entropy $0$, and such measures have entropy $0$. Gaps: $\mathcal U$ is of finite type (Lemma~\ref{lem:traintrack}(b)), its complete geodesics embed equivariantly into the unit tangent bundle of $\mathbb H^2/\Gamma_{\mathcal U}$, and finite invariant measures live on the compact non-wandering set; for a trivial stabilizer there is no such measure, for a cyclic stabilizer the entropy is $0$, and for a non-elementary one it is at most $\delta_{\rm cr}(\Gamma_{\mathcal U})<1$ (Lemma~\ref{lem:ergodic}(c)), as $\tilde{\mathcal U}$ is convex and not the whole plane, since $\beta\ne0$. So $h^*(0)\le\delta_\beta$.

\emph{Counting.} For $\la\in E^0$ we fix $\eta$ and $\mathsf r_0$ with $\beta_\la([\mathsf r,2\mathsf r])\le\eta \mathsf r$ for $\mathsf r\ge \mathsf r_0$; $E^0$ is the countable union over $\mathsf r_0$ of such sets. With $t_i=n2^{-i}$, $i=0,\dots,I'$, $t_{I'}\in[t_*,2t_*]$ and $t_*\ge\max(\mathsf r_0,l_1)$, the cell of $r(t_i)$ given that of $r(t_{i+1})$ is one of $\mathsf M_\eta(t_{i+1})$ cells. The product over the at most $\log_2n$ scales has a factor $C^{\log_2n}$, a power of $n$, which is absorbed by enlarging $\epsilon$. So the number of cells of depth $n$ is at most $Ce^{(h^*(2\eta)+\epsilon)n}$, each with a shadow of diameter at most $Ce^{-n}$, and $\mathcal H^{s'}=0$ for $s'>h^*(2\eta)+\epsilon$. We let $\epsilon,\eta\to0$.

\emph{Image in $\Lambda$.} On a subset on which the total mass crossed by the rays is at most $M_0$: $\Lambda$ is the graph of the boundary correspondence of the left and right earthquakes of $(S,m_-)$ along $\beta$ (Theorem~\ref{thm:mess}), and by Lemma~\ref{lem:window}(b) the left and right displacements along the ray are $l+O(1+M_0)$. So the shadows of the cells of depth $n$ in $\Lambda$ have a chart diameter of at most $C(M_0)e^{-n}$, and the same count gives the dimension bound $\delta_\beta$.
\end{proof}

\begin{lemma}\label{lem:dimension}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set $\{S_1\le S_0\}\cap\Lambda_\Sigma$ is contained in $E^0$ with a uniform modulus, and along its rays the total crossed mass is at most $C(1+\log(1+S_0))$.
\item In all cases in which both sides have cone points, or one side has no cone points and its bending lamination is not $0$, the set $\{S_1\le S_0\}\cap E^*$ has, for every $S_0$, a chart dimension of at most $\delta^*<1$, where $\delta^*$ is the maximum of the finitely many exponents of Lemma~\ref{lem:proper} and Theorem~\ref{thm:entropy}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The leaves crossed at depths in $[\mathsf r,2\mathsf r]$ with $d_L\ge \mathsf r/2$ have a total mass of at most $CS_0e^{-\mathsf r/2}$; those with $d_L<\mathsf r/2$ have a total mass of at most $\sum_Rb(R)\le C(1+\log(1+S_0))$ (Lemma~\ref{lem:normalscons}(iii)). So $\beta_\la([\mathsf r,2\mathsf r])\le C(1+\log(1+S_0))+CS_0e^{-\mathsf r/2}=o(\mathsf r)$. (b) follows from Lemma~\ref{lem:proper}, Theorem~\ref{thm:entropy} and (a); there are finitely many contact components.
\end{proof}

If the bending lamination of a side without cone points is $0$, then $\theta$ is Fuchsian; this case is treated separately in Section~\ref{sec:unbent}, without a dimension bound.

\subsection{The monotone slope function}
We lift $\Lambda$ to the graph of an increasing homeomorphism $\varphi$ of $\R$, lifting $\RP^1\times\RP^1$. A spacelike plane $\nu^\perp$ through $\la=(\vartheta_0,\varphi(\vartheta_0))$ meets the boundary of $\AdS$ in the graph of an increasing M\"obius map $\psi$ with $\psi(\vartheta_0)=\varphi(\vartheta_0)$. Writing $z=a(\sigma')\otimes b(\tau')$, the product $\bil\nu z$ is a non-vanishing multiple of $\sin(\psi(\sigma')-\tau')$, of constant sign. Since $\nu^\perp$ supports $\Kb$, which contains $\Lambda$, $\sin(\psi(\sigma')-\varphi(\sigma'))$ has a constant sign; with lifts chosen such that $\psi(\vartheta_0)=\varphi(\vartheta_0)$, the support planes one-sided for $S_+$ satisfy, by Lemma~\ref{lem:onesided}(b),
\[
\psi\le\varphi\le\psi+\pi\qquad\text{on all of }\R .
\]
For the support planes one-sided for $S_-$ the inequalities are $\psi\ge\varphi\ge\psi-\pi$, and in Lemma~\ref{lem:slope}(b) below $\sigma$ is replaced by $-\sigma$. In the rest of this section we write the formulas for $S_+$.

The slope $\psi'(\vartheta_0)$ depends only on the class $w$ in $\mathbb W_\la$, since the tangent line of $\nu^\perp\cap\partial\AdS$ at $\la$ is $w^\perp$; so along a whisker the slope is constant. Let $\sigma(\la)=\log\psi_\la'(\vartheta_0)$ for the tip $n^{\rm tip}_\la$. For a rational number $\varrho>0$ let
\[
E^\varrho=\{\la\in E^*\mid N^\Sigma_\la\ne\{n_\la\},\ r^{\rm tip}(\la)\ge\varrho\},
\]
where for corners we take the largest angle of the cell. At a corner we choose one of the vertices $n_1$, $n_2$ whose angle from $n_\la$ is largest and call it $n^{\rm tip}_\la$; $\sigma(\la)$ and the objects $\Pi_\la$, $\mathbf e_\la$, $\mathbf t_\la$ below refer to it. In this subsection and in the definition of thin points below, $E^*$, $E^\varrho$, $\sigma$, $\sigma^*_\varrho$ and $\Xi_\varrho$ are taken for one side at a time, here for $S_+$; the monotonicity in Lemma~\ref{lem:slope}(b) does not hold for the union of both sides.

\begin{lemma}\label{lem:slope}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $E^\varrho\cap\Lambda_\Sigma$ is closed and contained in $\{S_1\le C(\varrho)\}$; the tip duals on $E^\varrho$, normalized by $\bil\nu\nu=-1$, lie in a compact set $\mathcal K(\varrho)$ of spacelike duals.
\item There is $C'(\varrho)$ such that $\sigma+C'\ell_\Lambda$ is non-decreasing on $E^\varrho$, where $\ell_\Lambda$ is the arc length along $\Lambda$.
\item On a compact arc of $\Lambda$ let $\sigma^*_\varrho$ be the function that equals $\sigma+C'\ell_\Lambda$ on $E^\varrho$ and is linear in $\ell_\Lambda$ on the complementary intervals, constant on those at the ends of the arc. It is non-decreasing; let $\Xi_\varrho$ be its Stieltjes measure. The atoms of $\Xi_\varrho$ are at corners only.
\item The plane $\Pi_\la=\spn(n_\la,n^{\rm tip}_\la)$ and its unit normal $\mathbf e_\la$ satisfy, for $\la,\la'\in E^\varrho$, $|\mathbf e_\la-\mathbf e_{\la'}|\le C(\varrho)(|\la-\la'|+\Xi_\varrho([\la,\la']))$, and
\[
\mathbf e_{\la'}-\mathbf e_\la=c(\la)(\sigma(\la')-\sigma(\la))\,\mathbf t_\la+O\bigl(|\la-\la'|+|\sigma(\la')-\sigma(\la)|^2\bigr),
\]
with $c(\la)\ge c(\varrho)>0$, where $\mathbf t_\la$ is the unit vector of $\Pi_\la$ orthogonal to $n_\la$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\la_j\to\la$ in $E^\varrho$, the tips $n^{\rm tip}_{\la_j}$ are limits of normals at points of $\Sit$ near $\la_j$; a diagonal sequence shows that a limit $n$ of $n^{\rm tip}_{\la_j}$ lies in $N^\Sigma_\la$, at an angle of at least $\varrho$ from $n_\la$. By Lemma~\ref{lem:uvector}(c) and Lemma~\ref{lem:normalscons}(i), (ii), $S_1(\la)\le C(\varrho)$, and $\la\in E^\varrho$. \emph{Tip duals.} If a tip dual $\nu$ had a large Euclidean norm $K$, by~\eqref{eq:Q} $\nu/K$ would be within $CK^{-a'}$ of a point $\la_*$ of $\Lambda$; as $\bil\nu\la=0$, $\bil{\la_*}\la=O(K^{-a'})$, so $\la_*$ is close to $\la$ by acausality, and the normal of $\nu$ would be close to $n_\la$, against $r^{\rm tip}\ge\varrho$.

(b) For $\vartheta_0<\vartheta'_0$ in $E^\varrho$ with tips $\psi$, $\psi'$, lifted with $\psi(\vartheta_0)=\varphi(\vartheta_0)$ and $\psi'(\vartheta'_0)=\varphi(\vartheta'_0)$: $\psi'\le\varphi$ everywhere gives $(\psi'-\psi)(\vartheta_0)\le0$, and $\psi\le\varphi$ gives $(\psi'-\psi)(\vartheta'_0)\ge0$. By the mean value theorem there is $\xi\in[\vartheta_0,\vartheta'_0]$ with $(\psi'-\psi)'(\xi)\ge0$. The tips lie in a compact set of M\"obius maps by (a), so $|\psi''|\le C$ and $\psi'(\vartheta'_0)-\psi'(\vartheta_0)\ge-C|\vartheta'_0-\vartheta_0|$, where the first $\psi'$ is the derivative of the second tip; slopes are bounded from below, so $\sigma(\vartheta'_0)-\sigma(\vartheta_0)\ge-C|\vartheta'_0-\vartheta_0|\ge-C'(\ell_\Lambda(\vartheta'_0)-\ell_\Lambda(\vartheta_0))$.

(c) The linear interpolation is continuous on the complementary intervals. A jump of $\sigma$ at $\la_0\in E^\varrho$ gives, by the closedness of the set of support planes, two support duals at $\la_0$ with different slopes, that is, non-proportional classes $w$, both limits of normals from $\Sit$; by Lemma~\ref{lem:uvector}(c), $\la_0$ is a corner.

(d) The map $w\mapsto Jw'$ modulo $n_\la$ is a linear isomorphism from $\mathbb W_\la$ onto $\R^3/\R n_\la$, since its kernel would contain $w-c'\la\in\R e_0$ with $\bil{e_0}\la=0$, which is impossible; it depends smoothly on $\la$. So the great circles through $n_\la$ are parametrized diffeomorphically by the slope, on the compact range given by (a). Hence $\mathbf e_\la=E(\la,\sigma(\la))$ with a smooth map $E$ with $|\partial_\sigma E|\ge c(\varrho)$ and $\partial_\sigma E$ parallel to $\mathbf t_\la$; and for $\la<\la'$ in $E^\varrho$, $\sigma(\la')-\sigma(\la)=\sigma^*_\varrho(\la')-\sigma^*_\varrho(\la)-C'(\ell_\Lambda(\la')-\ell_\Lambda(\la))$, where $0\le\sigma^*_\varrho(\la')-\sigma^*_\varrho(\la)\le\Xi_\varrho([\la,\la'])$.
\end{proof}

\subsection{Generic Killing fields}
For a Killing field $\eta=\eta_{\hat A}$ we write $w^\eta$ for the field of $\Zh-\eta$, $V^\eta=V_\alpha-\hat A|_\Lambda$, $X^\eta(\la)=X(\la)-\eta(M(\la))$, $\eta(\la)=\eta(M(\la))=J(\hat A\la)'/\la_0$, and $u^\eta(\la)=u(\la)-\eta(\la)$; replacing $\Zh$ by $\Zh-\eta$ replaces $\alpha$ by $\alpha$ minus the coboundary of $\hat A$, $A$ by $A-\hat A$, and $u$ by $u^\eta$.

\begin{definition}\label{def:good}
A Killing field $\eta$ is \emph{good} if, for both sides,
\begin{enumerate}[label=\textup{(\roman*)}]
\item $V^\eta$ has no zero on $\Lambda$;
\item at each corner, $u^\eta(\la)$ is not in the planes spanned by the sides of the cell $N_\la$;
\item for each cell with interior points, which occur only at corners by Lemma~\ref{lem:uvector}(c) and are countably many, $\pm u^\eta(\la)/|u^\eta(\la)|$ is not on its boundary;
\item no zero of $w^\eta$ lies on the cell over a thin point of some $E^\varrho$ that is not a corner;
\item no zero of $w^\eta$ lies at the tip of a whisker.
\end{enumerate}
\end{definition}

The field $w^\eta$ on the cells is defined in Section~\ref{sec:extended}; the conditions (iv) and (v) refer to that definition. We fix $\delta^*<s'<s<1$, with $\delta^*$ from Lemma~\ref{lem:dimension}(b). A point $\la\in E^\varrho$ is \emph{right-thin} if there is $r_0>0$ with $\Xi_\varrho([\la,\la'])\le|\la'-\la|^{s'}$ for all $\la'\in E^\varrho$ with $\la<\la'<\la+r_0$, along an oriented arc of $\Lambda$; \emph{left-thin} is defined in the same way, and \emph{thin} means right-thin or left-thin. Only values of $\sigma$ on $E^\varrho$ enter. A point that is isolated in $E^\varrho$ on one side is thin. This occurs at corners, for instance at the ends of boundary atoms, where $\Xi_\varrho$ can have an atom; corners are treated by (ii) and (iii), not by (iv).

\begin{lemma}\label{lem:covering}
Let $B'$ be a subset of a compact arc of $\Lambda$, $O$ a relatively open set that contains $B'$, $\mathcal H^s(B')=0$, and $\epsilon,r_0>0$. There is a countable family of closed arcs $I\subset O$ with pairwise disjoint interiors and $|I|\le r_0$, each meeting $B'$, that covers $B'$, with $\sum|I|^s\le\epsilon$. For every finite measure $\Xi$ on the arc, $\sum_I\Xi(I)\le2\,\Xi(O)$.
\end{lemma}
\begin{proof}
We use the arc length coordinate and dyadic intervals. Let $B'_n=\{b\in B'\mid\operatorname{dist}(b,\text{complement of }O)>2^{-n+2}\}$. We cover $B'_n\setminus B'_{n-1}$ by sets of diameter less than $\min(r_0,2^{-n})/4$ with a sum of the $s$-th powers of the diameters of at most $\epsilon2^{-n}/8$, which is possible as $\mathcal H^s=0$; sets of diameter $0$ are replaced by intervals of small positive length, keeping the bound on the sum. A set of diameter $\delta'>0$ lies in the union of at most two adjacent dyadic intervals of length $2^{-m}$ with $\delta'\le2^{-m}<2\delta'$; these lie within $2\delta'<2^{-n-1}$ of a point of $B'_n$, hence in $O$. We collect the dyadic intervals so obtained, keep the maximal ones, since dyadic intervals are nested or have disjoint interiors and their lengths are bounded, and discard those that do not meet $B'$. The family covers $B'$, its sum of $s$-th powers is at most $2\cdot2^s\epsilon/8\le\epsilon$, and the intervals overlap only at end points, so $\sum\Xi(I)\le\Xi(O)$ plus the atoms at end points, each counted at most twice, which is at most $2\,\Xi(O)$.
\end{proof}

\begin{lemma}\label{lem:gstar}
Let $\la\in\Lambda_\Sigma$ with $S_1(\la)<\infty$ and $N^\Sigma_\la\ne\{n_\la\}$, and let $\upsilon^\perp(\la)$ be the coefficient of $u(\la)$ along $JM(\la)$ in the splitting orthogonal to $n_\la$, that is, $u(\la)=\pr_{\perp n_\la}X(\la)+\upsilon^\perp(\la)JM(\la)$. Then
\begin{equation}\label{eq:gstar}
|\upsilon^\perp(\la)|\sin r^{\rm tip}(\la)\le Cg^*(S_1(\la)),\qquad g^*(S')=\sup_{L'\ge S'-1}(1+\log(1+L'))^{10}(1+L')^{-a_1},
\end{equation}
and $g^*(S')\to0$ for $S'\to\infty$.
\end{lemma}
\begin{proof}
We take points $q_j\to\la$ of $\Sit$ with normals $n(q_j)\to n^{\rm tip}_\la$, which exist by the definition of the tip, and put $t_j=d(p_0,q_j)$. By Lemma~\ref{lem:normalization}(a) and Proposition~\ref{prop:R}(d), $w(q_j,n(q_j))$ is the projection orthogonal to $n(q_j)$ of $\upsilon(q_j)JM(\hat x_{q_j})+J(Z_{q_j}^\perp)'/(\hat x_{q_j})_0$.

The projection of the first term is at most $C|\upsilon(q_j)|(\sin\angle(n(q_j),n_{\la_{q_j}})+e^{-ct_j})$. By the first bound of Proposition~\ref{prop:R}(d), by Lemma~\ref{lem:normals} and by $S_1(q_j)\le C(1+t_j)e^{t_j}$, and as $S_1(\la)\le\liminf S_1(q_j)$, its upper limit is at most $Cg^*(S_1(\la))$. The second term converges to a bounded vector $\bar X(\la)$ with $\bar X(\la)-X(\la)\in\R n_\la$, by the last part of the proof of Lemma~\ref{lem:uvector}(b), which applies also if $S_1(\la)<\infty$; so $\bar X(\la)=\pr_{\perp n_\la}X(\la)+c'JM(\la)$ with $|c'|\le C$.

By Lemma~\ref{lem:uvector}(b) the limit of $w(q_j,n(q_j))$ is the projection of $u(\la)$ orthogonal to $n^{\rm tip}_\la$. Hence $|\upsilon^\perp(\la)-c'|\sin r^{\rm tip}(\la)\le Cg^*(S_1(\la))$. Lemma~\ref{lem:normals} in the limit gives $\sin r^{\rm tip}(\la)\le C(1+S_1(\la))^{-a_1}\le Cg^*(S_1(\la))$, and~\eqref{eq:gstar} follows.
\end{proof}

\begin{lemma}\label{lem:generic}
Suppose that we are in one of the cases of Lemma~\ref{lem:dimension}(b).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For good $\eta$, zeros of $w^\eta$ over $\Lambda$ occur only over finitely many lifts of contact components and over corners of finitely many lifts of outside atoms, only at points with $S_1(\la)\le S_0(\eta)$, and at an angle of at least $c(\eta)>0$ from $n_\la$.
\item The set of the Killing fields that are not good has Lebesgue measure zero.
\item The open set of Killing fields of Lemma~\ref{lem:three} contains good Killing fields.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By (i), Lemma~\ref{lem:projection} and compactness, $|\pr_{\perp n_\la}X^\eta(\la)|\ge c_\eta>0$ on $\Lambda$; and $\pr_{\perp n_\la}u^\eta=\pr_{\perp n_\la}X^\eta$, since $u-X$ is parallel to $n_\la$ by Lemma~\ref{lem:uvector}(a) and~\eqref{eq:uV}. Over lifts $\gamma\Sit$ and $\gamma l$ with large $|\gamma|$ the cells are within $o(1)$ of $n_\la$, with values $o(1)$-close to $\pr_{\perp n_\la}X^\eta$, by Lemma~\ref{lem:joining} and~\eqref{eq:thin}, so they carry no zero.

On a cell over $\la\in\Lambda_\Sigma$ we write $u^\eta(\la)=\upsilon^\eta(\la)JM(\la)+P'$ with $P'=\pr_{\perp n_\la}X^\eta(\la)$, $|P'|\ge c_\eta$, and $|\upsilon^\eta-\upsilon^\perp|\le C(\eta)$, with $\upsilon^\perp(\la)$ as in Lemma~\ref{lem:gstar}. A zero at the angle $\vartheta_z$ from $n_\la$ means that $u^\eta$ is parallel to the zero, so $|\upsilon^\eta(\la)||JM(\la)||\tan\vartheta_z|=|P'|\ge c_\eta$ (if $\vartheta_z\ne\pi/2$). We fix $\vartheta_1(\eta)>0$ small. If $r^{\rm tip}(\la)\ge\vartheta_1$, then $S_1(\la)\le C(\vartheta_1)$ by Lemma~\ref{lem:slope}(a). Let $\vartheta_z\le r^{\rm tip}(\la)<\vartheta_1$. Then $|\upsilon^\perp(\la)|\sin\vartheta_z\ge c_\eta/C$ for $\vartheta_1$ small, as $|JM|$ is bounded on $\Lambda$. By Lemma~\ref{lem:gstar}, $c_\eta/C\le|\upsilon^\perp(\la)|\sin r^{\rm tip}(\la)\le Cg^*(S_1(\la))$. As $g^*(S')\to0$ for $S'\to\infty$, we get $S_1(\la)\le S_0(\eta)$ in all cases. On the compact set $\{S_1\le S_0(\eta)\}\cap\Lambda_\Sigma$ the map $u$ is continuous (Lemma~\ref{lem:uvector}(d)), so $|\upsilon^\eta(\la)|\le C(S_0,\eta)$, and $|\upsilon^\eta(\la)||JM(\la)||\tan\vartheta_z|\ge c_\eta$ gives $\vartheta_z\ge c(\eta)$. At corners of outside atoms the cells and values are those of Lemma~\ref{lem:corner}, and~\eqref{eq:thin} gives the finiteness.

(b) (i) We follow~\cite[Lemma~2.3.9]{PSS26}. The stabilizer of a timelike geodesic in $\PSL\times\PSL$ is a product of two groups of rotations, and it acts simply transitively on $\RP^1\times\RP^1$. Let $\mathfrak t\subset\so$ be its Lie algebra. For every $B''\in\so$ and $\la\in\Lambda$ there is exactly one $\hat A\in B''+\mathfrak t$ with $\hat A(\la)=V_\alpha(\la)$. By Lemma~\ref{lem:field} this defines a map from $\Lambda$ to $B''+\mathfrak t\cong\R^2$ which is of class $C^{0,s}$ for every $s<1$. Since $\Lambda$ is a rectifiable curve, the image has Hausdorff dimension at most $1/s$, so its measure is zero. By Fubini's theorem the set of the $\hat A$ for which (i) does not hold has measure zero in $\so$; it is closed.

(ii), (iii) The map $\eta\mapsto\eta(\la)$ is affine and onto $\R^3$; each condition excludes, for each of the countably many corners, a finite union of hyperplanes or of two-dimensional cones.

(iv) We fix $\varrho$, a lift and a compact arc. In this step a thin point means a thin point that is not a corner.

\emph{Thin points carry no $\Xi_\varrho$-mass and no $\mathcal H^s$-mass.} We have $\mathcal H^s(\text{thin points})=0$, since they lie in $E^\varrho\cap\{S_1\le C(\varrho)\}$, of dimension at most $\delta^*<s$. Let $T_n$ be the set of the right-thin points with $r_0\ge1/n$ that are not corners; $\Xi_\varrho$ has no atom at a point of $T_n$ by Lemma~\ref{lem:slope}(c). The set $T_n$ is a Borel set, since its closure in $E^\varrho$ contains, besides $T_n$, only corners, which are countably many: if $\la_i\to\la$ with $\la_i\in T_n$ and $\la$ is not a corner, then $\Xi_\varrho$ has no atom at $\la$, and the inequalities $\Xi_\varrho([\la_i,\la'])\le|\la'-\la_i|^{s'}$ pass to the limit. Let $J'$ be an interval of length $r<1/n$ that meets $T_n$. If $J'\cap T_n$ is one point, then $\Xi_\varrho(J'\cap T_n)=0$. Otherwise we take $\la_m<\la'_m$ in $T_n$, with $\la_m$ decreasing to $\inf(J'\cap T_n)$ and $\la'_m$ increasing to $\sup(J'\cap T_n)$, equal to them if they are attained; then $\Xi_\varrho(J'\cap T_n)\le\Xi_\varrho([\la_m,\la'_m])+o(1)\le r^{s'}+o(1)$. By the mass distribution principle, $\Xi_\varrho(T_n)>0$ would give $\dim T_n\ge s'>\delta^*$; so $\Xi_\varrho(T_n)=0$, and the same holds for left-thin points.

\emph{The bad set over a point.} A zero on the whisker over $\la$ requires $\mathbf e_\la\cdot u^\eta(\la)=0$, and $\mathbf e_\la\cdot u^\eta=\mathbf e_\la\cdot X^\eta$, since $u^\eta-X^\eta$ is parallel to $n_\la$, which is orthogonal to $\mathbf e_\la$. So the bad set over $\la$ is the hyperplane $H_\la=\{\eta\mid\mathbf e_\la\cdot X^\eta(\la)=0\}$; the linear part of $\eta\mapsto\mathbf e_\la\cdot X^\eta(\la)$ has a norm of at least $c$, uniformly.

\emph{Covering.} Let $\epsilon>0$, and let $O$ be an open set that contains the thin set with $\Xi_\varrho(O)<\epsilon$. By Lemma~\ref{lem:covering} we cover the thin set by arcs $I\subset O$ with $\sum|I|^s<\epsilon$. For $\eta$ in a ball $B_R$ and thin points $\la,\la_I\in I$, $|\mathbf e_\la\cdot X^\eta(\la)-\mathbf e_{\la_I}\cdot X^\eta(\la_I)|\le C_R(|I|^s+\Xi_\varrho(I))$, since $X^\eta$ is of class $C^{0,s}$ by Lemma~\ref{lem:field}, uniformly for $\eta\in B_R$, and by Lemma~\ref{lem:slope}(d) for $\mathbf e_\la$. So over $I$ the hyperplanes $H_\la$ lie in a slab of thickness at most $C_R(|I|^s+\Xi_\varrho(I))$ in $B_R$, and the union has measure at most $C_R\sum(|I|^s+\Xi_\varrho(I))\le C_R(\epsilon+2\epsilon)$. We let $\epsilon\to0$ and take the countable union over $\varrho$, lifts and arcs.

(v) We fix $\varrho$, a lift, a compact arc, and $\delta_1>0$; we show that the set of the $\eta\in B_R$ with $\min_\Lambda|\pr_{\perp n_\la}X^\eta|\ge\delta_1$ and a zero at a tip over $E^\varrho\cap$arc is a null set; as $\delta_1\to0$ these sets exhaust the $\eta$ that satisfy (i). Corners are countable, and each excludes a null set, since $u^\eta(\la)$ on the line of a vertex of the cell gives two conditions; so we consider points that are not corners.

Let $e'>0$ and $A_j=\{\la\in E^\varrho\cap\text{arc not a corner}\mid r^{\rm tip}(\la)\in[je',(j+1)e')\}$, $0\le j\le\pi/e'$. The sets $A_j$ are Borel sets: by the proof of Lemma~\ref{lem:slope}(a) limits of tips over $\la_i\to\la$ lie in $N^\Sigma_\la$, so $r^{\rm tip}$ is upper semicontinuous on the closed set $E^\varrho\cap\text{arc}$, and the corners are countably many. A zero at the tip of the whisker over $\la\in A_j$ means that $u^\eta(\la)$ is parallel to $n^{\rm tip}_\la$: $\mathbf e_\la\cdot u^\eta(\la)=0$ and $\angle(n_\la,\pm u^\eta(\la))=r^{\rm tip}(\la)$. Let $\omega_u$ be the modulus of continuity of $u$ on $\{S_1\le C(\varrho)\}\cap\Lambda_\Sigma$ (Lemma~\ref{lem:uvector}(d)).

For an arc $I$ that meets $A_j$ at $\la_I$, the bad $\eta$ over $I\cap A_j$ lie in the intersection of the slab $\{|\mathbf e_{\la_I}\cdot u^\eta(\la_I)|\le C_R(|I|^s+\Xi_\varrho(I))\}$, as in (iv), and the set $\{|\angle(n_{\la_I},\pm u^\eta(\la_I))-je'|\le e'+w_I\}$, where $w_I=C|I|+C\omega_u(|I|)/\delta_1+C_R|I|/\delta_1$; here we use that $\la\mapsto n_\la$ is Lipschitz, that $\eta(\la)$ is smooth in $\la$, and that $|u^\eta|\ge\delta_1$, so that the angle is Lipschitz in $u^\eta$.

In the coordinates $v=u^\eta(\la_I)$, which are affine in $\eta$ with surjective linear part, these are a slab orthogonal to $\mathbf e_{\la_I}$ and a conical shell about the axis $n_{\la_I}$ in the region $|\pr_{\perp n}v|\ge\delta_1$, $|v|\le C_R$. Let $h_1$ be the thickness of the slab and $h_2=e'+w_I$. We write $v=y_1n_{\la_I}+y_2\mathbf t_{\la_I}+y_3\mathbf e_{\la_I}$ and $\rho_v=|\pr_{\perp n}v|=(y_2^2+y_3^2)^{1/2}$. If $|y_3|\le\delta_1/2$, then $|y_2|\ge\rho_v/2$. For fixed $y_3$ let $y_1=R'\cos\phi_0$, $|y_2|=R'\sin\phi_0$; the angle $\phi$ between $n_{\la_I}$ and $v$ satisfies $\cos\phi=R'\cos\phi_0/|v|$ and $\sin\phi=\rho_v/|v|$, so $d\phi/d\phi_0=|y_2|/\rho_v\ge1/2$, and the shell has area at most $C_Rh_2$ in the plane with this $y_3$.

Integrating over $|y_3|\le h_1$, the intersection has volume at most $C_Rh_1h_2$ if $h_1\le\delta_1/2$; if $h_1>\delta_1/2$, the volume $C_Rh_2$ of the shell alone is at most $C_{R,\delta_1}h_1h_2$. As the linear part of $\eta\mapsto v$ is surjective, uniformly in $\la_I$, the bad set over $I\cap A_j$ has measure at most $C_{R,\delta_1}(|I|^s+\Xi_\varrho(I))(e'+w_I)$.

We choose an open set $O_j\supset A_j$ with $\Xi_\varrho(O_j)\le\Xi_\varrho(A_j)+e'^2$, by outer regularity, and by Lemma~\ref{lem:covering}, as $\mathcal H^s(A_j)=0$, arcs $I\subset O_j$ that cover $A_j$ with $\sum|I|^s\le e'^2$ and $|I|$ so small that $w_I\le e'$. The measure over $A_j$ is then at most $Ce'\sum(|I|^s+\Xi_\varrho(I))\le Ce'(e'^2+2\Xi_\varrho(A_j)+2e'^2)$. Summing over $j\le\pi/e'$ and using that the sets $A_j$ are disjoint gives at most $Ce'(e'+\Xi_\varrho(E^\varrho\cap\text{arc}))\to0$.

(c) By Lemma~\ref{lem:three} (using only vertices of $\St_+$, which lie outside the contact subsurface) the set is open and not empty, and a null set does not contain it.
\end{proof}

\subsection{The extended field}\label{sec:extended}
Let $\eta$ be a Killing field. We define $w^\eta$ on $\GG(\Kb)$ as follows.
\begin{itemize}
\item On $\GG_+\cup\GG_-$ it is the field of Section~\ref{sec:limitfield} for $\Zh-\eta$.
\item On the cell over $\la$: if $\la\in E^*$, for some lift and some side, or if $\la$ is a corner, we put $w^\eta(\la,n)=\pr_nu^\eta(\la)$ on the part of the cell that is one-sided for that side, with $u$ from Lemma~\ref{lem:uvector}, and at corners from Lemma~\ref{lem:corner}. If the cell is $\{n_\la\}$ and $\la$ is not in $E^*$ and not a corner, we put $w^\eta(\la,n_\la)=\pr_{\perp n_\la}X^\eta(\la)$.
\end{itemize}
By Lemmas~\ref{lem:uvector}(b), (c) and~\ref{lem:joining}, a cell is $\{n_\la\}$ unless $\la\in E^*$ or $\la$ is a corner, and its part one-sided for $S_+$ is $N^\Sigma_\la$ for $\la\in\Lambda_\Sigma$. On a cell that is a segment through $n_\la$ with two halves (Lemma~\ref{lem:onesided}(c)) the two halves carry $\pr_nu_+^\eta$ and $\pr_nu_-^\eta$, which agree at $n_\la$, where both are equal to $\pr_{\perp n_\la}X^\eta$, and the halves meet only at $n_\la$.

\begin{proposition}\label{prop:extcont}
The field $w^\eta$ is continuous on $\GG(\Kb)$.
\end{proposition}
\begin{proof}
\emph{On $\GG_+\cup\GG_-$} this is Lemma~\ref{lem:convergence}.

\emph{Approaching a cell from $\GG_+\cup\GG_-$}: by Lemma~\ref{lem:joining}, all limits of sequences $(p_j,n_j)$ are covered by its cases (A) and (B), with Lemma~\ref{lem:uvector}(b) and Lemma~\ref{lem:corner} at corners.

\emph{Along the cells.} Let $(\la_j,n_j)\to(\la,n)$ with $n_j\in N_{\la_j}$; by upper semicontinuity $n\in N_\la$.
\begin{itemize}
\item If $\la_j$ lies in lifts $\gamma_j\Sit$ with $|\gamma_j|\to\infty$, or at corners of lifts $\gamma_jl$ of outside atoms with $|\gamma_j|\to\infty$, the cells over $\la_j$ shrink to $n_\la$ with values that tend to $\pr_{\perp n_\la}X$ (Lemma~\ref{lem:joining} and~\eqref{eq:thin}); so $n=n_\la$, and both definitions give $\pr_{\perp n_\la}X^\eta(\la)$ at $(\la,n_\la)$, since $u-X$ is parallel to $n_\la$. So we may assume that the points $\la_j$ lie in one lift $\Sit$, as finitely many remain, or in no lift.
\item If $S_1(\la_j)\to\infty$, or $\la_j$ is in no lift, or has the cell $\{n_{\la_j}\}$: then $r^{\rm tip}(\la_j)\to0$, as a tip at an angle of at least $\varrho$ forces $S_1\le C(\varrho)$ by Lemma~\ref{lem:slope}(a), so $n=n_\la$; and $|\upsilon^\perp(\la_j)|\sin r^{\rm tip}(\la_j)\le Cg^*(S_1(\la_j))\to0$ by~\eqref{eq:gstar}, so $\pr_{n_j}u^\eta(\la_j)-\pr_{n_j}\pr_{\perp n_{\la_j}}X^\eta(\la_j)\to0$, and the values tend to $\pr_{\perp n_\la}X^\eta(\la)$.
\item If $S_1(\la_j)\le S_0$ along a subsequence, then $S_1(\la)\le S_0$ by Lemma~\ref{lem:normalscons}(ii), $u(\la_j)\to u(\la)$ by Lemma~\ref{lem:uvector}(d), corners included, as they lie in $\{S_1<\infty\}$, and $\pr_{n_j}u^\eta(\la_j)\to\pr_nu^\eta(\la)$. If the cell over $\la$ is $\{n_\la\}$, this is $\pr_{n_\la}u^\eta(\la)=\pr_{\perp n_\la}X^\eta(\la)$.
\item At corners of outside atoms that are different for different $j$, we use~\eqref{eq:thin}: by~\eqref{eq:uV}, $u(\la_j)$ is the sum of $X(\la_j)$ and of a multiple of $n_{\la_j}$ of size at most $C(1+|u(\la_j)|)$, so $w^\eta(\la_j,n_j)$ converges to $\pr_{\perp n_\la}X^\eta(\la)$, and $n_j\to n_\la$.
\end{itemize}
\emph{At $n_\la$} both definitions give $\pr_{\perp n_\la}X^\eta(\la)$.
\end{proof}

\subsection{The index of clusters of zeros}
\emph{Fan coordinates} near a zero $(\la_0,n_{r_*})$ on a whisker: $r$ is the angle from $n_{\la_0}$ along great circles, $e_r(n)$ is the unit tangent vector at $n$ of the great circle from $n_{\la_0}$, and $e_\phi=n\times e_r$; these are continuous for $n$ away from $\pm n_{\la_0}$, and zeros are at an angle of at least $c(\eta)$ from $n_{\la_0}$ by Lemma~\ref{lem:generic}(a). Over a short arc of $\Lambda$, $\GG(\Kb)$ is $C^1$-close to the unit sphere of normals at $M(\la_0)$, as a parallel surface of a convex body, and fan coordinates are coordinates on a neighbourhood of the cell over $\la_0$ in $\GG(\Kb)$: for a point $(p,n)$ of $\GG(\Kb)$ with $p$ near $M(\la_0)$ they are the fan coordinates of the direction of $p+n-M(\la_0)$. We write $r_{\la_0}$ for the height $r$ in these coordinates. On the cell over a point $\la$ near $\la_0$, $r_{\la_0}$ differs from the angle to $n_\la$ by at most $C|\la-\la_0|$.

\emph{Sides of rectangles.} On a whisker over $\la$ the component of $w^\eta$ along the unit normal $\mathbf e_\la$ of $\Pi_\la$ is the constant $g_\la:=\mathbf e_\la\cdot X^\eta(\la)$. If $\la$ is a corner, ``the cell over $\la$'' as a side of a rectangle means the side of the two-dimensional cell that contains the tip with the slope $\sigma(\la)$; $\mathbf e_\la$ is the normal of its plane, and the same formula holds. In the rectangles below, $\Pi_\la$ for the two sides is close to $\Pi_{\la_0}$, and Lemma~\ref{lem:winding} is applied with a continuous orthonormal frame close to $(e_r,e_\phi)$ that is tangent and normal to the cells along these two sides; so the signs of the normal component on the sides are those of $g_\la$, and they do not depend on $\la_0$.

\begin{lemma}\label{lem:winding}
Let $\mathcal R$ be a closed disc in $\GG(\Kb)$ bounded by two arcs of cells, over points $t_1<t_2$ of $\Lambda$ and with $r$ in an interval, and by two transverse arcs, one at heights near $r_1$ and one at heights near $r_2>r_1$, such that $f:=w\cdot e_r$ has a fixed sign $s_1$ on the transverse arc near $r_1$ and the opposite sign $-s_1$ on the arc near $r_2$, and $g:=w\cdot e_\phi\ne0$ on the two cell arcs, with the signs $g_1$, $g_2$. Then $\deg(\mathcal R,w)$ depends only on $(s_1,g_1,g_2)$: it is $0$ if $g_1=g_2$ and $\pm1$ otherwise, the sign being determined by $s_1$, $g_1$ and the orientation. In particular two fields with the same signs on the four sides have the same degree on $\mathcal R$.
\end{lemma}
\begin{proof}
Along each side the vector $(f,g)$ stays in an open half plane, since on the transverse arcs $f$ keeps its sign and on the cell arcs $g$ keeps its sign. So the change of its angle along each side is determined, in $(-\pi,\pi)$, by the quadrants of its end points, which are determined by the signs.
\end{proof}

\begin{lemma}\label{lem:onezero}
Let $\eta$ be good and $(\la_0,n_{r_*})$ a zero of $w^\eta$ on the whisker over $\la_0$, not at the tip. Let $\varpi=\min(r^{\rm tip}(\la_0)-r_*,r_*)/4$ and $\varrho'$ rational with $r_*+\varpi<\varrho'<r^{\rm tip}(\la_0)$. Then $\la_0\in E^{\varrho'}$, it is neither right-thin nor left-thin there, and for every neighbourhood of the zero there is a rectangle $\mathcal R$ inside it, over an arc $[\la_1,\la_2]$ with $\la_1<\la_0<\la_2$ in $E^{\varrho'}$, with transverse arcs at the heights $r_*\pm\varpi'$, $\varpi'\le\varpi$, such that $\deg(\mathcal R,w^\eta)=+1$. Moreover $\la_1$ and $\la_2$ can be chosen with $|\la_i-\la_0|+\Xi_{\varrho'}([\la_1,\la_2])$ arbitrarily small, and $g=w\cdot e_\phi$ has at $\la_1$ and at $\la_2$ the signs of a left and of a right end, which depend only on the sign of $\mathbf t_{\la_0}\cdot u^\eta(\la_0)$.
\end{lemma}
\begin{proof}
The point $\la_0$ is not a corner: at a corner whose cell is a segment, $u^\eta(\la_0)$ is not in the plane of the segment by condition (ii), so there is no zero. Hence (iv) applies. Let $u_0=u^\eta(\la_0)$, and let us compare $w=w^\eta$ on the boundary of $\mathcal R$ with the gradient field $w_0(n)=\pr_nu_0$ of the function $n\mapsto n\cdot u_0$, carried to $\GG(\Kb)$ by the $C^1$-close identification above. At the zero, $u_0$ is parallel to $n_{r_*}$, which lies in $\Pi_{\la_0}$, so $u_0\cdot\mathbf e_{\la_0}=0$ and $\mathbf t_{\la_0}\cdot u_0=\pm|u_0|\sin r_*\ne0$.

\emph{Cell arcs.} Since $\la_0$ is not thin on either side, there are $\la_1<\la_0<\la_2$ in $E^{\varrho'}$, arbitrarily close, with $\Xi_{\varrho'}([\la_0,\la_i])>|\la_i-\la_0|^{s'}$, with closed intervals between the points, for $\la_1$ the interval $[\la_1,\la_0]$. Since $\Xi_{\varrho'}$ has no atom at $\la_0$, as an atom would give two support duals with non-proportional classes at $\la_0$, that is, a two-dimensional cell (Lemma~\ref{lem:slope}(c)), while the cell over $\la_0$ is a whisker, $\Xi_{\varrho'}([\la_1,\la_2])$ is small for $\la_i$ close to $\la_0$.

We may assume in addition that $|\sigma^*_{\varrho'}(\la_i)-\sigma^*_{\varrho'}(\la_0)|>|\la_i-\la_0|^{s'}$. Indeed $\Xi_{\varrho'}([\la_0,\la_2])=\sigma^*_{\varrho'}(\la_2+)-\sigma^*_{\varrho'}(\la_0)$, with the limit from the right. If this limit is larger than $\sigma^*_{\varrho'}(\la_2)$, points of $E^{\varrho'}$ accumulate at $\la_2$ from the right, because $\sigma^*_{\varrho'}$ is linear on the complementary intervals; we replace $\la_2$ by such a point, close enough to it. The same applies to $\la_1$ from the left.

The whiskers over $\la_1$ and $\la_2$ reach beyond $\varrho'>r_*+\varpi$. On the whisker over $\la_i$ we have $e_\phi=\mathbf e_{\la_i}+O(|\la_i-\la_0|)$, $w\cdot e_\phi=u^\eta(\la_i)\cdot e_\phi=\mathbf e_{\la_i}\cdot X^\eta(\la_i)+O(|\la_i-\la_0|)$, as $u^\eta-X^\eta$ is parallel to $n_{\la_i}$, which is orthogonal to $\mathbf e_{\la_i}$, and $w_0\cdot e_\phi=u_0\cdot\mathbf e_{\la_i}+O(|\la_i-\la_0|)=\mathbf e_{\la_i}\cdot X^\eta(\la_0)+O(|\la_i-\la_0|)$, as $u_0-X^\eta(\la_0)$ is parallel to $n_{\la_0}$ and $n_{\la_0}\cdot\mathbf e_{\la_i}=O(|\la_i-\la_0|)$. By Lemma~\ref{lem:field}, $w\cdot e_\phi=w_0\cdot e_\phi+O(|\la_i-\la_0|^s)$. By Lemma~\ref{lem:slope}(d),
\[
w_0\cdot e_\phi=c(\la_0)(\sigma(\la_i)-\sigma(\la_0))(\mathbf t_{\la_0}\cdot u_0)+O(|\Delta\sigma|^2+|\la_i-\la_0|),
\]
and $\sigma(\la_i)-\sigma(\la_0)=\sigma^*_{\varrho'}(\la_i)-\sigma^*_{\varrho'}(\la_0)+O(|\la_i-\la_0|)$, which is positive for $i=2$ and negative for $i=1$, of modulus larger than $|\la_i-\la_0|^{s'}/2\gg|\la_i-\la_0|^s$. So $w\cdot e_\phi$ and $w_0\cdot e_\phi$ have the same non-zero sign at $\la_1$ and at $\la_2$, and these two signs are opposite; they are determined by the sign of $\mathbf t_{\la_0}\cdot u_0$.

\emph{Transverse arcs.} We choose small closed discs $U_1,U_2$ around $(\la_0,n_{r_*\mp\varpi'})$ in $\GG(\Kb)$ on which $|w-w_0|<|u_0|\sin(\varpi')/2$, by the continuity of the extended field at cell points (Proposition~\ref{prop:extcont}), and on which $w_0\cdot e_r=|u_0|\sin(r_*-r)$ has the sign of $\pm(r_*-r)$. For $\la_1,\la_2$ close enough to $\la_0$, in the sense that $|\la_i-\la_0|+\Xi_{\varrho'}([\la_1,\la_2])$ is small, so that $\Pi_{\la_i}$ is close to $\Pi_{\la_0}$, the cells over $\la_1$ and $\la_2$ cross $U_i$ as disjoint arcs; we join them inside $U_i$ by an arc between them. On these arcs $w\cdot e_r$ has the sign of $w_0\cdot e_r$, opposite on the two arcs.

\emph{Conclusion.} The four arcs bound a disc $\mathcal R$, and the boundary data of $w$ and $w_0$ have the same signs on its four sides. By Lemma~\ref{lem:winding}, $\deg(\mathcal R,w)=\deg(\mathcal R,w_0)$. The field $w_0$ has exactly one zero in $\mathcal R$, at $+u_0/|u_0|$ or $-u_0/|u_0|$, a non-degenerate maximum or minimum of a linear function on the sphere, of index $+1$. Hence $\deg(\mathcal R,w)=+1$.
\end{proof}

\begin{lemma}\label{lem:clusters}
Let $\eta$ be good. The zeros of the extended field $w^\eta$ on the cells over $\Lambda$ form a compact set $Z_0$, and there are finitely many closed regions in $\GG(\Kb)$ with disjoint interiors, each a finite union of closed discs, without zeros on its boundary and of degree $+1$, whose interiors contain $Z_0$. The regions can be chosen in any given neighbourhood of the union of all cells over $\Lambda$. There is a neighbourhood $O$ of the union of all cells over $\Lambda$ such that the closure of $O$ minus the union of these regions carries no zero of $w^\eta$.
\end{lemma}
\begin{proof}
\emph{Compactness and projection.} The field $w^\eta$ is continuous on $\GG(\Kb)$ by Proposition~\ref{prop:extcont}, so its zero set is closed, and $Z_0$ is compact. By Lemma~\ref{lem:generic}(a), $Z_0$ lies over finitely many lifts and corners of outside atoms and over $\{S_1\le S_0(\eta)\}$, at an angle of at least $c(\eta)$ from $n_\la$. A cell lies in an open half sphere and carries at most one zero of $\pr_nu^\eta$, at $\pm u^\eta/|u^\eta|$, at most one of which is in the cell. Zeros in two-dimensional cells, which occur at corners, lie in the interior by (iii); a neighbourhood in $\GG(\Kb)$ of an interior point of a two-dimensional cell lies in the cell, where the field is $\pr_n$ of a fixed vector, so these zeros are isolated, of index $+1$. The zeros on whiskers are not at tips by (v), and they project injectively to a compact set $Z'$ of $\Lambda$.

\emph{Rectangles.} For $z\in Z'$ let $r_*(z)$ be the height of its zero and $\varpi(z)=\min(r^{\rm tip}(z)-r_*(z),r_*(z))/4>0$. We fix $\varpi'(z)\in(0,\varpi(z)]$. For an arc $J_z=[p_z,q_z]$ around $z$ as in Lemma~\ref{lem:onezero} let $\mathcal R_z$ be the disc bounded by the cells over $p_z$, $q_z$ and by the arcs of the level lines $r_z=r_*(z)\pm\varpi'(z)$ between these cells. By Lemma~\ref{lem:onezero} and the continuity of $w^\eta$ we can choose $J_z$ with $|J_z|+\Xi(J_z)$ so small that:
\begin{enumerate}[label=(\arabic*)]
\item for $z'\in Z'$ with $|z'-z|\le2|J_z|$ we have $|r_*(z')-r_*(z)|<\varpi'(z)/8$, and the zeros over $z$ and $z'$ are both positive or both negative multiples of $u^\eta$; indeed the zeros on whiskers form a compact set, since those in two-dimensional cells are isolated in $Z_0$, and they project injectively, so the zero over $z'$ depends continuously on $z'\in Z'$, and $u^\eta$ is continuous and not zero on $Z'$ (Lemma~\ref{lem:uvector}(d));
\item the cells over $p_z$ and $q_z$ reach beyond the height $r_*(z)+\varpi'(z)$, $g_{p_z}$ has the sign of a left end and $g_{q_z}$ that of a right end, and $\deg(\mathcal R_z)=+1$;
\item $f:=w^\eta\cdot e_r$ has, at all points of $\mathcal R_z$ with $|r_z-r_*(z)|\ge\varpi'(z)/4$, the sign of $\pm(r_*(z)-r_z)$, the sign $\pm$ being that of $u^\eta(z)\cdot n$ for the zero $n$ over $z$; on $\mathcal R_z$ the field is as close as we like to the gradient field $w_0$ of Lemma~\ref{lem:onezero}, for which $w_0\cdot e_r=\pm|u_0|\sin(r_*(z)-r_z)$; so all zeros of $w^\eta$ in $\mathcal R_z$ satisfy $|r_z-r_*(z)|<\varpi'(z)/4$;
\item on the cells over the points of the arc of length $4|J_z|$ centred at $z$, $r_z$ differs from the angle to $n_\la$ by at most $\varpi'(z)/100$, and $|r_z-r_{z'}|\le\varpi'(z)/50$ near these cells for $|z'-z|\le2|J_z|$.
\end{enumerate}
The set $Z'$ lies in $\{S_1\le S_0(\eta)\}\cap E^*$, which has dimension less than $1$ by Lemma~\ref{lem:dimension}(b), so $Z'\ne\Lambda$; we fix a point of $\Lambda\setminus Z'$ and take all $J_z$ so small that they do not contain it. The zeros on the two halves of cells with two halves are treated separately, with separate covers. We take a finite minimal cover of $Z'$ by the interiors of the arcs $J_z$, and write $z_i$, $J_i=[p_i,q_i]$, $\mathcal R_i$, $r_i$, $\varpi'_i$. On the arc $\Lambda$ minus the fixed point these intervals are ordered, and only the interiors of consecutive ones can meet; then $J_i\cap J_{i+1}=[p_{i+1},q_i]$. Every $z'\in Z'$ lies in the interior of some $J_i$, and then $|z'-z_i|\le|J_i|$, so by (1) and (4) the zero over $z'$ lies in the interior of $\mathcal R_i$.

\emph{Overlaps.} The sign of $\mathbf t\cdot u^\eta$, hence the sign pattern of Lemma~\ref{lem:onezero}, is the same for consecutive centres, by (1): $|z_{i+1}-z_i|\le2\max(|J_i|,|J_{i+1}|)$, and $\mathbf t_z\cdot u^\eta(z)=\pm|u^\eta(z)|\sin r_*(z)$ with the sign of (1). Let $Q'=\mathcal R_i\cap\mathcal R_{i+1}$, a region over $[p_{i+1},q_i]$ without zeros on its boundary. We claim that $\deg(Q',w^\eta)=+1$. Suppose that $|J_i|\ge|J_{i+1}|$; the other case is symmetric. Then $|z_{i+1}-z_i|\le2|J_i|$, so $|r_*(z_{i+1})-r_*(z_i)|<\varpi'_i/8$ by (1), and by (4) $r_i$ and $r_{i+1}$ differ by at most $\varpi'_i/50$ near the cells over $[p_{i+1},q_i]$.
\begin{itemize}
\item \emph{Case $\varpi'_{i+1}\ge\varpi'_i/2$.} Let $S''$ be the disc bounded by the cells over $p_{i+1}$, $q_i$ and the level lines $r_i=r_*(z_i)\pm\varpi'_i/3$. The cell over $q_i$ reaches beyond $r_*(z_i)+\varpi'_i$, and the cell over $p_{i+1}$ beyond $r_{i+1}=r_*(z_{i+1})+\varpi'_{i+1}\ge r_*(z_i)+3\varpi'_i/8$, that is, beyond $r_i=r_*(z_i)+3\varpi'_i/8-\varpi'_i/50>r_*(z_i)+\varpi'_i/3$; so both cross the band of $S''$. By (3) for $\mathcal R_i$, $f$ has the required signs on the level lines, and all zeros of $w^\eta$ in $\mathcal R_i$ over $[p_{i+1},q_i]$ are in $S''$. A zero in $S''$ satisfies $|r_i-r_*(z_i)|<\varpi'_i/4$, hence $|r_{i+1}-r_*(z_{i+1})|<2\varpi'_i/5<\varpi'_{i+1}$, so it lies in $\mathcal R_{i+1}$. So $S''$ and $Q'$ contain the same zeros.
\item \emph{Case $\varpi'_{i+1}<\varpi'_i/2$.} Let $S''$ be the part of $\mathcal R_{i+1}$ over $[p_{i+1},q_i]$. The cell over $p_{i+1}$ reaches beyond $r_*(z_{i+1})+\varpi'_{i+1}$, and the cell over $q_i$ beyond $r_i=r_*(z_i)+\varpi'_i\ge r_*(z_{i+1})+7\varpi'_i/8$, that is, beyond $r_{i+1}=r_*(z_{i+1})+7\varpi'_i/8-\varpi'_i/50>r_*(z_{i+1})+\varpi'_{i+1}$; so $S''$ is a disc bounded by these two cells and two level lines of $r_{i+1}$, on which $f$ has the required signs by (3) for $\mathcal R_{i+1}$. A zero in $S''$ satisfies $|r_{i+1}-r_*(z_{i+1})|<\varpi'_{i+1}/4<\varpi'_i/8$, hence $|r_i-r_*(z_i)|<\varpi'_i/3$, so it lies in $\mathcal R_i$. So $S''$ and $Q'$ contain the same zeros.
\end{itemize}
In both cases $g$ has on the two cell sides of $S''$ the signs of a left end, at $p_{i+1}$, and of a right end, at $q_i$, by (2). By Lemma~\ref{lem:winding}, $\deg(S'')$ is that of a single rectangle, $+1$, and by excision $\deg(Q')=\deg(S'')=+1$.

\emph{Chains.} The interiors of $\mathcal R_i$ and $\mathcal R_{i+2}$ do not meet. Indeed $q_i\le p_{i+2}$, since the cover is minimal. The cell over $q_i$ reaches every height that occurs in $\mathcal R_i$, and the cell over $p_{i+2}$ every height that occurs in $\mathcal R_{i+2}$, by (2). A common interior point would lie strictly before the cell over $q_i$ and strictly after the cell over $p_{i+2}$, at a height that both cells reach. Heights can be measured by $r_i$ for both cells: if two points of $\mathcal R_{i+2}$ have the same $r_{i+2}$, their values of $r_i$ differ by at most $C(|J_{i+2}|+\Xi(J_{i+2}))$, which is less than the amount by which the cell over $p_{i+2}$ reaches beyond $\mathcal R_{i+2}$, for small $J_{i+2}$; this amount is bounded from below independently of $J_{i+2}$, since the end points of $J_z$ are in $E^{\varrho'}$ with $\varrho'>r_*(z)+\varpi(z)$ fixed before $J_z$ is chosen (Lemma~\ref{lem:onezero}). As $q_i\le p_{i+2}$ and the cells are disjoint arcs that issue from the section $\{(\la,n_\la)\}$ in the order of their base points, this is impossible. The same argument applies to $\mathcal R_i$ and $\mathcal R_l$, $l>i+2$. The boundaries of all $\mathcal R_i$ carry no zeros. By the additivity of the degree, $\deg(\mathcal R_i\cup\mathcal R_{i+1})=\deg(\mathcal R_i)+\deg(\mathcal R_{i+1})-\deg(\mathcal R_i\cap\mathcal R_{i+1})$, and so on; the union of a chain of $n$ rectangles has the degree $n-(n-1)=+1$, and its boundary carries no zero. The arcs of $\Lambda$ under different chains have disjoint interiors, so different chain regions have disjoint interiors; over a cell with two halves the halves are treated separately, and the regions stay away from $n_\la$.

\emph{Regions.} The chain regions and small discs around the zeros in two-dimensional cells that are not contained in chain regions, which are not on the zero-free boundaries, are finitely many closed regions of degree $+1$ with disjoint interiors that contain $Z_0$ in their interiors. For $J_z\to z$ with fixed $\varpi'(z)$, $\mathcal R_z$ converges to an arc of the cell over $z$, and the discs around the zeros in two-dimensional cells lie in the cells; so all regions can be taken in a given neighbourhood of the cells.

\emph{The neighbourhood $O$.} If no such $O$ existed, there would be zeros $(p_j,n_j)$ of $w^\eta$ outside the regions that converge to a point of a cell; by continuity the limit is a zero, hence in the interior of a region, which is a contradiction for large $j$.
\end{proof}
\section{The count}\label{sec:count}

\subsection{Three zeros}
\begin{lemma}\label{lem:three}
Suppose that $V_+\ne\emptyset$ and that there is no $A\in\so$ with $\zeta=Ax$ on $\Vt_+$. Then there is a non-empty open set of Killing fields $\eta$ of $\R^3$ with the following property. There are three different vertices $v_1,v_2,v_3\in\Vt_+$, vectors $n_i$ in the interior of the normal cones of $\Kb$ at $M(x(v_i))$, and numbers $h_i\neq0$ such that
\[
\Zh(v_i)-\eta(M(x(v_i)))=h_in_i\qquad\text{for }i=1,2,3 .
\]
In other words, $w^\eta$ has a non-degenerate zero at $(M(x(v_i)),n_i)$ in the interior of the vertex cell, and $\Zh(v_i)\ne\eta(M(x(v_i)))$.
\end{lemma}
\begin{proof}
We write $y_v=M(x(v))$ and $\Zh_v=\Zh(v)$ for $v\in\Vt_+$. The points $y_v$ are extreme points of $\Kb$ by Lemma~\ref{lem:sphere}, so no three of them are collinear. They are not contained in a plane. In fact every orbit of $\Gamma$ in $\Omt$ accumulates at all points of $\Lambda$, so otherwise $\Lambda$ would be contained in a plane, the spacetime would be Fuchsian, and $\St_+$, as a part of the boundary of $K_+$, would be contained in this plane, although $S_+$ has cone points.

Let $v_1,v_2,v_3$ be three different vertices, $n_i$ interior points of their normal cones, $y_i=y_{v_i}$ and
\[
a_{ij}=n_i\cdot(y_i-y_j)>0,\qquad\ell_{ij}=(\Zh_{v_i}-\Zh_{v_j})\cdot(y_i-y_j)\qquad(i\neq j).
\]
A vector field on the three points $y_i$ is the restriction of a Killing field if and only if it preserves the three distances to first order. So for given $h_i$ there is a Killing field $\eta$ with $\eta(y_i)=\Zh_{v_i}-h_in_i$ for all $i$ if and only if
\begin{equation}\label{eq:system}
h_ia_{ij}+h_ja_{ji}=\ell_{ij}\qquad\text{for the pairs }(1,2),(2,3),(1,3),
\end{equation}
and it is unique, since the points are not collinear. The determinant of this system of linear equations for $h_1,h_2,h_3$ is
\[
a_{12}a_{23}a_{31}+a_{21}a_{32}a_{13}>0 .
\]
Hence there is exactly one solution, and we obtain a Killing field $\eta=\mathsf H(n_1,n_2,n_3)$, which depends analytically on the vectors $n_i$.

If $\ell_{ij}=0$ for all pairs of vertices in $\Vt_+$, then $v\mapsto\Zh_v$ is the restriction of a Killing field, because the points $y_v$ span $\R^3$ affinely. This Killing field is $\eta_A$ for some $A\in\so$. Then $\zeta(v)$ and $Ax(v)$ have the same image under the transformation of Lemma~\ref{lem:pogorelov}, so they are equal, against the assumption. Therefore we can choose the three vertices such that not all of $\ell_{12},\ell_{23},\ell_{13}$ are zero.

We claim that none of the functions $h_i$ of $(n_1,n_2,n_3)$ vanishes identically. Suppose that $h_1=0$ for all $(n_1,n_2,n_3)$. By~\eqref{eq:system} $h_2=\ell_{12}/a_{21}$, $h_3=\ell_{13}/a_{31}$ and
\[
\ell_{12}\frac{a_{23}}{a_{21}}+\ell_{13}\frac{a_{32}}{a_{31}}=\ell_{23}.
\]
The first quotient depends only on $n_2$ and the second one only on $n_3$, and neither is constant, because $y_1$, $y_2$, $y_3$ are not collinear. So $\ell_{12}=\ell_{13}=0$ and $\ell_{23}=0$, a contradiction. The other cases are the same. Since the functions are analytic on a connected open set, there is an open dense set of triples $(n_1,n_2,n_3)$ for which $h_1h_2h_3\ne0$.

For such a triple the derivative of $\mathsf H$ is injective. If $\dot n_i$ is a variation of the unit vectors $n_i$, then $\dot\eta(y_i)=-\dot h_in_i-h_i\dot n_i$, and the component orthogonal to $n_i$ is $-h_i\dot n_i$. So $\dot\eta=0$ implies $\dot n_i=0$. As both spaces have dimension six, the image of $\mathsf H$ contains a non-empty open set of Killing fields with the required property.
\end{proof}

\subsection{Several blocks, both sides, and sides without contact}\label{sec:allconfig}
Each contact component $\Sigma$ of $\mathsf s_+$ is a union of closures of full blocks glued along internal atoms; Sections~\ref{sec:transfer}, \ref{sec:normals} and~\ref{sec:generic} were written for such $\Sigma$, with the internal atoms included in $\beta$ and with Lemma~\ref{lem:corner} at their corners. Limit sets of different lifts of contact components are disjoint (proof of Lemma~\ref{lem:joining}). The set $E^*$ is the union over finitely many components and their lifts, and Lemma~\ref{lem:dimension} gives the dimension bound, with the maximum of finitely many exponents less than $1$. Contact atoms outside $\mathsf s$ are treated by Lemmas~\ref{lem:twofaces}, \ref{lem:atleaf}, \ref{lem:corner} and~\ref{lem:far}.

All statements of Sections~\ref{sec:normals} to~\ref{sec:generic} hold for $S_-$ after time reversal, with $E^*_-$, the slope functions and the measures $\Xi_\varrho$ of that side. By Lemma~\ref{lem:onesided}(c) a cell receives normals from both sides only if it is a segment through $n_\la$, whose two halves are one-sided; the half for $S_+$ is approached only from $\GG_+$ and from cells one-sided for $S_+$, the half for $S_-$ only from $\GG_-$. Goodness is required for both sides, which excludes a null set for each. Zeros over $\Lambda$ avoid $n_\la$ by Lemma~\ref{lem:generic}(a), so each zero lies in the interior of one half, and the rectangles of Lemmas~\ref{lem:onezero} and~\ref{lem:clusters} can be chosen inside the region of that side. So Lemma~\ref{lem:clusters} holds with both sides.

If $\mathsf s_+$ is empty, the surface $\St_+$ is polyhedral near every point outside the lifts of the outside atoms, and the cells over $\Lambda$ that are one-sided for $S_+$ are $\{n_\la\}$ or corner cells of outside atoms. If moreover $S_+$ does not meet the core, all cells one-sided for $S_+$ are points.

\subsection{An unbent side without cone points}\label{sec:unbent}
Suppose that $d_-$ has no cone point, so that $d_+$ has one. Then $S_-=\partial C_-$ for every element of $\F$, and $\mathsf s_-=S$. The number $\eps_k$ involves only $\theta$ and $V_+$, and $\eps_k>0$ (Section~\ref{sec:field}); $(\alpha,\zeta)$ is not trivial in the sense of Lemma~\ref{lem:nontrivial}, with $\Vt_-=\emptyset$. Proposition~\ref{prop:bound} holds on $\Sh_+$, and on $\Sh_-$ by Corollary~\ref{cor:nocone}. If $\theta$ is not Fuchsian, then $\beta_-\ne0$; Theorem~\ref{thm:bend} applies on $\Sigma=S$ (Corollary~\ref{cor:nocone}), the Sections~\ref{sec:normals} to~\ref{sec:generic} apply on $S_-$ with $\Sigma=S$, without boundary curves, the dimension bound is Theorem~\ref{thm:entropy} with $\beta=\beta_-\ne0$ (Lemma~\ref{lem:dimension}), and Lemma~\ref{lem:three} is applied on $S_+$. If $\theta$ is Fuchsian, the dimension bound is replaced by the following lemma.

\begin{lemma}\label{lem:unbent}
Suppose that $d_-$ has no cone point and that $\theta$ is Fuchsian. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Cb$ is the disc $\overline D$, $D=\Ct$, in a spacelike plane $H$, $\St_-=D$, and $S_+$ does not meet $C$.
\item For every $\la\in\Lambda$, $N^*_\la$ is the cone spanned by $\la$ and $\nu_H$: the cell is the arc $[n_\la,n_H]$ of a great circle, where $n_H$ is the exterior normal of $M(H)$. The cells form a closed annulus $\mathrm{Ann}$ in $\GG(\Kb)$ between the section $\{(\la,n_\la)\}$ and the circle of tips $\{(\la,n_H)\}$; $\mathrm{Ann}$ together with the face $\{(p,n_H)\mid p\in M(D)\}$ is a closed disc $D_-^\GG$ in $\GG(\Kb)$ bounded by the section $\{(\la,n_\la)\}$, and the rest of $\GG(\Kb)$ is $\GG_+$.
\item $\zeta=Ax$ on $D$ with $A(q)-A(q')=\int\mathsf R_{x(L)}\,d\mathfrak a(L)$, where $\mathfrak a\ge0$ is a transverse measure on $\mathcal L$ and the leaves lie in $D$. For a Killing field $\eta=\eta_{\hat A}$ let $\mathbf b+\mathbf c\times M$ be the Euclidean Killing field $\eta_{A(p_0)-\hat A}$. On the face, $w^\eta$ is the tangential part of $\mathbf b+\mathbf c\times M$. There is a continuous vector field $u$ on $\Lambda$ with $u-X$ parallel to $n_\la$ and
\[
u^\eta(\la):=u(\la)-\eta(\la)=\eta_{A(p_0)-\hat A}(M(\la))+b'(\la)\,n_H,
\]
with a continuous function $b'$.
\item We define $w^\eta$ on $\mathrm{Ann}$ by $\pr_nu^\eta(\la)$. Then $w^\eta$ is continuous on $\GG(\Kb)$, and for almost every $\eta$ it has finitely many zeros in $D_-^\GG$, none on the section $\{(\la,n_\la)\}$, each of index $+1$. So $\deg(D_-^\GG,w^\eta)\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $\beta_-=0$, so $\partial\Ct_-$ is totally geodesic: $\Lambda$ lies in a plane $H$, and $\St_-=\partial\Ct_-=D$ by Lemma~\ref{lem:nocontact}(b). If $\St_+$ met $D$ at a point $p$, which is not on $\Lambda$, a support plane of $K_+$ at $p$ would support $D$ at an interior point, hence be $H$; $\St_+$ lies in the closed future of $H$ and in the closed past of that plane, so in $H$, and $S_+$ would have no cone point (Lemma~\ref{lem:nocontact}(a)).

(b) $\Lambda$ has measure zero in the boundary of $\Kb$, so by Lemma~\ref{lem:clarke}, as in the proof of Lemma~\ref{lem:onesided}(c), $N^*_\la$ is generated by limits of duals at regular points of $\St_+$ and of $D$ near $\la$. The regular points of $D$ all have the dual $\nu_H$. Those of $\St_+$ have normalized duals that tend to $\la$: $S_+$ does not meet $C$, so Lemma~\ref{lem:far} gives case (A), since cases (B) and (C) would produce a complete geodesic in $\St_+$, against Lemma~\ref{lem:contact}(a). Both $\la$ and $\nu_H$ support $\Kb$. So $N^*_\la$ is the cone spanned by $\la$ and $\nu_H$. The map $\nu\mapsto J\nu'$ is injective on $\spn(\la,\nu_H)$: its kernel is $\R e_0$, and $e_0=a_0\la+b_0'\nu_H$ would give $-\la_0=\bil{e_0}\la=0$. Hence the chart normals form the arc from $n_\la$ to $n_H$, of length less than $\pi$. Near a point of an open cell, $\GG(\Kb)$ consists of cell points, because the normals of $\St_+$ near $\la$ are near $n_\la$ and those of $D$ equal $n_H$.

(c) By Lemma~\ref{lem:bendconv}(b) and Corollary~\ref{cor:nocone}, Theorem~\ref{thm:bend} applies with $\beta=0$, so $\mathfrak a\ge0$ is a transverse measure on $\mathcal L$ and $\zeta=Ax$ on $D$, with $A=A^\Sigma$ of Corollary~\ref{cor:transfer}. For $y$ in the span of $H$, which is $\nu_H^\perp$ and contains $\Lambda$, and $L$ in $D$, the vector $\mathsf R_{x(L)}y$ is a multiple of $\nu_H$, since $\mathsf R_{x(L)}$ turns $H$ about $x(L)$. So the tangential part of $\zeta$ on $D$ is that of $A(p_0)x$, and with Lemma~\ref{lem:pogorelov} the field $w^\eta$ on the face is the tangential part of $\mathbf b+\mathbf c\times M$. For $\la\in\Lambda$ let
\[
V'(\la)=A(p_0)\la+\int_{\mathrm{Sep}(p_0,\la)}\mathsf R_{x(L)}\la\,d\mathfrak a(L).
\]
\emph{Convergence.} For $\la$ beyond $L$, $|\mathsf R_{x(L)}\la|\le Ce^{-d_L}$, as we see by conjugating $L$ to a geodesic through $p_0$ by a translation of length $d_L$, which fixes $\nu_H$; and the $\mathfrak a$-mass of the leaves of $\mathrm{Sep}(p_0,\la)$ with $d_L\in[R,R+1)$ is at most $C$, since they are nested and cross a geodesic arc of length at most $1$, as in Lemma~\ref{lem:normalscons}(iii), and $\mathfrak a$ is bounded on such arcs.

\emph{Continuity.} The truncation to $d_L<R$ is continuous in $\la$, by dominated convergence over the leaves that meet a ball, which have finite mass: for leaves that do not end at $\la$ the indicator converges, and for leaves that end at $\la$ the integrand tends to $\mathsf R_{x(L)}\la=0$; the tail is at most $Ce^{-R}$ uniformly.

\emph{Automorphy.} For $q$ on the ray to $\la$, $A(q)\la\to V'(\la)$. For $\gamma\in\Gamma$, $A(\gamma q)\theta(\gamma)\la=\alpha(\gamma)\theta(\gamma)\la+\theta(\gamma)A(q)\la$ by the equivariance of Corollary~\ref{cor:transfer}(c). The points $\gamma q$ lie on the ray from $\gamma p_0$ to $\gamma\la$, which is asymptotic to the ray from $p_0$; the leaves that separate $\gamma q$ from the nearest point of the latter cross a segment of bounded length at a depth $d\to\infty$, so their $\mathfrak a$-mass is bounded; in the frame at the depth $d$ the point $\gamma\la$ has a norm of at most $Ce^{-d}$, $\mathsf R_{x(L)}$ is bounded for these leaves, and $\mathsf R_{x(L)}\gamma\la$ is a multiple of $\nu_H$, which $\theta(\Gamma)$ fixes; so the difference of the values of $A$, applied to $\gamma\la$, is at most $Ce^{-d}$. Hence $V'(\gamma\la)=\theta(\gamma)V'(\la)+\alpha(\gamma)\theta(\gamma)\la$, with the homogeneity of degree one in $\la$; that is, $V'$ is a continuous automorphic field for $\alpha$. By the uniqueness in Lemma~\ref{lem:field}, $V'$ represents $V_\alpha$ modulo $\la$.

Let $u(\la)=JV'(\la)'/\la_0$. It is continuous, $u-X$ is parallel to $n_\la$, since $J\la'/\la_0=JM(\la)$, and $u(\la)-J(A(p_0)\la)'/\la_0$ is a multiple of $J\nu_H'$, hence of $n_H$. With $\eta(\la)=J(\hat A\la)'/\la_0$ this gives the formula for $u^\eta$.

(d) \emph{Continuity.} On $\mathrm{Ann}$, $\pr_nu^\eta(\la)$ is continuous, as $u$ and the cells vary continuously. On the section $\{(\la,n_\la)\}$ it equals $\pr_{\perp n_\la}u^\eta=\pr_{\perp n_\la}X^\eta$, the limit from $\GG_+$ by Lemma~\ref{lem:far}(A). At the tips, $\pr_{n_H}u^\eta(\la)=\pr_{n_H}(\mathbf b+\mathbf c\times M(\la))$, the limit of the field on the face as $p\to M(\la)$ in $M(D)$. No point of $\GG_+$ or of the face accumulates at an open cell. So $w^\eta$ is continuous on $\GG(\Kb)$.

\emph{Exceptional $\eta$.} Let $\eta$ satisfy condition (i) of Definition~\ref{def:good}, whose complement is a null set. We exclude also (t) the $\eta$ for which $\pr_{n_H}(\mathbf b+\mathbf c\times M(\la))=0$ for some $\la$; these are two conditions on $(\la,\eta)$, with $\la$ in a curve, and $\eta\mapsto\eta_{A(p_0)-\hat A}(M(\la))$ is affine onto $\R^3$, so this is a null set; and (f) the $\eta$ for which the planar field on the face is identically $0$ or has the rotation part $\mathbf c\cdot n_H=0$, a hyperplane.

\emph{The section.} There $w^\eta=\pr_{\perp n_\la}X^\eta\ne0$ by Lemma~\ref{lem:projection}.

\emph{The face.} The tangential part of $\mathbf b+\mathbf c\times M$ on the plane $M(H)$ is a planar Killing field; for $\mathbf c\cdot n_H\ne0$ it has exactly one zero in the plane, a centre of index $+1$, and by (t) it is not on the conic $M(\Lambda)$.

\emph{Open cells.} Let $T_\Lambda(\la)$ and $N_\Lambda(\la)$ be the unit tangent and the inner unit normal of the conic $M(\Lambda)$ in the plane $M(H)$, $\kappa_\Lambda(\la)>0$ its curvature, a positive function on the conic, and let us use the arc length of $M(\Lambda)$ as the parameter. Every support plane at $M(\la)$ contains the tangent line, so $\spn(n_\la,n_H)=T_\Lambda(\la)^\perp$. We have $n_\la\cdot N_\Lambda<0$: $M(D)$ lies on the side of the support line $M(H)\cap\la^\perp$ opposite to its exterior normal, which is the projection of $n_\la$ to $M(H)$ and is not zero because $\la^\perp\ne H$. As $n_H\cdot N_\Lambda=0$, every $n=a_0n_\la+b_0'n_H$ with $a_0,b_0'>0$ in the open cell has $n\cdot N_\Lambda<0$. On the cell over $\la$ we write $w=f\,\partial_rn+g\,T_\Lambda$, with $r$ the arc length from $n_\la$, $f=u^\eta(\la)\cdot\partial_rn$ and $g(\la)=T_\Lambda(\la)\cdot u^\eta(\la)=T_\Lambda(\la)\cdot(\mathbf b+\mathbf c\times M(\la))$ by (c), as $T_\Lambda$ is orthogonal to $n_H$; $g$ is real analytic in $\la$. At a zero $(\la_0,n_*)$ in the open cell, $u^\eta(\la_0)=s_*n_*$ with $s_*\ne0$, as $|\pr_{\perp n_\la}u^\eta|=|\pr_{\perp n_\la}X^\eta|>0$. Since $dM/d\la=T_\Lambda$ and $(\mathbf c\times T_\Lambda)\cdot T_\Lambda=0$,
\[
g'(\la_0)=\kappa_\Lambda N_\Lambda\cdot(\mathbf b+\mathbf c\times M(\la_0))=\kappa_\Lambda N_\Lambda\cdot u^\eta(\la_0)=\kappa_\Lambda s_*(N_\Lambda\cdot n_*),
\]
of the sign $-\operatorname{sgn}(s_*)$. Also $f(r,\la_0)=s_*\sin(r_*-r)$, where $r_*$ is the height of the zero, so for small $\delta_2$ the value $f(r_*\pm\delta_2,\la)$ has the sign $\mp\operatorname{sgn}(s_*)$ for $|\la-\la_0|\le\delta_3$, by continuity, and $g(\la_0\pm\delta_3)$ has the sign $\mp\operatorname{sgn}(s_*)$. The map $(r,\la)\mapsto(\la,n(r,\la))$ is a chart of $\GG(\Kb)$ near the zero, positively oriented with respect to the frame $(\partial_rn,T_\Lambda)$: $\partial_\la n\cdot T_\Lambda=-n\cdot\partial_\la T_\Lambda=-\kappa_\Lambda(n\cdot N_\Lambda)>0$. So on the boundary of the rectangle $[r_*-\delta_2,r_*+\delta_2]\times[\la_0-\delta_3,\la_0+\delta_3]$ the field has the same signs as the linear field $(-s_*(r-r_*),\kappa_\Lambda s_*(N_\Lambda\cdot n_*)(\la-\la_0))$, whose Jacobian $-\kappa_\Lambda s_*^2(N_\Lambda\cdot n_*)$ is positive. Lemma~\ref{lem:winding}, which requires only the continuity of $f$ in $\la$, gives index $+1$.

\emph{Finiteness.} We have $g'\ne0$ at the $\la$-coordinates of zeros in the cells, so these zeros are isolated; they cannot accumulate at the section, where $\pr_{\perp n_\la}X^\eta\ne0$, or at the tips, which is excluded by (t), so there are finitely many. The face carries at most one zero. All zeros in $D_-^\GG$ have index $+1$, so $\deg(D_-^\GG,w^\eta)\ge0$.
\end{proof}

\subsection{The final count}
\begin{proposition}\label{prop:final}
The set $\F$ consists of one point.
\end{proposition}
\begin{proof}
Suppose not. We take $N$ and the sequence $N_k\to N$, $N_k\ne N$, of Proposition~\ref{prop:baire}, and $(\alpha,\zeta)$, $w$ as in Sections~\ref{sec:field} and~\ref{sec:limitfield}, for a subsequence; $(\alpha,\zeta)$ is not trivial by Lemma~\ref{lem:nontrivial}. By time reversal we may assume that $d_+$ has a cone point. As announced in Section~\ref{sec:bairestep}, no restriction is placed on $\mathsf s$, the internal atoms or the configuration of the blocks of $N$. If $\theta$ is Fuchsian and $d_-$ has cone points, both surfaces miss the core by Lemma~\ref{lem:nocontact}(a), $\mathsf s$ is empty, and there are no atoms in contact.

\emph{Step 1.} Suppose that $\zeta$ on $\Vt_+$ is not of the form $Ax$. By Lemma~\ref{lem:three} there is a non-empty open set of Killing fields $\eta$, and for each of them three vertices $v_i\in\Vt_+$, outside the contact subsurface by Lemma~\ref{lem:fullblocks}(a), with non-degenerate zeros of $w^\eta$ in the interiors of the vertex cells and $\Zh(v_i)\ne\eta(M(x(v_i)))$. By Lemma~\ref{lem:generic}(b), (c) we choose such an $\eta$ that is good. If $\theta$ is Fuchsian and $d_-$ has no cone point, Lemma~\ref{lem:generic} is not available, and we choose instead an $\eta$ of this open set that satisfies (i) of Definition~\ref{def:good} and avoids the sets (t) and (f) of the proof of Lemma~\ref{lem:unbent}; the excluded set has measure zero: for (i) the proof of Lemma~\ref{lem:generic}(b)(i) applies without the dimension bound.

\emph{Step 2: $\theta$ is not Fuchsian, or both metrics have cone points.} By Proposition~\ref{prop:extcont}, $w^\eta$ is continuous on the $C^{1,1}$ sphere $\GG(\Kb)$. By Lemma~\ref{lem:clusters} and Section~\ref{sec:allconfig}, the zeros of $w^\eta$ on the cells over $\Lambda$ lie in the interiors of finitely many closed regions $D_i$ with disjoint interiors, zero-free boundaries and $\deg(D_i)=+1$, which do not contain the three vertex zeros: these lie in $\GG_+$, at a positive distance from the compact union of the cells, and the regions can be chosen close to the cells. There is a neighbourhood $O$ of the union of the cells such that the closure of $O$ minus the $D_i$ carries no zero. The zeros of $w^\eta$ outside $\bigcup D_i$ lie outside $O$, and the boundaries of the $D_i$ carry no zeros. So these zeros form a compact subset $Z_1$ of $\GG_+\cup\GG_-$, which is disjoint from the $D_i$ and contains the three vertex zeros. Let $U_\pm$ be open sets with compact closure in $\GG_\pm$, whose closures are disjoint from the $D_i$, with $Z_1\cap\GG_\pm\subset U_\pm$. Their boundaries carry no zeros. By Corollary~\ref{cor:posdeg}, $\deg(U_+,w^\eta)\ge3$ and $\deg(U_-,w^\eta)\ge0$. The complement of $U_+\cup U_-\cup\bigcup D_i$ carries no zero, so by the theorem of Poincar\'e and Hopf on the sphere,
\[
\deg(U_+)+\deg(U_-)+\sum_i\deg(D_i)=2 .
\]
So $3\le2$, a contradiction.

\emph{Step 2': $\theta$ is Fuchsian and $d_-$ has no cone point.} Then $S_+$ does not meet $C$ by Lemma~\ref{lem:unbent}(a), the surface $\St_+$ is polyhedral, and $\GG(\Kb)$ is the union of $\GG_+$, the section $\{(\la,n_\la)\}$ and $D_-^\GG$ (Lemma~\ref{lem:unbent}(b)). The field $w^\eta$ is continuous on $\GG(\Kb)$ by Lemma~\ref{lem:unbent}(d), and it does not vanish on the section, hence not on a closed annular neighbourhood $V^\circ$ of it. Let $U_+=\GG_+\setminus V^\circ$, an open set with compact closure in $\GG_+$ and zero-free boundary; shrinking $V^\circ$ we may assume that $U_+$ contains the three vertex zeros. By Corollary~\ref{cor:posdeg}, $\deg(U_+,w^\eta)\ge3$; by Lemma~\ref{lem:unbent}(d), $\deg(D_-^\GG\setminus V^\circ,w^\eta)=\deg(D_-^\GG,w^\eta)\ge0$. The theorem of Poincar\'e and Hopf gives $\deg(U_+)+\deg(D_-^\GG\setminus V^\circ)=2$. So $3\le2$, a contradiction.

\emph{Step 3.} Hence $\zeta=Ax$ on $\Vt_+$ for some $A\in\so$. By~\eqref{eq:equiv},
\[
\bigl(\alpha(\gamma)-A+\Ad(\theta(\gamma))A\bigr)x(\gamma v)=0\qquad\text{for }v\in\Vt_+,\ \gamma\in\Gamma .
\]
For fixed $\gamma$ the vectors $x(\gamma v)$ span $\R^{2,2}$, because the points $M(x(v))$, $v\in\Vt_+$, span $\R^3$ affinely (proof of Lemma~\ref{lem:three}). So $\alpha$ is the coboundary of $A$. Conjugating $N_k$ by $\exp(-\eps_kA)$ we may assume that $\alpha=0$ and $\zeta=0$ on $\Vt_+$. If $d_-$ has no cone point, then $\Vt_-=\emptyset$, and $(\alpha,\zeta)$ is now trivial, against Lemma~\ref{lem:nontrivial}. Otherwise we run Steps~1 and~2 on $S_-$, after time reversal: $\zeta=A'x$ on $\Vt_-$, and $A'$ commutes with $\theta(\Gamma)$, since $\alpha=0$ and the vectors $x(\gamma v)$, $v\in\Vt_-$, span $\R^{2,2}$. Both components of $\theta$ are Fuchsian representations, whose images have a trivial centralizer in $\mathfrak{sl}_2(\R)$, so $A'=0$, and $(\alpha,\zeta)$ is trivial: a contradiction.

The contradiction is reached for the sequence $N_k$ of Proposition~\ref{prop:baire}; so $\F$ does not have more than one point.
\end{proof}

If both surfaces of a realization meet the core in the empty set or in finitely many closed geodesics, then every sequence of realizations that converges to it satisfies the conclusions of Proposition~\ref{prop:baire} for large $k$, with $\mathsf s$ empty: complete geodesics in $\St_{\pm,k}$ converge to complete geodesics in $\St_\pm$, and they are lifts of the contact geodesics of $N$ by the uniqueness of closed geodesics in $\CAT(-1)$ metrics. In this case the argument above, in which all cells over $\Lambda$ are points or corner triangles, shows directly that such a realization is an isolated point of $\F$.

\subsection{Proof of Theorem~\ref{thm:main}}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:conn} the set $\F$ of convex realizations of $(d_+,d_-)$ is not empty, and by Proposition~\ref{prop:final} it has at most one point.
\end{proof}
\part*{Conclusion}
\section{Proofs of Theorem~\ref{thm:mainall} and of Corollary~\ref{cor:cont}}\label{sec:mainproof}

Let $d_+$ and $d_-$ be hyperbolic metrics on $S$ with finitely many cone points, possibly none, all of angle greater than $2\pi$. If at least one of them has a cone point, the pair has exactly one convex realization by Theorem~\ref{thm:main}, which is proved in Section~\ref{sec:count}. For every convex realization, Lemma~\ref{lem:nocontact}(b) shows that $S_+$ is the future boundary component of the convex core, or the whole core if the spacetime is Fuchsian, if $d_+$ has no cone point. After a reversal of time it shows the same for $S_-$ and the past boundary component if $d_-$ has no cone point. This proves the last statement of Theorem~\ref{thm:mainall}.

Suppose now that neither $d_+$ nor $d_-$ has a cone point. By Proposition~\ref{prop:conn} the pair $(d_+,d_-)$ has a convex realization. Let $(\Om(\theta),S_+,S_-)$ be a convex realization, and let $M=(x,y)\in\Teich\times\Teich$ be the marked spacetime $\Om(\theta)$, as in Section~\ref{sec:convcore}. If $M$ is not Fuchsian, then $S_+$ and $S_-$ are the future and the past boundary component of the convex core by the first paragraph. The isometries from $(S,d_\pm)$ to $S_\pm$ are compatible with the marking, and therefore the classes of $d_+$ and $d_-$ in $\Teich$ are the classes $m_+$ and $m_-$ of the metrics of these components. If $M$ is Fuchsian, then $S_+=S_-=C$, and the classes of $d_+$ and $d_-$ are both equal to the class $x$ of the metric of $C$, which is $m_+=m_-$ by definition. In both cases $I(M)=([d_+],[d_-])$. By Theorem~\ref{thm:main1} the map $I$ is injective, so that $M$ is determined by $d_+$ and $d_-$.

Let $(\Om',S'_+,S'_-)$ be a second convex realization, with the isometries $\phi'_\pm\colon(S,d_\pm)\to S'_\pm$, and let $\phi_\pm$ be those of the first one. By the preceding paragraph there is an isometry $F$ from $\Om(\theta)$ to $\Om'$ that respects the marking, the orientation and the time orientation. It maps the convex core onto the convex core and the future and the past boundary component onto the future and the past boundary component, respectively. By the first paragraph $F(S_\pm)=S'_\pm$. The map $\phi'^{-1}_+\circ F\circ\phi_+$ is an isometry of $(S,d_+)$ that is homotopic to the identity, because $\phi_+$ and $\phi'_+$ are compatible with the markings and $F$ respects them. An isometry of a closed hyperbolic surface of genus at least two that is homotopic to the identity is the identity. Hence $F\circ\phi_+=\phi'_+$, and in the same way $F\circ\phi_-=\phi'_-$. So the two realizations are equal, and the pair $(d_+,d_-)$ has exactly one convex realization.\qed

\begin{proof}[Proof of Corollary~\ref{cor:cont}]
By Theorem~\ref{thm:mainall} the realizations $N_n$ and $N$ exist and are unique. By Lemma~\ref{lem:smoothing}, applied to the two surfaces of $N_n$ as in the proof of Proposition~\ref{prop:conn}, there are smooth strongly convex realizations whose distance from $N_n$, and whose boundary metrics' distance from $d_n^\pm$, are at most $1/n$. These boundary metrics converge uniformly to $d_\pm$. So Lemma~\ref{lem:compact} shows that every subsequence of $N_n$ has a subsequence that converges to a convex realization of $(d_+,d_-)$, which is $N$ by Theorem~\ref{thm:mainall}. Hence $N_n\to N$. If the surfaces of $N_n$ met the core for infinitely many $n$, they would contain complete geodesics by Lemma~\ref{lem:contact}(a), and in the limit we would obtain a complete geodesic in $\St_+$ or $\St_-$, which is contained in $\Ct$ by the same lemma; so if the surfaces of $N$ do not meet the core, those of $N_n$ do not either, for large $n$.
\end{proof}

\appendix
\section{A direct proof of local uniqueness}\label{sec:appendix}

In the proof of Theorem~\ref{thm:main2} we need uniqueness for prescribed bending laminations only in a neighbourhood of a given spacetime. This local statement can be obtained directly from the infinitesimal rigidity theorem of Prosanov, Schlenker and Smith~\cite[Thm.~1.1.5]{PSS26} in the following way. As in Section~\ref{sec:Kproof}, let $X=(\Teich\times\Teich)\setminus\Delta$ be the space of non-Fuchsian spacetimes. Let $\mathcal L\colon X\to\ML\times\ML$, $\mathcal L(M)=(l,\mu)$, be the map given by the bending laminations. It is continuous by~\eqref{eq:Einverse}.

\begin{theorem}\label{thm:local}
Every $M\in X$ has a neighbourhood on which $\mathcal L$ is injective. Consequently, $\mathcal L$ is a local homeomorphism.
\end{theorem}

The second statement follows from the first by invariance of domain, since $X$ and $\ML\times\ML$ are manifolds of dimension $12g-12$. We approximate $\mathcal L$ by maps that are defined by surfaces of constant curvature, as in~\cite[Sec.~7]{PSS26} and, for hyperbolic manifolds, in~\cite[Sec.~4]{DS24}.

Let $M\in X$. The complement of the convex core has a past and a future component. By a theorem of Barbot, B\'eguin and Zeghib~\cite{BBZ11}, in the form stated in~\cite[Sec.~7.3]{PSS26}, each of them has a unique foliation by closed spacelike surfaces $S_\kappa^-(M)$ and $S_\kappa^+(M)$, respectively, of constant curvature $\kappa\in(-\infty,-1)$. These surfaces are strongly convex, and together $S^-_\kappa(M)$ and $S^+_\kappa(M)$ bound a compact neighbourhood $N_\kappa(M)$ of the convex core. They approach the core as $\kappa\to-1$ and the past and the future singularity of $M$ as $\kappa\to-\infty$. Let $h_\kappa^\pm(M)\in\Teich$ be the class of the hyperbolic metric $|\kappa|\,I_\kappa^\pm$, where $I_\kappa^\pm$ is the induced metric of $S_\kappa^\pm(M)$.

\begin{lemma}\label{lem:ksurfaces}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The surfaces $S_\kappa^\pm(M)$ depend smoothly on $\kappa$ and $M$. For every closed curve $c$ that is not contractible, the length $L_c(S_\kappa^\pm(M))$ of the closed geodesic of $S^\pm_\kappa(M)$ homotopic to $c$ decreases as $\kappa$ decreases.
\item The map $G_\kappa\colon X\to\Teich\times\Teich$, $G_\kappa(M)=(h_\kappa^-(M),h_\kappa^+(M))$, is a local diffeomorphism.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In this proof let $B$ be the shape operator of $S=S_\kappa^\pm(M)$, with the sign for which it is positive definite. By the Gauss equation $\kappa=-1-\det B$. If $S$ moves with normal velocity $f$, where $f>0$ means that it moves away from the convex core, then the first variations of $B$, of the curvature and of the induced metric are
\[
\dot B=f(\id+B^2)-\Hess f,\qquad \dot\kappa=-\det B\,\operatorname{tr}\bigl(B^{-1}\dot B\bigr),\qquad \dot I=-2f\,I(B\,\cdot,\cdot).
\]
The operator $f\mapsto\operatorname{tr}(B^{-1}\dot B)=\operatorname{tr}(B^{-1}+B)f-\operatorname{tr}(B^{-1}\Hess f)$ is elliptic of index zero, and its coefficient of order zero is positive. By the maximum principle it is invertible, and its inverse maps positive functions to positive functions. The implicit function theorem gives closed surfaces of constant curvature that depend smoothly on $\kappa$ and $M$. They lie outside the core. At the points of such a surface where the curvature of the leaf through the point is largest or smallest, the surface touches this leaf from one side, and the maximum principle shows that it is itself a leaf. This proves the first statement. If $\kappa$ decreases, then $\operatorname{tr}(B^{-1}\dot B)>0$ and therefore $f>0$. By the formula for $\dot I$ the induced metrics decrease along the curves orthogonal to the leaves, and so do the lengths $L_c$.

(b) Let $v$ be a tangent vector of $X$ at $M$ with $dG_\kappa(v)=0$. Both metrics $I_\kappa^\pm$ have constant curvature $\kappa$ along a curve in the direction of $v$, and their classes in $\Teich$ are constant to first order. Their first variations are thus Lie derivatives, and the induced metric on the boundary of $N_\kappa(M)$ is constant to first order up to isotopy. By~\cite[Thm.~1.1.5]{PSS26}, which applies because the boundary of $N_\kappa(M)$ is smooth and strongly convex, the first variation of $N_\kappa(M)$ is trivial. The holonomy is then constant to first order up to conjugation, and $v=0$. The dimensions of $X$ and $\Teich\times\Teich$ are equal.
\end{proof}

\begin{lemma}\label{lem:kconvergence}
For every closed curve $c$ that is not contractible, $L_c(S_\kappa^-(M))\to i(l,c)$ and $L_c(S_\kappa^+(M))\to i(\mu,c)$ as $\kappa\to-\infty$, uniformly for $M$ in compact subsets of $X$.
\end{lemma}
\begin{proof}
It is enough to consider $S_\kappa^-$, since a change of the time orientation exchanges the two cases. The past singularity of $M$ is the real tree dual to $l$~\cite{BB09}. By a theorem of Belraouti~\cite[Thm.~2.10]{Bel17} the universal covers of the surfaces $S_\kappa^-(M)$, with the action of $\Gamma$, converge to this tree in the equivariant Gromov topology. The theorem is stated for the levels of a time function on the whole spacetime, but it concerns only the levels near the singularity, and the surfaces $S_\kappa^-(M)$ are the levels of such a function on the past component. Let $\gamma\in\Gamma$ be in the class of $c$. For a point $q$ of the tree there are points $p_\kappa$ of the universal covers such that $d(p_\kappa,\gamma^jp_\kappa)\to d(q,\gamma^jq)$ for $j=1,2$. By hyperbolic trigonometry $L_c(S^-_\kappa(M))$ differs from $d(p_\kappa,\gamma^2p_\kappa)-d(p_\kappa,\gamma p_\kappa)$ by at most $C|\kappa|^{-1/2}$ with a universal constant $C$. In a real tree the translation length of $\gamma$, which is $i(l,c)$ here, is the maximum of $0$ and $d(q,\gamma^2q)-d(q,\gamma q)$. It follows that $L_c(S_\kappa^-(M))\to i(l,c)$ for every $M$. By Lemma~\ref{lem:ksurfaces}(a) the functions $M\mapsto L_c(S_\kappa^-(M))$ are continuous and decrease as $\kappa\to-\infty$. Their limit $M\mapsto i(l,c)$ is continuous as well. By Dini's theorem the convergence is uniform on compact sets.
\end{proof}

Fix $m_0\in\Teich$ and simple closed curves $c_1,\dots,c_r$ such that $\nu\mapsto(i(\nu,c_j))_j$ is a topological embedding of $\ML$ into $\R^r$. For $\nu\in\ML$ and every $j$ we have
\begin{equation}\label{eq:DSlength}
\bigl|L_{c_j}(E_L^\nu(m_0))-i(\nu,c_j)\bigr|\le L_{c_j}(m_0)
\end{equation}
by~\cite[Lemma~4.4]{DS24}. By~\ref{E2} there are unique $\nu_\kappa^\pm(M)\in\ML$ with $E_L^{\nu_\kappa^\pm(M)}(m_0)=h_\kappa^\pm(M)$. We put
\[
\Psi_\kappa\colon X\to\ML\times\ML,\qquad \Psi_\kappa(M)=|\kappa|^{-1/2}\bigl(\nu_\kappa^-(M),\nu_\kappa^+(M)\bigr).
\]
This map is the composition of $G_\kappa$ with a homeomorphism from $\Teich\times\Teich$ onto $\ML\times\ML$, so that it is a local homeomorphism by Lemma~\ref{lem:ksurfaces}(b). Since $L_{c_j}(h_\kappa^\pm(M))=|\kappa|^{1/2}L_{c_j}(S_\kappa^\pm(M))$, the numbers $|\kappa|^{-1/2}i(\nu_\kappa^\pm(M),c_j)$ and $L_{c_j}(S_\kappa^\pm(M))$ differ by at most $|\kappa|^{-1/2}L_{c_j}(m_0)$ according to~\eqref{eq:DSlength}. With Lemma~\ref{lem:kconvergence} we conclude that $\Psi_\kappa\to\mathcal L$ as $\kappa\to-\infty$, uniformly on compact subsets of $X$, for the distance on $\ML\times\ML$ that is defined by the numbers $i(\cdot,c_j)$. We fix a sequence $\kappa_n\to-\infty$ and write $\Psi_n=\Psi_{\kappa_n}$.

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Let $M\in X$, $z=\mathcal L(M)$ and $F=\mathcal L^{-1}(z)$.

\emph{Step 1: the fibre.} The pair $z=(l,\mu)$ fills $S$ by Lemma~\ref{lem:fill}, and $F$ is compact by~\cite[Prop.~1.8]{BS12}. By~\eqref{eq:Ksystem} and its converse, $F$ is the set of all $(x',E_R^{2l}(x'))$ with $E_R^{2l}(x')=E_L^{2\mu}(x')$. Earthquakes along a fixed lamination are real analytic, and hence $F$ is a compact real analytic set. Such a set can be triangulated by a theorem of {\L}ojasiewicz; see~\cite{Sul71}. In particular, the component $F_0$ of $F$ that contains $M$ is open in $F$, and it is itself a compact real analytic set.

\emph{Step 2: cells.} Let $U$ be a relatively compact open neighbourhood of $F_0$ in $X$ with $F\cap\overline U=F_0$. The compact set $\mathcal L(\partial U)$ does not contain $z$. Let $K\subset\ML\times\ML$ be a closed ball in a chart, with $z$ in its interior and disjoint from $\mathcal L(\partial U)$. For large $n$ we have $\Psi_n(\partial U)\cap K=\emptyset$ and $\Psi_n(F_0)\subset\operatorname{int}K$. The set $U\cap\Psi_n^{-1}(K)=\overline U\cap\Psi_n^{-1}(K)$ is then compact, and $\Psi_n$ restricts to a proper local homeomorphism from this set to $K$. This is a covering map, and since $K$ is simply connected, every component of $U\cap\Psi_n^{-1}(K)$ is mapped homeomorphically onto $K$. Let $D_n$ be the component that contains the connected set $F_0$. It is a closed cell in $U$, and $F_0$ is contained in its interior.

\emph{Step 3: $F_0=\{M\}$.} The neighbourhood $U$ in Step~2 can be chosen arbitrarily small. Hence $F_0$ is the intersection of a decreasing sequence of closed cells, and by the continuity of \v{C}ech cohomology its reduced cohomology with coefficients in $\mathbb Z/2$ vanishes. On the other hand, a compact real analytic set of dimension $d$ has non-zero homology with coefficients in $\mathbb Z/2$ in degree $d$ (\cite{BH61}, see also~\cite{Sul71}). It follows that $d=0$, and the connected set $F_0$ is a point. Since $M\in X$ was arbitrary, all fibres of $\mathcal L$ are discrete.

\emph{Step 4: injectivity near $M$.} We use an argument of Dular and Schlenker~\cite[Lemma~4.10]{DS26}. Let $U$, $K$ and $D_n$ be as in Step~2, where now $F_0=\{M\}$. Let $V\subset U$ be a connected neighbourhood of $M$ with $\overline V\subset U$ and $\mathcal L(\overline V)\subset\operatorname{int}K$. For large $n$ we have $\Psi_n(V)\subset K$, and therefore $V\subset D_n$. We claim that $\mathcal L$ is injective on $V$. Suppose that $M_1,M_2\in V$ are different and that $\mathcal L(M_1)=\mathcal L(M_2)=z'$. By Step~3 the point $M_1$ is isolated in $\mathcal L^{-1}(z')$. There is an open neighbourhood $U_1$ of $M_1$ with $\overline{U_1}\subset U$ and $M_2\notin\overline{U_1}$, such that $z'\notin\mathcal L(\partial U_1)$. Choose a connected open neighbourhood $W\subset K$ of $z'$ whose closure is disjoint from $\mathcal L(\partial U_1)$. For large $n$ the points $\Psi_n(M_1)$ and $\Psi_n(M_2)$ are in $W$, and $\Psi_n(\partial U_1)\cap W=\emptyset$. The set $D_n\cap\Psi_n^{-1}(W)$ is homeomorphic to $W$, and thus it is connected. It contains $M_1\in U_1$ and $M_2\notin\overline{U_1}$, but it does not meet $\partial U_1$. This is a contradiction.
\end{proof}
\section{Index of notation for Part~II}\label{sec:notationindex}

The numbers refer to the sections in which a symbol is introduced. Symbols that are used only inside one proof are not listed.

\medskip
\noindent\emph{Spacetimes and surfaces.}\par
\begin{tabular}{@{}p{0.2\textwidth}p{0.72\textwidth}@{}}
$S$, $g$, $\Gamma$, $\gamma$ & the surface, its genus, its fundamental group, elements of $\Gamma$ (\ref{sec:theorem}, \ref{sec:notation})\\
$d_\pm$, $V_\pm$ & the two cone metrics and their sets of cone points (\ref{sec:theorem}, \ref{sec:struct})\\
$\theta=(\rho_l,\rho_r)$, $\gamma_l$, $\gamma_r$ & the holonomy and its factors (\ref{sec:notation})\\
$\AdS$, $\R^{2,2}$, $\bil\cdot\cdot$ & anti-de Sitter space and its linear model (\ref{sec:notation})\\
$\mathcal K$, $J_0$ & the future unit timelike Killing field $X\mapsto J_0X$ (\ref{sec:notation})\\
$\Lambda$, $\la$, $\varphi$ & the limit curve, its points, the boundary homeomorphism (\ref{sec:notation})\\
$\Om(\theta)$, $\Omt$, $C$, $\Ct$, $\Cb$ & spacetime, domain of dependence, convex core and its lifts (\ref{sec:notation})\\
$\partial C_\pm$, $m_\pm$, $\beta_\pm(\theta)$ & boundary components of the core, their metrics and bending laminations (\ref{sec:laminations})\\
$S_\pm$, $\St_\pm$, $K_\pm$ & the two surfaces, their lifts, the hulls of $\St_\pm\cup\Lambda$ (\ref{sec:theorem}, \ref{sec:convexsurf})\\
$\Sh_\pm$, $\Vt_\pm$, $x$ & universal covers of $(S,d_\pm)$, vertices, the realization map (\ref{sec:struct})\\
$N$, $N_k$, $x_k$, $\theta_k$ & realizations and their data; objects of $N_k$ carry the index $k$ (\ref{sec:nearby})\\
$\F$ & the set of convex realizations of $(d_+,d_-)$ (\ref{sec:conn})\\
$\nu$ & duals of planes, support duals (inner normals) (\ref{sec:notation}, \ref{sec:convexsurf})\\
$\alpha$, $V_\alpha$, $X(\la)$ & the cocycle, its field on $\Lambda$, and $JV'/\la_0$ (\ref{sec:notation}, \ref{sec:quoted}, \ref{sec:uvector})\\
$\mu(\gamma)$, $\la(\gamma)$, $\delta(\gamma)$ & repelling point, attracting point and decay rate (\ref{sec:infinity})
\end{tabular}

\medskip
\noindent\emph{Contact with the core.}\par
\begin{tabular}{@{}p{0.2\textwidth}p{0.72\textwidth}@{}}
atom, block, full block & closed leaf of $\beta_\pm$; component of $\partial C_\pm$ minus atoms; block in contact (\ref{sec:blocks})\\
$\mathsf A_\pm(N)$ & the union of the contact components (\ref{sec:blocks})\\
$\mathsf s$, $\mathcal A$, $\F(\mathsf s,\mathcal A,j)$ & types, multicurves, closed sets of the Baire step (\ref{sec:baire})\\
$\Sigma$, $\Sit$, $\Gamma_\Sigma$, $\Lambda_\Sigma$ & a contact component, a lift, its stabilizer, its limit set (\ref{sec:heights}, \ref{sec:normals})\\
$m$ & the hyperbolic metric $d_+|_\Sigma$ (\ref{sec:heights})\\
$\beta$, $\beta_k$ & bending of $N$ and $N_k$ on the interior of $\Sigma$ (\ref{sec:heights}, \ref{sec:baire})\\
$\Psi$, $\Psi_k$, $B_k$ & isometries of the Mess form and the relative cocycle (\ref{sec:messform}, \ref{sec:baire})\\
$R^k_q$ & frames between $x$ and $x_k$ (\ref{sec:baire})\\
$\mathbf a$, $\kappa$, $\varkappa_\nu$ & acceleration measure, curvature measure, $-\bil\nu{\mathbf a}$ (\ref{sec:heights})\\
$F_1$, $F_2$, $P_i$, $\nu_i$, $\mathsf R$ & faces, planes and duals at an atom; rotation about it (\ref{sec:leaves})
\end{tabular}

\medskip
\noindent\emph{Laminations and train tracks.}\par
\begin{tabular}{@{}p{0.2\textwidth}p{0.72\textwidth}@{}}
$\mathsf X_L$, $\mathsf R_L$ & unit infinitesimal translation along $L$; unit infinitesimal bending about $x(L)$ (\ref{sec:laminations}, \ref{sec:bendsetting}, \ref{sec:transfer})\\
$E^{l,r}_\beta$, $\rho^{l,r}_\beta$, $\theta_\beta$, $\mathrm{Pl}_\beta$, $\iota_p$ & earthquake cocycles, holonomies, pleated map, rotation by $\pi$ (\ref{sec:laminations})\\
$\mathcal L$, $p_0$, $d_0$ & Hausdorff limit of supports, base point, its distance from $\mathcal L$ (\ref{sec:bendsetting})\\
$\tau$, $U(\tau)$, $e$, $\mathsf k_e$, $\mathbf p(L)$ & train track, tie neighbourhood, edges, ties, train path of a carried geodesic (\ref{sec:bendsetting}, \ref{sec:comb})\\
$s_k$, $\mathfrak a_0$, $\mathfrak a$ & weight differences, direction cocycle, transverse cocycle (\ref{sec:bendsetting}, \ref{sec:cut})\\
$\mathsf p$, $\mathcal W_r$, $\mathcal W_r(\beta^1)$ & edge paths and words, words of depth $r$ (\ref{sec:comb})\\
$\mathfrak g$, $r(\mathfrak g)$, $\mathfrak g^\pm$ & gaps of $\mathcal L$, their depth, entry and exit sides (\ref{sec:cut}, \ref{sec:ucoef})\\
$A$, $A^q$, $A_D$, $\mathfrak n(\mathfrak g)$ & the infinitesimal bending map, its normalized values, cut values (\ref{sec:transfer}, \ref{sec:ucoef})
\end{tabular}

\medskip
\noindent\emph{The vector fields.}\par
\begin{tabular}{@{}p{0.2\textwidth}p{0.72\textwidth}@{}}
$M$, $e_0$, $J$, $y'$ & affine chart, base vector, $\operatorname{diag}(1,1,-1)$, spatial part (\ref{sec:chart})\\
$\Kb$ & the convex body $\conv(M(\St_+)\cup M(\St_-)\cup M(\Lambda))$ (\ref{sec:chart})\\
$\GG(\cdot)$, $\GG_\pm$, $\GG_k$ & normal bundles (\ref{sec:index}, \ref{sec:limitfield})\\
$N_v$, $N_\la$, $N^*_\la$, $n_\la$ & normal cones, cells, cones of support duals, $J\la'/|J\la'|$ (\ref{sec:index}, \ref{sec:onesided})\\
$\eps_k$, $\zeta_k$, $\zeta$ & normalization, normalized difference and its limit (\ref{sec:field})\\
$\bar x_k$, $\xi_k$ & midpoint map and difference (\ref{sec:midpoint})\\
$\Zh$, $\Zh_k$, $w$, $w_k$, $w^\eta$ & Pogorelov fields and their tangential parts (\ref{sec:index}, \ref{sec:limitfield})\\
$\eta$, $\eta_A$ & Euclidean Killing fields (\ref{sec:index})\\
$u(\la)$, $u^\eta$, $X^\eta$, $V^\eta$ & the limit vector and its variants for $\Zh-\eta$ (\ref{sec:uvector}, \ref{sec:corners}, \ref{sec:generic})\\
$S_1(q)$, $S_1(\la)$ & weighted bending crossed by $[p_0,q]$ or $[p_0,\la)$ (\ref{sec:normals})\\
$\mathsf F_d$, $\mathcal U_X$, $f_X$, $\upsilon$, $\upsilon^\perp$ & height bound, coefficients along the attracting direction (\ref{sec:normals}, \ref{sec:ucoef}, \ref{sec:generic})\\
$\mathcal E(D)$, $\mathcal E_1$, $\mathcal E_2$, $\mathcal E_{S_0}$ & error terms (\ref{sec:ucoef}, \ref{sec:uvector})\\
$E^*$, $E^\varrho$, $N^\Sigma_\la$, $n^{\rm tip}_\la$ & points with finite $S_1$, long whiskers, one-sided part of a cell, tip (\ref{sec:uvector}, \ref{sec:corners}, \ref{sec:generic})\\
$\sigma$, $\sigma^*_\varrho$, $\Xi_\varrho$ & slope, monotone modification, its Stieltjes measure (\ref{sec:generic})\\
$\Pi_\la$, $\mathbf e_\la$, $\mathbf t_\la$ & plane of a whisker, its normal, its direction (\ref{sec:generic})\\
$a$, $a'$, $a''$, $a_1$, $b_0$ & H\"older exponent of $\varphi$ and derived exponents (\ref{sec:quoted}, \ref{sec:normals})
\end{tabular}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}